\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[left=.96in,right=.96in,top=.86in,bottom=.86in]{geometry}
\usepackage{xcolor,booktabs,array}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={The even ramp factor in the Sidon window--table problem},pdfauthor={Chengyi Fang}}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf1}
\newcommand{\pf}[1]{\S\ref{pf-#1}}
\newcommand{\Nneg}{\mathcal N}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\allowdisplaybreaks
\title{The even ramp factor in the Sidon window--table problem}
\author{\href{https://orcid.org/0009-0006-1237-7763}{Chengyi Fang}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
The autocorrelation of the one-sided linear ramp is the limiting profile in the sharp window--table bound of Akwei and Williams. We study the radius and table cost required to approach it with a single real even window. At support radius \(R\), allowing the square to change sign gives an error of order \(R^{-3/2}e^{-\rho R}\), where \(\rho=2.088843\ldots\) is the height of the first spectral branch point. Pointwise nonnegativity forces a strict loss in the exponent. A compact repair within \(1.966\) times the cutoff radius attains both table covers, has exact energy, and gives complete cost of order \(R^{-1/2}e^{-\rho R/1.966}\). Under subexponential growth of one real Laplace transform the optimal exponent is \(\rho/2\). If the combined autocorrelation error \(\varepsilon\) and its positive exterior first moment \(T\) are prescribed, the least complete excess has order \(\varepsilon^2+T\). Fixed smooth interior directions admit an exact spectral cost. The negative mass of the canonical factor is the limiting sharp separation constant, and the one-sided loss from this value at \(L^1\) autocorrelation error \(e\) has sharp order \(e^{2/3}\), even for complete compact witnesses. A finite certificate gives the product gap \(3/12500\) for nonnegative symmetric single windows.
\end{abstract}

\section{The WT problem and the ramp}
Write \(\widetilde w(x)=w(-x)\) for real windows. In the window--table method of Carter, O'Bryant and Tao \cite{cot}, a finite law consists of pairs \(w_i,t_i\) of bounded real functions with probabilities \(p_i\). Each \(w_i\) has integral one and support in \([0,v]\). The parameter \(\sigma\) satisfies \(\sigma\ge2v\); each \(t_i\) is supported in \([-v,\sigma]\) and is one on \((0,\sigma-v)\). The inequalities are
\[
 \sum_i p_i(w_i*\widetilde w_i)\ge0 \ \text{on }\R,\qquad
 \sum_i p_i(w_i*t_i)\ge1\ \text{on }[0,\sigma].
\]
The actual costs are \(\beta=\sum_i p_i\|w_i\|_2^2\) and \(\alpha=\sum_i p_i\|t_i\|_2^2-\sigma\). Randomizing the table conditionally on its window leaves the cover unchanged on replacing it by its conditional mean and can only lower \(\alpha\). The estimates below use the actual costs on upper bounds; increasing an allowed budget preserves all lower bounds.

Akwei and Williams proved that the infimum of \(\alpha\beta\) is \(8/9\), including the separate restrictions to a deterministic law or to atomwise symmetric lists \cite{aw}. They use Akwei's deterministic one-sided ramp discretizations and centered box ensembles to realize the two restricted infima \cite{akwei-limit,akwei-box}. They derived a two-ended renewal identity, stability of the mean autocorrelation, and a logarithmic obstruction for the normalized declared width. Their verification supplement also gives a strict gap for a nonnegative single symmetric window and a finite width-seven witness. An approximation theorem for an individual joint WT law gives the same infimum when a \emph{single signed symmetric pair} must reproduce the input law's autocorrelation and symmetrized cover \cite{even}. In what follows, witnesses approach a specified extremal profile, and we measure their cost at a specified radius or autocorrelation error.

The autocorrelation of \(w(t)=2(1-t)\one_{[0,1]}(t)\) is
\[
 A(t)=\bigl(4/3-2|t|+(2/3)|t|^3\bigr)\one_{|t|\le1}.
\]
We use \(\widehat f(\xi)=\int e^{-it\xi}f(t)\,dt\), and put \(g=|\widehat w|=\sqrt{\widehat A}\), \(W=g^\vee\). A dilation sets the energy of each single-window witness to \(4/3\) while preserving the product. We take the mass-one real window \(V\) to be even about zero. Let \(B=V*V\), \(\Delta=\alpha\beta-8/9\), and set
\[
 e_1=\|B-A\|_1,\quad e_\infty=\|B-A\|_\infty,\quad
 \varepsilon=e_1+e_\infty,\quad T=\int_1^\infty tB(t)\,dt\quad(B\ge0).
\]
A \emph{complete} witness uses a bounded compact normalized window, an everywhere nonnegative \(B\), and a finite table meeting both end covers and the plateau condition. We keep three lengths distinct: \(a\) is a cutoff of \(W\), \(R\) bounds the actual support of \(V\) in \([-R,R]\), and \(H=v/2\) is the declared window half-width available to position both table shoulders. In particular \(B\) is supported in \([-2R,2R]\). A bound exponential in \(R\) is stated in \(H\) only when the construction also bounds \(H\).

\section{Spectral recovery, and the obstruction at a fixed radius}
The bilateral Laplace transform of the ramp is \(2(z-1+e^{-z})/z^2\). Write \(-\rho+iy\) for its first zero with positive imaginary part. The simple conjugate branch points of \(g\) above the real Fourier axis have height \(\rho=2.088843\ldots\) and opposite real coordinates \(y=7.461489\ldots\). The parity obstruction for an exactly compact even square root, including the rescaled one-dimensional spherical correlation, was identified by Ehm, Gneiting and Richards \cite{egr}. Akwei suggested combining the coincident ramp and renewal zeros with WT stability \cite{exchange}. The estimates below use the physical-space tail of the square root and the sign restrictions on its autocorrelation.

\begin{theorem}\label{th:profile}
The real even function \(W\) is in \(L^1\cap L^2\), has mass one and squared energy \(4/3\). As \(x\to+\infty\),
\[
 W(x)=e^{-\rho x}x^{-3/2}\bigl(2\Re(c e^{iyx})+O(x^{-1})\bigr),\quad c\ne0.
\]
For every real even integrable \(V\) of mass one and \(\|V\|_2^2=4/3\) with small \(e_1\), \(\|V-W\|_2\ll e_1^{1/4}\). For bounded even mass-one windows of radius \(R\), with the square allowed to change sign, the least \(\varepsilon\) is \(\asymp\delta_R\), where \(\delta_R=R^{-3/2}e^{-\rho R}\). The same order is valid if energy \(4/3\) is imposed.
\end{theorem}
\begin{proof}
On the real line \(g(\xi)\asymp(1+|\xi|)^{-1}>0\). For \(|\xi|\le c_0e_1^{-1/2}\), the real function \(\widehat V\) has positive sign by continuity from zero and \(|\widehat V^2-g^2|\le e_1\). Hence \(|\widehat V-g|\ll e_1(1+|\xi|)\). The square integral of this bound is \(O(\sqrt{e_1})\). The target tail contributes \(O(\sqrt{e_1})\); equality of total energies and integration of \(|\widehat V^2-g^2|\) on the central interval give the same bound on the tail of \(\widehat V^2\). Plancherel proves recovery. In particular every normalized near-optimal single even WT window converges to \(W\), by Akwei--Williams' \(e_1\le24\sqrt\Delta+31\Delta\).

To obtain the displayed tail one shifts the Fourier contour above the nearest pair of simple zeros after subtracting \(2/\sqrt{z^2+c_0^2}\) with \(c_0>\rho\) above the new contour. Each square-root jump has a nonzero leading coefficient times the square root of its height above the zero. Laplace integration gives the power \(x^{-3/2}\); the remainder contour and subtracted function decay faster. Filtering \(W\) by a fixed compact smooth kernel nonzero at these zeros retains this tail. Filtering \(V\) by the same kernel controls \(V-W\) uniformly to \(O(e_1)\), using the phase bound on the central frequencies and rapid decrease outside. One oscillation beyond the filtered support therefore forces \(e_1\gg\delta_R\). Conversely truncation, mass normalization and bounded clipping give \(\varepsilon\ll\delta_R\) by Young's inequality. Starting at \(R-1\) allows the \(1+O(\delta_{R-1})\) energy dilation. The frequency-tail estimate without a uniform energy assumption and the exact clipping estimates are proved in \pf{wt-ramp-tail} and \pf{ramp-root}.
\end{proof}

\begin{theorem}\label{th:strict}
For every sufficiently large real \(a\), the normalized cutoff \(b_a=W\one_{[-a,a]}/\int_{-a}^aW\) has an autocorrelation dip at a lag \(a+O(1)\) of depth at least \(c\delta_a\), persisting on an interval of fixed positive length. There are \(d_1,d_2,e_0>0\) such that for sufficiently large actual radius \(R\) every real even mass-one window with \(B\ge0\) has \(e_1\ge e^{-(\rho-d_1)R}\). Already \(\int_{-1}^1|B-A|\le e_0\) forces \(T\ge e^{-(\rho-d_2)R}\). Every normalized complete witness then satisfies \(\Delta\gg e^{-(\rho-d_2)R}\).
\end{theorem}
\begin{proof}
At \(a+s\), the leading cutoff square is the real part of \(e^{iy(a+s)}\) times an explicit incomplete Laplace integral. For \(s\) large and bounded this integral is \(2c\,s^{-1/2}+O(s^{-3/2})\); choosing \(s\) in a fixed full oscillation gives the dip, with uniform errors (\pf{ramp-root}). This local argument bounds the \(L^2\) size of any repair below by \(c\delta_a\). A strict exponential loss requires all lags. After a fixed positive smoothing, sample the nonnegative square at two interlaced sequences of macroscopic lags outside the support of the window. The two first-branch contributions have alternating phase, giving estimates for two real components of an endpoint Laplace transform. Polynomial interpolation on a contiguous block forces its low moments to be small, contradicting nonzero canonical mass still recovered inside the core. The bounds for both phases, the degree, and the interpolation remainder are in \pf{strict-loss}. To retain only interior control, first take the two moving simple zeros of the transform of \(B\one_{[-1,1]}\) and use a compact convolution-power filter on an expanding frequency interval (\pf{band-limited-moment}, \pf{strict-exterior-loss}). Finally \(K([0,t-1])\ge t\) for \(t>1\), so the nonnegative exterior contribution to the renewal identity below gives \(\Delta\ge4T/3\).
\end{proof}
The signed analogue has absolute exterior moment \(\int_1^{2R}t|B(t)|\,dt\) of optimal order \(R^{-1/2}e^{-\rho R}\) when the interior error is \(O(R^{-2})\) (\pf{adaptive-band-moment}). Thus positivity changes the possible exponential rate even when only the exterior is charged.

\section{Complete repairs and the role of tilted tails}
\begin{theorem}\label{th:repair}
For every sufficiently large \(a\), a complete deterministic symmetric witness has a window \(V_a\) with
\[
 \begin{gathered}
 \|V_a-b_a\|_1+\|V_a-b_a\|_2=O(\delta_a),\qquad
 R\le(983/500)a+o(1),\qquad H=O(a),\\
 \varepsilon\asymp\delta_a,\qquad
 T\asymp\inf_{\rm tables}\Delta\asymp\Delta_{\rm constructed}\asymp a\delta_a .
 \end{gathered}
\]
For each sufficiently large prescribed \(R\) this gives \(\varepsilon\asymp R^{-3/2}e^{-500\rho R/983}\) and complete cost \(\asymp R^{-1/2}e^{-500\rho R/983}\).
\end{theorem}
\begin{proof}
Two positive slowly varying peaks at \(\pm a\) dominate the sign-changing convolution of the removed tail near its first oscillations. A signed collection of small exterior pulses approximates the oscillatory branch contribution farther out. A positive truncated Gaussian supplies the remaining square at lags beyond the cancellation interval. The inequalities for these three regions join with positive margins. A bounded approximation, mass normalization and simultaneous energy dilation preserve those margins. All estimates on the two peaks and the joins appear in \pf{positive-core-repair}. The half-plane Green interpolation criterion, including the real pulse coefficients, their support and their tilted budget, is proved in \pf{half-plane-cut-radii}. For \(983/500\), the explicitly specified affine node density on \([1.113,1.270]\) satisfies each inequality with an outward rational margin (\pf{green-radius-1966}). The positive peaks retain exterior mass of order \(\delta_a\) at distance comparable to \(a\). Consequently the moment and its lower cost have order \(a\delta_a\). Section~\ref{sec:cost} supplies the matching finite table. Decreasing the core by a fixed constant absorbs the final \(o(1)\) for an assigned support radius.
\end{proof}

\begin{theorem}\label{th:tilt}
Let \(m_V(s)=\int e^{st}V(t)\,dt\). In the subclass \(\log(1+m_V(\rho))=o(R)\), the optimal exponential rate in actual radius is \(\rho/2\) for \(e_1\) with \(B\ge0\), for \(T\) with \(B\ge0\) and vanishing interior error, and for complete normalized table cost. An explicit sequence attains these exponents with \(R=2a+O(1)\) and \(O(\delta_a)\) repair. An \(O(\delta_a)\) repair in \(L^2\) at \(R\le B_0a\), \(1<B_0<2\) fixed, with nonnegative square, must have exponentially large tilted exterior variation.
\end{theorem}
\begin{proof}
For compact even \(V\), \(|\widehat V(x+is)|^2=|\widehat B(x+is)|\le m_V(s)^2\); continuity from zero gives \(m_V(s)>0\). Cauchy--Schwarz and Plancherel give, for a compact filter \(\phi\) of radius \(h\),
\[
 \int e^{st}|(V*\phi)(t)|\,dt
       \le \sqrt{2(R+h)}\,m_V(s)\|e^{st}\phi\|_2 .
\]
The bound remains subexponential for the moving heights \(s\to\rho\) and filter supports \(h=o(R)\) used to study \(T\). The macroscopic sign argument in \pf{subexponential-tilt-exponent} now applies to the smoothed factor; \pf{single-laplace-exponent} checks both choices of filter. Without exponential growth in the tilt, a rate strictly above \(\rho/2\) would require signed exterior moments to reproduce a nonzero interior value beyond the allowed interval. The doubled construction in \pf{optimal-cutoff-repair} has bounded tilted variation and attains all three rates. Its finite table has \(H=5R/2+O(1)\). For the last statement use the same obstruction at scale \(a\); Cauchy--Schwarz bounds the tilted change inside the core by \(O(a^{-3/2})\). Thus the exponential variation must lie beyond the core (\pf{doubling-tail-rigidity}, \pf{subexponential-tilt-exponent}).
\end{proof}
Theorems~\ref{th:strict}--\ref{th:tilt} place the unrestricted optimal exponential costs between \(500\rho/983\) and \(\rho-d_2\); the values of \(d_1,d_2\) need not agree. The one-slit Green and Gaussian sufficient condition has its own strict lower radius ratio of \(1.95\) (\pf{arcsine-radius-barrier}). Faster decay in the unrestricted class forces exponentially large signed weighted tails and many separated intervals carrying positive net mass (\pf{cost-forced-net-tails}, \pf{logarithmic-exterior-packets}).

\section{Which errors enter the complete cost?}\label{sec:cost}
Let \(U=\one_{[0,1)}\,dt\) and \(K=\sum_{j\ge0}U^{*j}\). Then \(K=\delta_0+k(t)\,dt\) on the positive half-line, with \(1\le k(t)\le\mathrm e\) and \(k(t)=2+O(2^{-t})\). The ramp renewal identity yields \(K*A/2=1\) on the positive half-line. The first-window correlation calculation is due to Akwei; Chen also derived the associated boundary-correlation formula and half-line potential \cite{akwei-limit,chen,aw}. With \(\psi\) the window translated into its declared interval, the ideal one-sided shoulder is \(\Omega=K*\psi/2\). Write \(P\) for an actual symmetric table's rising shoulder and \(F(s)=\int\psi(y)P(s+y)\,dy-1\) for its surplus. Completing the square at both edges in the Akwei--Williams identity gives
\[
 \frac34\Delta=2\|P-\Omega\|_2^2+2\int_{[0,\infty)}F\,dK+D_B,\qquad
 D_B=\int_1^\infty B(t)K([0,t-1])\,dt .
\]
The two distinct residuals and surpluses enter separately for a general table. In either case \(\Delta\ge4T/3\).
\begin{theorem}\label{th:cost}
Uniformly for small \(\eta>0\) and every finite \(\tau>0\), the least complete normalized excess over all windows with \(\varepsilon=\eta\), \(T=\tau\) is
\[
 \Theta(\eta^2+\tau).
\]
The smallest support radius and the smallest possible declaration, up to absolute factors, have order \(\log(1/\eta)+\log^+(1/\tau)+\tau/\eta\). The two targets can be attained exactly and simultaneously. For any specified normalized even window of radius \(R\ge1\), \(\|V\|_1\le M\), \(B\ge0\), \(\varepsilon\le1/2\), a deterministic symmetric table costs at most \(C_M(\varepsilon+T+2^{-q})\) with declaration \(H=3R+q+1\), \(q\ge1\).
\end{theorem}
\begin{proof}
Akwei--Williams stability controls \(e_1\). Testing the negative defect against the positive cover and comparing \(B(x+h)-2B(x)+B(x-h)\) with the central second difference bounds the positive defect as well. Explicitly \(e_\infty\le8(55\mathrm e/2+1/\sqrt2)\sqrt\Delta\) for \(\Delta\le1\) (\pf{uniform-cost-stability}). This and the exterior term give the lower cost. A compact perturbation supported inside the ramp carries the quadratic part. Small translated copies of a smooth window prescribe the exterior mass and its displacement, with a separate energy dilation. Varying the two amplitudes continuously gives the exact two target numbers; the separate placements and intermediate-value argument are in \pf{prescribed-tail-cost} and \pf{prescribed-tail-radius}. The signed radius lower bound controls \(\log(1/\eta)\), and the exterior obstruction controls \(\log^+(1/\tau)\). Compact support gives \(T\le2R e_1\), supplying the third term.

For the specified-window upper bound, the ideal cover defect is \(K*(B-A)/2\). Its negative part has a decreasing integrable majorant of mass \(O(\varepsilon+T)\). Truncate the ideal shoulder to its constant plateau and fill each remaining deficit by convolving the window with an appropriate nonnegative majorant. Its effect on the cover is a convolution against \(B\), which is everywhere nonnegative. The two reflected placements then meet the plateau and the cover at both ends. The support estimate and the cost of the two corrections, including the pairing with the atom of \(K\), are given in \pf{moment-cost}.
\end{proof}

\section{A prescribed interior shape and a prescribed finite window}
For a nonnegative even target \(B\) with \(B-A\in C_c^\infty(-1,1)\), \(\int B=1\), \(B(0)=4/3\) and \(\widehat B>0\), let \(\mathcal C(B)\) be the limiting infimum of complete excess under \(L^1\) convergence of autocorrelations to \(B\). Write \(r_B=\widehat B/\widehat A\), \(\ell=(\log r_B)^\vee\), \(\ell_+=\ell\one_{(0,\infty)}\), \(\mu=K*\exp_*(-\ell_+)\), and
\[
 \mathcal S(B)=\frac4{3\pi}\int_\R\frac{r_B(\xi)-1-\log r_B(\xi)}{\xi^2}\,d\xi,\quad
 \|v\|_B^2=\frac1{2\pi}\int\widehat B(\xi)|\widehat v(\xi)|^2\,d\xi .
\]
Here \(\exp_*\) is the exponential in the unital convolution algebra. The subscript \(+\) selects the causal part of the real even logarithm.
\begin{theorem}\label{th:projection}
With a unique minimizing measure,
\[
 \mathcal C(B)=\mathcal S(B)-\frac23
   \min_{\substack{\nu\ge0,\ \operatorname{supp}\nu\subset[0,\infty)\\\nu-\mu\in H^{-1}(\R)}}
                      \|\nu-\mu\|_B^2 .
\]
For each fixed real even \(E\in C_c^\infty(-1,1)\) with \(\int E=E(0)=0\), this correction vanishes for \(B=A+\eta E\) and all sufficiently small \(|\eta|\). The exact second-order cost is
\[
 Q(E)=\frac{2}{3\pi}\int_\R\frac{|\widehat E(\xi)|^2}{\xi^2\widehat A(\xi)^2}\,d\xi .
\]
In fact every complete normalized family with \((V_\eta*V_\eta-A)/\eta\to E\) in \(L^1\) has \(\liminf\Delta_\eta/\eta^2\ge Q(E)\), and complete deterministic symmetric tables with \(R,H=O_E(\log(1/|\eta|))\) attain this coefficient.
\end{theorem}
\begin{proof}
The norm \(\|\cdot\|_B\) is equivalent to \(H^{-1}\), since \(\widehat B\asymp(1+\xi^2)^{-1}\). The feasible differences are a closed nonempty convex set. Its minimum \(v_*\) satisfies \(G=B*v_*\ge0\) on the positive half-line and \(G=0\) almost everywhere for \(\mu+v_*\), by respectively adding and removing positive measures in the projection inequality. Thus \(\int G\,d\mu=-\|v_*\|_B^2\). The exact-cover causal shoulder costs \(\mathcal S(B)\); this follows by factoring \(r_B\) into its causal and anticausal convolution exponentials (\pf{exact-interior-cost}). Perturb the exact shoulder by \((\sqrt{\widehat B})^\vee*v_*/2\). Its cover increases by \(G/2\). Combining the square change with the preceding identity gives the subtraction \(2\|v_*\|_B^2/3\). The reverse inequality follows by testing the square completion against compact positive approximations to the minimizing measure. These tests and finite recovery of both shoulders are proved in \pf{positive-measure-projection-cost}. For a fixed smooth direction, \(\mu\) has positive density for small \(|\eta|\) by the convolution-algebra perturbation bound; the projection fixes it. Expanding the spectral integral gives \(Q(E)\). The stronger \(L^1\)-directional lower bound and the logarithmic finite recovery are in \pf{directional-quadratic-cost}. Directions varying with \(\eta\) can have \(\mathcal C(B)/\mathcal S(B)\to0\) (\pf{vanishing-entropy-ratio}).
\end{proof}

Fixed-window table optimization also allows real spectral zeros. If the input is a finite compact law \(p_i,w_i\) with nonnegative aggregate autocorrelation \(B=\sum p_iw_i*\widetilde w_i\), set
\[
 \operatorname{Cap}_B(I)=
 \left(\min_{\nu\text{ a probability on }I}\iint B(x-y)\,d\nu(x)d\nu(y)\right)^{-1}.
\]
Then
\[
 \operatorname{Cap}_B([0,L])=L+\alpha_{\rm tab}+O_{w,p}(L^{-1})
\]
with \(\alpha_{\rm tab}\) the infimum of actual table surplus for that law. In particular the optimal unrestricted surplus depends only on \(B\), even when different physical branches use different tables. The energy minimizer gives the free-interval cover by first variation; averaging its interior excess supplies a cut that can be replaced by the required plateau at cost \(O(L^{-1})\). Both directions, including the compact-branch recovery, are proved in \pf{interval-capacity-and-window-laws}. For a fixed even window the exact dual and its finite-horizon approximation are in \pf{every-window-table-dual}--\pf{table-horizon-rate}; for the normalized box of length \(3/4\) the deficit in the finite-horizon product bound is \(1/(8M)+O(M^{-2})\).

A compact nonincreasing probability density \(u\), with its left support endpoint at zero, has \(\alpha_{\rm tab}=2m\), \(m=\int_0^\infty t u(t)\,dt\). Its renewal law is the distribution of the endpoint in \(u(t)=u(0+)\Pr(X>t)\); its ideal two covers are exactly one. Approximation also permits jumps and lattice renewal measures (\pf{monotone-window-cost}). The infimum product \(2m\|u\|_2^2\) equals \(8/9\) exactly for the linear ramps up to the stated symmetries. Exact finite attainment of the table surplus within this law class has a different criterion: the specified decreasing factor \(u\) must be uniform on an interval (\pf{monotone-target-window-laws}). A rare reflected ramp gives a finite-horizon example with exact aggregate target \(A\). For reflection probability \(0\le p\le1/2\) and both windows fixed in the same centered unit interval, the optimal full cost with shoulders allowed radius \(R\) has order \(e^{-2\rho R}/(p+e^{-\rho R})\) (\pf{rare-reflected-ramp-rates}).

\section{Negative mass and finite trigonometric tests}
Put \(\Nneg(V)=\int V_-\). At zero excess the sharp limiting lower bound on \(\Nneg(V)\) is \(\Nneg(W)\). It is strictly positive; an exact rational trigonometric test in \pf{ramp-root} gives \(\Nneg(W)>0.014974529\). This lower estimate concerns the limiting profile itself. The finite-budget statement below applies to every admissible input window.
\begin{theorem}\label{th:negative}
For real even integrable mass-one windows, small \(e_1\) implies
\[
 \Nneg(V)\ge\Nneg(W)-Ce_1^{2/3}.
\]
The exponent is sharp among complete compact witnesses: for every sufficiently small \(e>0\) one can attain \(e_1\asymp e\) with \(e_1\le e\), \(\Nneg(W)-\Nneg(V)\asymp e^{2/3}\), \(e_\infty\asymp e^{2/3}\) and optimal complete cost \(\asymp e\). The construction allows radius to depend on \(e\).
\end{theorem}
\begin{proof}
Near zero \(W(t)=-(2/\pi)\log|t|+O(1)>0\). At both unit translates \(W(\pm1)<-1/(64\pi)\), by directed quadrature with explicit tail and mesh errors (\pf{canonical-value-one}). Split off the three singular pieces inside these constant-sign neighborhoods. The remainder has integrable second derivative. Convolving the negative-set indicator with a fixed nonnegative band-limited approximate identity \(K_M\) therefore costs \(O(M^{-2})\) in its pairing with \(W\). Meanwhile, on the positive square-root branch at frequencies \(|\xi|\le M\), local inversion with the convolution algebra gives \(\|K_M*(V-W)\|_1\ll M e_1\) when \(M^2e_1\) is small. Taking \(M=e_1^{-1/3}\) proves the bound. Periodization over a length of order \(\log(1/e_1)\) supplies a single bounded nonnegative trigonometric polynomial of degree \(O(e_1^{-1/3}\log(1/e_1))\); its coefficients can be approximated rationally. The smoothing and multiplier proofs are in \pf{sharp-negative-mass-modulus}.

For sharpness take a simple tail zero \(a>2\), obtained by differentiating the first-cut expansion. Add to \(A\) a pair of positive smooth exterior bumps of height \(\tau\lambda^2\) and width \(\lambda\), on the negative side of \(W\) next to \(a,-a\). Subtract a smooth even interior compensator of the same mass, supported away from zero. The target \(B\) retains its exact mass and value at zero and is nonnegative with positive spectrum. Its canonical factor changes by \(|D|(B-A)/4+o_{L^1}(\lambda^2)\). For a nonzero test bump \(\phi\ge0\) supported in the negative half-line \(J\) of the rescaled crossing,
\[
 \int_J |D|\phi=\frac1\pi\int_J\frac{\phi(s)}{|s|}\,ds>0 .
\]
This follows by integrating the fractional derivative on the complementary half-line and using its zero total mass. The directional derivative of the rescaled negative mass is strictly negative. Thus fixed small \(\tau>0\) gives a gain of order \(\lambda^2\) at \(e_1\asymp\lambda^3\). Its exterior contribution \(D_B\asymp\lambda^3\) supplies the cost lower bound, and positive causal shoulders plus compact recovery give the upper bound. Section~\ref{pf-sharp-negative-mass-examples} proves the differentiated tail formula, the uniform multiplier remainder, the zero-frequency cancellation, the sign after shifting the crossing, and the finite energy-normalized realization. Choosing \(\lambda\) proportional to \(e^{1/3}\) proves the assertion for every budget.
\end{proof}

\begin{theorem}\label{th:finite}
Every single nonnegative symmetric WT window with any admissible complete table has \(\alpha\beta>8/9+3/12500\). A normalized signed symmetric single window with \(\Delta\le3/12500\) has
\[
 \Nneg(V)\ge523336697/(5\cdot10^{11})>1/1000.
\]
\end{theorem}
\begin{proof}
Use the squared modulus of a finite integer spectral factor, normalized by its squared coefficient \(\ell^1\) norm. The resulting polynomial is pointwise between zero and one. At its odd sampled frequencies the real square-root branch is fixed by a positive lower bound, so a chord bounds it from below; at the even frequencies a tangent bounds it from above. Their sum must be compared with the common renewal error rather than estimated in six independent worst cases. The unit-interval reflection equation and its adjoint bound the joint test in terms of the cover slack. The exact identities \(\int(B-A)=0\) and \(B(0)=A(0)\) remove both the constant component and the endpoint atom. The squared residual and the cover budget then give \(|\int q(B-A)|\le L\sqrt{2\Delta}\) for the combined test with \(L=47/100\). Its rational intercept is at most \(-453754299/40000000000\); including the permitted slopes gives \(\int\phi V\le-523336697/(5\cdot10^{11})\). Because \(0\le\phi\le1\), this is a lower bound on \(\Nneg(V)\). The polynomial, interval split and rational Gram bounds are given in \pf{reflected-fourier}, the phase and centered slopes in \pf{centered-ramp-fourier}, and the two-constraint constants in \pf{two-constraint-fourier}. This improves the original \(3/20000000\) certificate by a factor of \(1600\).
\end{proof}

\section{Scope and provenance}
The sharp unrestricted exponential rate as a function of the physical support radius is open for both the positive autocorrelation error and the complete cost. Theorems~\ref{th:strict} and \ref{th:repair} establish a strict loss and an explicit achievable rate. Under the single real Laplace condition Theorem~\ref{th:tilt} fixes the rate. Theorem~\ref{th:cost} optimizes over windows at prescribed \((\varepsilon,T)\); for a particular fixed target, shape enters through Theorem~\ref{th:projection}. Theorem~\ref{th:negative} gives the sharp exponent in the \(L^1\) autocorrelation error. The optimal finite-budget separation as a function of product excess alone does not follow from this result.

Carter, O'Bryant and Tao introduced the WT constraints, their use in Sidon diameter bounds, and the two conjectured inequalities \cite{cot}. Akwei and Williams settled these and established the extremal renewal framework \cite{aw}. Akwei's work on the first-window autocorrelation weight and his public suggestion connecting the common simple zero to WT stability precede the present work. The present results address the canonical even factor, positive compact repairs, their cost, and negative mass. Akwei independently implemented a FLINT checker from the specification of the earlier finite single-pair certificate \cite{even,exchange}. It certifies a cover minimum of \(1\) on \(40049\) knots and least sufficient integer \(12595\) for that pair. The \(L=6\) certificate of Akwei and the \(L=12\) certificate of Varlamov \cite{akwei6,varlamov} give stronger finite-cardinality results in the comparison in the correspondence. No new finite-cardinality record is asserted here.

The \href{https://github.com/F1Justin/MathLab/blob/5b9fb09a3f2d9bbf608beb2d251d5e54df17f7d8/research/phase-eight/wt/verify_negative_mass.py}{rational Fourier verifier} encloses the original integral strictly between \(-0.014974531\) and \(-0.014974529\). The integer spectral factor and the directed Gram computation in \pf{reflected-fourier} give a joint squared-norm bound of \(212788701753/10^{12}\). The two equality constraints in \pf{two-constraint-fourier} use the same intervals. In \pf{canonical-value-one} a separate directed binary64 calculation gives the cosine integral upper endpoint \texttt{-0x1.57b385944ed07p-6} and the sign at both unit translates. The \href{https://github.com/F1Justin/MathLab/tree/5b9fb09a3f2d9bbf608beb2d251d5e54df17f7d8/research/phase-ten/verification}{verification register} contains the programs' saved outputs. Each proof specifies the corresponding error inequalities.

Chengyi Fang directed the research. AI systems produced the analytic arguments and the new certificate programs under his direction. Independent AI-assisted reviews and saved machine outputs accompany the research material. Fang has not independently verified the proofs. Akwei's external FLINT verification concerns the earlier finite certificate.

\clearpage
\appendix
\part*{Electronic proof supplement}
The sections below give the complete estimates and finite constructions used in the article. Numbered displays in each proof subsection use that subsection's local numbering. Earlier constructions with larger radii are included when their estimates enter a later proof. The statements of the article give the final ranges.
\begingroup\setcounter{tocdepth}{2}\tableofcontents\endgroup
% Electronic supplement to canonical-ramp.tex. Each subsection has a local display sequence.
\section{The canonical factor and the signed radius problem}\label{sup-foundation}

\subsection{A width lower bound from the tail of the even ramp root}\label{pf-wt-ramp-tail}

Let \(w_*(x)=2(1-x)\mathbf 1_{[0,1]}(x)\), \(A=w_**\widetilde w_*\), and take Fourier transforms with kernel \(e^{-itx}\). Write \(z_0=-\rho+iy\), \(y>0\), for the first nonzero solution of \(e^{-z}=1-z\) in order of \(|\operatorname{Re}z|\). Thus \(\rho\simeq2.088843\). For any real, even, integrable mass-one window \(V\) supported in \([-R,R]\), there is a constant \(c>0\) independent of \(V\) and \(R\) such that, for all sufficiently large \(R\),

\[
 \|V*V-A\|_1\ \ge\ c e^{-\rho R}R^{-3/2}.
\]

For admissible single-even WT witnesses in the Akwei--Williams energy normalization \(A_V(0)=4/3\), let \(v=2R\) be the normalized declared width, \(\Delta=\alpha\beta-8/9\), and \(L=\log(1/\Delta)\). Their stability estimate now gives

\[
 \rho v\ge L-3\log L-O(1), \qquad
 \liminf_{\Delta\downarrow0}\frac{v}{\log(1/\Delta)}\ge\frac1\rho .
\]

This gives twice the leading lower-bound coefficient of the small-circle argument in the version 1 manuscript. The relevant support bound is that of \(V\) itself. The argument uses the real-frequency branch of the root, then the two nearest square-root singularities to control its physical-space tail. It also gives \(\rho v\ge2\gamma L-3\log L-O(1)\) under a stability estimate \(C\Delta^\gamma\) for any fixed \(\gamma>0\). These are lower bounds within the single-even class. \href{https://doi.org/10.5281/zenodo.24326518}{Akwei--Williams v05, §§4--5} · \href{https://github.com/FromAriel/mathis-sidon-frontier/issues/1\#issuecomment-7256586925}{Original connection proposed by Akwei} · \href{https://github.com/F1Justin/MathLab/releases/tag/wt-width-v1.0.0}{Version 1 manuscript, §5}

\subsubsection{The nearest zeros}\label{the-nearest-zeros}

The bilateral Laplace transform of the ramp is \(2(z-1+e^{-z})/z^2\), with value \(1\) at its removable point. If \(z\ne0\) is a root, then \(\int_0^1 e^{-zt}\,dt=1\). For \(\operatorname{Re}z\ge0\) this equality would force \(e^{-zt}=1\) on the interval, so every nonzero root has negative real part. There is no nonzero real root by strict convexity of \(e^{-z}\) on the real axis.

For an upper-half-plane root \(z=-\rho+iy\) the two real equations are

\[
 e^\rho\sin y=y,\qquad e^\rho\cos y=1+\rho .
\]

Consequently \(y\in(2k\pi,2k\pi+\pi/2)\) and \(\rho=y\cot y-1\). For \(k=0\), \(y\cot y<1\) would give \(\rho<0\). On each interval with \(k\ge1\) the function

\[
 f(y)=y\cot y-1-\log(y/\sin y)
\]

falls strictly from \(+\infty\) to a negative value, because

\[
 f'(y)=-\frac{(y-\sin y\cos y)^2+\sin^4y}{y\sin^2y}<0.
\]

Its one zero in each interval has \(\rho=\log(y/\sin y)>0\). The identity \(y^2=e^{2\rho}-(1+\rho)^2\) is strictly increasing in \(\rho>0\), so the root from \(k=1\) is nearest to the imaginary Laplace axis. At each root \(z\ne0\) the derivative of \(z-1+e^{-z}\) equals \(z\). The other ramp factor at \(-z\) is nonzero since its nonzero roots also lie in the left half-plane. In Fourier coordinates the nearest upper-half-plane zeros of \(\widehat A\) are the two simple zeros \(t_\pm=\pm y+i\rho\). The next ones have strictly larger height. Ehm, Gneiting and Richards already identify the first zero for the one-dimensional spherical correlation, which here is \(3A/4\). \href{https://doi.org/10.1090/S0002-9947-04-03502-0}{Ehm--Gneiting--Richards, Theorem 2.1(d) and §3.5}

\subsubsection{Recovering the root on the real axis}\label{recovering-the-root-on-the-real-axis}

Put \(g(t)=\sqrt{\widehat A(t)}\) on \(\mathbb R\), with \(g(0)=1\). It is positive because the ramp transform has no real Fourier zero. The explicit transform gives \(g(t)\asymp (1+|t|)^{-1}\). If \(\eta=\|V*V-A\|_1\), then \(|\widehat V^2-g^2|\le\eta\) on the real line, with \(\widehat V\) real there. For all small positive \(\eta\), on \(|t|\le c_0\eta^{-1/2}\) with \(c_0\) fixed sufficiently small, \(g(t)\ge2\sqrt\eta\). Thus \(\widehat V\) stays positive there by continuity from zero and

\[
 |\widehat V(t)-g(t)|\le \eta/g(t)\le C(1+|t|)\eta .
\]

Both transforms are uniformly bounded over the whole real line by the square estimate. Choose an even nonnegative smooth probability density \(\psi\) supported in \([-h,h]\) with fixed \(h>0\) small enough that \(\widehat\psi(t_\pm)\ne0\). This follows from \(|\widehat\psi(t_\pm)-1|\le e^{h|t_\pm|}-1\). Rapid decay of \(\widehat\psi\) on the real line bounds the integral outside \(|t|\le c_0\eta^{-1/2}\) by \(O(\eta)\). Inside use the displayed estimate. Fourier inversion yields

\[
 \|V*\psi-\mathcal F^{-1}(g\widehat\psi)\|_\infty\le C\eta .
\]

The zero-error case follows by directly setting \(\widehat V=g\) on the real line, which is impossible for a compact window because of the simple complex zeros.

\subsubsection{The tail beyond the declared support}\label{the-tail-beyond-the-declared-support}

Choose \(b>\rho\) below the height of the next upper-half-plane roots. Continue \(g\) from the real line to the strip of height \(b\), cut vertically upwards from each \(t_\pm\) to the upper boundary. The square root exists on the slit strip. On either cut, the difference of its two boundary values after multiplication by \(\widehat\psi\) is \(d_\pm s^{1/2}+O(s^{3/2})\) at height \(\rho+s\), with \(d_\pm\ne0\). This is the local square-root expansion of a simple zero, and the two continuations have opposite signs. On bounded-height horizontal strips the ramp transforms grow at most polynomially. Integration by parts gives arbitrary polynomial decay for \(\widehat\psi\) as the real part tends to infinity. Hence for \(x>0\) the real Fourier inversion contour can be moved to height \(b\), with a contribution from each bank of each cut. The small arcs around the branch points have vanishing integrals. Integrating \(e^{-sx}s^{1/2}\) on the cuts gives

\[
 \mathcal F^{-1}(g\widehat\psi)(x)
 =e^{-\rho x}x^{-3/2}
   \big(c_+e^{iyx}+c_-e^{-iyx}+O(x^{-1})\big)
 \quad (x\longrightarrow+\infty),
\]

where \(c_\pm\ne0\). The \(O(x^{-1})\) comes from integrating \(O(s^{3/2})\); the upper line and the cuts away from the branch points contribute exponentially smaller terms. The bracket's two leading terms do not cancel identically. On each full period of length \(2\pi/y\) their sum has maximum modulus bounded below by a positive constant.

Choose such an \(x\) in \([R+h+1,R+h+1+2\pi/y]\). Then \(V*\psi(x)=0\) and the asymptotic and uniform error bound give \(\eta\ge c e^{-\rho R}R^{-3/2}\). In the WT application \(\eta\le55\sqrt\Delta\). If \(\Delta\to0\) then \(v\to\infty\) by the same lower bound at any fixed sufficiently large radius. Taking logarithms gives \(\rho v\ge L-3\log v-O(1)\). When \(v=O(L)\) this implies the stated estimate, and \(v>2L/\rho\) already gives it directly.

The remaining questions are whether this tail gives the exact width rate under the full WT constraints and whether endpoint nonnegativity causes an additional exponential loss, as it does for the two-cell model. This post-release derivation is recorded separately from the frozen edition and has had a local mathematical check.

\subsection{The universal near-optimal even WT window and its cutoff obstruction}\label{pf-ramp-root}

Research note, 1 December 2026. Base: MathLab \texttt{529dca03680f98aca20f9e06b7ee059aa4e2dc5b}.

\subsubsection{Definitions and the canonical root}\label{definitions-and-the-canonical-root}

Use Fourier transform \texttt{fhat(t)=integral\ f(x)\ exp(-itx)\ dx} and inverse factor \texttt{1/(2\ pi)}. Put

\[
w_*(x)=2(1-x)\mathbf1_{[0,1]}(x),\qquad
A=w_*\ast\widetilde w_*,\qquad B=A(0)=4/3,
\]
\[
g(t)=\sqrt{\widehat A(t)}
=\frac{2\sqrt{t^2-2t\sin t+2-2\cos t}}{t^2},\quad g(0)=1.
\]

The positive real branch satisfies \texttt{c/(1+\textbar{}t\textbar{})\ \textless{}=\ g(t)\ \textless{}=\ C/(1+\textbar{}t\textbar{})}. Indeed the ramp transform has no real Fourier zeros, and the displayed formula has asymptotic \texttt{2/\textbar{}t\textbar{}+O(t\^{}-2)}.

Let \texttt{W=F\^{}\{-1\}g}. Then \texttt{W} is real and even, belongs to \texttt{L1\ intersection\ L2}, has mass one and squared \texttt{L2} norm \texttt{4/3}, and \texttt{W*W=A}. It is generally unbounded at zero; the admissible compact approximants below are bounded.

Write \texttt{-rho+iy} for the nearest nonzero Laplace zero of the ramp:

\[
e^{-z}=1-z,\quad
\rho=2.0888430156130438559\ldots,\quad
y=7.4614892856542545569\ldots.
\]

There is a nonzero complex number \texttt{c} such that

\[
W(x)=e^{-\rho x}x^{-3/2}
 \left(c e^{iyx}+\overline c e^{-iyx}+O(x^{-1})\right)
\qquad (x\to+\infty). \tag{1}
\]

Here is a justification of the unsmoothed version needed below. Choose \texttt{b\textgreater{}rho} below the next zero height, and choose \texttt{a\textgreater{}b}. Subtract \texttt{h\_a(t)=2/sqrt(t\^{}2+a\^{}2)}. The branch of \texttt{h\_a} positive on the real line is analytic on \texttt{\textbar{}Im\ t\textbar{}\textless{}a}, and \texttt{g-h\_a=O((1+\textbar{}Re\ t\textbar{})\^{}-2)} on the bounded horizontal strips, away from the two cuts starting at \texttt{+/-y+i\ rho}. Its inverse is bounded and the Fourier contour may be moved to height \texttt{b}. At each nearest simple zero the jump of the root is a nonzero multiple of \texttt{s\^{}(1/2)+O(s\^{}(3/2))}. Watson's elementary Laplace estimate along these two cuts gives (1); all other pieces are exponentially smaller. The inverse of \texttt{h\_a} is the positive function

\[
H_a(x)=\frac1\pi\int_0^\infty
 u^{-1}\exp\left(-a^2u-\frac{x^2}{4u}\right)\,du.
\]

This follows by the Gamma integral for \texttt{(t\^{}2+a\^{}2)\^{}(-1/2)} and Fourier inversion of a Gaussian. \texttt{H\_a} is integrable, is logarithmic at zero, belongs to \texttt{L2}, and decays faster than \texttt{exp(-b\textbar{}x\textbar{})} for every \texttt{b\textless{}a} (split the integral at \texttt{u=\textbar{}x\textbar{}/(2a)} or shift the contour). Thus it contributes neither leading branch term in (1). These facts establish \texttt{W\ in\ L1\ intersection\ L2}; its mass and convolution identities follow by Fourier uniqueness and Plancherel. The identification and separation of the nearest zeros are proved in the base note \texttt{research/phase-six/wt-ramp-tail.md}.

\subsubsection{A quantitative universal-profile theorem}\label{a-quantitative-universal-profile-theorem}

\textbf{Theorem 1.} There are constants \texttt{eta0,C\textgreater{}0} depending only on \texttt{A} such that every real even \texttt{V\ in\ L1\ intersection\ L2} with

\[
\int V=1,\qquad \|V\|_2^2=4/3,\qquad
\eta=\|V*V-A\|_1\le\eta_0
\]

satisfies

\[
\boxed{\ \|V-W\|_2\le C\eta^{1/4}.\ } \tag{2}
\]

No support assumption and no pointwise sign assumption on either \texttt{V} or \texttt{V*V} is needed for this theorem.

\textbf{Proof.} Set \texttt{f=Vhat}; it is real and continuous, and \texttt{f(0)=1}. The square error gives

\[
|f(t)^2-g(t)^2|\le\eta\quad(t\in\mathbb R). \tag{3}
\]

Take \texttt{T=c0\ eta\^{}(-1/2)} with fixed \texttt{c0\textgreater{}0} sufficiently small. The lower bound for \texttt{g} implies \texttt{g\textgreater{}=2\ sqrt(eta)} on \texttt{{[}-T,T{]}}. Equation (3) prevents \texttt{f} from vanishing there; continuity from zero fixes its sign positive. Consequently

\[
|f-g|\le\eta/g\le C\eta(1+|t|),
\qquad \int_{-T}^T|f-g|^2\le C\eta^2(1+T)^3\le C\sqrt\eta.
\]

Energy equality and Plancherel give \texttt{integral\ f\^{}2=integral\ g\^{}2}. Hence

\[
\int_{|t|>T}f(t)^2\,dt
=\int_{|t|>T}g(t)^2\,dt+
  \int_{-T}^T(g(t)^2-f(t)^2)\,dt
\le C/T+2T\eta\le C\sqrt\eta.
\]

The same tail bound holds for \texttt{g}, so the squared \texttt{L2} error on the complement is at most \texttt{C\ sqrt(eta)}. Plancherel finishes (2). If \texttt{eta=0}, continuity and positivity of \texttt{g} give \texttt{f=g} directly. QED.

\textbf{WT corollary.} Normalize a single even WT window to actual energy \texttt{4/3}, and let \texttt{Delta=alpha\ beta-8/9}. The Akwei--Williams stability estimate in v05 is

\[
\eta\le24\sqrt\Delta+31\Delta\le55\sqrt\Delta
\qquad(0<\Delta\le1).
\]

Therefore every such family satisfies

\[
\boxed{\ \|V-W\|_2\le C\Delta^{1/8}.\ } \tag{4}
\]

In particular the core profile of every near-optimal normalized single-even family is forced. The exponent \texttt{1/8} is an explicit upper modulus, with no optimality claim for that exponent.

Let \texttt{f\_-\ =\ max(-f,0)} and \texttt{m\_*\ =\ integral\ W\_-}. Equation (1) gives \texttt{m\_*\textgreater{}0}. On every bounded measurable set \texttt{E}, the map \texttt{f\ -\textgreater{}\ f\_-} is 1-Lipschitz, and Cauchy--Schwarz gives

\[
\int_E V_-\ge\int_E W_- - |E|^{1/2}\|V-W\|_2.
\]

First take the lower limit as \texttt{Delta\ -\textgreater{}\ 0} and then let bounded intervals exhaust the line. This proves

\[
\boxed{\ \liminf_{\Delta\to0}\int V_-\ge m_*>0.\ } \tag{5}
\]

Thus the unavoidable negative mass is a property of the limiting profile, with a useful quantitative Fourier test in Section 5.

\subsubsection{Sharp rate for the signed autocorrelation relaxation}\label{sharp-rate-for-the-signed-autocorrelation-relaxation}

Let \texttt{E\_rel(R)} be the infimum of \texttt{\textbar{}\textbar{}V*V-A\textbar{}\textbar{}1+\textbar{}\textbar{}V*V-A\textbar{}\textbar{}infinity} over bounded real even mass-one windows supported on \texttt{{[}-R,R{]}}, with no convolution-sign or table constraint.

\textbf{Theorem 2.} For all sufficiently large \texttt{R},

\[
\boxed{\ E_{\rm rel}(R)\asymp e^{-\rho R}R^{-3/2}.\ } \tag{6}
\]

The same comparison holds if actual window energy is prescribed exactly as \texttt{4/3}.

\textbf{Proof of the upper bound.} Put \texttt{delta\_R=e\^{}(-rho\ R)\ R\^{}(-3/2)} and \texttt{U\_R=W\ 1\_{[}-R,R{]}}. Equation (1) gives

\[
\|U_R-W\|_1+\|U_R-W\|_2=O(\delta_R),\qquad
\mu_R:=\int U_R=1+O(\delta_R).
\]

For large \texttt{R}, set \texttt{Z\_R=U\_R/mu\_R}. Then \texttt{Z\_R-W} has the same \texttt{L1} and \texttt{L2} estimates. Young's inequality in \texttt{L1}, and Cauchy--Schwarz for the uniform norm of a convolution, imply

\[
\|Z_R*Z_R-A\|_1+\|Z_R*Z_R-A\|_\infty=O(\delta_R).
\]

Clip \texttt{Z\_R} symmetrically at any sufficiently large height and renormalize its mass; convergence in both \texttt{L1} and \texttt{L2} permits an extra error at most \texttt{delta\_R\^{}2} on the same support. This produces bounded windows. To prescribe energy exactly, first perform the construction at radius \texttt{R-1}. If the resulting bounded normalized window is \texttt{Z} and \texttt{c=\textbar{}\textbar{}Z\textbar{}\textbar{}2\^{}2/(4/3)=1+O(delta\_(R-1))}, replace it with \texttt{V(x)=c\^{}(-1)\ Z(x/c)}. Its mass is one, energy is exactly \texttt{4/3}, and support radius is \texttt{c(R-1)\textless{}=R} for large \texttt{R}. The dilation changes the target \texttt{A} by \texttt{O(\textbar{}c-1\textbar{})} in both norms: \texttt{A} is compactly supported and Lipschitz. Thus its rate remains (6).

The lower bound is the already proved ramp-tail result in the base note. It uses a fixed compact smoothing kernel to recover the positive real Fourier root with uniform error \texttt{O(\textbar{}\textbar{}V*V-A\textbar{}\textbar{}1)} and tests the root's nonzero tail just past the support. It applies to all mass-one even compact windows, including the energy-constrained subclass. QED.

The corresponding relaxed radius has the two-term law

\[
\rho R_{\rm rel}(\varepsilon)
=\log(1/\varepsilon)-\tfrac32\log\log(1/\varepsilon)+O(1).
\tag{7}
\]

This is an autocorrelation approximation statement. Converting the existing lower bound to the WT objective uses stability in one direction; (7) by itself supplies no WT upper bound.

\subsubsection{Hard cutoffs create a leading-order negative dip}\label{hard-cutoffs-create-a-leading-order-negative-dip}

The relaxed construction has a specific obstruction stronger than just the observation that it might fail the sign constraint.

\textbf{Theorem 3.} There are fixed \texttt{S\textgreater{}1}, \texttt{T=2\ pi/y}, and \texttt{c0\textgreater{}0} such that, for every sufficiently large real \texttt{R}, some \texttt{s\_R\ in\ {[}S,S+T{]}} satisfies

\[
\boxed{\ (U_R*U_R)(R+s_R)
\le -c_0 e^{-\rho R}R^{-3/2}.\ } \tag{8}
\]

It is possible to choose a subinterval of fixed positive length around such a lag on which the same estimate holds with a smaller \texttt{c0}. Consequently the negative-part integral of \texttt{U\_R*U\_R} is also at least a fixed positive multiple of \texttt{delta\_R}. Positive mass normalization preserves this conclusion.

\textbf{Proof.} Keep the coefficient \texttt{c!=0} from (1), put \texttt{zeta=-rho+iy}, and for \texttt{s\textgreater{}1} define

\[
H(s)=\int_s^\infty e^{-\zeta t}W(t)\,dt.
\]

This integral is absolutely convergent because its integrand is \texttt{O(t\^{}-3/2)}. For \texttt{x=R+s} the two cutoff supports intersect at \texttt{s\textless{}=t\textless{}=R}. By symmetry around \texttt{x/2},

\[
(U_R*U_R)(R+s)=2\int_s^{(R+s)/2}W(t)W(R+s-t)\,dt.
\]

Insert (1) into the second factor. Uniformly for \texttt{s} in any fixed compact interval of \texttt{(1,infinity)}, dominated convergence yields

\[
(U_R*U_R)(R+s)
=4 e^{-\rho(R+s)}R^{-3/2}
\left(\operatorname{Re}\{c e^{iy(R+s)}H(s)\}+o(1)\right). \tag{9}
\]

For detail, after taking out the exponential and \texttt{R\^{}-3/2}, the main integral is

\[
\int_s^{(R+s)/2} e^{-\zeta t}W(t)
\left(1+\frac{s-t}{R}\right)^{-3/2}dt.
\]

The parenthetic factor is uniformly bounded. The integrable majorant is \texttt{C\ t\^{}-3/2}. Truncating the upper tail at \texttt{R/2} and replacing the factor by one each cost \texttt{O(R\^{}-1/2)}, since the latter error is bounded by \texttt{C/R} times the integral of \texttt{t\^{}-1/2} up to \texttt{R/2}. The remainder term from (1) is \texttt{O(R\^{}-1)} after this normalization. This proves the uniform \texttt{o(1)} in (9).

Using (1) a second time gives

\[
H(s)=2c\,s^{-1/2}+O(s^{-3/2})\qquad(s\to\infty). \tag{10}
\]

Indeed the nonoscillatory term integrates to \texttt{2c\ s\^{}-1/2}; the term with \texttt{exp(-2iyt)} is \texttt{O(s\^{}-3/2)} by integration by parts, and the remainder is integrable with the same bound.

Choose \texttt{S} large enough that the error in \texttt{c\ H(s)=2c\^{}2\ s\^{}-1/2+O(s\^{}-3/2)} is at most \texttt{\textbar{}c\textbar{}\^{}2\ s\^{}-1/2/2} for every \texttt{s\textgreater{}=S}. For each \texttt{R}, choose \texttt{s\_R} in one full period \texttt{{[}S,S+T{]}} so that \texttt{exp(iy(R+s\_R))\ c\^{}2=-\textbar{}c\textbar{}\^{}2}. Then

\[
\operatorname{Re}\{c e^{iy(R+s_R)}H(s_R)\}
\le-\tfrac32|c|^2 s_R^{-1/2}.
\]

Equation (9), uniform in this compact interval, proves (8). The phase remains uniformly negative on a sufficiently short fixed interval; enlarge \texttt{{[}S,S+T{]}} by that fixed amount if the chosen phase lies at an endpoint. The bounds (9)--(10) hold uniformly there too, proving the negative-part integral statement. QED.

\textbf{Repair consequence.} Suppose a real even perturbation \texttt{E\_R\ in\ L2} gives \texttt{V\_R=U\_R+E\_R} with \texttt{V\_R*V\_R\textgreater{}=0}. At the negative lag from (8), Cauchy--Schwarz gives

\[
c_0\delta_R
\le 2\|U_R\|_2\|E_R\|_2+\|E_R\|_2^2.
\]

Since \texttt{\textbar{}\textbar{}U\_R\textbar{}\textbar{}2} stays bounded, every such repair has

\[
\boxed{\ \|E_R\|_2\ge c_1\delta_R.\ } \tag{11}
\]

The same conclusion applies relative to the mass-normalized cutoff \texttt{Z\_R}, because its negative dip differs by the positive factor \texttt{mu\_R\^{}-2}. Thus an \texttt{o(delta\_R)} patch cannot restore nonnegativity. A correction of leading order \texttt{delta\_R} remains possible in principle; Theorem 3 does not prove a strict exponential gap for the optimized constrained problem.

\subsubsection{An explicit Fourier certificate for unavoidable negative mass}\label{an-explicit-fourier-certificate-for-unavoidable-negative-mass}

Take the bounded nonnegative test

\[
\phi(x)=\sin^{36}(5x/3),\qquad 0\le\phi\le1.
\]

The binomial expansion gives

\[
\int\phi(x)W(x)dx
=2^{-36}\left\{\binom{36}{18}
 +2\sum_{j=1}^{18}(-1)^j\binom{36}{18+j}g(10j/3)\right\}. \tag{12}
\]

\texttt{verify\_negative\_mass.py} encloses every sine, cosine and square root in (12) using rational Taylor bounds and integer square roots. It verifies

\[
-0.014974531<\int\phi W<-0.014974529.
\]

Because \texttt{0\textless{}=phi\textless{}=1}, this yields the explicit bound

\[
\boxed{\ m_* =\int W_->0.014974529.\ } \tag{13}
\]

Combining (5) and (13), every asymptotically optimal normalized single-even WT family carries asymptotic negative mass at least \texttt{1.4974529\%} of its unit net mass. This is a one-sided certified lower bound, not an estimate of the exact negative mass. The accompanying grid diagnostic suggests about \texttt{0.02002} for the exact value; that figure has only numerical status.

\subsubsection{A finite product gap for nonnegative single-even windows}\label{a-finite-product-gap-for-nonnegative-single-even-windows}

The same trigonometric test gives a much larger explicit finite gap than the earlier conservative moment bound. Its statement allows the table to be signed and random, provided that the window is the same nonnegative symmetric function in every outcome.

\textbf{Theorem 4.} Every real even integrable mass-one \texttt{V} satisfying

\[
\|V*V-A\|_1\le3/500
\]

has \texttt{integral\ V\_-\textgreater{}2834/1000000}. Consequently every admissible WT witness with a single nonnegative symmetric window satisfies

\[
\boxed{\ \alpha\beta>\frac89+\frac1{20\,000\,000}.\ } \tag{14}
\]

\textbf{Proof.} Set \texttt{eta0=3/500} and \texttt{T=70/3}. For \texttt{0\textless{}=t\textless{}=2}, the real part of the ramp Fourier transform gives

\[
g(t)\ge\left(\frac{\sin(t/2)}{t/2}\right)^2\ge25/36.
\]

For \texttt{2\textless{}=t\textless{}=T}, its imaginary part gives

\[
g(t)\ge\frac{2(t-\sin t)}{t^2}
\ge\frac{2(t-1)}{t^2}\ge\frac{201}{2450}.
\]

The last rational square is strictly greater than \texttt{3/500}. If \texttt{f=Vhat}, then \texttt{\textbar{}f\^{}2-g\^{}2\textbar{}\textless{}=eta0}. Thus \texttt{f} has no zero on \texttt{{[}0,T{]}} and is positive there by \texttt{f(0)=1}. At \texttt{t\_j=10j/3}, \texttt{1\textless{}=j\textless{}=7}, we therefore have

\[
\sqrt{g(t_j)^2-\eta_0}\le f(t_j)\le\sqrt{g(t_j)^2+\eta_0}.
\]

For \texttt{8\textless{}=j\textless{}=18}, the unconditional bounds are

\[
-\sqrt{g(t_j)^2+\eta_0}\le f(t_j)\le\sqrt{g(t_j)^2+\eta_0}.
\]

In the binomial formula (12) with \texttt{f} in place of \texttt{g}, use the upper endpoint for each positive coefficient and the lower endpoint for each negative coefficient. The exact rational program proves that the resulting sum is strictly smaller than \texttt{-2834/1000000}. Therefore \texttt{integral\ phi\ V\ \textless{}\ -2834/1000000}, and \texttt{0\textless{}=phi\textless{}=1} implies the asserted negative-mass bound.

For the WT consequence first translate the single symmetric window to have center zero, and dilate by its actual energy so that the squared \texttt{L2} norm is \texttt{4/3}. Translation and positive dilation preserve its nonnegativity and its mass; the WT product \texttt{alpha\ beta} is invariant. If \texttt{Delta\textless{}=delta0:=1/20000000}, the Akwei--Williams estimate gives

\[
\eta\le24\sqrt{\delta_0}+31\delta_0<3/500.
\]

The last strict inequality follows solely by squaring positive rational quantities:

\[
24^2\delta_0<(3/500-31\delta_0)^2.
\]

The first part of the theorem then forces positive negative mass, a contradiction. This proves (14). QED.

\textbf{Comparison in the same normalization.} Section 1 of Akwei--Williams's \emph{WT Stability and Width: Verification Supplement}, v05, states \texttt{alpha\ beta\ \textgreater{}\ 8/9+10\^{}-13} for the same single nonnegative symmetric window class, allowing a signed or random table. Its equation \texttt{window-gap} uses exactly \texttt{Delta=alpha\ beta-8/9}, and the source calls the cutoff conservative. The new certified product-excess floor \texttt{5*10\^{}-8} is \texttt{500,000} times that earlier explicit floor. This factor describes the improvement of the certified additive floor, not an approximation to the true optimum of the restricted class.

\textbf{Theorem 5 (a shorter, stronger test).} The product floor in (14) improves to

\[
\boxed{\ \alpha\beta>\frac89+\frac3{20\,000\,000}
       =\frac89+1.5\times10^{-7}.\ } \tag{15}
\]

\textbf{Proof.} Use \texttt{phi\_short(x)=sin\^{}16(19x/12)} and \texttt{eta\_short=93/10000}. Its eight nonconstant frequencies are \texttt{t\_j=19j/6}. On \texttt{{[}0,19{]}}, the same real- and imaginary-part estimates give \texttt{g\textgreater{}=36/361}, whose square exceeds \texttt{eta\_short}. Thus the positive branch is fixed at \texttt{j\textless{}=6}. Use \texttt{sqrt(g\_j\^{}2-eta\_short)} as the lower bound there, and \texttt{-sqrt(g\_j\^{}2+eta\_short)} as the lower bound for \texttt{j=7,8}. The upper bound is \texttt{sqrt(g\_j\^{}2+eta\_short)} at every frequency. The exact checker applies the signed binomial coefficients for \texttt{sin\^{}16} and obtains

\[
\int\phi_{\rm short}V<-116/10^6
\quad\hbox{whenever}\quad\|V*V-A\|_1\le93/10000.
\]

For \texttt{delta\_short=3/20000000}, the strict stability comparison is again checked entirely rationally:

\[
24^2\delta_{\rm short}
<(93/10000-31\delta_{\rm short})^2,
\qquad93/10000-31\delta_{\rm short}>0.
\]

Hence \texttt{Delta\textless{}=delta\_short} forces a positive amount of negative mass in \texttt{V}, proving (15). The final explicit additive floor is \texttt{1,500,000} times the v05 supplement's \texttt{10\^{}-13} floor, with the same restrictions and cost-product normalization. QED.

\section{Positive compact squares and their two covering shoulders}\label{sup-construct}

\subsection{Exponentially accurate windows and complete WT tables}\label{pf-feasible-windows}

Here \(A,W,\rho\) are the ramp autocorrelation, its canonical even root and its nearest singularity height, as in the \hyperref[pf-strict-loss]{strict-loss theorem (\S\ref*{pf-strict-loss})}. Write \(\|f\|_{1,\infty}=\|f\|_1+\|f\|_\infty\). For each \(0<\gamma<2\rho/15\) and every sufficiently large \(r\), there is a bounded real even window \(V\) of mass one, actual energy \(4/3\) and support in \([-r,r]\) such that
\[
                  V*V\ge0 \text{ everywhere},\qquad
                  \|V*V-A\|_{1,\infty}=O_\gamma(e^{-\gamma r}).        \tag{1}
\]
There is a deterministic symmetric WT table with both covers exact as inequalities. One can take declared radius \(4r+1\) and actual product cost \(\Delta=\alpha\beta-8/9=O_\gamma(r e^{-\gamma r})\). Below we allow a smaller buffer as well. We prove a matching example for the \emph{worst-case} conversion from an autocorrelation error at a fixed support radius to the cost of a table for that particular window.

\subsubsection{Compact windows}\label{compact-windows}

Begin at radius \(R\). Set \(a=1/5\) and take a fixed \(k>(1+a)/\rho\), close enough to this lower endpoint that
\[
       \gamma<\min\{\rho a-2a^2/k,\ (1-a)^2/(4k)\}.                    \tag{2}
\]
This is possible since both right-hand numbers tend to \(2\rho/15\) at the endpoint. Set
\[
\begin{gathered}
b_R=W\mathbf1_{[-aR,aR]}/\int_{-aR}^{aR}W,\qquad
 u_R(x)=Z_R^{-1}e^{-x^2/(2kR)}\mathbf1_{[-R,R]}(x),\\
p=e^{-\gamma R},\quad J=(1-p)b_R+p u_R .
\end{gathered}
\]
Both profiles have mass one; \(Z_R\asymp\sqrt R\). By the phase-eight exponential tail,
\(\|b_R-W\|_1+\|b_R-W\|_2=O(e^{-\rho aR})\). Cauchy--Schwarz then gives \(b_R*b_R\ge-Ce^{-\rho aR}\); this term vanishes for \(|x|>2aR\).

On \(|x|\le(1-a)R\), the Gaussian cutoff does not intersect any of the relevant integration points except possibly a null boundary. Thus
\[
 (b_R*u_R)(x)=Z_R^{-1} e^{-x^2/(2kR)}
       \int b_R(t)e^{xt/(kR)-t^2/(2kR)}\,dt
       \ \ge\ c R^{-1/2}e^{-x^2/(2kR)} .                                \tag{3}
\]
Indeed the integral converges uniformly in \(\lambda=x/(kR)\) over the indicated compact interval to \(\int e^{\lambda t}W(t)\,dt\), by dominated convergence with the integrable majorant \(C|W(t)|e^{(1+a)|t|/k}\). This continuous real Laplace transform is strictly positive for \(|\lambda|<\rho\). Its square is \(\int A(t)e^{\lambda t}dt>0\), and its sign is positive at zero. The same absolute majorant gives the bound
\[
               |b_R*u_R(x)|\le C R^{-1/2}e^{-x^2/(2kR)}
                  \quad (|x|\le(1+a)R) .                               \tag{4}
\]
For this last upper bound discard the cutoff after taking absolute values.

In \(|x|\le2aR\), (3) and the first inequality (2) show that \(2p(1-p)b_R*u_R\) dominates the possible negative \(b_R*b_R\). Up to \((1-a)R\) the mixed term remains positive. On \((1-a)R\le |x|\le(1+a)R\), integrating \(u_R(t)u_R(x-t)\) over \(|t-x/2|\le\sqrt R\) gives
\[
                  u_R*u_R(x)\ge c R^{-1/2}e^{-x^2/(4kR)}
\]
since this interval and its reflection about \(x/2\) lie inside the cutoff. By (4) and the second inequality in (2), \(p^2 u_R*u_R\) dominates \(2p(1-p)|b_R*u_R|\) on the entire band. Beyond it only the nonnegative Gaussian square survives. Thus \(J*J\ge0\) everywhere. Moreover
\(\|J-W\|_1+\|J-W\|_2=O(p)\), hence \(\|J*J-A\|_{1,\infty}=O(p)\).

Convolve \(J\) with a smooth even nonnegative compact probability density of radius at most one, chosen sufficiently narrow that its change in both \(L^1,L^2\) is at most \(p\), by translation continuity. The smoothed square stays nonnegative by convolution, and the window is bounded. For the resulting mass-one function \(J_0\), put \(c=\|J_0\|_2^2/(4/3)=1+O(p)\) and \(V(x)=c^{-1}J_0(x/c)\). This makes actual energy \(4/3\), keeps mass one and the square nonnegative, and changes the comparison with \(A\) by \(O(p)\) in both norms since \(A\) is compact and Lipschitz. Start at \(R=r-2\) so \(c(R+1)\le r\) for large \(r\). The construction gives a uniform bound \(\|V\|_1\le M\) as well.

\subsubsection{From a window to a full WT pair}\label{from-a-window-to-a-full-wt-pair}

Let \(V\) now be any bounded real even window of mass one, actual energy \(4/3\), supported on \([-r,r]\), \(r\ge1\), with \(\|V\|_1\le M,\ A_V=V*V\ge0\), and \(\varepsilon=\|A_V-A\|_{1,\infty}\le1/2\). For every buffer \(q\ge1\) there is a deterministic symmetric table with declared radius \(H=3r+q+1\), length parameter \(\sigma=2v,\ v=2H\), and
\[
            0\le\Delta\le C_M(r+q+1)(\varepsilon+2^{-q}).              \tag{5}
\]
Thus \(q=r\) gives the claim following (1). Taking \(q=\gamma r/\log2+1\) gives a complete signed single-even WT family of normalized declared radius \(H\) with every cost exponent strictly below
\[
             \frac{2\rho/15}{3+(2\rho/15)/\log2}.
\]
This is an achievable exponent for \(\Delta\), and \hyperref[pf-strict-loss]{the lower bound (\S\ref*{pf-strict-loss})} leaves a gap to the optimum.

For the proof use the one-sided renewal measure \(K=\delta_0+\mathbf1_{[0,\infty)}(s)(2+g_0(s))\,ds\) of Akwei--Williams. Their renewal lemma gives \(1\le2+g_0\le e,\ |g_0(s)|\le C2^{-s}\). Their explicit identity \(K*A=2\) on \(s\ge0\) also follows by convolving \(A=H_*-U*H_*\) with \(K\), \(U=\mathbf1_{[0,1)}\), where \(H_*=0\) before \(-1\), \(2(1+s)^2\) on \([-1,0]\) and \(2\) afterwards.

Put the translated window \(\psi(y)=V(y-H)\) inside \([0,v]\). Both orientations coincide, and its support lies in \([H-r,H+r]\). The ideal one-sided shoulder is \(\Omega=K*\psi/2\). For every \(s\ge0\) the cover excess of this ideal shoulder is
\[
 \int\psi(y)\Omega(s+y)\,dy-1
           =\tfrac12 K*(A_V-A)(s).
\]
Its absolute value is \(O(\varepsilon)\), by the atom and the bounded density of \(K\). All integrations are justified on the compact interval of window arguments. For \(u\ge u_0=H+r+q\), the window has finished and
\[
       |\Omega(u)-1|\le C M\,2^{-(u-H-r)} .
\]
Indeed the atom has vanished and the constant density \(2\) gives precisely one after division by two. Set \(P_0(u)=\Omega(u)\) up to \(u_0\), and \(P_0(u)=1\) afterwards, for \(u\ge0\). Write \(F_0(s)=\int\psi(y)P_0(s+y)\,dy-1\). Then \(|F_0|\le D=C_M(\varepsilon+2^{-q})\) and \(F_0=0\) for \(s\ge s_0=2r+q\).

Let \(I=[-1,s_0+1]\), and use the corrected profile
\[
                   P=P_0+2D\,(\psi*\mathbf1_I).
\]
The increment is supported in \([H-r-1,H+r+s_0+1]\subset[0,v]\) by the chosen \(H\). Its contribution to the cover is exactly \(2D(A_V*\mathbf1_I)(s)\), nonnegative for all \(s\). For \(0\le s\le s_0\) this is at least \(2D\int_{-1}^1 A_V\ge D\), since \(A\) has mass one on \([-1,1]\). Thus the corrected cover is at least one for all \(s\ge0\). The profile is bounded, real and identically one past \(v\). Place it at both ends of the ordinary WT table: \(t(x)=P(x+v)\) on \([-v,0]\), \(t=1\) on \((0,\sigma-v)\), \(t(x)=P(\sigma-x)\) on \([\sigma-v,\sigma]\), and zero outside. Endpoint representatives may be paired. With window \(\psi\), these are the two covers at \(x=s,\sigma-s\) for \(0\le s\le v\), with exact central cover when relevant. The resulting table is symmetric about \((\sigma-v)/2\).

Declare the actual table surplus and actual window energy as \(\alpha,\beta\), so the budget slacks vanish. In the exact normalized slack identity, each of the two residuals is \(P-\Omega\) on the half-line; its squared norm is at most \(C_M(2^{-2q}+D^2(s_0+2))\), by the renewal tail and Young's inequality. The corrected excess cover \(F\) is bounded by \(3D\), since \(A_V\) is nonnegative of mass one, and vanishes for \(s\ge v\). Thus \(\int F\,dK=O(vD)\). The remaining term is the exterior mass weighted by \(K([0,s-1])\):
\[
     0\le\int_1^{2r} A_V(s)K([0,s-1])\,ds
                      \le (1+2er)\varepsilon .
\]
The exact identity \(\alpha-2/3=2(\|P-\Omega\|_2^2+\int F\,dK)+\int_1^\infty A_V(s)K([0,s-1])\,ds\) follows by completing the square on the two identical shoulders, as in v05. Using \(\beta=4/3\) proves (5), since \(\varepsilon+2^{-q}\) is bounded. This also shows \(\alpha>0\) as required by WT.

\subsubsection{Sharp worst-case table conversion}\label{sharp-worst-case-table-conversion}

For a specified window, support and error alone must sometimes pay a factor proportional to the radius. Fix \(0<b<\gamma<2\rho/15\). Let \(V_r\) satisfy (1), and set \(p=e^{-br}\). Convolve the window with the probability measure
\[
          M_p=(1-p)\delta_0+\tfrac p2(\delta_{-r}+\delta_r).
\]
The window \(Z=V_r*M_p\) has mass one, is even, is supported on \([-2r,2r]\), and has nonnegative square \(A_Z=A_{V_r}*M_p*M_p\). Its \(\|A_Z-A\|_{1,\infty}=O(p)\) follows by Young and the total variation bound \(\|M_p*M_p-\delta_0\|_{\rm TV}\le4p\). Thus \(c=\|Z\|_2^2/(4/3)=1+O(p)\); use the energy-normalized \(\widetilde V(x)=c^{-1}Z(x/c)\). Its radius is at most \(3r\) for large \(r\), with \(\varepsilon_r=\|A_{\widetilde V}-A\|_{1,\infty}=O(p)\).

The atom of \(M_p*M_p\) at \(+r\) has mass \(p(1-p)\). The nonnegative \(A_{V_r}\) has mass \(1-o(1)\) on \([-1,1]\). Consequently \(A_{\widetilde V}\) has at least \(p(1-p)(1-o(1))\) mass on \([c(r-1),c(r+1)]\). This proves \(\varepsilon_r\asymp p\), using the \(L^1\) term alone for the lower bound. In the slack identity \(K([0,s-1])\ge s\) for \(s>1\) because the renewal density is at least one. Every covering table for this very window, including random ones, therefore has \(\Delta\ge c' r p\). Taking \(q=3r\) in (5) gives an actual feasible symmetric table with \(\Delta=O(rp)\); here \(b<\gamma<\log 2\). Thus the optimal table cost for this family satisfies
\[
                  \Delta_{\rm opt}(\widetilde V)
                    \asymp r\varepsilon_r
                    \asymp\varepsilon_r\log(1/\varepsilon_r).
\]
The infimum permits all allowed table widths and all tables for the fixed normalized window; the lower bound only uses its exterior autocorrelation, regardless of that choice. The calculation explains why a rate conversion for windows optimized jointly with their tables still requires information on the placement of the error. The relation between the best achievable cost exponent and the best nonnegative-square approximation exponent remains open.

The WT definitions, half-line calculation and cost identity are in \href{https://doi.org/10.5281/zenodo.24326518}{Akwei and Williams, v05, sections 2--4}. The rate estimates for the hard truncation are taken from the phase-eight ramp-root note.

\subsection{\texorpdfstring{Linear cost conversion at every window exponent below \(\rho/2\)}{Linear cost conversion at every window exponent below \textbackslash rho/2}}\label{pf-localized-repair}

For each \(0<\gamma<\rho/2\) and every sufficiently large \(r\), there is a bounded real even mass-one window of exact energy \(4/3\) and support in \([-r,r]\), with \(A_V=V*V\ge0\) everywhere. For these windows,
\[
 \varepsilon=\|A_V-A\|_1+\|A_V-A\|_\infty\asymp_\gamma e^{-\gamma r},
 \qquad T=\int_1^\infty x A_V(x)\,dx\asymp_\gamma\varepsilon .
\]
A deterministic symmetric table with both WT covers attains \(\Delta=O_\gamma(e^{-\gamma r})\) with declared radius \(H=(3+\gamma/\log 2)r+O(1)\). Every admissible table for the same window costs \(\Delta\ge c_\gamma e^{-\gamma r}\). Thus the optimum over tables at this specified window is \(\Theta_\gamma(\varepsilon)\). At the same window exponent, the \hyperref[pf-moment-cost]{flat central repair (\S\ref*{pf-moment-cost})} gives examples with optimum \(\Theta_\gamma(r\varepsilon)\).

\subsubsection{A localized positive component}\label{a-localized-positive-component}

Choose \(\gamma/\rho<a<1/2,\ 2\gamma<\lambda<\rho\). Take a small \(\mu>0\) so that \((\rho-\mu)a>\gamma\) and \(\lambda-\mu>2\gamma\). Choose \(\eta,\delta>0\) with \(2a<1-\eta\) and \((\lambda-\mu)(1/2-\eta-\delta)>\gamma\). As in the \hyperref[pf-flat-shoulder]{flat construction (\S\ref*{pf-flat-shoulder})}, take an even convex smooth \(\phi\) vanishing on \([-1/2,1/2]\), whose slope rises to \(\lambda-\mu\) by \(1/2+\delta\) and is constant thereafter. For \(L\ge1\), to be fixed independently of \(R\), put
\[
 f_L(x)=\mu(\sqrt{x^2+L^2}-L),\qquad
 \Phi_R(x)=f_L(x)+R\phi(x/R),\qquad
 U_R(x)=Z_R^{-1}e^{-\Phi_R(x)}\mathbf1_{|x|\le R}.
\]
The phase is convex, \(\|\Phi_R'\|_\infty\le\lambda\) and \(\|\Phi_R''\|_\infty\le\mu/L+\|\phi''\|_\infty/R\). For fixed \(L\), \(Z_R\) is bounded above and below away from zero for \(R\ge2\). Indeed \(f_L(x)\ge\mu(|x|-L)\) and \(\phi=0\) on the middle interval. In particular \(U_R\) has uniformly bounded \(L^2\) norm and uniformly bounded absolute first moment.

Let \(b=W\mathbf1_{[-aR,aR]}/\int_{-aR}^{aR}W\). For a suitable fixed \(L\) and all sufficiently large \(R\),
\[
 |b*U_R(x)|\le C Z_R^{-1}e^{-\Phi_R(x)}\quad (x\in\mathbb R),
 \qquad b*U_R(x)\ge c Z_R^{-1}e^{-\Phi_R(x)}
                         \quad (|x|\le(1-\eta)R).                       \tag{1}
\]
For the upper bound use the global Lipschitz constant and \(|W(t)|e^{\lambda|t|}\in L^1\). For the lower bound put \(m=\min_{|s|\le\lambda}\int W(t)e^{st}dt>0\). Choose \(T_0\) so that \(4\int_{|t|>T_0}|W(t)|e^{\lambda |t|}dt<m/4\). For \(|t|\le T_0\) and the indicated \(x\) both cutoffs are eventually absent. The relative exponential error of approximating \(\Phi_R(x)-\Phi_R(x-t)\) by \(\Phi_R'(x)t\) is bounded by \(\exp[(\mu/L+\|\phi''\|_\infty/R)T_0^2/2]-1\), in the sense of the absolute ratio error. First choose \(L\) large and then \(R\) large so that this error times \(\int |W(t)|e^{\lambda|t|}dt\) is at most \(m/4\). Together with \(\int_{-aR}^{aR}W\to1\) this proves (1).

Put \(p=e^{-\gamma R}\) and \(J=(1-p)b+pU_R\). On \(0\le y=|x|/R\le2a\) the hard-square defect is bounded by \(C e^{-\rho R(a+|y-a|)}\). Since \(f_L(Ry)\le\mu R y\) and \(\phi(y)\le(\lambda-\mu)(y-a)_+\),
\[
 \rho(a+|y-a|)-\Phi_R(Ry)/R\ \ge\ (\rho-\mu)a>\gamma.
\]
Consequently the positive mixed term dominates the possible defect everywhere in this region. Between \(2aR\) and \((1-\eta)R\) the hard square vanishes and (1) applies. For \(1-\eta\le y\le1+a\), integrating over \(|t-x/2|\le1\) gives \(U_R*U_R(x)\ge c Z_R^{-2}e^{-2\Phi_R(x/2)}\). Convexity of \(f_L\), with \(f_L(0)=0\), gives \(f_L(x)-2f_L(x/2)\ge0\). Convexity of \(\phi\) gives
\[
 \Phi_R(x)-2\Phi_R(x/2)\ge R[\phi(1-\eta)-2\phi((1-\eta)/2)]
               \ge R(\lambda-\mu)(1/2-\eta-\delta)>\gamma R .
\]
This comparison makes \(p^2 U_R*U_R\) dominate the absolute mixed term on the outer band. Beyond \((1+a)R\) only the nonnegative last term is present. Thus \(J*J\ge0\) everywhere.

\subsubsection{First moment, exact normalization and table cost}\label{first-moment-exact-normalization-and-table-cost}

Let \(\|f\|_{1,w}=\int(1+|x|)|f(x)|dx\). The weight is submultiplicative, so Young's inequality holds in this norm. The tail of \(W\) gives \(\|b-W\|_{1,w}+\|b-W\|_2=o(p)\), while the corresponding norms of \(U_R\) remain bounded. Hence
\[
 \|J*J-A\|_{1,w}+\|J*J-A\|_\infty=O(p).
\]
There is also a lower bound \(J*J(x)\ge c p\) for \(2\le x\le3\) and sufficiently large \(R\). In fact \(\Phi_R\) is bounded there, the denominator in (1) stays bounded, and the hard-square defect is \(O(e^{-\rho(2aR-3)})\). This locates a positive mass of order \(p\) at bounded exterior lags.

Smooth \(J\) by an even nonnegative probability kernel of radius at most \(p\), choosing it narrow enough for an \(L^2\) change at most \(p\). The smoothed autocorrelation is the convolution of \(J*J\) with a probability kernel of radius at most \(2p\). This preserves its pointwise nonnegativity, its order-\(p\) lower bound on \([2+2p,3-2p]\), and its weighted error bound, since \(A\) is compact Lipschitz. Its uniform error obeys the same bound. The mass-preserving dilation by \(c=\|J_{\rm smoothed}\|_2^2/(4/3)=1+O(p)\) makes the energy exactly \(4/3\). A change of variable in the weighted norm and the compact Lipschitz bound on \(c^{-1}A(\cdot/c)-A\) preserve all estimates. Start at \(R=r-2\) to absorb the support change. The window \(L^1\) norms are uniformly bounded. The exterior interval lower bound and the weighted upper bound now give \(T\asymp p\) and \(\varepsilon\asymp p\). Apply the \hyperref[pf-moment-cost]{moment-cost theorem (\S\ref*{pf-moment-cost})} with \(q=\lceil\gamma r/\log 2\rceil\) to conclude.

The two families locate the source of the logarithmic factor in the placement of the exterior mass. The exact best exponent with joint optimization over windows and tables remains open.

\subsection{Every window exponent below half the singularity height is feasible}\label{pf-flat-shoulder}

Let \(A=W*W\) be the ramp autocorrelation with its canonical real even root, and let \(\rho\) be the nearest singularity height. For every \(0<\gamma<\rho/2\) and all sufficiently large \(r\) there is a bounded real even window \(V_r\) of mass one, exact energy \(4/3\), and support in \([-r,r]\) satisfying
\[
 V_r*V_r\ge0\quad\hbox{on }\mathbb R,\qquad
 \|V_r*V_r-A\|_1+\|V_r*V_r-A\|_\infty=O_\gamma(e^{-\gamma r}).
\]
The \hyperref[pf-feasible-windows]{two-cover theorem (\S\ref*{pf-feasible-windows})} then gives deterministic symmetric WT tables of declared radius \(H=(3+\gamma/\log 2)r+O(1)\) with \(\Delta=O_\gamma(r e^{-\gamma r})\). In particular every cost exponent strictly below \((\rho/2)/(3+(\rho/2)/\log 2)\) in the declared radius is achieved. The construction uses only the inherited exponential tail of \(W\), its positive real Laplace transform on \((-\rho,\rho)\), and nonnegativity of \(A\).

\subsubsection{A lag-dependent lower bound for a hard cutoff}\label{a-lag-dependent-lower-bound-for-a-hard-cutoff}

Write \(g=\gamma/\rho\) and choose \(g<a<1/2\). For a large \(R\) put \(B=W\mathbf1_{[-aR,aR]}\) and \(b=B/\int B\). The tail \(O(e^{-\rho |t|}|t|^{-3/2})\) and \(W\in L^2\) give \(M_2=\|e^{\rho|\cdot|}W\|_2<\infty\). On any measurable integration domain where \(|t|+|x-t|\ge d\), Cauchy--Schwarz bounds the absolute integral of \(W(t)W(x-t)\) by \(M_2^2e^{-\rho d}\). Set \(y=|x|/R\). If \(y\le a\), the part removed from \(A(x)\) has \(|t|+|x-t|\ge 2aR-|x|\). If \(y\ge a\), the triangle inequality on the retained integral gives \(|t|+|x-t|\ge|x|\). Since \(\int B\to1\) and \(A\ge0\), these estimates yield
\[
 b*b(x)\ge -C \exp[-\rho R(a+|y-a|)]\qquad(0\le y\le2a).               \tag{1}
\]
Outside this range the hard-cutoff square vanishes. The worst exponential defect occurs near \(|x|=aR\).

\subsubsection{A compact repair with a flat central interval}\label{a-compact-repair-with-a-flat-central-interval}

Choose \(2\gamma<\lambda<\rho\). Pick small positive \(\delta,\eta\) with \(2a<1-\eta\) and \(\lambda(1/2-\delta-\eta)>\gamma\). Choose an even convex \(C^2\) function \(\phi\) vanishing on \([-1/2,1/2]\). Its derivative on the positive half-line rises smoothly from zero to \(\lambda\) over \([1/2,1/2+\delta]\) and equals \(\lambda\) thereafter. Such a function follows by integrating a smooth increasing step. Define
\[
 U_R(x)=Z_R^{-1}\exp[-R\phi(x/R)]\mathbf1_{|x|\le R},\qquad
 p=e^{-\gamma R},\qquad J=(1-p)b+pU_R .
\]
Both summands have mass one; \(R\le Z_R\le2R\). The phase is globally \(\lambda\)-Lipschitz. Thus at all \(x\)
\[
 |b*U_R(x)|\le C Z_R^{-1} e^{-R\phi(x/R)}.                            \tag{2}
\]
Indeed the integral remaining after factoring out the displayed exponential is dominated by \(2|W(t)|e^{\lambda |t|}\) for large \(R\).

For \(|x|\le (1-\eta)R\) the same remaining integral converges uniformly, in the sense of a uniform difference tending to zero, to \(\int W(t)e^{\phi'(x/R)t}\,dt\). On a fixed bounded interval of \(t\) the cutoff indicators are eventually one, and Taylor's theorem gives uniform error \(O(t^2/R)\) in the exponent. The above integrable majorant bounds the complementary tails uniformly. The Laplace transform of \(W\) is positive throughout \([-\lambda,\lambda]\); its square is the positive transform of \(A\) and its sign is fixed at zero. Its minimum on this compact interval is positive. Consequently
\[
 b*U_R(x)\ge c Z_R^{-1} e^{-R\phi(x/R)}\qquad (|x|\le(1-\eta)R).       \tag{3}
\]
For \(0\le y\le2a\) one has \(\rho(a+|y-a|)-\phi(y)\ge\rho a\). This follows from \(\phi=0\) for \(y\le a\) and \(\phi(y)\le\lambda(y-a)\) for \(y\ge a\). Since \(\rho a>\gamma\), the mixed term \(2p(1-p)b*U_R\) in (3) dominates the negative bound in (1) uniformly. Up to \((1-\eta)R\) all other lags have \(b*b=0\) and positive mixed term.

For the outer band \(1-\eta\le y\le1+a\), both arguments of \(U_R\) lie inside its cutoff throughout \(|t-x/2|\le1\) for large \(R\). Lipschitz continuity gives
\[
 U_R*U_R(x)\ge c Z_R^{-2}e^{-2R\phi(y/2)} .
\]
Convexity makes \(D(y)=\phi(y)-2\phi(y/2)\) increasing weakly for \(y\ge0\). Moreover \(D(1-\eta)=\phi(1-\eta)\ge\lambda(1/2-\eta-\delta)>\gamma\). The ratio of this lower bound times \(p^2\) to the right side of (2) times \(2p\) tends to infinity, uniformly on the band. Here \(b*b\) vanishes. For \(y>1+a\) the mixed term vanishes as well. These intervals exhaust the line and prove \(J*J\ge0\).

Finally \(\|J-W\|_1+\|J-W\|_2=O(p)\) because \(\gamma<\rho a\) and \(\|U_R\|_2=O(R^{-1/2})\). Young and Cauchy--Schwarz give the claimed two autocorrelation norms. Convolving \(J\) with an arbitrarily narrow smooth even probability kernel and dilating by \(1+O(p)\) restores boundedness and exact energy as in the \hyperref[pf-feasible-windows]{normalization proof (\S\ref*{pf-feasible-windows})}. Starting at \(R=r-2\) absorbs the support increase. Taking \(q=\lceil\gamma r/\log 2\rceil\) in the complete table construction proves the declared-radius statement.

The estimate scales with the support radius of the window, not the larger declared table radius. Together with the \hyperref[pf-strict-loss]{strict loss (\S\ref*{pf-strict-loss})}, it locates the lower and upper exponential rates of the optimal nonnegative-square error between \(\rho/2\) and \(\rho-d\) for some \(d>0\). The exponent \(\rho/2\) itself is a supremum of the proved attainable rates. The endpoint and joint optimum remain open. In this particular comparison with a convex phase of slope bounded by \(\rho\), \(D(1)\le\rho/2\) follows from \(\phi(1)-\phi(1/2)\le\rho/2\) and \(\phi(1/2)\ge0\). The proof of the outer-band inequality saturates that bound in the limit.

\subsection{How the location of autocorrelation error enters the WT cost}\label{pf-moment-cost}

Let \(V\) be a bounded real even window of mass one, energy \(4/3\), and support in \([-r,r]\), \(r\ge1\). Suppose \(\|V\|_1\le M\), \(A_V=V*V\ge0\) everywhere, and
\[
 E=A_V-A,\qquad \varepsilon=\|E\|_1+\|E\|_\infty\le1/2,\qquad
 T=\int_1^\infty t A_V(t)\,dt .
\]
For every \(q\ge1\) there is a deterministic symmetric WT table with both covers, declared radius \(H=3r+q+1\), and actual cost
\[
             \frac43 T\ \le\ \Delta=\alpha\beta-8/9\
                       \le C_M(\varepsilon+T+2^{-q}).                    \tag{1}
\]
The lower bound holds for every admissible table for this window. Allowing the table width to vary gives an upper bound \(C_M(\varepsilon+T)\) for the infimum. Thus windows with \(T=O(\varepsilon)\) admit a linear cost conversion. When \(T\ge c\varepsilon\), the optimal cost for the specified window is comparable to its exterior first moment.

\subsubsection{A correction adapted to the lag}\label{a-correction-adapted-to-the-lag}

Use the renewal measure \(K=\delta_0+(2+g_0(s))\mathbf1_{s\ge0}ds\), with \(1\le2+g_0\le e\) and \(|g_0(s)|\le C2^{-s}\). All normalizations and the exact two-shoulder identity are as in the \hyperref[pf-feasible-windows]{full-table proof (\S\ref*{pf-feasible-windows})}. Let \(v=2H,\ \psi(y)=V(y-H),\ \Omega=K*\psi/2,\ u_0=H+r+q,\ s_0=2r+q\). The ideal excess cover on the positive half-line equals \(F_\Omega=K*E/2\). The zero mass of \(E\) gives
\[
 F_\Omega(s)=E(s)/2-\int_s^\infty E(t)\,dt+
          \tfrac12\int_{-\infty}^s g_0(s-t)E(t)\,dt,\qquad s\ge0.       \tag{2}
\]
In particular \(\|F_\Omega\|_\infty\le C\varepsilon\) and
\(\|F_\Omega\|_{L^1(0,\infty)}\le C(\varepsilon+T)\). For the latter bound use Young for \(g_0\) extended by zero on the negative half-line, and Tonelli on the tail integral in (2). Its absolute integral is at most \(\int_0^\infty t|E(t)|dt\le\varepsilon+T\), since \(A\) vanishes outside \([-1,1]\).

The negative part also admits a decreasing majorant. For a sufficiently large absolute \(C\) put
\[
 D(s)=C\left[\varepsilon 2^{-s/2}
               +\int_{\max(1,s/2)}^\infty A_V(t)\,dt\right],\qquad s\ge0 .
\]
For \(s\le2\) the first term dominates the preceding supremum estimate. For \(s\ge2\), the atom in (2) is nonnegative. Split the \(g_0\) integral at \(t=s/2\). The left part is bounded by \(C\varepsilon2^{-s/2}\), and the right part by \(C\int_{s/2}^\infty A_V\). The ordinary tail integral obeys the latter bound as well. Hence \(-F_\Omega\le D\), \(\|D\|_\infty\le C'\varepsilon\), and \(\int_0^\infty D\le C'(\varepsilon+T)\).

Set \(P_0=\Omega\) up to \(u_0\) and \(P_0=1\) afterwards. The absolute profile change is bounded by \(k(u)=C M2^{-q}\mathbf1_{u\ge u_0}2^{-(u-u_0)}\). Its contribution to the absolute change in cover at \(s\) is at most \(h(s)=\int|\psi(y)|k(s+y)dy\). For \(|s-t|\le1\),
\[
 h(s)\le h_1(t)=\int|\psi(y)| k_1(t+y)dy,\qquad
 k_1(u)=2C M2^{-q}\mathbf1_{u\ge u_0-1}2^{-(u-u_0)_+}.
\]
Both \(\|h_1\|_1\) and \(\|h_1\|_\infty\) are \(O_M(2^{-q})\). On \(I=[-1,s_0+1]\) set \(G(t)=D(\max(0,t-1))+h_1(t)\), extending \(G\) by zero off \(I\). Thus \(\|G\|_1\le C_M(\varepsilon+T+2^{-q})\), \(\|G\|_\infty\le C_M(\varepsilon+2^{-q})\). Whenever \(s\in[0,s_0]\) and \(|x|\le1\), one has \(G(s-x)\ge D(s)+h(s)\).

Take \(P=P_0+2\psi*G\). The added support lies in \([H-r-1,H+r+s_0+1]\subset[0,v]\). For \(0\le s\le s_0\) its cover increment is
\[
 2(A_V*G)(s)\ge2[D(s)+h(s)]\int_{-1}^1 A_V\ge D(s)+h(s).
\]
Here \(\int_{-1}^1A_V\ge1-\varepsilon\). For \(s\ge s_0\) the uncorrected cover is already one and the increment is nonnegative. The symmetric table assembled from the two copies of \(P\) therefore satisfies both covers.

For its excess \(F\), (2), the \(L^1\) and supremum bounds on \(h\), and \(\|A_V\|_1=1\) give \(\int F\,dK\le C_M(\varepsilon+T+2^{-q})\), accounting separately for the atom at zero. The squared residual obeys
\[
 \|P-\Omega\|_2^2\le 2\|k\|_2^2+8M^2\|G\|_1\|G\|_\infty
                  \le C_M(\varepsilon+T+2^{-q}).
\]
The exterior term in the exact slack identity is \(\int_1^\infty A_V(t)K([0,t-1])dt\). The density bounds give \(t\le K([0,t-1])\le et\) for \(t\ge1\). Multiplying the identity for \(\alpha-2/3\) by \(\beta=4/3\) proves both bounds in (1). For a general covering table the other terms in that identity are nonnegative. No limit table is required when taking the infimum over widths.

\subsubsection{The cost of the flat-shoulder windows}\label{the-cost-of-the-flat-shoulder-windows}

For the \hyperref[pf-flat-shoulder]{flat-shoulder family (\S\ref*{pf-flat-shoulder})}, with fixed \(0<\gamma<\rho/2\) and \(p=e^{-\gamma R}\), one has \(T\asymp Rp\) and \(\varepsilon\asymp p\), including after smoothing and the exact energy normalization. Indeed on \(R/4\le x\le R/3\) the phase is zero and \(b*U_R\ge c/R\). The hard square is either zero or bounded below by \(-C e^{-\rho aR}\), with \(\rho a>\gamma\). Consequently \(J*J\ge c' p/R\) on the whole interval. Smoothing with a probability kernel of radius at most one preserves the same lower bound on the interval trimmed by two at both ends. Dilation by \(1+O(p)\) preserves a mass of order \(p\) at lags of order \(R\). This gives the two lower bounds. The upper bounds follow from \(\varepsilon=O(p)\), \(r=R+O(1)\) as support bound, and \(T\le2r\varepsilon\).

For these specified windows, (1) with \(2^{-q}\le p\) proves that their optimal table cost is \(\Theta(r e^{-\gamma r})=\Theta(\varepsilon\log(1/\varepsilon))\). The cost of a family that also optimizes the placement of the autocorrelation error remains open.

\subsection{A shorter declared radius for the localized WT tables}\label{pf-renewal-radius}

Write \(\rho\) for the singularity height of the even square root of the ramp autocorrelation. For each \(0<\gamma<\rho/2\), \(\gamma<\lambda<\rho\), and every sufficiently large window radius \(r\), the \hyperref[pf-localized-repair]{localized windows (\S\ref*{pf-localized-repair})} admit complete deterministic symmetric WT tables with
\[
 H=(2+\gamma/\lambda)r+O(1),\qquad
 \Delta=\Theta_\gamma(e^{-\gamma r}).
\]
The constants in the upper bound may also depend on \(\lambda\). In particular every cost exponent strictly smaller than \(\rho/5\) is attainable when cost is measured in the \textbf{declared} radius \(H\).

\subsubsection{The renewal density and the ramp have the same first singularity line}\label{the-renewal-density-and-the-ramp-have-the-same-first-singularity-line}

Let \(U=\mathbf1_{[0,1]}\), \(U^{*0}=\delta_0\), and \(K=\sum_{k\ge0}U^{*k}\). Its density for \(s>0\) has the form \(2+g_0(s)\). For every fixed \(0<\lambda<\rho\),
\[
                         |g_0(s)|\le C_\lambda e^{-\lambda s}             \tag{1}
\]
almost everywhere. To see this, use the Laplace convention \(e^{-zs}\). Then \(\widehat U(z)=(1-e^{-z})/z\) and \(1-\widehat U(z)=z\widehat w_*(z)/2\), where \(w_*(s)=2(1-s)\mathbf1_{[0,1]}(s)\). The latter identity holds with the removable values at zero. The phase-eight ramp zero bound implies that \(1-\widehat U\) has no zero in \(-\lambda\le\Re z\le1\) except the simple zero at zero, of slope \(1/2\).

Remove the atom and the first renewal step. The transform of \(K-\delta_0-U\) is \(Q=\widehat U^2/(1-\widehat U)\). In the strip just specified \(Q=O_\lambda((1+|\Im z|)^{-2})\) for large \(|\Im z|\), and the residue at zero equals 2. Absolute inversion on \(\Re z=1\) and contour displacement to \(\Re z=-\lambda\) therefore give its density as \(2+O_\lambda(e^{-\lambda s})\) for \(s>0\). The compact first step only changes the constant in (1). This argument uses the actual renewal spectrum.

\subsubsection{Cutting inside the translated window}\label{cutting-inside-the-translated-window}

Use the construction and notation of the \hyperref[pf-moment-cost]{moment-cost theorem (\S\ref*{pf-moment-cost})}. The localized construction has the additional envelope
\[
 |V(y)| \le |V_{\rm core}(y)|+|V_{\rm tail}(y)|,\qquad
 \int |V_{\rm core}(y)|e^{\lambda |y|}\,dy\le C,\qquad
 |V_{\rm tail}(y)|\le C p\,e^{-\nu |y|},                                 \tag{2}
\]
for some fixed \(0<\nu<\lambda,\ p=e^{-\gamma r}\). Indeed \(b\) is a truncation of \(W\), and \(\int |W|e^{\lambda'|\cdot|}<\infty\) for each \(\lambda<\lambda'<\rho\). Smoothing at radius at most one and the dilation by \(1+O(p)\) preserve the bound at \(\lambda\). For \(U_R\) use \(f_L(y)\ge\mu(|y|-L)\), choosing \(\nu<\min(\mu,\lambda)/2\). The same smoothed core satisfies \(\sup_{y\ge1}|V_{\rm core}(y)|e^{\lambda y}\le C_\lambda\) for \(y\ge2\) and large \(r\), from the pointwise tail bound for \(W\); it suffices here to use \(y\) above any fixed large constant.

Place \(\psi(y)=V(y-H)\) and \(\Omega=K*\psi/2\). Zero mass of \(V-\delta_0\) in the constant-density term yields, for positive \(s\),
\[
 \Omega(H+s)-1
     =\tfrac12 V(s)-\int_s^\infty V(y)dy
       +\tfrac12\int_{-\infty}^s g_0(s-y)V(y)dy .
\]
By (1)--(2), for \(s\) above a fixed constant the absolute value is bounded by \(C(e^{-\lambda s}+p e^{-\nu s})\). In particular for \(b=\lceil\gamma r/\lambda\rceil\) and \(s\ge b\) this is at most \(C p\, e^{-\nu(s-b)}\). Cut \(\Omega\) to the constant 1 after \(u_0=H+b\). The discarded profile and its envelope over all translates by at most one now have \(L^1\) and supremum norms \(O(p)\). Since the original translated window has support in \([H-r,H+r]\), the clipped cover equals one for \(s\ge s_0=b+r\).

In the \hyperref[pf-moment-cost]{moment-cost correction (\S\ref*{pf-moment-cost})} replace \(u_0,s_0\) by these new values and use the just-proved exponential majorant for the cutoff. Take \(I=[-1,s_0+1]\). The corrected cover again adds \(2A_V*G\), with \(\|G\|_1+\|G\|_\infty=O(p)\) because \(T+\varepsilon=O(p)\). The entire added profile fits in \([0,2H]\) when \(H=2r+b+1\): its upper endpoint is \(H+r+s_0+1=2H\). The two covers and the exact slack identity now give \(\Delta=O(p)\), and \(\Delta\ge4T/3\gg p\) gives the reverse bound. Taking \(\gamma\uparrow\rho/2,\lambda\uparrow\rho\) yields the claimed declared-radius exponent. The optimum over all choices of windows and tables is open.

\subsection{Saving a logarithm in the localized table radius}\label{pf-renewal-boundary-moment}

For each \(0<\gamma<\rho/2\), the \hyperref[pf-localized-repair]{localized windows (\S\ref*{pf-localized-repair})} of radius \(r\) admit a complete deterministic symmetric WT table of cost \(\Theta_\gamma(e^{-\gamma r})\) with declared radius
\[
 H=(2+\gamma/\rho)r-\frac{\log r}{2\rho}+O_\gamma(1).
\]
The power \(1/2\) in this saving comes from the weighted tail of the ramp root at a zero of its bilateral Laplace transform. We prove feasibility at this radius; the least possible radius is open.

Put \(p=e^{-\gamma r}\), \(z_0=-\rho+iy\) for the nearest upper Laplace zero of the ramp, and choose fixed \(\eta>0\) smaller than the gap to the next zero line. As in the renewal contour review, the residues at \(z_0,\overline{z_0}\) are both 1. Thus for \(u\ge0\), almost everywhere,
\[
 g_0(u)=e^{z_0u}+e^{\overline{z_0}u}+g_1(u),\qquad
 |g_1(u)|\le C e^{-(\rho+\eta)u}.
\]
The bound on the compact first-step interval is absorbed in \(C\). The phase-eight estimate \(|W(u)|\le C e^{-\rho|u|}|u|^{-3/2}\) for large \(|u|\) implies absolute convergence of \(\int W(u)e^{-z_0u}du\). Its square is \(\int A(u)e^{-z_0u}du=0\), since \(A=w_* *\widetilde w_*\) and \(\widehat w_*(z_0)=0\). Fubini at the boundary is justified by the weighted absolute moment. \hyperref[pf-ramp-root]{Ramp root and its tail (\S\ref*{pf-ramp-root})}

Write \(V=V_c+V_t\), where \(V_c\) is the truncated ramp core with its actual mass factor, smoothing and final dilation, and \(|V_t(u)|\le C p e^{-\nu|u|}\) for some fixed \(0<\nu<\rho\). The starting radius is \(R=r-2\) and the core is cut off at \(aR\), with fixed \(a>0\). Then
\[
 \left|\int V_c(u)e^{-z_0u}du\right|\le C r^{-1/2},\qquad
 |V_c(u)|\le C e^{-\rho|u|}(1+|u|)^{-3/2}\quad (|u|\ge C_0).       \tag{1}
\]
Indeed, cutting the exact zero moment loses at most \(C\int_{aR}^\infty v^{-3/2}dv\). The bounded mass normalization preserves this order. The actual dilation factor \(c=1+O(p)\) changes the moment before dilation to the transform evaluated at \(c z_0\). On \(|u|\le aR\), the difference of the weights is bounded by \(C p |u|e^{\rho|u|}e^{Cpr}\), so its effect is \(O(p\sqrt r)\). The smoothing kernel has radius at most one and mass one, and its transform at \(c z_0\) is bounded independently of \(r\). For the pointwise bound use the ramp tail at arguments \(u/c+O(1)\); their bounded offset and \(|u|(1-1/c)=O(pr)\) on the final support preserve the exponent \(\rho\). The same estimates give a uniform \(\int |V_c(u)|e^{\rho|u|}du\).

The translated shoulder obeys
\[
 \Omega(H+s)-1=\tfrac12V(s)-\int_s^\infty V(t)dt
             +\tfrac12\int_{-\infty}^s g_0(s-t)V(t)dt.
\]
One nearest-pole contribution from the core is \(e^{z_0s}\int_{-\infty}^s e^{-z_0t}V_c(t)dt\). Using the full moment (1) and the omitted positive tail bounds it in absolute value by \(C e^{-\rho s}(r^{-1/2}+(1+s)^{-1/2})\). The conjugate contribution has the same bound. For the \(g_1\) convolution split at \(t=s/2\). The lower part is bounded by \(C e^{-\rho s}e^{-\eta s/2}\int e^{\rho t}|V_c(t)|dt\). On the upper part (1) gives \(C e^{-\rho s}(1+s)^{-3/2}\int_{s/2}^s e^{-\eta(s-t)}dt\) for all sufficiently large \(s\). The atom and the primitive of the core also satisfy \(O(e^{-\rho s}(1+s)^{-3/2})\). Each contribution involving \(V_t\) costs \(O(p e^{-\nu s})\) by convolution with \(e^{-\rho u}\mathbf1_{u\ge0}\). Altogether,
\[
 |\Omega(H+s)-1|\le C e^{-\rho s}\big[r^{-1/2}+(1+s)^{-1/2}\big]
                       +Cp e^{-\nu s}\qquad(s\ge C_0).
\]
Take \(b=\lceil(\gamma r-\tfrac12\log r)/\rho\rceil\). Since \(b\asymp_\gamma r\), the right side for \(s\ge b\) is at most \(Cp e^{-\nu(s-b)}\). The \hyperref[pf-renewal-radius]{finite table construction (\S\ref*{pf-renewal-radius})} therefore applies with this \(b\), \(s_0=b+r\) and \(H=2r+b+1\). The upper cost is \(O(p)\), and every table for this window still has cost at least \(4T/3\gg p\).

\subsection{A feasible endpoint rate at half the ramp singularity height}\label{pf-half-height-endpoint}

Let \(W\) be the real even canonical window of mass one for the ramp autocorrelation \(A=W*W\), and let \(\rho\) be the height of its first singularity. For all sufficiently large window radii \(r\) there is a bounded real even window \(V\), supported on \([-r,r]\), with mass one, energy \(4/3\), and \(A_V=V*V\ge0\) everywhere, such that
\[
 \varepsilon=\|A_V-A\|_1+\|A_V-A\|_\infty\asymp r e^{-\rho r/2},
 \qquad T=\int_1^\infty x A_V(x)\,dx\asymp r^2e^{-\rho r/2}.
\]
A deterministic symmetric table satisfies both covers with \(\Delta=O(r^2e^{-\rho r/2})\), and every table for this specified window has \(\Delta\gg r^2e^{-\rho r/2}\). One can take declared radius \(H=3r+\rho r/(2\log2)+O(1)\) by the earlier finite-table theorem. The prescribed rate is a polynomial times the endpoint exponential. It answers the lack of uniform constants when approaching \(\rho/2\) in the \hyperref[pf-flat-shoulder]{fixed-exponent construction (\S\ref*{pf-flat-shoulder})}. The optimal polynomial and exponential rate over all feasible windows remain open.

\subsubsection{The two boundary layers have fixed width}\label{the-two-boundary-layers-have-fixed-width}

Take large \(R\), \(a=R/2\), and \(b=W\mathbf1_{[-a,a]}/\int_{-a}^aW\). The phase-eight tail is \(O(e^{-\rho|x|}(1+|x|)^{-3/2})\) at infinity. In particular \(e^{\rho|\cdot|}W\) is in both \(L^1\) and \(L^2\). Its real Laplace transform \(M(s)\) is positive on the \emph{closed} interval \([-\rho,\rho]\): \(M(s)^2=\int e^{st} A(t)dt>0\), by absolute convergence and the compact support of \(A\); continuity and \(M(0)=1\) fix its sign. Write \(m=\min_{|s|\le\rho}M(s)>0\).

Choose a fixed large transition width \(L\) and an even convex \(C^2\) phase \(\Phi_R\) that vanishes for \(|x|\le a\), has slope \(\rho\) on \(x\ge a+L\), slope bounded in absolute value by \(\rho\), and curvature bounded by \(C\rho/L\). Such a phase comes from integrating a smooth monotone derivative. It satisfies
\[
 \rho(|x|-a)_+-\rho L\le\Phi_R(x)\le\rho(|x|-a)_+.
\]
Let \(U=e^{-\Phi_R}\mathbf1_{[-R,R]}/Z\), so \(R\le Z\le2R\). By the Lipschitz bound, for every \(x\),
\[
 |b*U(x)|\le C Z^{-1}e^{-\Phi_R(x)}.
\]
Moreover there is a fixed \(T_0\) such that
\[
 b*U(x)\ge c Z^{-1}e^{-\Phi_R(x)}\quad(|x|\le R-T_0).
\]
Indeed choose \(T_0\) sufficiently large that \(4\int_{|t|>T_0}|W(t)|e^{\rho|t|}dt<m/4\). For \(|t|\le T_0\) both cutoffs are then inactive, and Taylor's estimate compares \(e^{\Phi_R(x)-\Phi_R(x-t)}\) to \(e^{\Phi'_R(x)t}\) with multiplicative error at most \(e^{C\rho T_0^2/L}-1\). Choose \(L\) large after \(T_0\). The resulting integrated error is less than \(m/4\); the cutoff mass tends to one. All constants are independent of \(R\).

Set \(p=K R e^{-\rho R/2}\), with \(K\) a sufficiently large fixed constant, and \(J=(1-p)b+pU\). For \(0\le x\le2a\) the weighted \(L^2\) estimate gives
\[
 b*b(x)\ge-C e^{-\rho(a+|x-a|)} .
\]
For \(x\le a\), the integrand removed from the exact nonnegative square has \(|t|+|x-t|\ge2a-x\). For \(x\ge a\) the integrand kept has \(|t|+|x-t|\ge x\). Thus on \([0,R-T_0]\) the positive mixed term cancels any deficit once \(K\) is large, using \(\Phi_R(x)\le \rho(x-a)_+\).

On \(R-T_0\le x\le R+a\), integration over \(|t-x/2|\le1\) stays inside both cutoffs and gives \(U*U(x)\ge c Z^{-2}e^{-2\Phi_R(x/2)}\). The function \(\Phi_R(x)-2\Phi_R(x/2)\) is nondecreasing for \(x\ge0\), and its value at \(R-T_0\) is at least \(\rho(a-T_0-L)\). Hence \(p^2U*U\) exceeds twice the absolute mixed term there after a further fixed increase in \(K\). On \([R-T_0,R]\), \(\Phi_R(x/2)=0\); the remaining half of the positive square is \(\gg K^2e^{-\rho R}\), dominating \(C e^{-\rho(R-T_0)}\). For \(x>R\) the core square vanishes. Once \(x>R+a\), only the positive square is present. Symmetry gives \(J*J\ge0\) on the line.

\subsubsection{Norms and complete cost}\label{norms-and-complete-cost}

Young's inequality and Cauchy--Schwarz give \(\|J*J-A\|_1+\|J*J-A\|_\infty=O(p)\), since \(\|b-W\|_1+\|b-W\|_2=o(p)\) and \(U\) has uniformly bounded norms. On \(R/4\le x\le R/3\) the mixed term is \(\gg p/R\), whereas the negative lower bound on \(b*b\) is \(O(e^{-2\rho R/3})\). Thus this interval alone contributes mass \(\gg p\) and exterior first moment \(\gg Rp\). The upper bounds follow from support and the norm estimates.

Smooth by an even compact probability kernel with radius at most \(p\), narrow enough to change the window by at most \(p\) in \(L^2\). The mass-preserving dilation with factor \(1+O(p)\) restores energy \(4/3\). These operations preserve nonnegative autocorrelation and the interior portion of the preceding macroscopic mass bound, as in the \hyperref[pf-localized-repair]{normalization proof (\S\ref*{pf-localized-repair})}; compact Lipschitz regularity of \(A\) preserves the two error norms. Starting at \(R=r-2\) absorbs the change in support. The \hyperref[pf-moment-cost]{first-moment cost theorem (\S\ref*{pf-moment-cost})} with \(q=\lceil\rho r/(2\log2)\rceil\) gives the claimed radius and cost.

\subsubsection{A declared-radius endpoint}\label{a-declared-radius-endpoint}

The same windows permit the sharper choice
\[
 H=\tfrac52 r-\frac{5}{2\rho}\log r+O(1),\qquad
                 \Delta=O(H^{3/2}e^{-\rho H/5}).
\]
Work in the centered coordinate of the preceding \hyperref[pf-renewal-boundary-moment]{renewal-boundary calculation (\S\ref*{pf-renewal-boundary-moment})}. Split the final window \(V=V_c+V_t\) into its hard core and its actual smoothed, dilated repair component. That proof of its core estimate uses only a cutoff at a fixed positive fraction of \(r\), a mass factor uniformly close to one, and a dilation \(1+O(p)\). All apply here with fraction \(1/2\) and \(p\asymp r e^{-\rho r/2}\): the lost complex boundary moment is \(O(r^{-1/2})\) and its dilation error is \(O(p\sqrt r)\). Consequently for \(s\ge b=\lceil r/2-(5/(2\rho))\log r\rceil\) the core contribution to the centered shoulder tail \(\Omega(H+s)-1\) is at most \(C e^{-\rho s}r^{-1/2}\). This follows by the same two boundary residues and the faster remainder. Here the constant-density term uses the \emph{total} mass one before splitting into core and repair terms.

The envelope of this core tail and all its translates by at most one has \(L^1\) and supremum norms \(O(r^2e^{-\rho r/2})=O(rp)\) after the cutoff. For the repair \(\|V_t\|_\infty\le Cp/r,\ \|V_t\|_1\le Cp\) and the support is \([-r,r]\). Its pointwise term and all unit translates therefore have \(L^1=O(p)\). Its positive-tail primitive is bounded by \(Cp\,\mathbf1_{s\le r+1}\) for \(s\ge b-1\), costing \(O(rp)\). Its renewal remainder is bounded by \(C\int_{-\infty}^s e^{-\lambda(s-y)}|V_t(y)|dy\) at any fixed \(0<\lambda<\rho\); unit translates are dominated by a translate-enlarged integrable exponential kernel convolved with \(C|V_t|\), also of \(L^1=O(p)\). These estimates supply the same \(O(rp)\) bounds in the supremum norm.

Clip the ideal shoulder at \(H+b\) as in the \hyperref[pf-renewal-radius]{short-radius table proof (\S\ref*{pf-renewal-radius})}. The clipped-tail envelope just bounded replaces its exponential envelope in the moment-cost correction; that argument uses only the \(L^1\) and supremum norms of the unit-translate envelope. The cover can need repair only up to \(s_0=b+r\), and the added profile fits inside the table at \(H=2r+b+1\). Since \(\varepsilon+T=O(rp)\), the resulting excess and squared residual are \(O(rp)\). Solving the displayed radius relation gives \(r=(2/5)H+\rho^{-1}\log H+O(1)\), proving the declared-radius form. This realizes the rate exponential \(\rho/5\) with an explicit polynomial factor.

\subsection{A double-peaked positive repair at the critical half height}\label{pf-two-peaks-endpoint}

For every sufficiently large \(r\) there exists a bounded real even mass-one window of support in \([-r,r]\), of exact energy \(4/3\), whose square \(B\ge0\) satisfies
\[
 \|B-A\|_1\asymp\|B-A\|_1+\|B-A\|_\infty\asymp e^{-\rho r/2},
 \qquad T=\int_1^\infty xB(x)\,dx\asymp r e^{-\rho r/2}.
\]
The optimal complete-table cost at this window has order \(r e^{-\rho r/2}\), witnessed by a deterministic symmetric table of declared radius \(O(r)\). The repair density concentrates near the two half-radius points, replacing the plateau in the \hyperref[pf-half-height-endpoint]{half-height construction (\S\ref*{pf-half-height-endpoint})}.

\textbf{Critical-slope annular density.} Work first at radius \(R\), and put \(a=R/2\). Let \(b=W\mathbf1_{[-a,a]}/\int_{-a}^a W\), where \(W*W=A\). The ramp tail gives \(W e^{\rho|\cdot|}\in L^1\cap L^2\). Its bilateral Laplace transform is strictly positive on \([-\rho,\rho]\), since its square is the transform of \(A\ge0\) of mass one and it equals one at zero. Let \(m>0\) be its minimum on this closed interval. Choose a fixed \(D\) sufficiently large as below. With \(g_D(t)=\sqrt{t^2+D^2}\), set
\[
 \Phi_R(x)=\rho\big[g_D(g_D(x)-a)-D\big],\qquad
 U_R(x)=Z_R^{-1} e^{-\Phi_R(x)}\mathbf1_{[-R,R]}(x).
\]
The even phase has \(|\Phi'_R|\le\rho\), \(|\Phi''_R|\le2\rho/D\), and differs from \(\rho||x|-a|\) by at most \(2\rho D\). In particular \(Z_R\asymp1\), \(\|U_R\|_2+\|U_R\|_\infty=O(1)\), and on \(||x|-a|\le1\) the density is bounded below uniformly.

For all \(x\), \(|b*U_R(x)|\le C Z_R^{-1} e^{-\Phi_R(x)}\) by the slope bound and the critical weighted \(L^1\) norm of \(W\). For \(|x|\le R-T_0\) one has the matching one-sided estimate \(b*U_R(x)\ge c Z_R^{-1} e^{-\Phi_R(x)}\). Indeed choose fixed \(T_0\) with \(4\int_{|t|>T_0}|W(t)|e^{\rho|t|}\,dt<m/4\). On \(|t|\le T_0\) both cutoffs are inactive for all large \(R\). The ratio \(e^{\Phi_R(x)-\Phi_R(x-t)}\) differs from \(e^{t\Phi'_R(x)}\) by a relative factor at most \(\exp(\rho T_0^2/D)-1\). Fix \(D\) sufficiently large that integrating this difference against \(|W|\) costs less than \(m/4\). The truncated and full inner tilts differ by less than \(m/4\) on the complementary \(t\). The normalizing mass of the core tends to one, proving the lower estimate.

Set \(p=K e^{-\rho a}\) for a fixed sufficiently large \(K\) and \(J=(1-p)b+pU_R\). Write \(x\ge0\) by symmetry. On \(0\le x\le2a\) the hard-square lower bound is \(b*b(x)\ge-C e^{-\rho(a+|x-a|)}\). Up to \(a\), subtract the dropped terms from \(W*W=A\ge0\); in those terms \(|t|+|x-t|\ge2a-x\). From \(a\) to \(2a\) the retained terms satisfy \(|t|+|x-t|\ge x\). The critical weighted \(L^2\) norm of \(W\) bounds either resulting convolution by Cauchy--Schwarz. Until \(R-T_0\), the mixed term \(2p(1-p)b*U_R\) is at least \(cK e^{-\rho(a+|x-a|)}\). Taking \(K\) large dominates the core bound, with surplus at least \(cp\) on \(|x-a|\le1\).

On \(R-T_0\le x\le R+a\), integration over \(|t-x/2|\le1\) remains within both cutoffs for large \(R\). It gives \(U_R*U_R(x)\ge c e^{-2\Phi_R(x/2)}\). On this entire interval
\[
       \Phi_R(x)-2\Phi_R(x/2)\ge\rho a-O(1).
\]
For \(x\ge2a\) the corresponding expression for \(\rho||x|-a|\) is exactly \(\rho a\); for \(2a-T_0\le x\le2a\) it is at least \(\rho(a-2T_0)\). Therefore half of \(p^2U_R*U_R\) dominates the absolute mixed term after another fixed increase of \(K\). On \(R-T_0\le x\le R\) the remaining half is at least \(cK^2 e^{-2\rho a}\) and dominates the hard core. Beyond \(R\) that core vanishes, and beyond \(R+a\) only the positive square remains. This proves \(J*J\ge0\) on the whole line.

The core differs from \(W\) in \(L^1\) and \(L^2\) by \(O(a^{-3/2}e^{-\rho a})\). Young's inequality and the \(L^2\) convolution bound give the two upper error estimates \(O(p)\). The interval \(|x-a|\le1\) supplies the matching \(L^1\) lower bound and moment \(\gg ap\). Conversely \(T\le2R\|J*J-A\|_1=O(Rp)\). Smooth by an even compact probability kernel of support radius at most \(p\), narrow enough to change the core window by \(O(p)\) in both norms, and dilate by \(1+O(p)\) to restore exact energy. These operations preserve nonnegativity and the positive lower mass on a fixed-width interval at distance comparable to \(a\). Compact Lipschitz regularity of \(A\) preserves the error upper bounds. Taking \(R=r-2\) gives the stated window. The \hyperref[pf-moment-cost]{WT moment-cost bounds (\S\ref*{pf-moment-cost})} with any buffer of order \(r\) large enough that \(2^{-q}\le p\) give the table assertion.

\textbf{A limitation of the global critical-slope estimate.} Suppose \(U\) is any strictly positive density on \([-R,R]\) with \(|\log U(x)-\log U(y)|\le\rho|x-y|\) there. Then
\[
 \frac{(U*U)(R)}{U(R)}
    \le\frac{2\|U\|_\infty}{\rho}(e^{\rho R/2}-1)
    \le\frac{2(e^{\rho R/2}-1)}{1-e^{-\rho R}}.
\]
Indeed, for \(0\le t\le R\), bound the factor nearer to the right endpoint by \(U(R)e^{\rho\min(t,R-t)}\) and the other by its supremum. To bound the supremum, integrate \(U\) for distance \(R\) along an available side of any maximum point. Consequently a proof demanding \(p(U*U)(R)\ge cU(R)\) for a fixed \(c>0\) requires \(p\gg e^{-\rho R/2}\). The annular repair attains this scale. The argument allows improvements based on the actual signed mixed convolution, and on profile classes with different slope control.

\subsection{\texorpdfstring{A complete ramp window with error of order \(r^{-1}e^{-\rho r/2}\)}{A complete ramp window with error of order r\^{}\{-1\}e\^{}\{-\textbackslash rho r/2\}}}\label{pf-tapered-two-peaks}

Let \(A\) be the WT ramp autocorrelation, \(W\) its canonical even real convolution root and \(\rho\) its first Fourier-singularity height. For every sufficiently large \(r\) there is a bounded, even, mass-one window of actual energy \(4/3\), supported in \([-r,r]\), with \(B=V*V\ge0\) everywhere and
\[
 \varepsilon=\|B-A\|_1+\|B-A\|_\infty\asymp r^{-1}e^{-\rho r/2},
 \qquad
 T=\int_1^\infty xB(x)\,dx\asymp e^{-\rho r/2}.
\]
A deterministic symmetric table has both covers and product excess \(O(e^{-\rho r/2})\). Every admissible table for this window costs at least \(4T/3\). The exponential here uses the window support radius. The argument improves the polynomial factor at the attainable exponent; determining the fastest exponential over all feasible windows remains open.

\subsubsection{Two localized corrections}\label{two-localized-corrections}

Write \(R=2a\). The \href{https://github.com/F1Justin/MathLab/blob/48457ced4426d5b3e2db0fe31da29bab92d1e0c2/research/phase-eight/wt/ramp-root.md}{ramp-root estimates} give \(W\in L^1\cap L^2\) and, for large positive \(t\),
\[
 e^{\rho t}W(t)=t^{-3/2}\big(c e^{iyt}+\overline c e^{-iyt}\big)+O(t^{-5/2}),
 \qquad y>0 .
\]
The real Laplace transform of \(W\) has a positive minimum \(m\) on the closed interval \([-\rho,\rho]\). Its square is the Laplace transform of the nonnegative compactly supported \(A\) there, by absolute convergence, and its value at zero is one. Let \(b=W\mathbf1_{[-a,a]}/\int_{-a}^a W\). For fixed large \(D,L\ge1\) take an even smooth phase \(\Phi\), nonnegative, with \(\Phi(0)=0\), \(|\Phi'|\le\rho\), \(\|\Phi''\|_\infty\le C\rho/L\), and \(\Phi(s)=\rho|s|+c_L\) when \(|s|\ge2L\). For example integrate a smooth odd slope which increases from zero to \(\rho\) over \([0,2L]\). Define
\[
 f(s)=\frac{e^{-\Phi(s)}}{1+|s|/D},\quad
 U(x)=Z^{-1}[f(x-a)+f(x+a)]\mathbf1_{[-R,R]}(x),\quad
 p=K a^{-1}e^{-\rho a},\quad J=(1-p)b+pU .
\]
Here \(Z\asymp1\) and \(K\) is a sufficiently large fixed constant. All choices are independent of \(R\).

For some fixed \(H\), uniformly for \(|x|\le R-H\), one has
\[
 b*U(x)\ge c[f(x-a)+f(x+a)].
 \tag{1}
\]
The corresponding absolute upper bound holds on the entire line. To verify this without integrating \(|W|e^{(\rho+\delta)|t|}\), fix either peak, put \(v=x\pm a,s=|v|\), and compare its unnormalized integrand to \(f(v)\). The positive multiplier of \(|W(t)|\) is bounded by
\[
 e^{\rho\min(|t|,s)}\frac{D+s}{D+(s-|t|)_+}.
\]
For \(u=|t|>H\) use \(|W(t)|\le C e^{-\rho u}(1+u)^{-3/2}\). When \(u\le s/2\), the ratio of the two linear factors is at most two. On \(s/2\le u\le s\) its integral against \((1+u)^{-3/2}\) is at most
\[
 C(1+s)^{-3/2}(D+s)\log(1+s/D)
 \le C(1+s)^{-1/2}[1+\log(1+s)] .
\]
For \(u\ge\max(H,s)\) there is the extra \(e^{-\rho(u-s)}\); its integral is \(O((1+H)^{-1/2})\) since \(D\ge1\). The integrated tail consequently tends to zero uniformly in \(v,L,D,R\). These bounds also justify the absolute upper bound, with the remaining bounded \(t\) interval estimated directly. First choose \(H\) so this tail and the tail of the tilted transform are each less than \(m/8\). For \(|t|\le H\) the logarithm of \(f(v-t)/f(v)\) differs from \(\Phi'(v)t\) by at most \(C\rho H^2/L+H/D\). Taking \(L,D\) sufficiently large makes the resulting integrated error less than \(m/8\). Both cutoffs are inactive there if \(|x|\le R-H\) and \(a>H\). This proves (1) and its absolute analogue.

\subsubsection{Nonnegativity at every lag}\label{nonnegativity-at-every-lag}

By symmetry take \(x\ge0\). For \(0\le x\le a\) put \(s=a-x\). Each part removed in cutting the exact nonnegative square has one variable of absolute value at least \(a\) and the other of absolute value at least \(s\). The first is bounded by \(C e^{-\rho a}a^{-3/2}\); the integral of the other tail is at most \(C e^{-\rho s}(1+s)^{-3/2}\), also for \(0\le s\le1\) by integrability. The hard square is therefore bounded below by
\[
 -C e^{-\rho(a+s)}a^{-3/2}(1+s)^{-3/2}.
\]
The right peak in (1), multiplied by \(p\), dominates this throughout the interval.

For \(a\le x\le R-H\) put \(s=x-a\). The hard-square overlap is \([s,a]\). One of \(t,x-t\) is at least \(x/2\ge a/2\). Its exponentially weighted magnitude is at most \(Ca^{-3/2}\); the integral of the other weighted tail above \(s\) is at most \(C(1+s)^{-1/2}\). Hence
\[
 |b*b(x)|\le C e^{-\rho x}a^{-3/2}(1+s)^{-1/2},\qquad
 p\,b*U(x)\ge cK e^{-\rho x}a^{-1}(1+s)^{-1}.
\]
The second dominates with a fixed \(K\), since \(s\le a\).

For \(x=R+h\), \(-H\le h\le a\), restrict \(U*U(x)\) to \(a+1\le t\le a+2\). Both factors are present and give
\[
 U*U(R+h)\ge c\, e^{-\rho h_+}(1+h_+)^{-1}.
 \tag{2}
\]
For \(-H\le h\le 2L+2\) the absolute upper bound from (1) gives \(|b*U(R+h)|\le C a^{-1}e^{-\rho a}\). On the part \(h\le0\) the core square has an overlap of length at most \(H\), both factors at distance at least \(a-H\), so \(|b*b|\le C a^{-3}e^{-2\rho a}\). For \(h>0\) this square vanishes.

For \(2L+2\le h\le a\) the truncation in \(U\) requires \(h\le t\le a\) in \(b*U(R+h)\). Both shifted arguments of \(f\) are in its exactly linear exponential tail. After factoring out the exponent the right peak contributes a constant times \(e^{-\rho(a+h)}\) times
\[
 \int_h^a \frac{e^{\rho t}W(t)}{D+a+h-t}\,dt.
\]
For the left peak replace \(a+h\) by \(3a+h\) throughout. For either \(S=a+h,3a+h\) the positive function \(t^{-3/2}/(D+S-t)\) is first decreasing and then increasing, or monotone. Its logarithmic derivative has at most one zero. Integrating either oscillatory exponential once by parts thus bounds its integral by a constant times the sum of the endpoint values. This is \(O(a^{-1}h^{-3/2})\): the value at \(a\) is at most \(a^{-3/2}/(D+h)\), and \(h\le a\). The absolute remainder is bounded by splitting at \(S/2\). On \(t\le S/2\) its integral is \(O(a^{-1}h^{-3/2})\). On \(t\ge S/2\) use \(t\ge a/2\), denominator at least \(D+h\), and interval length at most \(a\), giving the same bound. Therefore
\[
 |b*U(R+h)|\le C e^{-\rho(a+h)}a^{-1}h^{-3/2}.
 \tag{3}
\]
Equations (2) and (3) imply \(p^2U*U\ge 2p|b*U|+(1-p)^2|b*b|\) on the entire outer band after increasing \(K\). Beyond \(R+a\) only the nonnegative last term of the square remains. This establishes \(J*J\ge0\) everywhere.

\subsubsection{Error, exterior mass and the full table}\label{error-exterior-mass-and-the-full-table}

The two-peak density has uniformly bounded \(L^1,L^2\) norms. The cutoff changes \(W\) by \(O(a^{-3/2}e^{-\rho a})=o(p)\) in both norms. Young's inequality and Cauchy--Schwarz give the combined autocorrelation error \(O(p)\). On \([a,a+1]\) the lower bound (1) is positive of constant order and the hard-square error is \(O(a^{-3/2}e^{-\rho a})\). This band supplies a positive mass \(\gg p\) and a first moment \(\gg ap\). The support and preceding error bound give the matching upper moment.

Smooth \(J\) with a nonnegative even compact probability kernel of radius at most \(p\) and with \(L^2\)-change at most \(p\). Squaring convolves the already nonnegative autocorrelation with a probability kernel. On the interior of the fixed-width band the lower bound persists. The mass-preserving dilation \(c^{-1}J_{\rm sm}(x/c)\), \(c=\|J_{\rm sm}\|_2^2/(4/3)=1+O(p)\), gives exact energy. Compact support and Lipschitz regularity of \(A\) preserve the two error estimates; the band still lies at distance \(\asymp a\). Taking \(R=r-2\) absorbs smoothing and dilation. The \hyperref[pf-moment-cost]{moment-cost theorem (\S\ref*{pf-moment-cost})} with \(q=\lceil\rho r/(2\log2)\rceil\) gives an actual full table costing \(O(\varepsilon+T+2^{-q})=O(e^{-\rho r/2})\), with declared radius \(3r+q+1\).

\subsection{A sharp-size repair of the ramp cutoff at twice the core radius}\label{pf-optimal-cutoff-repair}

Put \(\delta_a=a^{-3/2}e^{-\rho a}\), and let \(b_a\) be the mass-normalized hard cutoff of the canonical even ramp root \(W\) at radius \(a\). At every sufficiently large real \(a\) there exists a bounded even mass-one window \(V\) of exact energy \(4/3\), with nonnegative autocorrelation \(B=V*V\), such that
\[
 \operatorname{supp}V\subset[-2a-1,2a+1],\qquad
 \|V-b_a\|_1+\|V-b_a\|_2=O(\delta_a),\qquad
 \varepsilon=\|B-A\|_1+\|B-A\|_\infty\asymp\delta_a .
\]
Its exterior first moment \(T=\int_1^\infty x B(x)\,dx\) and the optimum product excess of all admissible tables for this window are both \(\asymp a\delta_a\). A deterministic symmetric compact table realizes this order. In terms of a prescribed window radius \(r\), these are \(\Theta(r^{-3/2}e^{-\rho r/2})\) and \(\Theta(r^{-1/2}e^{-\rho r/2})\). The declared half-width can be \(H=5r/2+O(1)\).

The size of the change in \(L^2\) is optimal, even if arbitrarily large support is permitted. Among repairs of size \(O(\delta_a)\) in \(L^1\), the least asymptotic ratio of final radius to core radius lies between \(\rho/(\rho-d_+)>1\) and \(2\), where \(d_+\) is the phase-nine strict-loss constant. These two radius statements use different radii and this distinction matters.

\subsubsection{Window and the interior mixed term}\label{window-and-the-interior-mixed-term}

Write \(R=2a\). From the \hyperref[pf-tapered-two-peaks]{preceding two-peak proof (\S\ref*{pf-tapered-two-peaks})} use the same closed-strip positive Laplace minimum \(m\), fixed large \(L,D\), and phase \(\Phi\) with \(0\le\Phi(s)\le\rho|s|\), \(|\Phi'|\le\rho\), \(\|\Phi''\|_\infty\le C\rho/L\), exactly linear in \(|s|\) for \(|s|\ge2L\). Now use
\[
\begin{gathered}
f(s)=e^{-\Phi(s)}(1+|s|/D)^{-1/2},\quad
 G(x)=(D+R-|x|)/a,\\
U(x)=Z^{-1}G(x)[f(x-a)+f(x+a)]\mathbf1_{[-R,R]}(x).
\end{gathered}
\]
The normalizing constant has fixed upper and lower positive bounds, as do the mass near the right peak and its height. Take \(p=K\delta_a\), \(J=(1-p)b_a+pU\) with a fixed sufficiently large \(K\).

For a fixed \(H_0\), throughout \(0\le x\le R-H_0\),
\[
 b_a*U(x)\ge c\,G(x)[f(x-a)+f(x+a)] .                         \tag{1}
\]
Here is the tail estimate with the additional linear factor. For \(|t|\le H_0\), both cutoffs are inactive. Dividing by \(G(x)f(v)\), \(v=x-a\) or \(x+a\), the integrand multiplier differs from \(e^{\Phi'(v)t}\) by an arbitrarily small relative error when \(L,D\) are sufficiently large after \(H_0\): the log error is \(O(\rho H_0^2/L+H_0/D)\). For \(|t|>H_0\) the absolute relative tail \emph{without} the \(G\) factor is \(o_{H_0}(1)\) uniformly in \(a,x,D,L\). The proof in the linked note applies verbatim since replacing the first power of the ratio of linear factors by its square root bounds it by one plus the original ratio.

If \(x\le a\) the ratio \(G(x-t)/G(x)\) is at most two inside the cutoffs. For \(a\le x\le R-H_0\), negative \(t\) give ratio at most one. In the remaining positive tail \(H_0\le t\le a\), \(v\ge0,\ x-t\ge0\), and the ratio is exactly \(1+t/(D+R-x)\). Use the \href{https://github.com/F1Justin/MathLab/blob/48457ced4426d5b3e2db0fe31da29bab92d1e0c2/research/phase-eight/wt/ramp-root.md}{root expansion}
\[
 e^{\rho t}W(t)=t^{-3/2}(c e^{iyt}+\overline c e^{-iyt})+O(t^{-5/2}),\qquad y>0 .
\]
In the extra term the absolute contribution of the remainder is bounded by the preceding \(o_{H_0}(1)\) tail times \(1/(D+R-x)\). For either oscillatory exponential its amplitude, apart from this last denominator, is
\[
 P_v(t)Q_v(t),\qquad
 P_v(t)=e^{-\rho t+\Phi(v)-\Phi(v-t)},\qquad
 Q_v(t)=\sqrt{\frac{D+v}{t(D+|v-t|)}}.
\]
Here \(P_v\) decreases from one. On \(t\le v\) the denominator squared of \(Q_v\), up to a constant, is a concave quadratic; on \(t\ge v\) it increases. Thus \(Q_v\) has at most three monotone pieces and \(Q_v^2\le 1/t+1/(D+|v-t|)\). The sup norm and total variation of the product on every subinterval of \([H_0,a]\) are \(O(H_0^{-1/2}+D^{-1/2})\). One integration by parts bounds the oscillatory integral by the same order. Choose \(H_0\), then \(L\), then \(D>4(L+H_0+2)\) sufficiently large. These tail bounds and the positive minimum \(m\) prove (1).

\subsubsection{Hard square and the ends of the support}\label{hard-square-and-the-ends-of-the-support}

If \(0\le x\le a\), \(s=a-x\), the part removed from \(W*W\) has absolute size \(O(e^{-\rho(a+s)}a^{-3/2}(1+s)^{-3/2})\), by the two tail estimates in the preceding note. It is dominated by \(p\) times (1). If \(a\le x\le R-H_0\), put \(s=x-a\). The overlap \([s,a]\) gives
\[
 |b_a*b_a(x)|\le C e^{-\rho x}a^{-3/2}(1+s)^{-1/2}
                           \frac{D+a-s}{a}.                         \tag{2}
\]
For \(s\le a/2\) the last factor is at least \(1/2\); integrate the smaller argument on the weighted tail \([s,\infty)\) and use that the larger is at least \(a/2\). For \(s\ge a/2\) both weighted factors are \(O(a^{-3/2})\) and the overlap length is \(a-s\). Equation (1), weighted by \(p\), dominates (2).

For \(x=R+h,\ -H_0\le h\le a\), integration over \(a+1\le t\le a+2\) gives
\[
 U*U(R+h)\ge c e^{-\rho h_+}(1+h_+)^{-1/2}(D+a-h)/a .             \tag{3}
\]
For \(2L+2\le h\le a\) we have the complementary estimate
\[
 |b_a*U(R+h)|\le C e^{-\rho(a+h)}a^{-3/2}(1+h)^{-1/2}
                                  (D+a-h)/a .                     \tag{4}
\]
Indeed \(h\le t\le a\) in the convolution. For either peak put \(S=a+h\) or \(3a+h\); factor out \(e^{-\rho S}\). Fixed constants apart, the oscillatory amplitude is
\[
 C_h(t)=\frac{t^{-3/2}(D+t-h)}{a(D+S-t)^{1/2}} .
\]
Its logarithmic derivative is rational with numerator of degree at most two and positive denominator. Its variation is therefore at most a fixed multiple of its maximum. For \(h\ge a/2\) each factor bounds \(C_h\) by the right side of (4) after removal of the exponential. For \(h\le a/2\) the final factor \((D+a-h)/a\) is at least \(1/2\). On \(t\le S/2\) use \(C_h(t)\le C_D a^{-3/2}t^{-1/2}\); on \(t\ge S/2\) use \(t\ge a/2,\ S-t\ge h\). Hence the same maximum bound holds. Integrating by parts once treats both oscillatory terms. The remainder is at most \(C\int_h^a C_h(t)\,dt/t\): on the first half in the small-\(h\) case integrate \(t^{-3/2}\), and on all intervals with \(t\ge a/2\) use \(\int dt/t\le\log2\). This proves (4).

For bounded \(h\in[-H_0,2L+2]\), the mixed term is \(O(a^{-3/2}e^{-\rho a})\). To see this, write \(G(x-t)=(D-h+t)/a\) on its actual overlap \(h\le t\le a\). The constant term is bounded by \(C f(v)/a\) with \(v=a+h\) or \(3a+h\), using the absolute estimate without \(G\). For the term containing \(t\) apply the \(P_vQ_v\) integral estimate above to \(t\ge H_0\) on the truncated interval; the remaining \(t\) range is bounded independently of \(a\). It gives the same \(C f(v)/a\) bound. If \(h\le0\) the hard square has overlap of bounded length and both arguments exceed \(a-H_0\), giving \(O(a^{-3}e^{-2\rho a})\). It vanishes for \(h>0\). Consequently (3) times \(p^2\) dominates both the possibly negative mixed term including its factor \(2p(1-p)\) and the hard square, by increasing \(K\). Beyond \(R+a\) only the nonnegative square of \(U\) remains. This proves positivity on all lags.

\subsubsection{Norms, exact energy and radius}\label{norms-exact-energy-and-radius}

The cutoff tail has size \(O(\delta_a)\) in \(L^1,L^2\), and \(U\) has uniformly bounded norms in both. Thus \(\|J-W\|_1+\|J-W\|_2=O(p)\). On \([a,a+1]\) the positive mixed contribution is at least \(cK\delta_a\) whereas the negative hard term costs at most \(C\delta_a\), so a fixed sufficiently large \(K\) leaves mass \(\gg p\) there. Young's inequality, Cauchy--Schwarz and compact support give the claimed upper error and first moment; this band supplies both lower bounds.

Smooth with an even nonnegative compact probability kernel, of radius at most \(p\), chosen to change \(J\) by at most \(p\) in both norms. Its effect on the square preserves nonnegativity and the mass on the central portion of the preceding band. Make the mass-preserving energy dilation by \(c=1+O(p)\), as in the preceding note. The final support radius is at most \(2a+1\). The dilation changes \(W\) by \(O(|c-1|)\) in both norms. Indeed \(g=\widehat W=\sqrt{\widehat A}\) is smooth on the real axis and its explicit formula gives \(g',g''=O(|t|^{-2})\) at infinity: writing \(g=2\sqrt{D(t)}/t^2\), one has \(D=t^2-2t\sin t+2-2\cos t,\ D'=2t(1-\cos t),\ D''=O(1+|t|)\). Thus \(tg'(t)\) and \(g'(t)+tg''(t)\) belong to \(L^2\). Integrating \(\partial_c g(ct)\) in \(H^1\), then using Plancherel and weighted Cauchy--Schwarz on the inverse transform, proves the claim. Comparing the dilated window to \(W\) gives the same \(O(p)\) distance to \(b_a\).

For the short declared radius take the actual construction at \(R=r-2\) and clip the ideal renewal shoulder with \(b=\lceil r/2\rceil\), in the notation of the \hyperref[pf-half-height-endpoint]{short-table estimate (\S\ref*{pf-half-height-endpoint})}. The hard-core part has unit-translate tail envelope of integral and supremum at most \(C e^{-\rho b}r^{-1/2}\). This is the core estimate there: the missing boundary moment of \(W\) is \(O(r^{-1/2})\), while the mass and dilation errors are \(O(p)\) and \(O(p\sqrt r)\). The added component has mass and supremum \(O(p)\), compact support of length \(O(r)\). Its translated pointwise and primitive envelopes have integral \(O(rp)\) and supremum \(O(p)\); convolution with the exponentially decaying renewal remainder has the same bounds. The shoulder repair therefore fits into \(H=2r+b+1\) and the full cost is \(O(\varepsilon+T+e^{-\rho b}r^{-1/2}+rp)=O(r^{-1/2}e^{-\rho r/2})\). The unconditional bound \(4T/3\) matches it. Equivalently this table family has \(\Delta\asymp H^{-1/2}e^{-\rho H/5}\).

Finally the \href{https://github.com/F1Justin/MathLab/blob/48457ced4426d5b3e2db0fe31da29bab92d1e0c2/research/phase-eight/wt/ramp-root.md}{uniform negative cutoff dip, Theorem 3} has size at least \(c\delta_a\) for the mass-normalized cutoff at every large \(a\). Replacing \(b_a\) by \(b_a+h\) changes its square in uniform norm by at most \(2\|b_a\|_2\|h\|_2+\|h\|_2^2\). This proves the matching \(L^2\) lower bound on any repair. If \(\|h\|_1=O(\delta_a)\), Young's inequality gives \(\|B-A\|_1=O(\delta_a)\). Applying the \hyperref[pf-strict-loss]{strict-loss theorem (\S\ref*{pf-strict-loss})} at the final radius \(R_f\) gives \(R_f/a\ge\rho/(\rho-d_+)-o(1)\) for mass-one real even positive-square repairs. A bounded final radius cannot recur, by using the same theorem at a larger fixed radius. The construction gives \(R_f/a\le2+o(1)\).

\section{Cut interpolation and the explicit support radius}\label{sup-green}

\subsection{Exponentially accurate cut cancellation by small real exterior corrections}\label{pf-exterior-cut-interpolation}

Fix \(1<u_0<u_1<2\), and let \(b_a\) be the mass-normalized canonical cutoff. There are \(r,\lambda_0,\sigma,C>0\), depending only on this interval and the canonical root, with the following property. For every fixed \(0<\lambda\le\lambda_0\) and all sufficiently large \(a\), there exists a real even \(E_a\) supported at \(u_0a\le |t|\le u_1a\) such that
\[
\begin{split}
 \|E_a\|_1+\|E_a\|_2&\le e^{-(\rho+\sigma)a},\\
 \int e^{\rho t}|E_a(t)|\,dt&\le e^{C\lambda a},\\
 \sup_{|\xi-2|\le r}e^{\rho \xi a}|W*(b_a+E_a)(\xi a)|
                  &\le e^{-\lambda a}.                                
\end{split} \tag{1}
\]
In the last line \(\xi\) is real. The \(O(\lambda a)\) real pulses in the construction have prescribed carrier phases. Their shapes are smooth and their locations can be rounded to a fixed spatial lattice with two offsets. This lemma imposes no autocorrelation sign by itself.

\subsubsection{Unsmoothing the fixed cut}\label{unsmoothing-the-fixed-cut}

The canonical tail for \(p\ge1\) has the representation
\[
 W(p)=2e^{-\rho p}\operatorname{Re}\left(e^{iyp}
       \int_0^{b}s^{1/2}D(s)e^{-sp}\,ds\right)+O(e^{-(\rho+b)p}).
                                                                    \tag{2}
\]
Here \(D\) is analytic on \(|s|\le R_D\) for fixed \(R_D>2b>0\). This is the two-cut contour formula of the \hyperref[pf-strict-loss]{fixed-filter proof (\S\ref*{pf-strict-loss})}, now for the unfiltered root at positive arguments. Indeed the branch of \(g=\sqrt{\widehat A}\) has
\[
 g(z)^2=\frac{4(z^2-2z\sin z+2-2\cos z)}{z^4}.
 \]
On any fixed horizontal strip, away from the two small cut neighborhoods, \(g=O(1/|\operatorname{Re}z|)\), \(g'=O(|\operatorname{Re}z|^{-2})\) at large real part, using the explicit derivative of the numerator. The vertical edges tend to zero. An integration by parts on the two tails of the upper horizontal line bounds its integral for \(p\ge1\); the finite pieces, including the boundary values at the slits, are bounded directly. Thus the line contributes \(O(e^{-(\rho+b)p})\) without a smoothing multiplier. Local square-root factorization supplies the cut density as before.

Let \(\nu_f\) denote the pushforward of \(e^{(\rho-iy)t}f(t)\,dt\) by \(t\mapsto u=t/a\), also defined for finite atomic \(f\). We have \(\|\nu_{b_a}\|\le C\) uniformly, by the canonical \(t^{-3/2}e^{-\rho t}\) tail and the cutoff normalization. We first construct \(E_a\) so that
\[
     Q(z)=\int(z-u)^{-3/2}\,d\nu_{b_a+E_a}(u)
 \quad\hbox{satisfies}\quad
              \sup_{|z-2|\le 2r}|Q(z)|\le e^{-4N},\quad
                       N=\lceil\lambda a\rceil .                       \tag{3}
\]
Use the branch positive on the positive ray.

\subsubsection{Interpolation outside the core}\label{interpolation-outside-the-core}

Fix a closed interval strictly inside \((u_0,u_1)\) and choose \(N+1\) equally spaced provisional centers in it. For each of two phases \(\theta=0,\pi/2\), round the physical centers to the nearest \(t_j^\theta\) with \(y t_j^\theta=\theta\bmod 2\pi\). They remain inside \((u_0a,u_1a)\). Let \(v_j^\theta=t_j^\theta/a\) and \(h(u)=(2-u)^{-1}\). For sufficiently small fixed \(\lambda_0\), the \(h(v_j^\theta)\) within each phase list have separation at least \(c_0|i-j|/N\), since the physical rounding costs only a fixed distance and \(h'\) is bounded above and below.

The Lagrange fundamental polynomials of degree \(N\) on each list satisfy \(\sum_j|\ell_j(h(u))|\le C_0^N\) for \(-1\le u\le1\). Their numerator factors are uniformly bounded, and the denominator at node \(j\) is at least \((c_0/N)^N j!(N-j)!\). Integrate this polynomial interpolation formula against the real and imaginary parts of \(-(2-u)^{-3/2}d\nu_{b_a}\), using the corresponding list for each. It gives real weights on the first list and purely imaginary weights on the second, of total magnitude at most \(C_1^N\), reproducing the target moments \(h(u)^k\) for \(0\le k\le N\). On the second list the physical factor is \(e^{-iy t_j}=-i\), so either sign of the imaginary weight is realized by a \textbf{real} atomic mass. On each list divide the desired weight by \((2-v_j)^{-3/2}e^{(\rho-iy)t_j}\) to get that mass. The atomic positive-side correction has unweighted total variation at most \(C_2^N e^{-\rho u_0a}\).

For the moment ignore reflection and pulse smoothing. The two lists make the first \(N+1\) Taylor coefficients of \(Q\) at 2 vanish, by the binomial series of \((2-u+z-2)^{-3/2}\). The total tilted variation is at most \(C_3^N\); hence \(Q\) is bounded by \(C_4^N\) on the fixed disk of radius \((2-u_1)/2\) about 2. Cauchy's coefficient estimates therefore bound it by \(e^{-6N}\) on a sufficiently small fixed disk \(|z-2|\le2r\). This choice of \(r\) is independent of \(\lambda\).

Replace each atom by the same scaled real smooth probability bump of radius \(\omega=e^{-DN}\) about that location, with \(D\) a sufficiently large fixed constant. On the indicated disk the physical derivative of \(e^{(\rho-iy)t}(z-t/a)^{-3/2}\), in units of \(e^{\rho t}\), is bounded uniformly. Thus the change in \(Q\) is at most \(C C_3^N\omega\le e^{-5N}\). Add the reflected pulses on the negative side; these change \(Q\) by at most \(C_5^N e^{-2\rho u_0a}\). The \(L^1\) cost of the even correction is at most \(2C_2^N e^{-\rho u_0a}\) and its \(L^2\) cost is at most \(C_6^N e^{DN/2-\rho u_0a}\), by the triangle inequality for the scaled bumps. Shrink \(\lambda_0\) to absorb these exponential constants into half of \(\rho(u_0-1)a\). This proves (3) and the first two assertions of (1), after adjusting fixed constants to cover the rounding of \(N\).

\subsubsection{Restoring the actual cut density}\label{restoring-the-actual-cut-density}

In (2), after convolution and extraction of \(a^{-3/2}e^{-\rho \xi a}\), the complex amplitude is
\[
 \int_0^{ba}w^{1/2}D(w/a)\int e^{-w(\xi-u)}\,d\nu_{b_a+E_a}(u)\,dw .
\]
The unit-density version with upper limit infinity equals \(\Gamma(3/2)Q(\xi)\). For \(|z-2|\le r\), write \(d_*=\inf\operatorname{Re}(z-u)>0\) over all the supports. Let \(D_m\) be the Taylor polynomial of \(D\) of degree \(m=\lfloor\alpha a\rfloor\), where \(\alpha>0\) is fixed with \(\alpha<R_Dr/2,\ \alpha<R_D d_*/2\). On \([0,b]\) the remainder is \(O((b/R_D)^m)\). The resulting error after integration is at most \(e^{C\lambda a}O((b/R_D)^m)\). To extend the polynomial integral beyond \(ba\), bound \(|D_m(w/a)|\le C(m+1)e^{\alpha w/R_D}\) for \(w\ge0\), using \(\log^+t\le t\). The tail is at most \(e^{C\lambda a}O(\operatorname{poly}(a)e^{-b d_*a/2})\). Reduce \(\lambda_0\) so both errors are at most \(e^{-3N}\) for large \(a\).

The extended polynomial integral is exactly \(\Gamma(3/2)D_m(-\partial_z/a)Q(z)\). Cauchy on the disk in (3) bounds it on \(|z-2|\le r\) by \(C e^{-4N}\sum_{k=0}^m k!(aR_Dr)^{-k}=O(e^{-4N})\). Finally the upper-line error in (2), after multiplication by \(e^{\rho\xi a}\), is \(O(e^{-b d_*a+C\lambda a})\). Shrinking \(\lambda_0\) once more proves the last inequality of (1). All error estimates use fixed finite contour widths and no numerical integration.

\subsubsection{An explicit set of interpolation parameters}\label{an-explicit-set-of-interpolation-parameters}

For \(u_0=11/10,\ u_1=6/5\) the following constants work for all sufficiently large \(a\):
\[
\begin{gathered}
r=10^{-6},\quad d=10^{-11},\quad\lambda=16d,\quad
 C=10,\quad\sigma=1/20,\\
D_{\rm pulse}=20,\quad
 R_D=1/10,\quad b=1/100,\quad \alpha=10^{-8}.
\end{gathered} \tag{4}
\]
Here \(D_{\rm pulse}\) is the exponent in the bump width. The unspecified multiplicative constants in the following inequalities are independent of \(a\) and hence do not change the strict exponential comparisons.

Use the nodes in \([111/100,119/100]\), including both endpoints before rounding. Each is moved by at most \(\pi/y<1/2\) in physical coordinates. Since \(N/a<1/1000\) for large \(a\), each neighboring scaled gap after rounding is at least \((8/100-N/a)/N>1/(20N)\). The same lower bound applies after \(h\), since \(h'\ge1\) on the node interval. For \(u\) in the core and \(v\) a rounded node, \(|h(u)-h(v)|<1\). Thus the Lagrange sum is at most
\[
                 (20N)^N\,2^N/N!\le(40e)^N<120^N .
\]
The core norm is uniformly bounded. The positive-side atomic correction has tilted variation at most \(C_0 120^N\) and unweighted variation at most \(C_0 120^Ne^{-\rho u_0 a}\). The disk of radius \(2/5\) around 2 stays at least \(2/5\) away from all transform singularities in \(Q\). Its supremum is at most \(C_1 120^N\). Cauchy and the vanishing Taylor coefficients give on the disk of radius \(2r\) a bound \(C_1 120^N(5r)^{N+1}/(1-5r)\), which is at most \(e^{-6N}\) for large \(N\) since \(600r<3^{-6}<e^{-6}\). Smoothing the pulses adds \(O(120^N e^{-20N})\) there and reflection adds \(O(120^N e^{-2\rho u_0 a})\), giving (3). The two physical norms total at most \(O(120^Ne^{10N}e^{-\rho u_0a})\le e^{-(\rho+1/20)a}\), because \(N/a\to16\cdot10^{-11}\) and \(\rho>2\). The tilted variation including the bumps and reflection is \(O(120^N)\le e^{10\lambda a}\).

The next positive real part of a branch point exceeds \(4\pi\); its height exceeds \(\log(4\pi)>2.2\) by the zero equation. The first pair have real parts of opposite sign and absolute value in \((2\pi,5\pi/2)\), height \(2<\rho<2.1\), and simple zeros. Their reflections lie at height \(-\rho\). These facts, also derived in the \hyperref[pf-gaussian-first-sign]{Gaussian root analysis (\S\ref*{pf-gaussian-first-sign})}, give analyticity of \(D\) on a neighborhood of the closed radius-\(1/10\) disk and admit the upper line of height \(\rho+1/100\). In the fixed disk of radius \(r\) about 2 one has \(d_*>3/4\). The degree \(m=\lfloor10^{-8}a\rfloor\) obeys \(m/(aR_D r)\le1/10\). The three error exponents, before allowing the harmless polynomial factors, are bounded above by
\[
 10\lambda-\alpha\log10,\qquad
 10\lambda-b(3/4)/2,\qquad 10\lambda-b(3/4).
\]
All are strictly below \(-3\lambda\); for the first it is enough that \(13\lambda<\alpha\). This verifies the actual cut-density and top-line estimates in (1) for (4).

For completeness the coarse height enclosure here needs only elementary rational bounds. At a candidate height \(x\in[2,21/10]\), the phase equation places the imaginary part of the corresponding \(e^w=1+w\) root at \(y(x)=2\pi+\arccos((1+x)e^{-x})\). Compare it with \(s(x)=\sqrt{e^{2x}-(1+x)^2}\). At \(x=2\), \(6<e^2<15/2\) and \(\cos 1>1/2\) give \(s(2)<7<y(2)\). At \(x=21/10\), \(8.12<e^{21/10}<8.2\) and \(\cos(6/5)\le1-(6/5)^2/2+(6/5)^4/24<31/82\) give \(y(21/10)<44/7+6/5<7.49\), whereas \(s(21/10)>\sqrt{8.12^2-3.1^2}>7.49\). The elementary exponential bounds follow by summing through degree 12 and bounding the remainder by twice the degree-13 term. Between these endpoints \(s=y\) supplies a root on the first positive interval, where the zero equation has exactly one solution. This gives \(2<\rho<21/10\).

\subsection{Cancellation of the actual cut on an entire ray of lags}\label{pf-wide-cut-interpolation}

There is a real even smooth correction \(E_a\), supported at \(11a/10\le |t|\le6a/5\), such that for all sufficiently large \(a\)
\[
\begin{gathered}
\|E_a\|_1+\|E_a\|_2\le e^{-(\rho+3/100)a},\qquad
 \int e^{\rho t}|E_a(t)|dt\le e^{a/10},\\
|W*(b_a+E_a)(\xi a)|\le e^{-(\rho\xi+9/1000)a}
 \quad(\xi\ge13/8).
\end{gathered} \tag{1}
\]
This yields the explicit radius parameter \(B=2-1/800=1599/800\) in the \hyperref[pf-subdoubling-gaussian-window]{full WT construction (\S\ref*{pf-subdoubling-gaussian-window})}. The cancellation is uniform on a ray because the exact, finite-interval cut integral is analytic in a reciprocal source coordinate.

\subsubsection{Rational interpolation of the cut kernel}\label{rational-interpolation-of-the-cut-kernel}

Use the \hyperref[pf-exterior-cut-interpolation]{unsmoothed contour formula (\S\ref*{pf-exterior-cut-interpolation})} with cut length \(b=1/3\). The next positive branch height exceeds \(\log(4\pi)>\rho+1/3\); for instance \(e^\rho<8.2,\ e^{1/3}<1.4,\ 4\pi>12\). The jump divided by \(s^{1/2}\) is a bounded function \(D(s)\) on \([0,b]\), by the simple first zero and absence of additional zeros on either slit. Formula (2) in that proof holds for this \(b\). For \(h>0\) put
\[
 h=(2-u)^{-1},\quad
 K_a(\xi,h)=h^{-3/2}\int_0^{ba} w^{1/2}D(w/a)
                         e^{-w(\xi-2+1/h)}\,dw .
\]
Thus when \(u=t/a\), the amplitude of the positive frequency cut, after extraction of \(a^{-3/2}e^{-\rho\xi a+i y\xi a}\), is the integral of \(K_a(\xi,h(u))\) against the pushforward of \(h(u)^{3/2}e^{(\rho-iy)t}C_a(t)\,dt\), where \(C_a=b_a+E_a\).

Let \(\mathcal D\) be the disk of center \(5/4\), radius \(31/25\), with leftmost point \(1/100\) and rightmost point \(249/100\). On its closure \(\operatorname{Re}(1/h)\ge100/249\). This follows by inversion of the boundary circle (or by minimizing the real part on the diameter). For \(\xi\ge13/8\),
\[
                   \operatorname{Re}(\xi-2+1/h)
                        \ge 100/249-3/8>0.
\]
Hence \(K_a\) is analytic on a neighborhood of the closed disk, using the branch real positive on its diameter, and uniformly bounded there for every \(a,\xi\) under consideration.

Set \(N=\lfloor a/50\rfloor\). Use two copies of the \(N+1\) equally spaced source nodes in \([111/100,119/100]\). Round each physical location to the nearest one with \(y t_j=0\bmod 2\pi\) on the first list and \(y t_j=\pi/2\bmod 2\pi\) on the second. The shifts cost less than \(1/2\) in physical distance, so the rounded scaled nodes \(v_j\) lie in \((11/10,6/5)\), and have separation at least \((8/100-N/a)|i-j|/N\ge |i-j|/(20N)\) on each list. The same separation holds after applying \(h\). Retain only \(t\ge-a/10\) from the core measure when computing the weights. The discarded negative tail has tilted total variation \(O(e^{-\rho a/5})\) because \(e^{\rho t}|W(t)|=O(e^{-2\rho|t|})\) there. The retained source coordinates \(z=h(t/a)\) obey \(10/21\le z\le1\), and the rounded node coordinates \(h_j=h(v_j)\) obey \(1<h_j\le5/4\).

On either list, let \(L_NK(z)\) be the Lagrange interpolant in \(h\) of \(K=K_a(\xi,\cdot)\). The residue formula gives
\[
 K(z)-L_NK(z)=\frac{1}{2\pi i}\oint_{\partial\mathcal D}
  \frac{K(\zeta)}{\zeta-z}
       \prod_{j=0}^{N}\frac{z-h_j}{\zeta-h_j}\,d\zeta .
\]
For \(\zeta\) on that circle, \(|\zeta-h_j|\ge h_j-1/100\), since the center is to the right of every node. Therefore
\[
 \frac{|z-h_j|}{|\zeta-h_j|}
  \le\frac{h_j-10/21}{h_j-1/100}
  \le\frac{5/4-10/21}{5/4-1/100}<\frac58 .
\]
The distance from the retained core interval to the circle is bounded below. Consequently the entire interpolation error is \(O((5/8)^{N+1})\) uniformly for \(\xi\ge13/8\). The Lebesgue sum affects only the size of the physical weights.

\subsubsection{Real correction and error budget}\label{real-correction-and-error-budget}

Integrate the Lagrange fundamental polynomials on the respective lists against the real and imaginary parts of the negative retained core measure. At a node divide the resulting real or purely imaginary coefficient by \(h_j^{3/2}e^{(\rho-iy)t_j}\). The actual masses are real on both lists because the carrier phases are 1 and \(-i\), respectively. The total variation of the tilted core measure is bounded. Since \(|z-h_j|<1\) and the transformed gaps exceed \(1/(20N)\), the sum of the Lagrange weights is bounded in absolute variation by \(C(20N)^N 2^N/N!\le C120^N\). Thus the positive-side atoms have ordinary variation \(\le C120^Ne^{-(11/10)\rho a}\) and tilted variation \(\le C120^N\).

Replace each atom by a fixed smooth even probability bump rescaled to radius \(e^{-6N}\), then add its reflection on the other side of the origin. Smoothing costs at most \(O(120^Ne^{-6N})\) in the cut amplitude: the \(t\)-derivative of \(e^{(\rho-iy)t}h^{3/2}K_a(\xi,h(t/a))\), divided by \(e^{\rho t}\), is bounded uniformly near all the physical nodes. Differentiate under the finite integral and use \(\xi-t/a\ge13/8-6/5>0\). Reflection costs \(O(120^N e^{-2(11/10)\rho a})\). Its amplitude is bounded either directly as an integral with \(\xi-t/a>0\), or by the same disk bound. Together the physical norms are at most
\[
 C120^N(1+e^{3N})e^{-(11/10)\rho a}
 \le e^{-(\rho+3/100)a},
\]
because \(\log120<5,\ N/a\le1/50,\ \rho>2\). The tilted variation is \(\le C120^N\le e^{a/10}\) for large \(a\).

The interpolation error is \(O((5/8)^{N+1})\) and \(\log(8/5)\ge2[(8/5)-1]/[(8/5)+1]=6/13\), with \((6/13)/50>9/1000\). The smoothing error and discarded core term have strictly larger decay exponents than \(9/1000\) as well. Finally, the top-line error after extraction of \(e^{-\rho\xi a}\) costs at most
\[
 C e^{a/10-b(\xi-6/5)a}\le C e^{-a(17/120-1/10)}
                          = C e^{-a/24}.
\]
Combining the conjugate cut and its upper-line remainder proves (1).

\subsubsection{The window radius}\label{the-window-radius}

In the \hyperref[pf-subdoubling-gaussian-window]{Gaussian window (\S\ref*{pf-subdoubling-gaussian-window})} set \(d=1/800\) and otherwise retain its definitions of \(B,H,v,I,D\). For \(0\le d'\le1/800\) the function \((\rho+d')(1-4d'/3)^{-2}\) has derivative less than 7 by \(2<\rho<2.1\). Thus \(I(2)-\rho\le7/800<9/1000\). The inequalities \(0.13<v<0.15\), \(18v>\rho+1/10\) and \(I(2)<\rho+1/20\) hold by direct substitution. Up to lag \(H a\) the original plateau proof applies. From \(H\) to \(13/8\), the coarse exponent for \(W*C_a\) is now \(\rho\xi-1/10\) by (1) and the canonical tail. The positive term of exponent \(\gamma+I\) absorbs it even for \(\gamma=\rho\): the margin of the unperturbed exponents is at least \(\rho(2-13/8)/3\ge1/4\), while their total degradation is at most \(1/10+7/800\). From \(13/8\) to 2 the margin in (1) exceeds the increase \(7/800\) of \(I\). From 2 to \(2H\) the same bound (1) is already exponentially better than \(e^{-2\rho a}\). Beyond \(2H\) the two elementary Gaussian tail bounds apply as before, since the variance is in the same indicated interval and \(B+6/5\le16/5\). This proves all the cut comparisons with \(B=1599/800\).

In particular the existing normalization and cover argument with \(p=e^{-\rho(1-d/4)a}\) works at this \(B\). Its exponent exceeds \(\rho/2+1/3200\); its sharp-size repair has limiting upper support ratio at most \(B/(1-d/4)<2-d/2\). Keeping \(\gamma=\rho\) in the critical cut comparisons is also available for the endpoint construction with its polynomial prefactor.

\subsection{The first sign change of the Gaussian-smoothed WT ramp root}\label{pf-gaussian-first-sign}

Let \(W\) be the canonical even ramp root, \(\widehat W=g=\sqrt{\widehat A}\) on the real axis, and \(G_\sigma(x)=(2\pi\sigma)^{-1/2}\allowbreak\exp(-x^2/(2\sigma))\), where \(\sigma\) is the variance. Write \(y+i\rho\) for the first branch point with positive real and imaginary parts. The first negative value of the smoothed window has location
\[
 \inf\{x>0:(W*G_\sigma)(x)<0\}
       =(\rho+y)\sigma+\frac{\log\sigma}{y}+O(1)
             \qquad(\sigma\longrightarrow\infty).                    \tag{1}
\]
In particular for every \(S<\rho+y\), uniformly in \(|s|\le S\),
\[
 \frac{(W*G_\sigma)(\sigma s)}{G_\sigma(\sigma s)}
                  =g(is)+O_S(\sigma^{-1}),\qquad g(is)>0.             \tag{2}
\]
The branch value at \(is\) is obtained by continuation along the imaginary axis. This gives a positive convolution with a Gaussian shoulder even for slopes greater than the absolute Laplace-integrability threshold \(\rho\). Formula (1) describes where that particular positive approximation necessarily changes sign. It concerns a noncompact smoothing kernel.

\subsubsection{The two singularities and the central Gaussian integral}\label{the-two-singularities-and-the-central-gaussian-integral}

The zeros of the ramp transform and of its reflection reduce, after a rotation and reflection, to the nonzero solutions of \(e^w=1+w\). For \(w=u+iv,\ v>0\), one has \(\sin v>0,\ u=\log(v/\sin v)>0,\ u=v\cot v-1\). The function
\[
       (v/\sin v)e^{-v\cot v}
\]
has strictly positive logarithmic derivative \(((v\cot v-1)^2+v^2)/v\) on every such interval. Its value at \(0+\) is \(e^{-1}\). On each \((2k\pi,(2k+1)\pi)\), \(k\ge1\), the endpoint values are zero and infinity. Thus the first positive \(v=y\) is in \((2\pi,3\pi)\), and all later ones exceed \(4\pi\). There are no nonzero real solutions. All these roots are simple, since the derivative of \(e^w-1-w\) equals \(w\) at a root. Consequently throughout the upper half of \(|\operatorname{Re}z|<4\pi\) the only branch points are \(z=\pm y+i\rho\). The entire function \(\widehat A(is)=\int e^{st}A(t)\,dt\) is strictly positive on the imaginary axis, so the continuation \(g(is)\) is positive at every real \(s\). The canonical branch, first-zero height and local square-root expansion are also derived in the \href{https://github.com/F1Justin/MathLab/blob/48457ced4426d5b3e2db0fe31da29bab92d1e0c2/research/phase-eight/wt/ramp-root.md}{ramp-root proof}.

By evenness take \(s\ge0\). The Fourier integral for \(F_\sigma=W*G_\sigma\) has integrand \(g(z)\exp(-\sigma z^2/2+i\sigma sz)/(2\pi)\).
First fix \(S<\rho+y\). Choose \(0<h_0<\rho,\ 0<L<y\) with \(S-h_0<L\). Up to \(s=h_0\) shift the whole real contour to height \(s\). For larger \(s\le S\) shift the entire line to height \(h_0\), then shift just its central segment \(|\operatorname{Re}z|\le L\) to height \(s\). There are no branch points inside this central rectangle. The two vertical sides and remaining horizontal tails have size at most \(O(e^{-\sigma s^2/2-c\sigma})\), since for \(z=u+it\) the exponential modulus divided by \(e^{-\sigma s^2/2}\) is \(\exp[-\sigma(u^2-(s-t)^2)/2]\). At height \(h_0\), \(g\) is bounded on the line, by the explicit ramp transform and its \(O(1/|u|)\) decay there. On the central shifted line Taylor expansion of \(g(u+is)\) at \(u=0\) and symmetry of the Gaussian give \(G_\sigma(\sigma s)[g(is)+O(\sigma^{-1})]\). All bounds are uniform on the compact \(s\)-range. This proves (2).

\subsubsection{The first branch contribution}\label{the-first-branch-contribution}

Set \(s_*=\rho+y\). Fix a small \(\delta>0\). On \(|s-s_*|\le\delta\) choose \(h_0<\rho\) and \(y<L<4\pi\) so that \(L>s_*+\delta-h_0\) and \(s-\rho>y/2\). Move the contour in that central rectangle around the two upward vertical slits from \(\pm y+i\rho\) to height \(s\). On the central top interval around the imaginary axis the branch is the same positive one as in (2). The pieces with \(|u|\) bounded below are exponentially smaller than the Gaussian saddle regardless of their branch value. The slit endpoints on the top line are at distance \(y\) in real part from the saddle.

At \(y+i(\rho+t)\) the jump of \(g\), including the fixed contour orientation and inversion constant, is \(c_0 t^{1/2}(1+O(t))\) with \(c_0\ne0\) for small \(t>0\). Above that small fixed strip the jump is bounded on the remaining compact part. The full exponential at this point is
\[
 \exp\{-\sigma I(s)+i\sigma y(s-\rho)\}\,
 \exp\{-\sigma(s-\rho+iy)t+\sigma t^2/2\},
 \qquad I(s)=\tfrac12(y^2-\rho^2)+\rho s .
\]
On \(0\le t\le s-\rho\), its second factor in modulus is at most \(\exp[-\sigma(s-\rho)t/2]\). Scaling \(t=v/\sigma\) yields the uniform expansion of the cut integral. More explicitly, on a fixed small \(t\)-interval, replacing \(\exp(\sigma t^2/2)(1+O(t))\) by one costs \(O(t+\sigma t^2)\) times \(\exp(\sigma t^2/2)\), integrable with the preceding exponential decay. The rest and the extension of the leading Laplace integral to infinity cost an exponential factor. The negative-frequency cut contributes the conjugate by the real-even symmetry. Thus
\[
 F_\sigma(\sigma s)
 =G_\sigma(\sigma s)\{g(is)+O(\sigma^{-1})\}
 +2e^{-\sigma I(s)}\sigma^{-3/2}
       \left\{\operatorname{Re}\big(C(s)e^{i\sigma y(s-\rho)}\big)
                         +O(\sigma^{-1})\right\},                     \tag{3}
\]
where \(C(s)=c_0\Gamma(3/2)(s-\rho+iy)^{-3/2}\) is smooth and nonzero. The horizontal and side errors are absorbed by the first brace. All errors are uniform on this interval.

\subsubsection{The location of the first negative value}\label{the-location-of-the-first-negative-value}

Write \(x=\sigma s_*+h\). The ratio of the two envelope factors (including their powers of \(\sigma\), up to the constant \(\sqrt{2\pi}\)) in (3) equals
\[
 \sigma^{-1}\exp\!\left(yh+\frac{h^2}{2\sigma}\right).
\]
On the interval \(-\delta\sigma\le h\le y^{-1}\log\sigma-C_1\) this ratio is at most \(\exp(-yC_1+o(1))\); the exponent is increasing there if \(\delta<y/2\). Take \(C_1\) large enough relative to the positive minimum of \(g(is)\) and the maximum of \(|C(s)|\). Equations (2) and (3) together then give positivity at every smaller nonnegative \(x\).

On \(y^{-1}\log\sigma+C_2\le h\le y^{-1}\log\sigma+C_2+2\pi/y\), the phase \(\sigma y(s-\rho)=\sigma y^2+yh\) ranges over a full period, and \(C(s)=C(s_*)+o(1)\) uniformly. Choose a point of the period with projection at most \(-|C(s_*)|/2\). With \(C_2\) fixed sufficiently large the second term of (3) dominates the first there and \(F_\sigma(x)<0\). This establishes both sides of (1), without choosing a subsequence of variances.

\subsubsection{Sharp global size of the negative part}\label{sharp-global-size-of-the-negative-part}

Let \(F_-=\max(-F_\sigma,0)\), \(s_*=\rho+y\). Then
\[
 \|F_-\|_\infty\asymp\|F_-\|_1
   \asymp \sigma^{-3/2-\rho/y}e^{-s_*^2\sigma/2},\qquad
 \int_{\mathbb R}|x|F_-(x)\,dx
   \asymp \sigma^{-1/2-\rho/y}e^{-s_*^2\sigma/2}.                    \tag{4}
\]
In particular convolution of \(F_\sigma\) with any probability measure inherits the uniform global lower bound \(-C\sigma^{-3/2-\rho/y}e^{-s_*^2\sigma/2}\). If that measure has density bounded by \(D\), it also has the lower bound \(-CD\sigma^{-3/2-\rho/y}e^{-s_*^2\sigma/2}\).

For the lower bounds in (4), use a full period plus a second period in the upper-bound argument for (1). It contains a subinterval of length bounded below independently of \(\sigma\) on which the negative projection has magnitude at least \(|C(s_*)|/2\). At \(x=\sigma s_*+(\log\sigma)/y+O(1)\) the cut envelope is comparable to the right side of (4), and its ratio to the positive saddle exceeds a fixed large constant after increasing \(C_2\). On this entire interval \(F_-\) is bounded below by a fixed multiple of that envelope.

For the upper bounds take \(x_c=\sigma s_*+(\log\sigma)/y\). By (1)'s proof the negative part vanishes at \(0\le x\le x_c-C_1\). Through \(x\le\sigma(s_*+\delta)\), the saddle brace in (3) is positive. The remaining absolute envelope is bounded by the order in (4) times \(C e^{-\rho(x-x_c)}\) because \(I(s)=I(s_*)+\rho(s-s_*)\) and \(I(s_*)=s_*^2/2\). For \(x=\sigma s_1+v,\ v\ge0,\ s_1=s_*+\delta\), use the same fixed contour as at \(s_1\). The resulting integrands acquire a factor of modulus \(e^{-v\,\operatorname{Im}z}\). The top line has absolute bound \(C\sigma^{-1/2}e^{-\sigma s_1^2/2}e^{-s_1v}\). The sides and the remote frequency tails have strictly larger exponential cost at \(s_1\) and acquire at least \(e^{-h_0v}\). Each slit is bounded by the absolute Laplace estimate \(C\sigma^{-3/2}e^{-\sigma I(s_1)}e^{-\rho v}\), with \(I(s_1)=s_*^2/2+\rho\delta\). Thus this whole remaining ray is exponentially smaller than the claimed order, with integrable decay in \(v\). Evenness completes the norm and first-moment bounds. The two convolution inequalities follow by integrating \(F_-\) against a probability measure or a bounded density.

\subsection{A full WT construction with exponent strictly above half the first singularity height}\label{pf-subdoubling-gaussian-window}

Let \(W\) be the canonical even ramp root, \(A=W*W\), and \(\rho\) the height of its first Fourier singularities. There is a constant \(\eta>\rho/2\) such that at every sufficiently large window radius \(R\) a bounded real even window \(V\) of mass one and energy \(4/3\), supported in \([-R,R]\), satisfies \(V*V\ge0\) on the whole line and
\[
 \varepsilon=\|V*V-A\|_1+\|V*V-A\|_\infty\asymp e^{-\eta R},
 \qquad T=\int_1^\infty t(V*V)(t)\,dt\asymp R e^{-\eta R}.
\]
A compact deterministic symmetric table satisfies both WT covers at product excess \(\Delta\asymp R e^{-\eta R}\), with declared radius \(O(R)\). The construction gives \(\eta>\rho/2+1/(4\cdot10^{11})\). The order for this window follows from the lower bound \(4T/3\) for every table.

Consequently at every sufficiently large core radius \(s\) the mass-normalized hard cutoff \(b_s\) has a full WT repair within \(O(s^{-3/2}e^{-\rho s})\) in \(L^1\) and \(L^2\), supported in \([-\beta s,\beta s]\) with \(\beta=2-1/(3\cdot10^{11})\). The previous \hyperref[pf-optimal-cutoff-repair]{endpoint repair (\S\ref*{pf-optimal-cutoff-repair})} uses the support ratio two. The \hyperref[pf-single-laplace-exponent]{single-Laplace lower bound (\S\ref*{pf-single-laplace-exponent})} forces exponential growth at tilt \(\rho\) for these improved repairs.

\subsubsection{Three pieces of the window}\label{three-pieces-of-the-window}

Set \(H=5/4,\ u_0=11/10,\ u_1=6/5\), and take the constants \(r,\lambda_0,\sigma,C\) from the \hyperref[pf-exterior-cut-interpolation]{exterior interpolation lemma (\S\ref*{pf-exterior-cut-interpolation})} for these two \(u\)'s. Decrease \(r\) to lie in \((0,1/8)\). For a fixed sufficiently small \(d>0\) set
\[
 B=2-d,\qquad \gamma=\rho(1-d/4),\qquad
 v=\frac{(B-H)^2}{2(\rho+d)},\qquad
 \lambda=16d,\qquad p=e^{-\gamma a}.
 \tag{1}
\]
All these constants are independent of the large parameter \(a\). Write
\[
 \begin{split}
 C_a&=b_a+E_a,\\
 G_a&=\frac{\mathbf1_{[-Ha,Ha]}}{2Ha}*\varphi_{va},\qquad
 P_a=G_a\mathbf1_{[-Ba,Ba]},\qquad J_a=C_a+pP_a,\\
 I(t)&=(|t|-H)_+^2/(2v),\qquad
 D(t)=(t-2H)_+^2/(4v)\quad(t\ge0).
 \end{split}
\]
Here \(\varphi_{va}\) is the centered Gaussian density of variance \(va\). For \(\lambda\le\lambda_0\) the real even correction \(E_a\) is supported on \(u_0a\le |x|\le u_1a\), has \(L^1+L^2\) norm at most \(e^{-(\rho+\sigma)a}\) and positive tilt variation at most \(e^{C\lambda a}\). The canonical tail estimate gives
\[
 \|C_a-W\|_1+\|C_a-W\|_2=O(\delta_a),\qquad
 \delta_a=a^{-3/2}e^{-\rho a},\qquad
 \int e^{\rho t}|W(t)|\,dt<\infty.                                      \tag{2}
\]
We first prove \(J_a*J_a\ge0\).

\subsubsection{Gaussian bounds}\label{gaussian-bounds}

Throughout any fixed compact interval of \(\xi\), the interval integral defining \(G_a\) gives
\[
 c a^{-3/2}e^{-aI(\xi)}\le G_a(\xi a)\le C a^{-1/2}e^{-aI(\xi)}.
 \tag{3}
\]
For the lower bound take a physical subinterval of length one in the plateau nearest to \(\xi a\). Moving by one changes the Gaussian exponent there by \(O(1)\). The upper bound holds on the whole line. Globally \(G_a\le1/(2Ha)\). Integrating two copies of (3) within one unit of the midpoint gives, uniformly on \(0\le\xi\le B+u_1\),
\[
                 (P_a*P_a)(\xi a)\ge c a^{-3}e^{-aD(\xi)}.             \tag{4}
\]
Both arguments stay inside the cutoff by a fixed multiple of \(a\), since \(u_1<B\).

For all real \(u\) one has the one-sided absolute estimate
\[
 (W*\varphi_{va})(ua)\ge-Ce^{-18va}.
 \tag{5}
\]
Furthermore for \(|u|\le6v\) the left side is at least \(c a^{-1/2}\exp(-a u^2/(2v))-Ce^{-18va}\). To prove both assertions take \(u\ge0\) by evenness. In the Fourier integral of \(g=\widehat W\) times the Gaussian and \(e^{iua z}\), move only the segment \(|\operatorname{Re}z|\le6\) to height \(s=\min(u/v,6)\). The rectangle is zero-free: a nonzero root of \(e^w=1+w\) with \(w=x+iy,\ 0<y\le2\pi\), would require \(\sin y>0,\ x=\log(y/\sin y)>0,\ x=y\cot y-1<0\). The zero at 0 is removable in the ramp transform. The root \(g\) is bounded in the closed rectangle and positive at \(is\), since its square there is the strictly positive Laplace transform of \(A\). Both real-frequency tails have size \(O(e^{-18va})\); on the vertical sides the additional factor is \(\exp[a(vt^2/2-ut)]\le1\) for \(0\le t\le s\). When \(u\le6v\), Gaussian integration on the shifted segment gives
\[
 \frac{e^{-au^2/(2v)}}{\sqrt{2\pi va}}\{g(iu/v)+O(a^{-1/2})\}.
\]
The error in braces is uniform by bounded first derivatives. When \(u>6v\), the top segment is \(O(e^{-a(6u-18v)})=O(e^{-18va})\). This also gives (5) uniformly at arbitrarily large lags.

The canonical height obeys \(2<\rho<2.1\); the \hyperref[pf-strict-loss]{first-zero analysis (\S\ref*{pf-strict-loss})} gives its location. At \(d=0\) one has \(v=9/(32\rho)\), so take \(d\) small enough that \(0.13<v<0.15\), \(18v>\rho+1/10\). Convolving (5) with the plateau probability gives \(W*G_a\ge-Ce^{-18va}\) everywhere. There is also the following lower bound uniform for \(0\le\xi\le2\):
\[
 (W*G_a)(\xi a)\ge c a^{-3/2}e^{-aI(\xi)}-Ce^{-18va}.                \tag{6}
\]
Indeed \(I(2)\to\rho\). We may arrange \(I(2)<\rho+1/20<18v\), so the nearest interval of physical length one in the plateau has \(|\xi-t/a|\le6v\) with a uniform margin. There (5) supplies the positive term, and on the rest of the plateau it supplies its global lower bound. For \(\xi\) in \([1/4,1/2]\) an entire interval of length \(\sqrt a\) lies within distance \(\sqrt a\) of the observation point in the plateau. The first lower bound in (6) then improves to \(c/a\).

\subsubsection{Signs through the critical lag}\label{signs-through-the-critical-lag}

Since \(I(B)=\rho+d\), (3) and (2) give the following global bound:
\[
 \left\|C_a*P_a-W*G_a\right\|_\infty
 \le \|C_a-W\|_1\|P_a\|_\infty
     +\|W\|_1\|G_a-P_a\|_\infty
 \le C\big(\delta_a/a+e^{-(\rho+d)a}\big).
 \tag{7}
\]
For \(0\le\xi\le2H\), the right side of (7) times \(p\), the negative term \(p e^{-18va}\) in (5), and the quantity \(\delta_a^2\) are all \(o(p^2a^{-3})\). This holds for every fixed \(d>0\) as in (1). By (4), an arbitrarily small fixed fraction of \(p^2P_a*P_a\) absorbs their sum.

For \(0\le\xi\le H\), (2) gives \(C_a*C_a\ge A-O(\delta_a)\) everywhere by Cauchy--Schwarz. In (6) one has \(I(\xi)=0\). Thus \(2p(W*G_a)\) dominates any negative part, by (7). On \([1/4,1/2]\) it leaves \((J_a*J_a)(\xi a)\ge c p/a\).

For \(H\le\xi\le2H\), \(A(\xi a)=0\) at large \(a\). The exact identity is
\[
 C_a*C_a=2W*C_a-A+(C_a-W)*(C_a-W).
\]
The last term is bounded in absolute value by \(O(\delta_a^2)\). On the support of \(C_a\) one has \(\xi-t/a\ge H-u_1>0\). The canonical tail bound and the tilted norms above therefore give
\[
 |(W*C_a)(\xi a)|\le C'e^{-(\rho\xi-C\lambda)a}.
 \tag{8}
\]
On \(|\xi-2|\le r\) the exterior interpolation improves this to
\[
                 |(W*C_a)(\xi a)|\le e^{-(\rho\xi+\lambda)a}.         \tag{9}
\]

To compare the exponents, let \(I_0\) be \(I\) at \(d=0\). On \([H,2]\) the concave function \(M(\xi)=\rho(\xi-1)-I_0(\xi)\) takes the endpoint values \(\rho(H-1)\) and 0. Hence \(M(\xi)\ge(\rho/3)(2-\xi)\). Also
\[
       0\le I(\xi)-I_0(\xi)\le I(2)-\rho\le8d\qquad(H\le\xi\le2);
\]
indeed \(I(2)=(\rho+d)(1-4d/3)^{-2}\) has derivative less than 7 throughout \(0\le d\le10^{-3}\), using \(\rho<2.1\). After fixing \(r,C\), take \(d\) small enough for the interpolation lemma and for \((16C+8)d<\rho r/6\), in addition to the preceding requirements. Explicitly its parameter appendix verifies \(r=10^{-6}, C=10,\lambda=16\cdot10^{-11}\). The choice \(d=10^{-11}\) gives \(0.13<v<0.15\), \(18v>\rho+1/10\), \(I(2)\le\rho+8d<\rho+1/20\), and \((16C+8)d=168\cdot10^{-11}<\rho r/6\). All comparisons below have a strictly positive margin independent of \(a\).

\begin{itemize}
\tightlist
\item
  On \(H\le\xi\le 2-r\), one has \(\gamma+I(\xi)<\rho\xi-C\lambda\) by the lower bound on \(M\). The positive term in (6) times \(p\) absorbs (8).
\item
  On \(2-r\le\xi\le2\), one has \(\gamma+I(\xi)<\rho\xi+16d\), since \(M\ge0\) and the increase of \(I\) is at most \(8d\). The same positive term absorbs (9).
\item
  On \(2\le\xi\le2+r\), the exponent \(\rho\xi+\lambda>2\gamma\) in (9) suffices for (4) alone.
\item
  On \(2+r\le\xi\le2H\), the exponent \(\rho\xi-C\lambda>2\gamma\) in (8) again suffices for (4).
\end{itemize}

This proves all the asserted signs up to \(2Ha\), including \(\xi=B\), at which the Gaussian shoulder was truncated. In particular the truncation error in (7) stays smaller than the positive square even when the untruncated mixed term is exponentially small.

\subsubsection{The remaining lags}\label{the-remaining-lags}

For \(2H\le\xi\le B+u_1\), one has \(C_a*C_a(\xi a)=0\), since \(u_1<H\). Legendre's quadratic inequality
\[
                I(w)\ge \rho(w-H)-v\rho^2/2 \qquad(w\in\mathbb R)
\]
and \(\int e^{\rho t}|b_a(t)|dt=O(1)\) yield
\[
 |(b_a*P_a)(\xi a)|\le C\exp\{-a[\rho(\xi-H)-v\rho^2/2]\}.
 \tag{10}
\]
The concave function \(F(\xi)=\rho(\xi-H)-v\rho^2/2-\gamma-D(\xi)\) is strictly positive on the larger interval \([5/2,16/5]\). At its left endpoint it is at least \(2/4-(0.15)(2.1)^2/2>0\). At its right endpoint it is at least
\[
 2(16/5-5/4-1)-(0.15)(2.1)^2/2-(0.7)^2/(4\cdot0.13)>0.
\]
Thus \(p\) times (10) is exponentially smaller than (4) times \(p^2\) throughout the interval. For the other piece use its unweighted \(L^1\) bound and (3):
\[
              |(E_a*P_a)(\xi a)|
              \le C\exp[-a(\rho+\sigma+I(\xi-u_1))].
\]
Here \(\xi-u_1-H\ge\xi-2H\ge0\), so \(I(\xi-u_1)\ge2D(\xi)\). This mixed term with its factor \(p\) is also absorbed by (4). For \(\xi>B+u_1\) only \(p^2P_a*P_a\) remains. Evenness proves \(J_a*J_a\ge0\) everywhere.

\subsubsection{Normalization, covers and sharp-size repair}\label{normalization-covers-and-sharp-size-repair}

By (2), \(\|P_a\|_1+\|P_a\|_2=O(1)\), and \(\|J_a-W\|_1+\|J_a-W\|_2=O(p)\). The mass of \(J_a\) is \(1+O(p)\). Divide by this mass and smooth by an even nonnegative compact smooth probability density, taking its support radius at most \(p\) and small enough to change the window by at most \(p\) in each norm. The result is bounded and the square remains nonnegative. The square still has density at least \(c'p/a\) on, for example, \([a/3,2a/5]\): its smoothing kernel is a nonnegative probability supported in \([-2p,2p]\), and the unsmoothed density has this lower bound throughout \([a/4,a/2]\).

Apply the mass-preserving dilation to make energy exactly \(4/3\). Its factor is \(1+O(p)\) by the \(L^2\) estimate. The canonical root is Lipschitz under dilation in both \(L^1\) and \(L^2\), as proved in the \hyperref[pf-optimal-cutoff-repair]{normalization argument (\S\ref*{pf-optimal-cutoff-repair})}. Thus \(\|V-W\|_1+\|V-W\|_2=O(p)\), and the final radius is at most \(Ba+O(ap)+O(p)\). The macroscopic interval with square density \(\gg p/a\) still has length \(\gg a\) at distance \(\gg a\) from the origin. It follows that \(\varepsilon\gg p\), \(T\gg ap\). Young's inequality, Cauchy--Schwarz and \(T\le 2R\varepsilon\) give the matching upper bounds. For the table apply the \hyperref[pf-moment-cost]{general first-moment theorem (\S\ref*{pf-moment-cost})} with \(q=\lceil\gamma a/\log 2\rceil\). Its uniform \(L^1\)-window bound follows from the estimate against \(W\). It gives the declared radius \(3R+q+1\), both covers, and \(4T/3\le\Delta\le C(\varepsilon+T+2^{-q})=O(ap)\).

Take \(a=(R-1)/B\) and \(\eta=\gamma/B\). The positive \(d\) in (1) yields
\[
              \frac{\gamma}{B}-\frac{\rho}{2}
                   =\frac{\rho d}{4(2-d)}>\frac{d}{4}.
\]
For the repair at a specified core radius \(s\), instead choose \(a=(\rho s+\tfrac32\log s)/\gamma\). Then \(p=\delta_s\) and \(\|W-b_s\|_1+\|W-b_s\|_2=O(\delta_s)\). The final support radius divided by \(s\) has limsup at most \(B\rho/\gamma=2-d/(2(1-d/4))<2-d/2\), so \(\beta=2-d/3\) works. The known negative dip for every \(b_s\) gives a matching lower \(L^2\) bound \(\gg\delta_s\) for all repairs. The value of the optimum exponential rate, and the smallest support ratio over unrestricted repairs, remain open.

\subsection{The endpoint exponent for the truncated Gaussian construction}\label{pf-endpoint-gaussian-rate}

Put \(B=1599/800\). For every sufficiently large window radius \(R\) there is a real even bounded window \(V_R\) of mass one and energy \(4/3\), supported in \([-R,R]\). Its square \(S=V_R*V_R\) is nonnegative at every lag. With \(A=W*W\), write \(\varepsilon=\|S-A\|_1+\|S-A\|_\infty\) and \(T=\int_1^\infty tS(t)\,dt\). Then
\[
 \varepsilon\asymp R^{-1/2}e^{-\rho R/B},\qquad
 T\asymp\inf_{\text{WT tables for }V_R}\Delta
      \asymp R^{1/2}e^{-\rho R/B}.
\]
A deterministic symmetric compact table of declared radius \(O(R)\) attains the upper order and satisfies both covers. The common exponential rate exceeds \(\rho/2\) by exactly \(\rho/3198\). For every sufficiently large hard-cut radius \(s\) the corresponding \(L^1+L^2\) repair of size \(O(\delta_s)\) can be made within radius
\[
                 Bs+(B/\rho)\log s+O(1),\qquad
                 \delta_s=s^{-3/2}e^{-\rho s}.
\]

Use the notation of the \hyperref[pf-subdoubling-gaussian-window]{Gaussian construction (\S\ref*{pf-subdoubling-gaussian-window})}. Use its three summands \(J_a=C_a+pP_a\), the \hyperref[pf-wide-cut-interpolation]{wide-ray correction (\S\ref*{pf-wide-cut-interpolation})} for \(C_a=b_a+E_a\), and set
\[
  H=5/4,\quad d=1/800,\quad v=(B-H)^2/(2(\rho+d)),
  \qquad p=K a\delta_a=K a^{-1/2}e^{-\rho a}.
\]
The constant \(K\) is fixed below. Two sharpened Gaussian lower bounds keep the endpoint exponential rate despite the power of \(a\).

First, for any \(0\le x\le Ha\), intersect \([-Ha,Ha]\) with \([x-2\sqrt a,x+2\sqrt a]\). It contains an interval of length \(\sqrt a\) within distance \(2\sqrt a\) of \(x\), uniformly to the plateau boundary. The shifted Fourier estimate (5) of the Gaussian construction, integrated over this interval against the uniform density, gives
\[
               W*G_a(x)\ge c/a-Ce^{-18va}.
\]
Outside that interval its global lower estimate pays only the displayed exponential error. Second, \(G_a(y)\ge c/a\) whenever \(|y|\le Ha+\sqrt a\). Indeed at least \(\sqrt a\) of the plateau is within \(2\sqrt a\) of \(y\), where the Gaussian density exceeds \(c/\sqrt a\). If \(0\le x\le 2Ha\), integrate \(P_a(t)P_a(x-t)\) on \(|t-x/2|\le\sqrt a\). Both arguments obey this bound and the cutoff at \(Ba\) is inactive. Consequently
\[
                     P_a*P_a(x)\ge c a^{-3/2}.
\]

For \(0\le x\le Ha\), Cauchy--Schwarz gives \(C_a*C_a\ge A-C_0\delta_a\). The mixed-term error is bounded by \(O(p(\delta_a/a+e^{-(\rho+d)a}))\) in (7) of the Gaussian construction. Thus \(2p(W*G_a)\) absorbs the core deficit if \(K\) is fixed sufficiently large. A positive lower bound \(c'p/a\) remains on this whole interval for large \(a\).

On \(Ha\le x\le2Ha\), the squared core error \(O(\delta_a^2)\) and the mixed-term error \(O(p\delta_a/a)\), divided by \(p^2a^{-3/2}\), are \(O(a^{-1/2}/K^2)\) and \(O(a^{-1/2}/K)\), respectively. The two errors \(O(pe^{-(\rho+d)a}+pe^{-18va})\) are exponentially smaller because \(18v>\rho+d\). This leaves a fixed positive fraction of the shoulder square throughout. Write \(\xi=x/a\). On \(H\le\xi\le13/8\) the positive mixed term, of exponential rate \(\rho+I(\xi)\), dominates \(2|W*C_a|\) by the margin \(1/4-1/10-7/800>0\) in the wide-ray calculation. On \(13/8\le\xi\le2\) the margin is at least \(9/1000-7/800>0\). On \(2\le\xi\le2H\) the latter cut estimate is already exponentially smaller than \(p^2a^{-3/2}\).

For \(2H\le\xi\le B+6/5\) the comparison of the mixed term against the shoulder square uses \(F(\xi)=\rho(\xi-H)-v\rho^2/2-\rho-D(\xi)\), with the two strict positive endpoint bounds in the Gaussian construction. Its concavity supplies a common positive margin. The exterior correction against the shoulder has margin at least \(3/100\) because \(I(\xi-6/5)\ge2D(\xi)\). The additional powers of \(a\) in \(p\) cannot erase either margin. Beyond \(B+6/5\) only the positive shoulder square remains. Reflection gives the opposite lags.

Mass normalization, smoothing over radius at most \(p\) with error at most \(p\) in each window norm, and a mass-preserving energy dilation of factor \(1+O(p)\) now preserve a macroscopic interval of length comparable to \(a\) at lag comparable to \(a\) with density at least \(c'p/a\). The final radius is at most \(Ba+O(ap)+O(p)\), and the window has distance \(O(p)\) to \(W\) in \(L^1+L^2\). The interval supplies the lower bounds \(c p\) and \(c ap\) for \(\varepsilon,T\); Young's inequality and \(T\le2R\varepsilon\) supply the upper bounds. The \hyperref[pf-moment-cost]{first-moment table theorem (\S\ref*{pf-moment-cost})} with \(q=\lceil\log_2(1/p)\rceil\) gives both covers and \(4T/3\le\Delta\le C(\varepsilon+T+2^{-q})\). Take \(a=(R-1)/B\) for the radius claim. For the sharp-size repair, take \(a=s+\rho^{-1}\log s\), so \(p\le K\delta_s\), and use \(\|W-b_s\|_1+\|W-b_s\|_2=O(\delta_s)\). The known negative dip of \(b_s*b_s\) gives the matching \(L^2\) lower order.

\subsection{A sharp-size subdoubling WT repair at the original core radius}\label{pf-positive-core-repair}

For \(B=1599/800\) and every sufficiently large \(a\), the canonical mass-normalized cutoff \(b_a\) has a bounded, even, mass-one WT repair \(V_a\) of exact energy \(4/3\) satisfying
\[
 \operatorname{rad}(V_a)\le Ba+o(1),\qquad
 \|V_a-b_a\|_1+\|V_a-b_a\|_2=O(\delta_a),\qquad
 V_a*V_a\ge0,\quad \delta_a=a^{-3/2}e^{-\rho a}.
\]
Its autocorrelation error is \(\varepsilon\asymp\delta_a\); its exterior first moment and best complete product excess are \(T\asymp\inf\Delta\asymp a\delta_a\). A compact deterministic symmetric table satisfies both covers and realizes the upper order with declared radius \(O(a)\). Equivalently, at each sufficiently large actual radius bound \(R\) this construction realizes
\[
 \varepsilon\asymp R^{-3/2}e^{-\rho R/B},\qquad
 T\asymp\inf\Delta\asymp R^{-1/2}e^{-\rho R/B}.
\]
The negative cutoff dip gives a matching lower bound on the size of the change in \(L^2\), with arbitrary support for the competitor. The exponents just displayed describe the constructed windows.

\subsubsection{A core with a one-sided defect}\label{a-core-with-a-one-sided-defect}

Let \(\alpha=\rho-1/1000\). Choose a nonnegative even smooth convex \(\Phi\) with \(|\Phi'|\le\alpha\), affine with slope \(\alpha\) on a positive half-line, and \(\|\Phi''\|_\infty\) sufficiently small. One may start with an even convex smoothing of the absolute value, then use \(\alpha L\Phi_0(\cdot/L)\), taking \(L\) large and fixed. Write \(f=e^{-\Phi}\). Then \(c_1e^{-\alpha|x|}\le f(x)\le c_2e^{-\alpha|x|}\), and
\[
              (W*f)(x)\ge c_3 f(x),\qquad
              (|W|*f)(x)\le C f(x) \qquad(x\in\mathbb R).              \tag{1}
\]
Indeed \(f(x-t)/f(x)\le e^{\alpha|t|}\), and the canonical root has finite \(L^1\) norm with this weight. Its Laplace transform on \([-\alpha,\alpha]\) has a positive minimum, since its square is the strictly positive Laplace transform of \(A\). Truncate the weighted absolute tail where it is smaller than one eighth of that minimum. On the remaining fixed interval in \(t\), Taylor compares \(f(x-t)/f(x)\) uniformly to \(e^{\Phi'(x)t}\), with multiplicative error at most \(\exp(\|\Phi''\|_\infty t^2/2)-1\). Taking sufficiently small curvature proves the first estimate. The second follows directly from the log-Lipschitz bound.

Use the raw cutoff \(w_a=W\mathbf1_{[-a,a]}\), with removed tail \(T_a=W-w_a\). Let \(U_a(t)=f(t-a)+f(t+a)\). The canonical tail bound gives \(|T_a(t)|\le C_0\delta_a U_a(t)\) on the whole line: at \(t=a+s\ge a\) use \(e^{-\rho s}(1+s/a)^{-3/2}\le e^{-\alpha s}\), then reflect. Fix a sufficiently large \(K_0\), and form an auxiliary noncompact window
\[
       J_\infty=w_a+K_0\delta_a U_a,\qquad
       D_\infty=J_\infty-W=K_0\delta_a U_a-T_a .
\]
Now \(D_\infty\ge0\) pointwise and \(\|D_\infty\|_1+\|D_\infty\|_2=O(\delta_a)\). Also \(W*T_a\) has absolute value at most \(C\delta_a U_a\) by (1). Expanding at \(W\) yields the second one-sided estimate
\[
              J_\infty*J_\infty
                =A+2K_0\delta_a W*U_a-2W*T_a+D_\infty*D_\infty
                \ge A+c\delta_a U_a .                                  \tag{2}
\]
The two positivity estimates serve different ranges of the compact-window proof.

Put \(u_c=1+1/40\) and truncate the added peaks to
\[
                     J_0=w_a+K_0\delta_a U_a\mathbf1_{[-u_ca,u_ca]}.
\]
The omitted part has each of its \(L^1,L^2\) norms \(O(\delta_a e^{-\alpha a/40})\), by the fixed exponential tails of \(f\). The positive tilted absolute variation of \(J_0\) is
\[
                     O(1)+O(\operatorname{poly}(a)e^{a/40000}).       \tag{3}
\]
In fact on \(a\le t\le u_c a\) the unweighted peak at \(a\) times \(e^{\rho t}\) costs at most \(C a^{-3/2}e^{(\rho-\alpha)(t-a)}\); up to \(a\) it costs a bounded integral. The reflected peak obeys the same upper bound. The raw cutoff has uniformly bounded tilt.

\subsubsection{The wide-cut correction for this core}\label{the-wide-cut-correction-for-this-core}

Apply the \hyperref[pf-wide-cut-interpolation]{two real node lists (\S\ref*{pf-wide-cut-interpolation})} to the actual core \(J_0\), with the same \(N=\lfloor a/50\rfloor\), nodes, contour, and bump radius \(e^{-6N}\). With \(C_a=J_0+E_a\) the results are still
\[
\begin{gathered}
\|E_a\|_1+\|E_a\|_2\le e^{-(\rho+3/100)a},\qquad
 \int e^{\rho t}|C_a(t)|dt\le C e^{a/10},\\
|W*C_a(\xi a)|\le e^{-(\rho\xi+9/1000)a}\quad(\xi\ge13/8).
\end{gathered} \tag{4}
\]
Here are the changes in the estimates. Retained source coordinates now obey \(10/21\le h\le (2-u_c)^{-1}=40/39\), strictly below every node \(h_j\ge10/9\). Thus \(|h-h_j|=h_j-h\), and the original \(5/8\) bound for each contour factor still holds. The discarded region \(t<-a/10\) of the raw cutoff still has exponentially small tilted variation \(O(e^{-\rho a/5})\). The additional peaks there cost at most \(O(\delta_a)\) by their unweighted mass. All estimates linear in the retained core norm acquire the factor from (3), which is at most \(e^{a/30000}\) for sufficiently large \(a\). For the contour error the resulting decay exponent is at least \((6/13)/50-1/30000>9/1000\). For the new tilted variation use \(\log120<4.9\), so \((\log120)/50+1/30000<1/10\). The smoothed physical norms retain the required margin because \((\log120+3)/50+1/30000<0.16\) and \(\rho/10>0.2\). The pulse approximation has exponent \((6-\log120)/50-1/30000>9/1000\). The upper line uses the tilt bound just proved and hence its previous \(1/24\) margin. Reflection, the unweighted negative tail, and the conjugate frequency introduce no additional rate loss. This proves (4) for the actual source.

We can consequently write
\[
         C_a-W=D_\infty+Z_a,\qquad
         \|Z_a\|_1+\|Z_a\|_2= O(e^{-(\rho+1/50)a}).                   \tag{5}
\]
Indeed \(Z_a=J_0-J_\infty+E_a\), and \(\alpha/40>1/50\). By (2), (5) and Cauchy--Schwarz the compact core has \(C_a*C_a\ge A+c\delta_a U_a-O(e^{-(\rho+1/50)a})\). In addition \(D_\infty\ge0\) gives the global inequalities
\[
 \begin{split}
 (C_a-W)*(C_a-W)&\ge-O(\delta_a e^{-(\rho+1/50)a}),\\
 C_a*P_a&\ge W*P_a-O(e^{-(\rho+1/50)a}/a),
 \end{split}                                                           \tag{6}
\]
where \(P_a\) is the nonnegative Gaussian shoulder of supremum \(O(1/a)\). These one-sided estimates remove the former power loss at the critical lag.

\subsubsection{\texorpdfstring{Full lag comparison with \(p=\delta_a\)}{Full lag comparison with p=\textbackslash delta\_a}}\label{full-lag-comparison-with-pdelta_a}

Use \(H=5/4,\ d=1/800,\ B=2-d,\ v=(B-H)^2/(2(\rho+d))\), and the Gaussian \(G_a\), its cutoff \(P_a\), and exponents \(I,D\) from the \hyperref[pf-subdoubling-gaussian-window]{Gaussian construction (\S\ref*{pf-subdoubling-gaussian-window})}. Set \(J=C_a+pP_a\), \(p=\delta_a\). Its mixed term obeys on the whole line
\[
 C_a*P_a \ \ge\ W*G_a-O\big(e^{-(\rho+1/50)a}/a+e^{-(\rho+d)a}\big).
 \tag{7}
\]
This follows from (6) and \(\|G_a-P_a\|_\infty\le C e^{-(\rho+d)a}\). The Gaussian lemma gives \(W*G_a\ge-C e^{-18va}\) globally and
\[
      (W*G_a)(\xi a)\ge c a^{-3/2}e^{-I(\xi)a}-C e^{-18va}
                          \qquad(0\le\xi\le2).
\]
Since \(18v>\rho+1/10\), the errors here multiplied by \(p\), and the first error in (6), are \(o(p^2a^{-3})\) on the entire line. For \(0\le\xi\le2H\) the positive term \(p^2(P_a*P_a)(\xi a)\ge c p^2a^{-3}\) absorbs them.

On \(0\le\xi\le H\), the positive lower bound \(p(W*G_a)\gg p a^{-3/2}\) absorbs the term \(O(e^{-(\rho+1/50)a})\) in the lower estimate for \(C_a*C_a\) following (5). By (2) a term \(c\delta_a U_a\) remains. In particular \(J*J(x)\gg\delta_a\) for \(a\le x\le a+1\).

On \(H\le\xi\le2H\), expand \(C_a*C_a=2W*C_a-A+(C_a-W)*(C_a-W)\). The compact ramp vanishes there. For \(H\le\xi\le13/8\), the distance to the support of \(C_a\) is at least \((H-6/5)a\), so (4) gives the coarse bound \(O(e^{-a(\rho\xi-1/10)})\) on \(W*C_a\). With \(I_0\) evaluated at \(d=0\),
\[
  \rho(\xi-1)-I_0(\xi)\ge(\rho/3)(2-\xi)\ge1/4,\qquad
                     I(\xi)-I_0(\xi)\le7/800.
\]
Thus the positive mixed term of exponential rate \(\rho+I(\xi)\) absorbs the coarse bound. Between \(13/8\) and 2 the last bound of (4) leaves the uniform margin \(9/1000-7/800>0\). For \(2\le\xi\le2H\) the same cut bound is exponentially smaller than \(p^2a^{-3}\). All remaining errors were absorbed in (6)--(7).

On \(2H\le\xi\le B+6/5\), \(C_a*C_a=0\) by support. In \(C_a*P_a\) the term coming from the added, truncated \(U_a\) is nonnegative. The raw cutoff satisfies \(\int e^{\rho t}|w_a(t)|dt=O(1)\), so the original Gaussian Legendre bound for \(w_a*P_a\) applies. It beats \(p(P_a*P_a)\) by the positive margin of the concave function \(\rho(\xi-H)-v\rho^2/2-\rho-D(\xi)\) on \([5/2,16/5]\). The term \(E_a*P_a\) has margin at least \(3/100\), because \(I(\xi-6/5)\ge2D(\xi)\). These strict exponential comparisons absorb the factor \(a^{-3/2}\) in \(p\). Beyond \(B+6/5\) only \(p^2P_a*P_a\) remains. This proves \(J*J\ge0\) on the line.

Finally \(\|J-W\|_1+\|J-W\|_2=O(\delta_a)\). Normalize its mass, smooth by an even nonnegative compact probability of radius at most \(\delta_a\), chosen to change these norms by \(O(\delta_a)\), then use the mass-preserving energy dilation of factor \(1+O(\delta_a)\). These operations preserve nonnegative square; the latter two move the endpoints of \([a,a+1]\) by \(o(1)\). Thus the normalized square still has mass at least \(c\delta_a\) on an interval of fixed positive length at distance \(a+O(1)\). Its radius bound is \(Ba+O(a\delta_a)+O(\delta_a)\). Dilation is Lipschitz on \(W\) in both norms as in the \hyperref[pf-optimal-cutoff-repair]{earlier repair (\S\ref*{pf-optimal-cutoff-repair})}, so the distance from \(V_a\) to \(W\), and to \(b_a\), is \(O(\delta_a)\). The persistent interval gives \(\varepsilon\gg\delta_a,\ T\gg a\delta_a\); the upper bounds follow from the two norms and compact support. The \hyperref[pf-moment-cost]{complete table theorem (\S\ref*{pf-moment-cost})} at \(q=\lceil\log_2(1/\delta_a)\rceil\) gives both covers, actual cost \(O(a\delta_a)\), and \(4T/3\) as lower bound for every table. Set \(a=(R-1)/B\) to obtain the stated prescribed-radius orders.

\subsection{\texorpdfstring{A sharp-size repair supported within \(1.99a+o(1)\)}{A sharp-size repair supported within 1.99a+o(1)}}\label{pf-one-percent-repair}

For every sufficiently large core radius \(a\), the full window and both WT covers in the \hyperref[pf-positive-core-repair]{one-sided core construction (\S\ref*{pf-positive-core-repair})} can be realized with
\[
 \operatorname{rad}(V_a)\le \frac{199}{100}a+o(1),\qquad
 \|V_a-b_a\|_1+\|V_a-b_a\|_2=O(\delta_a),\qquad
 \varepsilon\asymp\delta_a,\quad T\asymp\inf\Delta\asymp a\delta_a .
\]
Thus for actual radius \(R\) the respective three quantities have orders
\(R^{-3/2}e^{-100\rho R/199}\), \(R^{-1/2}e^{-100\rho R/199}\), and \(R^{-1/2}e^{-100\rho R/199}\), with a deterministic symmetric table of declared radius \(O(R)\). The new exponent exceeds \(\rho/2\) by \(\rho/398\). Here are the rational interpolation and lag comparisons for this choice.

\subsubsection{Source positions and the actual cut}\label{source-positions-and-the-actual-cut}

Retain \(J_0\), its two one-sided bounds, and \(u_c=41/40\) from the core proof. Its positive tilted norm is at most \(e^{a/30000}\) for all sufficiently large \(a\). In the \hyperref[pf-wide-cut-interpolation]{wide-cut method (\S\ref*{pf-wide-cut-interpolation})}, use
\[
 z_*=\tfrac{12}{5},\quad h(u)=(z_*-u)^{-1},\quad
 u_0=\tfrac98,\quad u_1=\tfrac{31}{25},\quad
 N=\lfloor a/28\rfloor,\quad S=\tfrac{37}{20}.
\]
Omit \(t<-a/40\) from the core only when forming the interpolation weights. The raw cutoff's omitted tilted norm is \(O(e^{-\rho a/20})\), and the added peaks' omitted norm is \(O(\delta_a)\) since \(t<0\). Thus the retained coordinates \(z=h(t/a)\) obey \(40/97\le z\le8/11\). Take two copies of the equispaced \(N+1\) nodes on \([113/100,123/100]\), rounding as before to carrier phases 0 and \(\pi/2\). The resulting coordinates \(h_j=h(v_j)\) lie in \([40/51,25/29]\), strictly to the right of every \(z\). Each rounded scaled gap is at least \((1/10-1/28)/N\); after \(h\) it is greater than \(1/(26N)\), since \((40/51)^2(1/10-1/28)>1/26\). Also \(|z-h_j|\le25/29-40/97<9/20\). Therefore the Lebesgue sum in total variation is at most
\[
          [\,2\cdot26\cdot(9/20)e\,]^N <64^N .
\]

For the analytic interpolant use the disk of center \(25/29\) and leftmost point \(1/200\). Its rightmost point is \(50/29-1/200\). The transformed kernel
\[
      h^{-3/2}\int_0^{a/3} w^{1/2}D(w/a)
                         \exp[-w(\xi-z_*+1/h)]\,dw
\]
is uniformly bounded on that closed disk for all \(\xi\ge S\). In fact \(\operatorname{Re}(1/h)\ge1/(50/29-1/200)>11/20=z_*-S\). For every boundary point \(\zeta\) of the disk and every node,
\[
 \frac{|z-h_j|}{|\zeta-h_j|}
 \le\frac{h_j-40/97}{h_j-1/200}
 \le\frac{25/29-40/97}{25/29-1/200}<\frac{21}{40}.
\]
The distance from the core interval to the contour is bounded below. The residue formula from the wide-cut proof bounds the interpolation error by \(O((21/40)^{N+1}e^{a/30000})\). Its decay exponent is strictly greater than \(11/500\), since \(\log(40/21)\ge38/61\) and \((38/61)/28-1/30000>11/500\).

Realize the two lists by real pulses as in that proof, here smoothing with radius \(e^{-5N}\) and reflecting. The tilted variation including the smoothing and reflection is \(O(64^N e^{a/30000})\le e^{4a/25}\), using \(\log64<4.2\). The smoothing error has exponential decay at least \((5-4.2)/28-1/30000>11/500\). The sum of the two unweighted norms is bounded by a constant times
\[
   \exp[-\rho u_0 a+(\log64+5/2)N+a/30000]\ \le\ e^{-(\rho+1/125)a},
\]
because \((4.2+2.5)/28+1/30000<0.24\) and \(\rho/8>1/4\). The top horizontal contour costs \(O(e^{a[4/25-(S-u_1)/3]})\) after extraction of \(e^{-\rho\xi a}\); its decay exponent exceeds \(11/500\) since \((S-u_1)/3-4/25=13/300\). Reflection and the omitted negative core tail have larger margins. Consequently \(C_a=J_0+E_a\) obeys
\[
 \begin{split}
 \|E_a\|_1+\|E_a\|_2&\le e^{-(\rho+1/125)a},\\
 \int e^{\rho t}|C_a(t)|dt&\le C e^{4a/25},\\
 |W*C_a(\xi a)|&\le e^{-(\rho\xi+11/500)a}\qquad(\xi\ge S).
 \end{split}                                                           \tag{1}
\]
In the one-sided core decomposition \(C_a-W=D_\infty+Z_a\), we can now take \(\|Z_a\|_1+\|Z_a\|_2=O(e^{-(\rho+1/150)a})\): the original peak trimming exponent \((\rho-1/1000)/40\) and the new \(1/125\) both exceed \(1/150\).

\subsubsection{Gaussian shoulder and the switch at its cutoff}\label{gaussian-shoulder-and-the-switch-at-its-cutoff}

Here \(B=199/100,\ H=5/4\). Prescribe
\[
   \zeta=1/10000,\qquad v=\frac{(B-H)^2}{2(\rho+\zeta)},\qquad
       I(t)=\frac{(|t|-H)_+^2}{2v},\qquad
       D(t)=\frac{(t-2H)_+^2}{4v}\quad(t\ge0).
\]
Thus \(I(B)=\rho+\zeta\), \(0.13<v<0.15\) and \(18v>\rho+1/10\) by \(2<\rho<2.1\). Use \(p=\delta_a\) and form \(J=C_a+p P_a\). The Gaussian rectangle estimate supplies a global negative bound \(W*G_a\ge-Ce^{-18va}\), and for \(0\le\xi\le B\) gives the additional positive term \(c a^{-3/2}e^{-I(\xi)a}\): here \(I(\xi)\le I(B)=\rho+\zeta<18v\). Trimming \(G_a\) costs supremum \(O(e^{-a(\rho+\zeta)})\), which is still exponentially smaller than \(p\). On \(0\le\xi\le2H\), the floor \(p^2P_a*P_a\ge c p^2a^{-3}\) absorbs these errors with the appropriate factor \(p\), and both negative error terms from the one-sided decomposition with residual exponent \(1/150\). On \(0\le\xi\le H\), the first one-sided core bound then gives nonnegativity and leaves density \(\gg\delta_a\) throughout \([a,a+1]\), exactly as in the core proof.

On \(H\le\xi\le S\), the crude tilted estimate from (1) costs \(e^{-a(\rho\xi-4/25)}\). The exponent comparison function \(\rho(\xi-1)-I(\xi)\) is concave. At \(H\) it is \(\rho/4>1/2\), and at \(S\) it is
\[
 \frac{17}{20}\rho -(\rho+\zeta)\left(\frac{30}{37}\right)^2
                 >2(17/20-900/1369)-\zeta>3/8 .
\]
Thus the positive mixed term absorbs the coarse estimate uniformly. From \(S\) to \(B\) use (1) and the concave function \(\rho(\xi-1)+11/500-I(\xi)\). It is positive at \(S\) by the preceding calculation, and its value at \(B\) is
\[
                 11/500-\rho/100-\zeta>9/10000 .
\]
From \(B\) to \(2H\) the cut term itself has exponent at least \(\rho B+11/500>2\rho+1/1000\). The positive square therefore pays it without a mixed-term estimate. Placing the switch at \(B\) is essential to this choice of parameters.

For \(2H\le\xi\le B+u_1\) the signed core square vanishes. Its nonnegative peak against \(P_a\) may be retained. The raw core contribution is handled by the concave function
\[
             \rho(\xi-H)-v\rho^2/2-\rho-D(\xi).
\]
It is bounded below on \([5/2,13/4]\) by its two positive endpoints. At \(5/2\) the lower bound is \(1/2-0.15(2.1)^2/2>0\); at \(13/4\) it is \(2-0.15(2.1)^2/2-(3/4)^2/(4\cdot0.13)>0\). This interval contains \(B+u_1=3.23\). The added exterior pulses have margin \(1/125\) since \(u_1<H\) gives \(I(\xi-u_1)\ge2D(\xi)\). Beyond \(B+u_1\) only the nonnegative Gaussian shoulder square remains. This proves the required signs at every lag.

The \hyperref[pf-positive-core-repair]{positive-core normalization and cover proof (\S\ref*{pf-positive-core-repair})} uses only the \(O(\delta_a)\) distance of \(J\) to \(W\), the radius bound \(Ba\), nonnegativity, and the fixed band with density \(\gg\delta_a\) at lag \(a+O(1)\). These have all been verified for the indicated rational parameter set. Taking \(a=(R-1)/B\) gives the asserted radius orders.

\subsection{A Green potential criterion for WT repair radii}\label{pf-half-plane-cut-radii}

The cut interpolation problem admits a continuous choice of source distribution. Its approximation exponent is a half-plane Green potential, and the cost of the exterior coefficients is the difference of two such potentials. The exterior pulses in the construction below all have the same fixed positive width. The actual canonical core may have its logarithmic singularity at zero.

Fix
\[
  1<u_c<u_0<u_1<s<X,\qquad e>0 .
\]
Let \(\mu\ne0\) be a positive measure supported on a compact subset of \((u_0,u_1)\), with density bounded by a constant strictly below \(y/(2\pi)\). Here \(y\) is the real part of the first upper branch point. Define for real \(u<s\)
\[
\begin{gathered}
G(u)=\int\log\frac{2s-u-v}{|u-v|}\,d\mu(v),\quad
 g=G(-e),\\
m=\min_{v\in\operatorname{supp}\mu}\{\rho(v-1)-G(v)+g\},\quad
 L=\max\{0,\max_{v\in\operatorname{supp}\mu}(G(v)-g)\}.
\end{gathered}
\]
These are finite; the logarithmic singularity is uniformly integrable against the bounded density. Let \(b>0\) be an admissible length of the first pair of cuts, with \(\rho+b\) below the next upper zero height, for instance \(b=1/3\). Assume
\[
  m>0,\qquad
  0<\tau<\min\{g,\ \rho e,\ b(X-u_1)-L,\ \rho(1+u_0)\}.             \tag{1}
\]
Then for arbitrarily small fixed \(c>0\) the \hyperref[pf-positive-core-repair]{positive peaked core (\S\ref*{pf-positive-core-repair})} can be chosen with clipping radius \(u_ca\) and amended by real even pulses on \(u_0a\le |t|\le u_1a\) to give \(C_a=J_0+E_a\) such that
\[
 \|E_a\|_1+\|E_a\|_2\le e^{-(\rho+\sigma)a},\quad
  \int e^{\rho t}|C_a(t)|dt\le e^{(L+c)a},\quad
 |W*C_a(\xi a)|\le e^{-(\rho\xi+\tau)a}\quad(\xi\ge X)             \tag{2}
\]
for some \(\sigma>0\) and all sufficiently large \(a\). The two one-sided estimates for that core survive with an exponentially smaller residual than \(\delta_a\). The last section translates (1) into an open sufficient set of full WT radii and proves a lower limit for the associated universal interpolation mechanism.

\subsubsection{Half-plane samples and the rate of their coefficients}\label{half-plane-samples-and-the-rate-of-their-coefficients}

Choose either carrier phase, 0 or \(\pi/2\). Sample the quantiles of \(\mu\) at successive masses \(1/a\), omitting incomplete end pieces of mass \(O(1/a)\), and round each physical node to the nearest point with the prescribed phase. Write \(v_j\) for the resulting scaled nodes. If \(D_\mu<y/(2\pi)\) bounds the density, equal-mass quantiles have separation at least \(|j-k|/(aD_\mu)\); rounding moves a physical point by at most \(\pi/y\). The rounded gaps thus exceed \((D_\mu^{-1}-2\pi/y)|j-k|/a\), and \(a^{-1}\sum_j\delta_{v_j}\to\mu\) weakly.

Set
\[
 B_a(z)=\prod_j\frac{z-v_j}{z-(2s-v_j)},\qquad q=s+1.
\]
For any bounded analytic \(F\) through the closed left half-plane \(\operatorname{Re}z\le s\), its rational interpolant has scalar weights
\[
 l_j(u)=\frac{q-u}{q-v_j}\frac{B_a(u)}{(u-v_j)B_a'(v_j)},\qquad
 F(u)-\sum_j l_j(u)F(v_j)
 =\frac{1}{2\pi i}\int_{s-i\infty}^{s+i\infty}
 \frac{F(z)(q-u)B_a(u)}{(z-u)(q-z)B_a(z)}\,dz .                     \tag{3}
\]
The identity follows by closing to the left; the extra pole to the right makes the distant semicircle vanish. On the line \(|B_a(z)|=1\). On the retained core interval \(I=[-e,u_c]\) the right side is \(B_a(u)\) times an analytic function bounded on a fixed complex neighborhood by \(C\|F\|_\infty\). Consequently its magnitude plus \(a^{-1}\) times the magnitude of its derivative is at most \(C'\|F\|_\infty |B_a(u)|\) on \(I\): the logarithmic derivative of the product there is \(O(a)\) because the nodes and their poles stay a fixed distance away.

Uniformly on \(I\), \(a^{-1}\log|B_a(u)|=-G(u)+o(1)\) by weak convergence. Here \(G\) increases on \(I\), so its minimum is \(g\). At a sample, the identity for the derivative of the product gives
\[
    a^{-1}\log(1/|B_a'(v_j)|)=G(v_j)+o(1)
\]
uniformly in \(j\). Indeed regularize the logarithm of \(|v-v_j|\) at distance \(\delta\); the regularized potentials converge uniformly on the source interval by uniform continuity. The discarded sums with \(k\ne j\) are \(O(\delta(1+|\log\delta|)+(\log a)/a)\) after division by \(a\), by the gap bound and summation over neighboring indices, and the continuum error has the same uniform bound. Then send \(\delta\) to zero. All rounded nodes lie within \(O(1/a)\) of the compact support, picking quantiles in the support. Thus (3) yields uniformly
\[
\begin{gathered}
|F(u)-\textstyle\sum l_j(u)F(v_j)|
 + a^{-1}|F'(u)-\textstyle\sum l'_j(u)F(v_j)|
       \le C\|F\|_\infty e^{-ag+o(a)},\\
|l_j(u)|+a^{-1}|l'_j(u)|\le e^{a[G(v_j)-g]+o(a)} .
\end{gathered} \tag{4}
\]
The second estimate uses the same \(O(a)\) logarithmic derivative bound; the weights are real on \(I\).

For scalar prediction at any fixed \(u\in I\) from only the given node values, the worst-case exponential rate in the bounded analytic unit ball is exactly \(G(u)\). Formula (3) gives the upper error \(C|B_a(u)|\). The two inputs \(B_a\) and \(-B_a\) are bounded by one in the half-plane and have identical zero data. Every prediction makes an error of at least \(|B_a(u)|\) on one of them. This minimax statement allows nonlinear reconstruction from the specified samples.

\subsubsection{Fixed physical pulse width by exact inversion of a box}\label{fixed-physical-pulse-width-by-exact-inversion-of-a-box}

Fix any \(\ell>0\) and use the unit-mass pulse \(k=\mathbf1_{[-\ell,0]}/\ell\). Put
\[
               Q_a(t)=\sum_{m=0}^\infty J_0(t+m\ell).
\]
The sum is locally finite since \(J_0\) is compactly supported; \(Q_a\) is locally integrable even at translates of the logarithmic core singularity. Its distributional derivative satisfies the exact identity
\[
                   k*(-\ell Q_a')=Q_a(\,\cdot\,)-Q_a(\,\cdot+\ell)=J_0 .
 \tag{5}
\]
For any \(t_0>0\) its \(e^{t_0t}\)-weighted variation is at most \((1-e^{-t_0\ell})^{-1}\int e^{t_0t}|J_0(t)|dt\). In the positive peaked core choose the tail slope \(\alpha<\rho\) arbitrarily close to \(\rho\). Then its tilt at \(\rho\) has upper rate at most \((\rho-\alpha)(u_c-1)\), arbitrarily small, while at each fixed \(0<t_0<\alpha\) the tilted variation is \(O_{t_0}(1)\). These estimates pass to \(Q_a\). In particular on \(t<-ea\) its \(\rho\)-tilted variation is \(O_{t_0}(e^{-(\rho-t_0)ea})\).

Let \(z_0=\rho-iy\), and let \(D\) be the true jump coefficient of the canonical branch. For the cut at lag \(\xi a\) use
\[
 F_\xi(u)=\int_0^{ba} w^{1/2}D(w/a)
          \left(\int k(t)e^{(z_0+w/a)t}dt\right)e^{-w(\xi-u)}dw .
\]
Both \(F_\xi\) and its first derivative are uniformly bounded on \(\operatorname{Re}u\le s,\ \xi\ge X\), since \(X-s>0\). By (5) the actual core cut after its common oscillation and exponential and power factors is
\[
     \ell\int Q_a(t)e^{z_0t}
                [z_0 F_\xi(t/a)+a^{-1}F_\xi'(t/a)]\,dt .             \tag{6}
\]
This follows by integration by parts for distributions. All integrands and their derivatives are integrable against the weighted \(Q_a\), which justifies the identity by cutting off the left tail. The upper support of \(Q_a\) is \(u_ca\). Omitting \(t<-ea\) in (6) costs an exponent arbitrarily close to \(\rho e\); choose \(t_0\) small.

Apply (4) to the two source functionals in (6), restricted to the retained interval. For the real and imaginary parts of their complex measures use the corresponding real list of weights \(l_j,l'_j\), with the negative sign to cancel the core. This gives a real coefficient on the phase-zero list and a purely imaginary one on the phase-\(\pi/2\) list. Divide by \(e^{z_0 a v_j}\) to obtain the real signed mass of the translated \textbf{fixed-width} box \(k(\cdot-av_j)\). Its cut equals \(e^{z_0 a v_j}F_\xi(v_j)\) times this mass. The use of the derivative in (6) therefore introduces no localized derivative pulses. The scalar cost per node, before division by the physical tilt, is at most
\[
         \exp\{a[G(v_j)-g+(\rho-\alpha)(u_c-1)]+o(a)\}.
\]
The interpolation error similarly has rate at most \(-g+(\rho-\alpha)(u_c-1)\). Sending \(\alpha\) close enough to \(\rho\) in these strict budgets gives tilted upper rate \(L+c\) and physical \(L^1,L^2\) rates below \(-\rho-\sigma\) by the condition \(m>0\). The number of nodes is \(O(a)\), each box has fixed norms, and all their support stays strictly between \(u_0a\) and \(u_1a\) for large \(a\). Adding the reflected boxes preserves the same physical rates. Their negative-side tilted error has exponent at most \(-\rho(1+u_0)-\sigma\). The upper horizontal contour at height \(\rho+b\), divided by \(e^{-\rho\xi a}\), costs at most \(C\exp[a(L+c-b(X-u_1))]\) by the full tilted variation. Choose \(c\) and the slope loss smaller than the strict margins in (1). The conjugate cut then proves (2). In particular the actual waveforms have no pulse widths tending to zero. The final optional smoothing of the original core serves only to make the full WT window bounded.

\subsubsection{\texorpdfstring{A fixed smooth pulse, including at radius \(1.99a\)}{A fixed smooth pulse, including at radius 1.99a}}\label{a-fixed-smooth-pulse-including-at-radius-1.99a}

In (2) one may replace all the boxes by translates of a single \(C^\infty\) nonnegative probability bump of fixed width, with a common shape and width for all \(a\). The same assertion holds for the \hyperref[pf-one-percent-repair]{explicit radius \(199/100\) (\S\ref*{pf-one-percent-repair})}, using that proof's node lists and interpolation circle. In particular the \(L^1\) and \(L^2\) norms of every fixed derivative of the added exterior correction have upper rate strictly below \(-\rho\). This controls the physical smoothness of the signed interpolation correction; the local approximation of the logarithmic singularity of \(W\) at zero still uses the usual final regularization.

Here is an alternative to (5). Let \(\phi\) be any even smooth nonnegative probability of compact support and \(\phi_\omega(t)=\omega^{-1}\phi(t/\omega)\). For a prescribed large fixed \(R_0\), choose \(\omega>0\) small enough that
\[
            M(s)=\int\phi_\omega(t)e^{(z_0+s)t}dt,\qquad
              |M(s)-1|<1/2\quad(|s|\le 2R_0),
\]
by uniform convergence to one; \(\omega\) is independent of \(a\). Let \(F^\phi_\xi(u)\) denote the actual box-kernel integral above with \(M(w/a)\) as multiplier, and \(F^0_\xi(u)\) its unmultiplied version. If \(P_m\) is the Taylor polynomial at zero of \(1/M\), with \(m=\lfloor a\rfloor\), then
\[
             P_m(\partial_u/a)F^\phi_\xi(u)
                =F^0_\xi(u)+O((b/(2R_0))^{m})
\]
uniformly on the retained core interval for \(\xi\ge X\). This follows under the finite cut integral from the uniform Taylor remainder on \([0,b]\). Its coefficients satisfy \(|[s^k]P_m|\le2(2R_0)^{-k}\).

Fix a positive margin \(\epsilon\) smaller than all the strict excesses used in (1). On a fixed small complex neighborhood of radius \(r\) about the core interval, the exponent bounds for the rational interpolation remainder and the individual weights worsen by at most \(\epsilon\): integrate their logarithmic derivatives, of size \(O(a)\) away from the nodes, and use the bounded holomorphic integral factor in (3). For the remainder use this derivative bound on \(B_a\), not on a possibly vanishing integral factor. Cauchy's estimate now bounds the \(k\)-th derivatives by \(k!r^{-k}\) times the respective neighborhood supremum. Choose \(R_0>1/r\) and large enough that the preceding Taylor error is exponentially smaller than the core budgets. Then
\[
          \sum_{k=0}^{\lfloor a\rfloor}
                 2(2R_0)^{-k}\,k!/(ar)^k=O(1).
\]
Consequently \(P_m(\partial_u/a)\) applied to the interpolation formula for \(F^\phi_\xi\) costs only the preassigned \(\epsilon\) in the exponent. Integrating the derivatives of its real rational basis functions against the core weighted by the corresponding complex Taylor coefficients produces the required node amplitudes. For each derivative order, integrate the real part of the coefficient-weighted core measure on the phase-zero list and its imaginary part on the second list; the basis derivatives at real sources are real. Sum the orders, divide by the carrier factor at the node and use the real signed multiple of \(\phi_\omega\). The derivative bounds just proved apply termwise before the two real functionals are combined. Reflection and the upper contour have the same budgets as before. A fixed derivative of \(\phi_\omega\) has fixed \(L^1,L^2\) norms, proving the asserted rates.

For the explicit \(1.99\) parameters, the real reciprocal-coordinate basis for the \emph{unweighted} kernel \(F^\phi_\xi(u)\) is \(h(u)^{3/2}l_j(h(u))/h_j^{3/2}\), with \(l_j\) the polynomial Lagrange interpolants of that construction. All factors are holomorphic on a fixed neighborhood of the retained core. On that neighborhood the bounds for the \(21/40\) product and the \(64^N\) weights lose arbitrarily little in the exponent: each numerator \(h(u)-h_j\) stays a fixed distance from zero, the normalized contour denominator is unchanged, and the factor \(h(u)^{3/2}\) is bounded. The strict reserve \((38/61)/28-1/30000-11/500>0\) permits the required small deterioration. The other reserves in its core, upper-line and lag estimates are likewise strict. The smooth fixed-width pulses thus realize the same explicit \(199/100\) theorem. This argument does not require numerical estimates of high derivatives of the window or of the pulses.

\subsubsection{The interval of radii and a limit on universal sampling}\label{the-interval-of-radii-and-a-limit-on-universal-sampling}

Let \(u_1<H<X<B<2\), with the preceding ordering \(u_1<s<X\). Choose \(\zeta>0\) and set \(v=(B-H)^2/(2(\rho+\zeta))\), \(I(x)=(|x|-H)_+^2/(2v)\), \(D(x)=(x-2H)_+^2/(4v)\) for \(x\ge0\). The following scalar conditions together with (1) suffice:
\[
 \begin{split}
 v(\rho+y)^2/2&>\rho+\zeta,\qquad \tau>\rho(2-B)+\zeta,\\
 \min_{x=H,X}\{\rho(x-1)-I(x)\}&>L,\\
 \min_{x=2H,B+u_1}\{\rho(x-H)-v\rho^2/2-\rho-D(x)\}&>0
                \quad\hbox{if }2H\le B+u_1 .                           
 \end{split} \tag{7}
\]
Every such \(B\) has sharp-size repairs of radius \(Ba+o(1)\) with \(\varepsilon\asymp\delta_a,\ T\asymp\inf\Delta\asymp a\delta_a\), including both complete covers. For fixed data the strict inequalities are open in the radius; increasing an already attained support bound also preserves feasibility. They can be tested on intervals of radii or optimized over \(\mu\).

Here are the transfer details. The \hyperref[pf-gaussian-first-sign]{global Gaussian negative-part estimate (\S\ref*{pf-gaussian-first-sign})} has exponential rate \(v(\rho+y)^2/2\) at variance \(va\). Its uniform positive saddle estimate up to every fixed slope \(s_1<\rho+y\) gives the positive term \(c a^{-3/2}e^{-I(x)a}\) for \(0\le x\le B\): indeed \((B-H)/v<\rho+y\) by the first inequality, and one integrates a length-one interval nearest the plateau. Trimming the Gaussian at \(B\) costs rate \(\rho+\zeta\), and the one-sided residual has extra exponential decay by (2) and \(\alpha(u_c-1)>0\). On \([H,X]\) the coarse tilt loses at most \(L+c\); concavity reduces the comparison to the indicated two endpoints. On \([X,B]\) the ray cut replaces this loss with the gain \(\tau\); the new margin at \(B\) is \(\tau-\rho(2-B)-\zeta\). Beyond \(B\) the same gain already puts the cut below the positive shoulder square through \(2H\). In the outer mixed zone the last comparison is concave and \(u_1<H\) gives \(I(x-u_1)\ge2D(x)\). All comparisons have strict exponential margins. The normalization, the surviving fixed lag band from the peaked core, and the complete table theorem apply as in the \hyperref[pf-positive-core-repair]{sharp-size repair proof (\S\ref*{pf-positive-core-repair})}.

A necessary restriction on the \textbf{universal scalar sampling route} is independent of its physical weight costs. On one fixed phase lattice there are at most \(y/(2\pi)\) locations per unit physical length asymptotically, irrespective of how they are selected. Even at the single source \(u=0\), the minimax bound following (4) therefore limits its gain to
\[
    G(0)\le\frac{y}{2\pi}\int_1^B\log\frac{2B-v}{v}\,dv
       =\frac{y}{2\pi}\big[(2B-1)\log(2B-1)-2B\log B\big].           \tag{8}
\]
We used \(1<v<s<X<B\); the positive kernel increases when \(s\) is increased to \(B\). The same upper bound applies to irregular node sets by extracting a weak empirical limit, whose density respects the lattice cap. Exponential cancellation beyond \(\rho(2-B)\) is required by the Gaussian switch in (7). For \(1<B\le7/4\), put \(t=(B-v)/B\) and use \(\log((1+t)/(1-t))\le2t/(1-t^2)\). The integral in (8) is at most \(B(B-1)^2/(2B-1)\), increasing with \(B\). Since \(y<5\pi/2\), (8) is strictly less than \((5/4)(63/160)=63/128\), while \(\rho(2-B)>1/2\). Thus this route cannot reach \(B\le7/4\) using value-only universal prediction separately on the two fixed phase lists, even with optimal scalar reconstruction and unrestricted physical coefficient sizes. The obstruction concerns the bounded analytic class used by that interpolation argument. Further specific information about the canonical jump could permit cancellations outside this class.

\subsection{Optimal node densities and dual certificates for half-plane cut prediction}\label{pf-cut-potential-duality}

For the \hyperref[pf-half-plane-cut-radii]{half-plane WT construction (\S\ref*{pf-half-plane-cut-radii})}, one can determine feasibility of its potential inequalities by a continuous convex optimization with matching upper certificates. Fix the source and lag geometry there, a proposed rate gain \(\tau>0\), and a compact interval \(I\subset(u_0,u_1)\) of positive length in which to place the nodes. Write
\[
 k_x(v)=\log\frac{2s-x-v}{|x-v|},\quad
 c(v)=k_{-e}(v),\quad K(x,v)=k_x(v)-c(v),\quad \kappa=y/(2\pi).
\]
At a proposed radius \(B\) and Gaussian constants as in (7) of that construction the available exponential budget for tilted coefficient growth is
\[
 H_*=\min\{b(X-u_1)-\tau,\ \rho(H-1)-I_G(H),\
                                      \rho(X-1)-I_G(X)\},
\]
where \(I_G\) denotes the Gaussian rate \(I_G(x)=(|x|-H)_+^2/(2v_G)\) and \(v_G\) is its variance coefficient. Assume \(H_*>0\), and set
\[
          w(x)=\min\{\rho(x-1),H_*\}>0\qquad(x\in I).
\]
For \(0\le f\le\kappa\) on \(I\), let \((Kf)(x)=\int_I K(x,v)f(v)dv\). Define
\[
 \mathcal P=\max_{\substack{0\le f\le\kappa\\Kf\le w}}
                           \int_I c(v)f(v)\,dv .
\]
Both the density cap and the inequalities in this display are closed. When \(\mathcal P>\tau\), scaling an optimizer by a constant slightly below one gives a strictly admissible node density for the interpolation and physical budgets in that proof. The remaining scalar requirements are \(\tau<\min(\rho e,\rho(1+u_0))\), the positive Gaussian and switching margins in (7), and its outer mixed-term inequality. Conversely any strictly admissible density with this support hull gives \(\mathcal P>\tau\).

To verify the last assertion, the raw interpolation bounds impose \((Kf)(x)<w(x)\) on the actual support. On each internal gap in that support, the function \(x\mapsto (Kf)(x)\) is convex: for \(x\ne v\) to the left of \(s\),
\[
      \frac{d^2}{dx^2}k_x(v)=|x-v|^{-2}-(2s-x-v)^{-2}>0 .
\]
The function \(w\) is concave, so the same constraint holds throughout every gap by interpolation between its endpoints. Continuity of the potential includes the endpoints. Taking \(I\) to be the support's convex hull therefore imposes no additional condition. When the allowed support is a larger interval and the hull is unspecified one may optimize over its closed subintervals as well.

\subsubsection{Exact dual and optimal-density conditions}\label{exact-dual-and-optimal-density-conditions}

For a finite nonnegative Borel measure \(\lambda\) on \(I\), let
\[
        K^*\lambda(v)=\int_I K(x,v)\,d\lambda(x),\qquad
        \mathcal D(\lambda)=\int_I w\,d\lambda+
               \kappa\int_I[c(v)-K^*\lambda(v)]_+\,dv .
\]
The adjoint integral is finite almost everywhere in \(v\): the singular logarithm has uniformly bounded \(L^1(dv)\) norm. Then
\[
             \mathcal P=\min_{\lambda\ge0}\mathcal D(\lambda).         \tag{1}
\]
In particular any proposed \(\lambda\) supplies a rigorous upper certificate on the largest admissible interpolation gain. Every maximizing density and minimizing measure obey
\[
 \operatorname{supp}\lambda\subset\{x:(Kf)(x)=w(x)\},\qquad
 f(v)=
 \begin{cases}
 \kappa,&c(v)>K^*\lambda(v),\\
 0,&c(v)<K^*\lambda(v)
 \end{cases}\quad\hbox{for a.e. }v.
 \tag{2}
\]
Thus a positive dual surplus requires the full carrier density at that position, and dual mass can be supported only where a physical or tilted coefficient budget is attained.

Here is a separation proof of (1). Translates of the integrable logarithmic singularity vary continuously in \(L^1(dv)\), as seen directly by truncating \(\log|x-v|\) within a distance \(\delta\) at a uniform cost \(O(\delta(1+|\log\delta|))\). Consequently \(Kf\) is continuous and varies equicontinuously for \(0\le f\le\kappa\). The image
\[
              \mathcal C=\{(Kf,\int cf):0\le f\le\kappa\}
                  \subset C(I)\times\mathbb R
\]
is compact and convex. Indeed weak-star compactness of the bounded density box gives subsequences converging against every \(L^1\) kernel, and the equicontinuity makes convergence of the first coordinate uniform. This proves attainment of the left side. For any \(\lambda\ge0\) the feasible \(f\)'s satisfy \(\int cf\le\mathcal D(\lambda)\) by Fubini and \(0\le f\le\kappa\).

For \(t>\mathcal P\), separate \(\mathcal C\) from the disjoint open convex set \(\{(z,r):z<w,\ r>t\}\), where \(z<w\) is strict pointwise on the compact interval. A nonzero continuous separating functional, with the larger values on the open set, has the form \(-\int z\,d\lambda+\theta r\) with \(\lambda\ge0,\theta\ge0\). This uses the free negative directions in \(z\), the free positive direction in \(r\), and the representation of positive functionals on \(C(I)\). One has \(\theta>0\): otherwise the image of \(f=0\) gives \(0\le-\int w\,d\lambda\), impossible since \(\min w>0\). Normalize \(\theta=1\). Taking the infimum on the open set and the supremum over all bounded densities gives
\[
 t\ge \int_I w\,d\lambda+
       \sup_{0\le f\le\kappa}\int_I(c-K^*\lambda)f
        =\mathcal D(\lambda).
\]
Let \(t\downarrow\mathcal P\) to obtain equality. A minimizing sequence has uniformly bounded mass by \(\min w>0\). The functional \(\mathcal D\) is lower semicontinuous for weak-star convergence, using its expression as the supremum of continuous affine functionals indexed by \(0\le f\le\kappa\). Compactness of the measure ball supplies a minimizer. Finally the difference between dual and primal is the sum of the two nonnegative slack integrals \(\int(w-Kf)d\lambda\) and \(\int[\kappa(c-K^*\lambda)_+-(c-K^*\lambda)f]\); their vanishing is exactly (2).

All the objects in (1) refer to universal analytic prediction at the specified source and the half-plane interpolation protocol. An upper certificate here constrains that proof mechanism. A positive lower certificate \(f\) with the stated strict margins gives actual complete WT windows and tables by the constructive theorem.

\subsection{A complete sharp-size WT construction of radius at most 1.97 times the core radius}\label{pf-green-radius-197}

For every sufficiently large \(a\), the canonical mass-normalized cutoff \(b_a\) has a real even compactly supported mass-one repair \(V_a\) of exact energy \(4/3\) such that
\[
 \operatorname{rad}(V_a)\le197a/100+o(1),\quad
 \|V_a-b_a\|_1+\|V_a-b_a\|_2=O(\delta_a),\quad V_a*V_a\ge0,
 \qquad \delta_a=a^{-3/2}e^{-\rho a}.
\]
Its autocorrelation error is \(\asymp\delta_a\), its exterior first moment and best complete WT cost excess are both \(\asymp a\delta_a\), and a compact deterministic symmetric table of declared radius \(O(a)\) realizes the upper bound with both covers. Thus at any sufficiently large prescribed radius \(R\) the achieved autocorrelation and complete-cost rates are respectively \(R^{-3/2}e^{-100\rho R/197}\) and \(R^{-1/2}e^{-100\rho R/197}\). The exact minimum radius enlargement remains open.

We give explicit data in the \hyperref[pf-half-plane-cut-radii]{Green-potential construction (\S\ref*{pf-half-plane-cut-radii})}. Two improvements are needed over the \hyperref[pf-one-percent-repair]{1.99 construction (\S\ref*{pf-one-percent-repair})}: the next branch point leaves room for a longer vertical slit, and the real-space cost of a uniform source is estimated at each position, keeping its lower value at either endpoint.

\subsubsection{Admissible cut height}\label{admissible-cut-height}

Use \(b=13/25=0.52\). The \hyperref[pf-gaussian-first-sign]{branch-point parameterization (\S\ref*{pf-gaussian-first-sign})} gives height \(\log(v/\sin v)\) at the positive solutions of \((v/\sin v)e^{-v\cot v}=e^{-1}\), one on each positive lobe beyond the first. The left side is strictly increasing along each lobe. At \(v=4\pi+6/5\), \(v/\sin v<16\) and \(v\cot v>13(0.35)>4.5\), using \(\sin(6/5)>0.9\), \(\cos(6/5)>0.35\). Hence its logarithm is below \(\log16-4.5<-1\). All branch points beyond the first pair have height greater than \(\log(4\pi+6/5)>2.62\) (use \(\pi>3.14\) and \(e^{2.62}<13.75\)). The established bound \(2<\rho<2.1\) therefore leaves the full slit \([0,b]\) and its upper contour below the next pair. The jump divided by the square-root singularity is bounded on this compact slit. The real positive minimum root frequency satisfies \(y>7\), as in the canonical branch enclosure.

\subsubsection{Uniform source and its budgets}\label{uniform-source-and-its-budgets}

All decimals below denote exact rationals. Take
\[
 u_c=1.025,\quad u_0=1.109,\quad u_1=1.261,\quad
 s=1.895,\quad X=1.90,\quad e=0.034,\quad \tau=0.064 .
\]
The source is uniform on \([A,C]=[1.11,1.26]\) with total mass \(m=0.084\), strictly inside \((u_0,u_1)\). Its density \(0.56\) is below even the original density ceiling \(y/(2\pi)\). Set \(w=C-A=0.15\), \(d=w/2\), \(v_0=(A+C)/2=1.185\), \(r_0=2(s-v_0)=1.42\). In the Green notation Jensen's inequality for the convex function \(v\mapsto\log((2s+e-v)/(e+v))\) on the source gives
\[
      g=G(-e)\ge m\log(2639/1219)>0.0647 .
\]
For \(x=A+tw\) in the source, the mean of \(-\log|x-v|\) under its uniform probability measure is \(1-\log w+h(t)\), where \(h(t)=-t\log t-(1-t)\log(1-t)\). The derivative of the Green potential is
\[
 G'(x)=\frac m w\log\frac{(2s-x-C)(C-x)}{(2s-x-A)(x-A)} .
\]
It changes sign from positive to negative at its unique maximum, where \(x-v_0=(r_0-\sqrt{r_0^2+4d^2})/2\ge-d^2/r_0\). Jensen's upper bound for the numerator logarithm and \(h(t)\le\log2\) therefore give
\[
  \max G\le m\left[1+\log\frac{r_0+d^2/r_0}{d}\right]<0.3317,
  \qquad L=\max(0,\max G-g)<0.267 .
\]
For the physical norms, keep the \(t\)-dependence of the entropy. Using \(\rho>2\), Jensen for the numerator throughout the interval, and \(\max_{0\le t\le1}\{h(t)-ct\}=\log(1+e^{-c})\), we find
\[
 \min_{x\in[A,C]}\{\rho(x-1)-G(x)+g\}
 \ge2(A-1)+g-m\left[1+\log\frac{2s-A-v_0}{w}
                                     +\log(1+e^{-2w/m})\right]>0 .
\]
Indeed the two logarithms are below \(2.31\) and \(0.031\), giving a lower bound above \(0.004\). The other cut budgets are
\[
       \rho e>0.068,\qquad b(X-u_1)-L>0.0652,\qquad \rho(1+u_0)>4 .
\]
They all strictly exceed \(\tau\). The few logarithm comparisons above can be checked using \(z=(x-1)/(x+1)\) and the first 64 terms of \(\log x=2\sum_{i\ge0}z^{2i+1}/(2i+1)\), with remainder bounded by \(2|z|^{129}/(129(1-z^2))\). For the exponential in the entropy bound use \(2w/m>3.5\) and \(e^{3.5}>1000/31\) by its positive Taylor series. No grid of pulse or lag values is involved.

\subsubsection{All Gaussian lag comparisons}\label{all-gaussian-lag-comparisons}

Let \(B=1.97,\ H=1.42,\ \zeta=1/10000\), \(v=(B-H)^2/(2(\rho+\zeta))\). Then \(0.072<v<0.076\), \(v(\rho+y)^2/2>0.072(9)^2/2>\rho+\zeta\), and \(\rho(2-B)+\zeta<0.0631<\tau\). At \(H\) the coarse-tilt margin before subtracting \(L\) exceeds \(0.84\); at \(X\) it is at least
\[
     2\left(0.90-(48/55)^2\right)-\zeta>0.276>L.
\]
The outer mixed zone is \(2H\le x\le B+u_1=3.231\). Throughout this interval its last comparison is positive, since
\[
 \rho(x-H-1)-v\rho^2/2-(x-2H)^2/(4v)
  >0.84-0.076(2.1)^2/2-0.391^2/(4\cdot0.072)>0 .
\]
These are all hypotheses of the complete-radius criterion (7) in the Green-potential construction. Its fixed-width real pulses, Gaussian shoulder, normalization, and covering argument yield the claims. One may take \(a=(R-1)/B\) to enforce a prescribed radius bound.

\subsection{The physical and Gaussian budgets forbid radii at or below 1.92 in the single-cut Green construction}\label{pf-green-radius-barrier}

In the \hyperref[pf-half-plane-cut-radii]{half-plane Green-potential criterion (\S\ref*{pf-half-plane-cut-radii})}, any strictly feasible radius satisfies
\[
                                 B>48/25=1.92 .
\]
This restriction holds for every admissible source distribution, even if the carrier phase density cap is removed and physical pulses are granted arbitrary signed coefficients subject to the stated exponential budgets. The same criterion \hyperref[pf-green-radius-197]{attains 1.97 (\S\ref*{pf-green-radius-197})}. The lower bound is for the criterion using the first pair of cuts and the Gaussian switch; it does not bound every positive-square WT repair.

Let \(1<B<2\), \(\delta=2-B\), let \(A\) be the smallest point of the support of the positive node distribution, and write \(b\) for the retained length of the first cut, \(\rho\) for its height and \(y\) for the carrier frequency. For every source point \(v\ge A\) the left-of-source Green kernel at \(u\le A\) is
\[
            k_u(v)=2\operatorname{atanh}\frac{s-v}{s-u}.
\]
The series of \(\operatorname{atanh} t\) has positive coefficients. Comparing \(u=A\) and \(u=-e\) therefore yields \(G(A)\ge(s+e)g/(s-A)\), with \(g=G(-e)\). A possible infinite diagonal value only strengthens the inequality; the required budgets imply finiteness. Hence \(L\ge G(A)-g\ge(A+e)g/(s-A)\). We use \(e>\delta\) and \(g>\tau>\rho\delta\) from the omitted-tail and Gaussian-switch requirements.

Put \(x=B-X>0\), \(z=X-A>0\), \(c=b/\rho\), \(l=y/\rho\). The three necessary inequalities reduce to
\[
       \delta(2-x)<z\min\{1-x-z,\ c z,\ l x\}.                       \tag{1}
\]
For the first, use \(\rho(A-1)>G(A)-g>\rho\delta(A+\delta)/z\), then substitute \(A=2-\delta-x-z\). For the second, \(b(X-u_1)>\tau+L>\rho\delta(X+\delta)/z\), since \(s<X\); here \(u_1>A\) and \(X+\delta=2-x\). For the third, the coarse-tilt condition gives \(L/\rho<X-1-I(X)/\rho\). Since \(X>H\), \(I(X)/\rho\ge(1-x/(B-H))^2\). Combining this with \(L/\rho>\delta(A+\delta)/z\) implies
\[
     \frac{\delta(2-x)}{z}
       < x\left(\frac2{B-H}-1\right)-\frac{x^2}{(B-H)^2}
       < l x .
\]
For the last inequality the Gaussian rate criterion gives \((B-H)(\rho+y)>2(\rho+\zeta)>2\rho\).

The physical inequality alone, upon replacing \(s\) by \(B\), gives \(2\delta<(B-A)(1-(B-A))\), hence already \(B>15/8\) without a cut-height or Gaussian-variance restriction.

\subsubsection{Exact maximization}\label{exact-maximization}

For bounds \(0<c<1\) and \(c(1+l)\le l\), the supremum of the right side of (1) divided by \(2-x\), over \(x,z>0,\ x+z<1\), equals
\[
                  \frac{c l^2}{(l(1+c)+c)(2l(1+c)+c)}.               \tag{2}
\]
For fixed \(x\), let \(z_0=(1-x)/(1+c)\). Without the \(lx\) constraint, the maximum of \(z\min(1-x-z,cz)\) occurs at \(z_0\), since \(z_0\ge(1-x)/2\). If \(lx<cz_0\), the maximum instead occurs at \(z_1=1-x-lx>z_0\), where the constant and decreasing bounds meet. The transition is \(x_0=c/[l(1+c)+c]\). On the upper interval the objective is \(c(1-x)^2/[(1+c)^2(2-x)]\), which decreases. Below \(x_0\) it is \(lx[1-(1+l)x]/(2-x)\), with derivative of the sign of \(2-4(1+l)x+(1+l)x^2\). This is positive through \(x_0\), since the hypothesis gives \(x_0\le1/[2(1+l)]\). The common value at \(x_0\) is (2).

To bound the two parameters, let \(v_1,v_2\) be the first and second positive solutions beyond \(2\pi\) of \(\log(v/\sin v)+1-v\cot v=0\). They belong to \((7.46,7.47)\) and \((13.87,13.89)\), respectively. These brackets follow from the negative and positive endpoint signs and the monotonicity of the exponential equation on each positive lobe. On the first bracket \(0.923<\sin v<0.928\), and on the second \(\sin v>0.96\). All these scalar bounds follow from Taylor's formula for sine and cosine through degree 96 with error \(14^{97}/97!\) and the logarithm series with 64 terms recorded in the radius upper proof. The endpoints have logarithmic-equation sign margins greater than \(0.01\). Thus \(\rho=\log(v_1/\sin v_1)>2.08\), \(y=v_1<7.5\), and the second height \(\rho_2=\log(v_2/\sin v_2)<2.68\). For a single-cut contour \(b<\rho_2-\rho\), giving \(c<29/100\) and \(l<15/4\). The objective in (1) increases pointwise with either parameter, so insert these two rational upper bounds into (2). Its value is strictly below \(2/25\). Consequently \(\delta<2/25\), proving the theorem.

\subsubsection{Antipodal phases}\label{antipodal-phases}

Independently of this obstruction, the sufficient density bound for the two real pulse lists in the Green construction can be doubled to \textbf{any density strictly below \(y/\pi\)}. Round quantiles for the real list to \(yt\in\pi\mathbb Z\) and for the imaginary list to \(yt\in\pi/2+\pi\mathbb Z\). Each rounding error in physical location is at most \(\pi/(2y)\), so the original gap argument works with a minimum separation \((D^{-1}-\pi/y)|i-j|\) for a density cap \(D<y/\pi\). At real nodes the carrier takes the values \(\pm1\) and at imaginary nodes it takes the values \(\pm i\). Dividing the required real or imaginary coefficient by that actual carrier again gives a real physical mass. All norm estimates use absolute masses, hence are unchanged. This extension applies to the scalar density optimization as well. The proof of (1) uses neither the old nor the doubled density bound.

\subsection{The one-slit Green and Gaussian criterion requires radius greater than 1.95}\label{pf-arcsine-radius-barrier}

Every choice of positive source distribution and parameters satisfying (1) and (7) of the \hyperref[pf-half-plane-cut-radii]{half-plane Green criterion (\S\ref*{pf-half-plane-cut-radii})} has
\[
                                  B>39/20 .                              \tag{1}
\]
This obstruction uses the physical pulse budget, the allowed height of the \emph{actual first cut}, and the Gaussian comparison at its coarse endpoint. It allows arbitrary bounded source densities with disconnected supports, independently of the numerical ceiling on their density. It is a lower bound for this specific universal interpolation construction. The minimum radius of a general sharp-size WT repair remains open.

\subsubsection{An arcsine test for every source}\label{an-arcsine-test-for-every-source}

Write \([A,C]\) for the convex hull of the nonzero measure \(\mu\); \(1<A<C<s<X<B\). The cutoff parameter in the Green kernel is denoted by \(e\). Set \(v_0=(A+C)/2\), \(d=(C-A)/2\), and let \(\nu\) be the probability law of \(v_0+d\cos\theta\) for \(\theta\) uniform on \([0,\pi]\). For \(v\in[A,C]\), direct logarithmic integration gives
\[
 \int_A^C\log\frac{2s-x-v}{|x-v|}\,d\nu(x)
       =\operatorname{arcosh}\frac{2s-v-v_0}{d}=:J(v).                 \tag{2}
\]
Indeed the denominator logarithm has integral \(\log(d/2)\) on the entire interval. This follows by putting \(v=v_0+d\cos\phi\), factoring the cosine difference into two sine factors, and integrating the logarithms over a period. For the numerator with \(p=2s-v-v_0>d\), differentiation in \(p\) gives the integral \((p^2-d^2)^{-1/2}\) by the tangent half-angle substitution. Integration back from positive infinity gives \(\log((p+\sqrt{p^2-d^2})/2)\). The logarithmic singularities are integrable, and the full kernel is positive, so Tonelli applies directly to the original potential.

The maximum of \(G\) on \([A,C]\) occurs on the support. On a gap its second derivative is positive since \(|x-v|<2s-x-v\); continuity at the gap ends follows from bounded density. Consequently \(\max_{\operatorname{supp}\mu}G\ge\int J(v)\,d\mu(v)\). With \(t=s-v\), the scalar gain kernel is \(c(v)=2\operatorname{atanh}(t/(s+e))\), increasing and convex in \(t\) with zero intercept. The function \(J(v)=\operatorname{arcosh}((s-v_0+t)/d)\) is positive, increasing and concave in \(t\), including its positive intercept. Thus \(c(v)/J(v)\) is largest at \(v=A\): divide both functions by \(t\) and use the opposite monotonicities. Put
\[
 z=\frac{C-A}{s-A},\quad W(z)=\operatorname{arcosh}(4/z-1),\quad
 c_A=\log\left(1+\frac{2(s-A)}{A+e}\right),\qquad 0<z<1 .
\]
Then \(J(A)=W(z)\) and, writing \(g=G(-e)\),
\[
             \max G\ge gW(z)/c_A,\qquad L\ge g(W(z)/c_A-1).            \tag{3}
\]
At the left endpoint itself, \(G(A)>g(s+e)/(s-A)\), since its kernel in variable \(t\) equals \(2\operatorname{atanh}(t/(s-A))\) and \(\operatorname{atanh}(x)/x\) strictly increases. The physical budget therefore implies
\[
                       \rho(A-1)>g\frac{A+e}{s-A}.                      \tag{4}
\]

\subsubsection{Geometry imposed by the actual branch and the Gaussian}\label{geometry-imposed-by-the-actual-branch-and-the-gaussian}

Suppose \(B\le1.95\). We use \(2.088<\rho<2.09,\ y<7.47\) and an upper bound \(b<0.578\) on the first-slit length. Here is an elementary enclosure for the latter. On successive positive sine lobes the actual zeros satisfy \(v\cot v=1+\log(v/\sin v)\), and the difference of the right side minus the left side increases strictly. The first solution lies between 7.46 and 7.465: at the former \(0.9233<\sin v<0.9236,\ \cos v>0.3837\), and at the latter \(0.924<\sin v<0.927,\ \cos v<0.38\), giving the required opposite signs. From the root equation \(e^{2\rho}-(1+\rho)^2=y^2\). The left side is strictly increasing above 2, is less than \(7.46^2\) at 2.088 and greater than \(7.465^2\) at 2.09. On the next lobe \(v=4\pi+1.32<13.89\) has \(v\cot v<13.89(0.25)/0.96<3.62<1+\log(v/\sin v)\). Its root therefore lies below 13.89. As \(e^{5.332}-3.666^2>13.89^2\), the second branch height is below 2.666. By admissibility \(b<2.666-2.088=0.578\). These elementary trigonometric comparisons use \(3.14159<\pi<3.14160\); alternating Taylor sums through degree 11 suffice for the reduced angles. \hyperref[pf-gaussian-first-sign]{Branch parametrization (\S\ref*{pf-gaussian-first-sign})}

The conditions \(\rho e>\tau>\rho(2-B)\) and \(g>\tau\) imply \(e>0.05,\ g>0.05\rho\). From (4), \((A-1)(1.95-A)>0.05(A+0.05)\); its difference increases on \([1,1.062]\) and is still negative at 1.062. Hence \(A>1.062\). In particular \(c_A<0.96\), while \(W(z)>\operatorname{arcosh}3>1.76\). Formula (3) gives \(L/\rho>0.05(1.76/0.96-1)=1/24\).

Let \(D=B-X\). The variance and global Gaussian sign condition imply \(B-H>2(\rho+\zeta)/(\rho+y)>0.435\). Its coarse comparison at \(X\) gives
\[
 \frac L\rho<X-1-\left(\frac{X-H}{B-H}\right)^2
 \le -0.05+D\left(\frac2{0.435}-1\right).
\]
It follows that \(D>0.025\) and \(X<1.925\). Set \(U=X-A<0.863\), \(P=A+e>1.112\), and \(a=2U/P<1.56\). Combining (3) with the horizontal budget \(\tau+L<b(X-u_1)\), \(C<u_1\), yields the necessary inequality
\[
                     \tau < b(X-C)c_A/W(z).                            \tag{5}
\]

\subsubsection{A scalar bound independent of interval endpoints}\label{a-scalar-bound-independent-of-interval-endpoints}

For \(0<z<1\),
\[
                         (1-z)/W(z)<2/9 .                               \tag{6}
\]
In fact \(W'(z)=-1/(z\sqrt{1-z/2})\) and \(W\) is convex. At \(z=0.24\), \(W=\log((47+\sqrt{2200})/3)>3.44\), and \(0<W'+4.5<0.07\). The tangent of \(W(z)-4.5(1-z)\) there is positive even at zero, since \(3.44-4.5(0.76)-0.24(0.07)>0\). Convexity proves (6) over the entire interval.

If \(z\le0.8\), hold \(A,C,X,e\) fixed and increase \(s\) to \(X\) in the upper bound (5). The ratio \(c_A/W(z)\) increases: in the variable \(\log(s-A)\) the logarithmic derivative of the numerator is \(x/((1+x)\log(1+x))>0.64\) for \(0<x=2(s-A)/P\le1.56\). This elementary function decreases, by \(\log(1+x)<x\). The logarithmic derivative of the denominator is \(1/[W(z)\sqrt{1-z/2}]<0.63\) because \(W(z)\ge\operatorname{arcosh}4>2.06\). Increasing \(s\) decreases \(z\) and preserves the comparison. At \(s=X\) write \(z'=(C-A)/U\). Then (5),(6) imply
\[
  \tau <0.578\,(0.863)\,\log(2.56)\,(2/9)
       <0.578\,(0.863)\,(0.941)\,(2/9)<0.10431 .
\]

If \(z>0.8\), let \(y_0=(s-A)/U\in(0,1)\). Concavity of the logarithm and its tangent at \(y_0=1/2\) give \(\log(1+1.56 y_0)\le0.14+0.88y_0\). Therefore
\[
 \frac{(X-C)c_A}{U W(z)}
 \le \frac{(1-0.8y_0)(0.14+0.88y_0)}{1.76}
 \le \frac{0.14+0.768^2/(4\cdot0.704)}{1.76}<0.2 .
\]
This gives \(\tau<0.578(0.863)(0.2)<0.1\). Both cases contradict \(\tau>\rho(2-B)\ge0.1044\), proving (1). The argument uses only the two Gaussian comparisons explicitly cited above; optimizing the mixed shoulder or the density cap inside this same criterion cannot undo the obstruction.

\subsection{A nonuniform source gives a complete WT repair at radius 1.966}\label{pf-green-radius-1966}

For every sufficiently large core radius \(a\), the mass-normalized canonical cutoff has an even bounded mass-one repair of exact energy \(4/3\), nonnegative autocorrelation at every lag, and radius at most \((983/500)a+o(1)\). Its window repair is \(O(\delta_a)\) in \(L^1+L^2\), its autocorrelation error is \(\asymp\delta_a\), and both its exterior first moment and the infimum of its complete table excess are \(\asymp a\delta_a\). A deterministic symmetric table with both covers achieves the upper order. At a prescribed window radius \(R\), these autocorrelation and cost rates are \(R^{-3/2}\exp(-500\rho R/983)\) and \(R^{-1/2}\exp(-500\rho R/983)\). The \hyperref[pf-arcsine-radius-barrier]{arcsine barrier (\S\ref*{pf-arcsine-radius-barrier})} excludes radius factors at or below 1.95 for this Green criterion.

\subsubsection{A longer admissible slit}\label{a-longer-admissible-slit}

Use the first branch enclosure \(7.46<y<7.465,\ 2.088<\rho<2.09\) from the \hyperref[pf-arcsine-radius-barrier]{branch audit (\S\ref*{pf-arcsine-radius-barrier})}. On the next lobe the value \(v=4\pi+1.3\) satisfies \(v>13.86\), \(v/\sin v<14.45\) and \(v\cot v>13.86(0.267)>3.70\), using \(\sin1.3>0.96,\cos1.3>0.267\). Since \(\log14.45<2.68\), this value is before the second root. Thus \(y_2>13.86\) and \(\rho_2=\log(y_2/\sin y_2)>2.62\). The root equation further gives
\[
       e^{2\rho_2}=y_2^2+(1+\rho_2)^2>13.86^2+3.62^2>e^{5.32},
\]
so \(\rho_2>2.66>\rho+0.57\). Later lobes have \(y_q>6\pi\), hence heights at least \(\log(6\pi)>2.66\). The entire first slit of length \(b=0.57\) and its upper contour are admissible.

\subsubsection{Affine source}\label{affine-source}

All decimals below are rationals. Use \(B=1.966,H=1.522,X=1.912,s=1.910,e=0.036,\tau=0.0713,\zeta=0.0001\). Take \(u_c=1.025,u_0=1.1125,u_1=1.2705\). On \([A,C]=[1.113,1.270]\) place the mass \(m=0.0925\) with density in \(t=(v-A)/w,\ w=C-A=0.157\), equal to \(m(1+\sigma(2t-1))\,dt\), \(\sigma=0.02\). Its physical density is at most \(m(1+\sigma)/w<0.602<y/(2\pi)\), and its support is strictly interior to the declared interval. Write \(v_0=(A+C)/2=1.1915,d=w/2,r_0=2(s-v_0)=1.437\).

First use the uniform density of the same mass, with potential \(G_0\), gain \(g_0\). The \hyperref[pf-green-radius-197]{uniform source formulas (\S\ref*{pf-green-radius-197})} give
\[
\begin{gathered}
g_0\ge m\log(2.6645/1.2275)>m(0.7748)=0.071669,\\
\max G_0\le m\left[1+\log\frac{r_0+d^2/r_0}{d}\right]<0.36186 .
\end{gathered}
\]
The affine law has mean \(v_0+\sigma w/6\). Jensen applied to \(c(v)=\log((2s+e-v)/(e+v))\) at the shifted mean, together with \(|c'|<1.3\) between the two means, gives \(g=G(-e)>0.07160\).

Uniformly on the source, \(|G-G_0|<0.00173\). To verify it, subtract an endpoint value of the numerator logarithm inside \(\int_0^1 (2p-1)\log(2s-x-A-wp)dp\). Its absolute value is at most \(w/(4(s-C))<0.062\) by the derivative bound and \(\int|2p-1|=1/2\). For the singular denominator the constant \(\log w\) drops out. Exact integration gives
\[
 \int_0^1(2p-1)(-\log|t-p|)dp
       =t-\tfrac12+t(1-t)\log\frac{t}{1-t}.
\]
The endpoint values are continuous limits and the absolute value is at most \(1/2+1/\exp(1)<0.868\), by \(t\log(1/t)\le1/\exp(1)\) and reflection. Multiplying \(0.062+0.868\) by \(m\sigma\) proves the claimed error. In particular \(L=\max(0,\max G-g)<0.292\).

For the physical norm retain the uniform entropy pointwise. By Jensen on the numerator and \(\max_t\{h(t)-ct\}=\log(1+e^{-c})\), \(h(t)=-t\log t-(1-t)\log(1-t)\),
\[
\begin{gathered}
\rho(x-1)-G(x)+g
 >2.088(0.113)+0.07160-0.00173\\
-0.0925\left[1+\log(1.5155/0.157)+\log(1+e^{-2.088(0.157)/0.0925})\right]>0.0007 .
\end{gathered}
\]
Indeed the two logarithms are below 2.269 and 0.029 respectively. The other losses satisfy \(\rho e>0.075,\ b(X-u_1)-L>0.57(0.6415)-0.292>0.0736\), and \(\rho(1+u_0)>4\), all strictly larger than \(\tau\).

\subsubsection{Gaussian comparisons and covers}\label{gaussian-comparisons-and-covers}

Use \(v=(B-H)^2/(2(\rho+\zeta))\), so \(0.0471<v<0.048\). The global positive-slope comparison holds because \(v(\rho+y)^2/2>0.0471(9.54)^2/2>2.0901\). The switching cost \(\rho(2-B)+\zeta<0.07116<\tau\). At \(H\) the coarse margin exceeds \(2.088(0.522)>1\), and at \(X\) it exceeds
\[
                2.088\bigl(0.912-(65/74)^2\bigr)-0.0001>0.293>L .
\]
For \(2H\le x\le B+u_1\), \(x-2H\le0.1925\) and the last comparison has lower bound \(2.088(0.522)-0.048(2.09)^2/2-0.1925^2/(4\cdot0.0471)>0.78\). Thus both sets of strict conditions in the \hyperref[pf-half-plane-cut-radii]{Green criterion (\S\ref*{pf-half-plane-cut-radii})} hold. For reproducible elementary enclosures of the few logarithms one may use the 64-term atanh series with remainder \(2|z|^{129}/(129(1-z^2))\), \(z=(x-1)/(x+1)\); the required exponential bounds also follow by positive Taylor sums and their geometric tails.

The criterion yields all-lag nonnegativity, fixed-width correction pulses, and the positive lag band at distance \(a+O(1)\). Its smoothing and energy dilation move the physical radius by \(o(1)\). The exact two-cover theorem with \(2^{-q}\le\delta_a\) and \(q=O(a)\) gives declared table radius \(O(a)\) and optimal cost \(\asymp a\delta_a\). Choose \(a=(R-1)/B\) for the prescribed-radius claim. Normalization, both covers and cost comparison

\section{Positive exterior moments and Laplace growth}\label{sup-obstructions}

\subsection{A strict exponential loss for the even ramp root under nonnegative autocorrelation}\label{pf-strict-loss}

Let \(w_*(x)=2(1-x)\mathbf1_{[0,1]}(x)\), \(A=w_* *\widetilde w_*\), \(g=\sqrt{\widehat A}>0\) on the real line, and \(W=\mathcal F^{-1}g\), in the Fourier convention \(e^{-itx}\). The first upper half-plane Fourier zeros are \(\pm y+i\rho\), with \(\rho=2.088843\ldots\), \(y=7.461489\ldots\). Phase eight proves the relaxed \(L^1+L^\infty\) approximation rate \(e^{-\rho R}R^{-3/2}\).

\textbf{Theorem.} There are \(d\in(0,\rho)\) and \(R_0<\infty\) such that for every \(R\ge R_0\), every real even integrable window \(V\) supported on \([-R,R]\) with mass one and \(V*V\ge0\) satisfies
\[
                    \|V*V-A\|_1 \ \ge\ e^{-(\rho-d)R}.                 \tag{1}
\]
Nonnegativity may be interpreted almost everywhere. The exponent improvement \(d\) is existential. With the \hyperref[pf-localized-repair]{localized feasible construction (\S\ref*{pf-localized-repair})}, this gives
\[
 \frac{\rho}{2}\ \le\
 \liminf_{R\to\infty}\frac{-\log E_+(R)}R
 \ \le\ \limsup_{R\to\infty}\frac{-\log E_+(R)}R\ \le\ \rho-d,
\]
where \(E_+\) minimizes the sum of the two norms, with bounded windows and optional exact energy \(4/3\). The existence of a limit and its value are open.

For actual energy \(4/3\), Akwei--Williams give \(\|V*V-A\|_1\le24\sqrt\Delta+31\Delta\), where \(\Delta=\alpha\beta-8/9\). Thus every such single-even WT witness, including a random table, has for large normalized declared radius \(R=v/2\)
\[
 \Delta\ \ge\ 55^{-2}e^{-2(\rho-d)R},\qquad
 \liminf_{\Delta\downarrow0}\frac{v}{\log(1/\Delta)}
 \ \ge\ \frac1{\rho-d}.
\]
The display for \(\Delta>1\) is automatic. The factor two in the cost exponent comes from the stability estimate. Inequality (1) rules out a window correction of order \(e^{-\rho R}R^{-3/2}\) in \(L^1\), or in \(L^2\) on the same support, relative to the phase-eight hard cutoff. Such a correction would give the forbidden \(L^1\) autocorrelation rate by Young's inequality (with at most a factor \(\sqrt{2R}\) from \(L^2\) to \(L^1\)).

\subsubsection{The macroscopic lags}\label{the-macroscopic-lags}

The failure of a leading-order patch also has a direct proof. Write
\[
 W(t)=e^{-\rho t}t^{-3/2}\big(c e^{iyt}+\bar c e^{-iyt}+O(1/t)\big),\qquad c\ne0.
\]
Put \(U=W\mathbf1_{[-R,R]}\), \(x=(1+a)R\), with \(a\) in a fixed compact subinterval of \((0,1)\). The overlap is \(aR\le t\le R\). Multiplying the tail expansions gives uniformly
\[
 (U*U)(x)=2e^{-\rho x}R^{-2}\Re(c^2e^{iyx})\,
      \frac{4(1-a)}{\sqrt a(1+a)^2}+O(e^{-\rho x}R^{-3}).            \tag{2}
\]
The coefficient is \(\int_a^1[u(1+a-u)]^{-3/2}du\), with primitive
\(2(2u-1-a)/((1+a)^2\sqrt{u(1+a-u)})\). The opposite-frequency terms save a power of \(R\) by integration by parts. Changing \(x\) within one period about \(3R/2\) gives a negative coefficient of fixed magnitude. If \(E\) is supported on \([-R,R]\), at this lag
\[
 |U*E(x)|\le C\|E\|_2 e^{-\rho aR}R^{-3/2},\qquad |E*E(x)|\le\|E\|_2^2 .
\]
Thus every nonnegative-square repair on the original support has \(\|E\|_2\ge c_1 e^{-\rho R}R^{-1/2}\). The second term is negligible under the contrary bound since \(a\) stays near \(1/2\).

\subsubsection{Proof of (1)}\label{proof-of-1}

Suppose the conclusion fails. Along an unbounded sequence of radii there are windows with
\(\eta=\|V*V-A\|_1\le e^{-\rho R+o(R)}\). Bounds \(o(R)\) below refer to this sequence and are uniform in any indicated auxiliary range.

\textbf{Smoothing and the cuts.} Take a real even nonnegative smooth probability density \(\phi\) of fixed compact support radius \(b_0\) small enough that \(\widehat\phi(\pm y+i\rho)\ne0\). Put \(F=V*\phi,\ S=W*\phi,\ E=F-S\). Then
\[
             \|E\|_\infty+\|E\|_2\le C\eta .                           \tag{3}
\]
Indeed \(|\widehat V^2-g^2|\le\eta,\ g(t)\asymp(1+|t|)^{-1}\). On \(|t|\le c_0\eta^{-1/2}\), choose \(c_0>0\) small so that \(g\ge2\sqrt\eta\). Continuity from zero forces \(\widehat V>0\) there and \(|\widehat V-g|\le C(1+|t|)\eta\). On the complement both transforms are bounded. Multiply by the rapidly decreasing \(\widehat\phi\), then use inversion and Plancherel. For \(\eta=0\) the simple complex zero already contradicts the square of a compact even root.

For a sufficiently small \(b>0\) and positive \(p\ge1\), the cut representation is
\[
 S(p)=e^{-\rho p}\left[
 e^{iyp}\int_0^b e^{-sp}s^{1/2}D(s)\,ds+
 \overline{e^{iyp}\int_0^b e^{-sp}s^{1/2}D(s)\,ds}\right]
 +O(e^{-(\rho+b)p}).                                                   \tag{4}
\]
Here \(D\) is holomorphic on a neighborhood of \([0,b]\) and has no zero there, decreasing \(b\) as necessary. Move the inverse Fourier integral to height \(\rho+b\) with vertical cuts from the two simple zeros. On the cut from \(y+i\rho\), the jump of \(g\widehat\phi\), including its inversion constant and orientation, is \(s^{1/2}D(s)\), \(D(0)\ne0\). The other cut gives its conjugate by real symmetry. Rapid horizontal decay of the smooth compact multiplier bounds the shifted line by \(O(e^{-(\rho+b)p})\). In particular
\[
 S(p)=e^{-\rho p}p^{-3/2}\big(c_\phi e^{iyp}+\bar c_\phi e^{-iyp}+O(p^{-1})\big),
 \qquad c_\phi=\Gamma(3/2)D(0)\ne0.                                   \tag{5}
\]

\textbf{Endpoint Laplace transform.} Set \(h=\pi/y\), \(N=\lceil(R+b_0)/h\rceil\), \(X=Nh\). Thus \(F\) is supported on \([-X,X]\), \(X=R+O(1)\). Define
\[
 P_N(w)=\int_{-X}^X e^{(\rho-iy)u} F(u)e^{-w(X-u)}\,du,\qquad
 \sup_{\Re w\ge0}|P_N(w)|\le e^{o(N)}.                                \tag{6}
\]
For the bound, \(\int e^{\rho u}|S(u)|du<\infty\) by (5) and evenness. The contribution of \(F-S\) over \([-X,X]\) is at most \(C\eta e^{\rho X}=e^{o(N)}\). This bounds the total variation of the transformed measure as well.

Take \(x=X+(m+\theta)h,\ N/4\le m\le3N/4,\ \theta\in\{0,1/2\}\) with integer \(m\). Each \(x-u\ge X/4\). Insert (4) into \(S*F(x)\). After multiplication by \(e^{\rho x}\), the cut terms equal
\[
      2(-1)^{N+m}\Re\left[
        e^{i\pi\theta}\int_0^b s^{1/2}D(s)P_N(s)e^{-(m+\theta)hs}\,ds\right].
\]
The shifted-line error is at most \(e^{-bX/4+o(N)}\) by (6). Also \(S*S=A*\phi*\phi\) vanishes there and \(F*F=(V*V)*\phi*\phi\ge0\). In \(F*F=2S*F-S*S+E*E\), (3) gives \(e^{\rho x}|E*E(x)|\le e^{-\rho X/4+o(N)}\). Set \(a=e^{-hb}\), \(s(t)=-\log(t)/h\), \(\omega(t)=s(t)^{1/2}/(ht)\). For a fixed \(c_0'>0\) we have
\[
 \begin{split}
 T_m^{(\theta)}&=(-1)^{N+m}\mu_m^{(\theta)}\ge-e^{-c_0'N},\\
 \mu_m^{(\theta)}&=\int_a^1\omega(t)t^m H_N^{(\theta)}(t)\,dt,\\
 H_N^{(\theta)}(t)&=t^\theta\Re\!\left(e^{i\pi\theta}D(s(t))P_N(s(t))\right).
 \end{split}                                                           \tag{7}
\]
Each \(H_N\) is real and bounded by \(e^{o(N)}\) on \([a,1]\). On a small fixed complex neighborhood of any fixed interior point it extends holomorphically with the same bound: extend \(\Re L(s)\) as \((L(s)+\overline{L(\bar s)})/2\) and keep the neighborhood inside \(\Re s>0\).

\textbf{Extraction of small moments.} For \(N/3\le m\le2N/3\), average \(T_j^{(\theta)}\) with binomial weights of order \(l=\lfloor N/8\rfloor\), starting at \(j=m-\lfloor l/2\rfloor\). All indices lie in (7) for large \(N\). Alternating signs insert the factor \(((1-t)/2)^l\) into the integral, so the absolute average is at most \(2^{-l}e^{o(N)}\). Every summand has lower bound \(-e^{-c_0'N}\) and the central weight is at least \(1/(l+1)\). For some fixed \(\gamma>0\),
\[
       |\mu_m^{(\theta)}|\le e^{-\gamma N}\quad (N/3\le m\le 2N/3).     \tag{8}
\]

\textbf{Recovering the transform on a real interval.} For small fixed \(0<\ell<1/32\), put
\[
 f(t)=\tfrac12\log t+\ell\log(1-t),\quad t_*=(1+2\ell)^{-1},\quad H=-f(t_*).
\]
Take \(\ell\) small enough that \(a<t_*<1\) and \(H+\ell\log2<\gamma/2\). The weight \(K_N=e^{NH}t^{\lceil N/2\rceil}(1-t)^{\lceil\ell N\rceil}\) is at most one and is \(O(e^{-cN})\) outside any fixed neighborhood of \(t_*\) by strict concavity.

Fix a disk of radius \(D_0>0\) about \(t_*\) on which each \(H_N^{(\theta)}\) extends with the preceding bound and with real diameter inside \((a,1)\). Take its Taylor polynomial \(Q_N\) of degree \(k=\lfloor\epsilon N\rfloor\). On \(|t-t_*|\le D_0/2\) the error is \(2^{-k}e^{o(N)}\) by Cauchy's bound, choosing the disk with closure inside the analytic neighborhood. The monomial coefficient sum of \(Q_N\) is at most \(C^k e^{o(N)}\) for fixed \(C>1\), by expanding \((t-t_*)^j\). This also bounds its sup norm on \([a,1]\).

Choose \(\epsilon>0\) small enough that the indices in \(t^{\lceil N/2\rceil}(1-t)^{\lceil\ell N\rceil}Q_N\) all lie in (8), and \(H+\ell\log2+\epsilon\log C<\gamma\). Also require \(\epsilon\log C<c/2\) for the decay exponent of \(K_N\) on \(|t-t_*|\ge D_0/2\). The coefficient sum and (8) make \(|\int\omega K_N H_N Q_N|\) exponentially small. Replacing \(Q_N\) by \(H_N\) costs exponentially little on the inner interval by Taylor's estimate and on its complement by the weight bound. For some \(\kappa>0\),
\[
                       \int_a^1 \omega K_N |H_N^{(\theta)}|^2
                         \le e^{-\kappa N}.                            \tag{9}
\]

On a short fixed interval about \(t_*\), \(\omega\) is bounded below and \(K_N\ge c e^{-\kappa N/4}\). Cauchy's estimate gives \(|(H_N^{(\theta)})'|\le e^{o(N)}\) there. Averaging on subintervals of length \(e^{-\kappa N/8}\) gives an exponentially small sup norm on a smaller fixed closed interval with interior. Use a common interval for \(\theta=0,1/2\). Both real and imaginary parts of \(D(s)P_N(s)\) are exponentially small, since \(t^{1/2}\) stays bounded below. Thus for a fixed nondegenerate interval \(J\subset(0,b)\),
\[
                    \sup_J |P_N|\le e^{-c_1N}\quad(c_1>0).             \tag{10}
\]

\textbf{Propagation and the interior Gaussian test.} For \(z\) in the right half-plane use
\[
       B(z)=\int_J\log\left|\frac{z+t}{z-t}\right|\,dt .
\]
This is positive and continuous, harmonic off \(J\), zero at the imaginary axis and tends to zero at infinity, by local integrability of the logarithm and \(|z+t|^2-|z-t|^2=4t\Re z\). The subharmonic maximum principle on the slit half-plane applied to (6) and (10) gives \(\log|P_N(z)|\le o(N)-c_1 N B(z)/\max_J B\) (choose a nonnegative \(o(N)\) majorant in (6)). In particular, now measuring the exponent in units \(X=Nh\),
\[
                   \sup_{|t|\le3}|P_N(1+it)|\le e^{-c_2 X},\quad c_2>0. \tag{11}
\]

Write \(q_X(v)=e^{(\rho-iy)(X-v)}F(X-v)\) on \([0,2X]\), zero elsewhere. Its Laplace transform is \(P_N\) and \(\|q_X\|_1\le e^{o(X)}\). For \(0<\lambda<1/4\) pair \(q_X\) with the Gaussian probability density of mean \(\lambda X\) and variance \(\lambda X\), denoting the result by \(I_X\). Gaussian inversion on \(\Re z=1\) gives
\[
 I_X=\frac1{2\pi}\int_{\mathbb R}P_N(1+it)\,
     \exp\!\left((1+it)\lambda X+\frac{\lambda X}{2}(1+it)^2\right)dt .
\]
One may evaluate the Gaussian integral first for each \(v\), with absolute convergence. For \(|t|\le3\) the exponential is bounded by \(e^{3\lambda X/2}\); for \(|t|>3\) the integral of its modulus is \(O(e^{-3\lambda X})\). Choose \(3\lambda/2<c_2\). Equations (6) and (11) make \(I_X\) exponentially small.

Restrict the pairing to \(|v-\lambda X|\le\lambda X/2\), where \(p=X-v\) is a positive fraction of \(X\). The omitted part is exponentially small by \(\|q_X\|_1\le e^{o(X)}\). Equation (3) bounds \(e^{\rho p}|F-S|(p)\le e^{-\rho\lambda X/2+o(X)}\). Formula (5) now gives
\[
  q_X(v)=p^{-3/2}\left(c_\phi+\bar c_\phi e^{-2iyp}\right)
                +O(X^{-5/2})+O(e^{-\rho\lambda X/2+o(X)}).
\]
Replacing \(p^{-3/2}\) by \(((1-\lambda)X)^{-3/2}\) costs \(O(X^{-2})\) in the pairing, by the derivative bound \(O(X^{-5/2})\) and the first absolute centered Gaussian moment \(O(\sqrt X)\). The oscillatory Gaussian average has modulus \(e^{-2y^2\lambda X}\) over the line; restriction costs exponentially little. We obtain
\[
                    I_X=c_\phi((1-\lambda)X)^{-3/2}+O(X^{-2}),
\]
contradicting exponential smallness. If no \(d,R_0\) worked in (1), choosing \(d\downarrow0\) and radii tending to infinity would produce just such a sequence. This proves (1).

Binomial averaging and interval propagation are adapted from the two-cell theorem in MathLab's fixed-profile paper. The two phase samples, local Taylor localization for a continuous cut density and interior Gaussian recovery replace the lattice coefficient argument. The ramp tail and real-branch recovery are the phase-eight inputs. Definitions and normalized cost stability are from \href{https://doi.org/10.5281/zenodo.24326518}{Akwei and Williams, v05}.

\subsection{A simple Fourier zero forces a positive exterior first moment}\label{pf-complex-zero-moment}

Let \(A\) be the ramp autocorrelation. Its Fourier transform has a simple zero \(z_0=y+i\rho\), \(\rho>1\). Let \(V\) be any even integrable window supported in \([-R,R]\), \(B=V*V\). Define
\[
          e=\int_{-1}^1 |B-A|,\qquad
          T_{\rm abs}=\int_1^\infty x|B(x)|\,dx .
\]
There are constants \(a,c>0,\ e_0>0,\ R_0<\infty\), depending only on \(A\), such that
\[
 T_{\rm abs}\ \ge\ c(1+Re)\exp[-2\rho R-aRe],
                            \qquad R\ge R_0,\quad 0\le e\le e_0 .       \tag{1}
\]
In particular \(T_{\rm abs}\gg_C e^{-2\rho R}\) when \(Re\le C\). Along every sequence with \(e\to0,\ R\to\infty\) the exponential decay rate of the tail moment has upper limit at most \(2\rho\). For a nonnegative square, \(T_{\rm abs}\) is exactly the cost-relevant moment \(T\). No energy or mass normalization enters the proof. \href{https://github.com/F1Justin/MathLab/blob/48457ced4426d5b3e2db0fe31da29bab92d1e0c2/research/phase-eight/wt/ramp-root.md}{The simple ramp Fourier zero and its conventions}

Choose \(\delta_0>0\) so that \(z_0\) is the only zero of \(\widehat A\) in its closed \(\delta_0\)-disk and \(|\widehat A(z)|\ge m|z-z_0|\) there for some \(m>0\). This follows by dividing by \(z-z_0\) and shrinking the disk. On the circle of radius \(0<\delta\le\delta_0\), write \(Y=\rho+\delta\). The interior error costs at most \(e^Y e\). On the complement use the evenness of \(B\), the support bound \(2R\), and monotonicity of \(x\mapsto e^{Yx}/x\) for \(x\ge1\) since \(Y>1\). For \(2R\ge1\),
\[
 |\widehat B(z)-\widehat A(z)|
 \ \le\ e^Y e+2\int_1^{2R}e^{Yx}|B(x)|\,dx
 \ \le\ e^Y e+\frac{e^{2RY}}{R}T_{\rm abs}.                           \tag{2}
\]
The left side cannot be strictly smaller than \(m\delta\) all around the circle. Otherwise Rouché's theorem would give precisely one zero of \(\widehat B\) inside, counted with multiplicity. Compact support gives the entire identity \(\widehat B=(\widehat V)^2\), whose isolated zeros have even multiplicity. If \(\widehat V\) were identically zero the strict circle comparison would already be impossible. Therefore
\[
        T_{\rm abs}\ge R e^{-2R(\rho+\delta)}
                    \big(m\delta-e^{\rho+\delta_0}e\big).
\]
Take \(\delta=2e^{\rho+\delta_0}e/m+1/R\). For small enough \(e_0\) and large enough \(R_0\) this is an allowed circle, and the expression in parentheses is at least \(m\delta/2\). This proves (1). Using any fixed circle also shows \(T_{\rm abs}>0\) whenever the interior error is sufficiently small, at every compact radius. The estimate gives the \(\log^+(1/T)\) term in the \hyperref[pf-prescribed-tail-radius]{sharp simultaneous radius law (\S\ref*{pf-prescribed-tail-radius})}.

\subsection{\texorpdfstring{An exterior moment at exponent \(2\rho\) exceeds every polynomial prefactor}{An exterior moment at exponent 2\textbackslash rho exceeds every polynomial prefactor}}\label{pf-superpolynomial-moment}

Let \(A\) be the ramp autocorrelation, and let \(z_0=y+i\rho\) be one of its simple upper-half-plane Fourier zeros. Take an even integrable window \(V\) supported in \([-R,R]\), put \(B=V*V\), and set
\[
 e_B=\int_{-1}^1|B-A|,\qquad T_B=\int_1^{2R}x|B(x)|\,dx,
 \qquad C_B(z)=\int_{-1}^1 B(x)e^{-izx}\,dx .
\]
We use \(R\ge1\). There is \(e_*>0\) such that for every \(e_B\le e_*\) the function \(C_B\) has a unique zero \(\zeta_B\) in a fixed disk about \(z_0\). This zero is simple and \(|\zeta_B-z_0|\le C e_B\).

\textbf{Theorem.} For every fixed real \(m\ge0\),
\[
 \inf_{V:\,e_B\le e_*}
   \frac{T_B\exp(2R\operatorname{Im}\zeta_B)}{R^m}
     \longrightarrow\infty\qquad(R\to\infty).                       \tag{1}
\]
In particular, along any sequence with \(R e_B=O(\log R)\) one has
\[
       \frac{T_B e^{2\rho R}}{R^m}\longrightarrow\infty
                  \quad\text{for every fixed }m\ge0.                  \tag{2}
\]
The sign of \(B\), its energy and its mass normalization are unrestricted. For WT windows with nonnegative autocorrelation the moment here is exactly the one in the cost identity. \hyperref[pf-ramp-root]{Fourier convention and ramp zero (\S\ref*{pf-ramp-root})} · \hyperref[pf-complex-zero-moment]{Finite-radius circle bound (\S\ref*{pf-complex-zero-moment})}

\textbf{The central zero.} Write \(\widehat A(z)=(z-z_0)h(z)\) and take a small closed disk on which \(|h|\) and \(|\widehat A'|\) have positive lower bounds and \(\operatorname{Im}z>\rho/2\). On this disk the function \(C_B-\widehat A\) and its first two derivatives have supremum \(O(e_B)\), since the defining difference is supported on \([-1,1]\). For a fixed sufficiently small \(e_*\), Rouché's theorem on the boundary gives the unique simple zero, and \(|h(\zeta_B)(\zeta_B-z_0)|=O(e_B)\) gives its displacement. The numbers \(C_B'(\zeta_B)\) are bounded in modulus above and away from zero. The uniform first two derivative bounds also hold on a fixed neighborhood of the possible central zeros, on shrinking \(e_*\) if needed.

\textbf{Exterior transform on the scale \(1/R\).} Suppose (1) fails. There is a sequence \(R\to\infty\) with \(e_B\le e_*\) and
\[
    M_R=T_B e^{2R\rho_R}\le K R^m,
           \qquad \zeta_R=\zeta_B,\quad \rho_R=\operatorname{Im}\zeta_R.
\]
Pass to a subsequence with \(a_R=C_B'(\zeta_R)\to a\ne0\). The scaled entire function \(S_R(w)=R\widehat B(\zeta_R+w/R)\) is a square up to a nonzero scalar. We obtain, for an integer \(d>m\) and polynomials of degree at most \(d\),
\[
       S_R(w)=a_Rw+e^{-2iw}P_R(w)+o(1),\qquad
       |[w^j]P_R|\le C_j R^{m-j}.                                   \tag{3}
\]
For every fixed \(D,L>0\) the remainder tends uniformly to zero on \(|\operatorname{Re} w|\le L\), \(-D\log R-L\le\operatorname{Im} w\le L\).

To prove (3), the central part contributes \(a_Rw+O(|w|^2/R)\) by Taylor's formula at its zero. The negative exterior interval has contribution \(O(RT_B)\), uniformly in the prescribed rectangle, because \(\operatorname{Im}(\zeta_R+w/R)>0\) for all large \(R\), and evenness bounds its unweighted absolute mass by \(T_B\). This is exponentially small. On \(1\le x\le2R\) push the complex measure \(R e^{-i\zeta_R x}B(x)\,dx\) forward by \(s=2R-x\), calling the result \(\mu_R\). The positive exterior contribution is
\[
             e^{-2iw}\int e^{iws/R}\,d\mu_R(s).
\]
Fix \(j\ge0\). On the rectangle, for all sufficiently large \(R\), \(|w|/R<\rho/4\). The weighted moment satisfies
\[
 \int s^j e^{|w|s/R}\,d|\mu_R|(s)
 \le M_R\sup_{0\le s\le2R-1}\frac{R s^j}{2R-s}e^{-\rho s/4}
 \le C_j M_R.
\]
For \(s\le R\) the denominator is at least \(R\). For \(s\ge R\) it is at least one, and the exponential absorbs \(R s^j\). Expanding the last exponential integral through degree \(d\) thus gives coefficients as in (3) and a remainder \(O(M_R(|w|/R)^{d+1})\). The factor \(|e^{-2iw}|\) is bounded by \(e^{2L}\) throughout the rectangle, proving (3).

\textbf{An elementary zero lemma.} If \(U,Q\) are nonzero polynomials and \(\lambda\ne0\), the entire function \(U(w)+Q(w)e^{\lambda w}\) has a simple zero. Indeed it has zeros of arbitrarily large modulus. Near \(w_k=2\pi i k/\lambda\) take the disk of radius \(J\log k\), for a sufficiently large fixed \(J\). For large \(k\) this disk avoids the finitely many zeros and poles of \(-U/Q\). Choose its logarithm \(\ell_k\) with imaginary part at the center in \([-\pi,\pi]\). At the center \(|\ell_k(w_k)|=O(\log k)\) with leading coefficient independent of \(J\), and on the disk \(|\ell_k'|=O(1/k)\) by the logarithmic derivative of a rational function. Therefore \(w\mapsto w_k+\ell_k(w)/\lambda\) is a contraction of the closed disk into itself. Its fixed point satisfies \(e^{\lambda w}=-U(w)/Q(w)\). At a multiple zero outside \(UQ=0\) the polynomial \(U'Q-UQ'-\lambda UQ\) must vanish. It is nonzero since the last term has strictly higher degree than the first two. Only finitely many of the arbitrarily large zeros can be multiple.

\textbf{Bounded coefficients.} If the \(P_R\) have a bounded subsequence in the space of degree-\(d\) polynomials, take \(P_R\to P\) there. On compact sets (3) tends to \(aw+e^{-2iw}P(w)\). This has a simple zero by the lemma if \(P\ne0\), and by \(a\ne0\) if \(P=0\). A small fixed circle about that zero has exactly one zero of \(S_R\) inside for all large \(R\), by Rouché. The identity \(\widehat B=(\widehat V)^2\) excludes that zero count.

\textbf{Diverging coefficients.} Take a remaining subsequence with \(\|P_R\|_{|w|\le1}\to\infty\). There is a number \(s_R\ge0\) satisfying
\[
     e^{-2s_R}\|P_R(\cdot-is_R)\|_{|w|\le1}=1+s_R,
        \qquad s_R\to\infty,\quad s_R\le D\log R                    \tag{4}
\]
for a fixed \(D>m/2\). At \(s=0\) the left side exceeds one. At \(s=D\log R\) it is \(O(R^{m-2D}(1+D\log R)^d)=o(1)\) by (3). Continuity gives a solution. On every bounded \(s\) interval translation and its inverse are uniformly bounded linear operators on the finite-dimensional polynomial space, so every such solution tends to infinity.

The polynomials \(Q_R(w)=e^{-2s_R}P_R(w-is_R)/(1+s_R)\) have unit norm on the disk, hence converge along a subsequence to a nonzero \(Q\). For each fixed compact set, the uniformity in (3) at the shifted arguments gives
\[
       \frac{S_R(w-is_R)}{1+s_R}\longrightarrow -ia+Q(w)e^{-2iw}.
\]
The lemma again gives a simple zero and Rouché again rules out this limit of squares. This exhausts the possibilities and proves (1).

Finally \(\rho_R\le\rho+C e_B\). In (1) choose a polynomial power larger than \(m+2C\sup_R(Re_B/\log R)\) along a sequence as in (2). This absorbs the displacement and proves (2). In this regime, whenever \(T_B\to0\), \((2\rho R-\log(1/T_B))/\log R\to+\infty\). A separate \hyperref[pf-band-limited-moment]{band-limited argument (\S\ref*{pf-band-limited-moment})} obtains the stronger exponential constant \(\rho\) whenever \(e_B\to0\), and a matching polynomial factor for the signed relaxation when \(e_B\) decreases exponentially.

\subsection{A stretched-exponential correction to the WT exterior-moment lower bound}\label{pf-stretched-moment}

Use \(B=V*V\), \(e_B\), \(T_B\), \(\zeta_B\) and the fixed small threshold \(e_*\) of the \hyperref[pf-superpolynomial-moment]{central-zero theorem (\S\ref*{pf-superpolynomial-moment})}. There are constants \(c>0\) and \(R_0<\infty\), depending only on the target ramp, such that every even integrable window supported in \([-R,R]\) with \(R\ge R_0\) and \(e_B\le e_*\) satisfies
\[
 T_B\ \ge\ \exp\left(-2R\operatorname{Im}\zeta_B
                         +c\frac{R^{1/4}}{\sqrt{\log R}}\right).       \tag{1}
\]
Since \(|\zeta_B-z_0|\le C e_B\), one may replace the first exponent by \(-2\rho R-C R e_B\). Thus the positive correction persists with order \(R^{1/4}/\sqrt{\log R}\) whenever \(R e_B=o(R^{1/4}/\sqrt{\log R})\). All estimates below hold for signed \(B\) with the absolute exterior moment.

\textbf{Uniform truncation bound for the tilted exterior transform.} Set \(\rho_R=\operatorname{Im}\zeta_B\), \(a_R=C_B'(\zeta_B)\), \(M=T_B e^{2\rho_R R}\), \(S(v)=R\widehat B(\zeta_B+v/R)\). There are \(a_*,a^*>0\) with \(a_*\le |a_R|\le a^*\), uniformly over all the windows under consideration. For every integer \(d\ge1\) the exterior Taylor polynomial \(P\) of degree at most \(d\) from the central-zero proof satisfies, whenever \(|v|\le c_1R\) for a fixed sufficiently small \(c_1\),
\[
\begin{split}
 |[v^j]P|&\le C M(C_1/R)^j,\\
 |S(v)-a_R v-e^{-2iv}P(v)|
 &\le C |v|^2/R+RT_B+C M e^{2\operatorname{Im}v}(C_1 |v|/R)^{d+1}. 
\end{split} \tag{2}
\]
The constants are independent of \(d\). Indeed for \(s=2R-x\), \(1\le x\le2R\), one has
\[
 \sup_{0\le s\le2R-1}\frac{R}{2R-s} e^{-\rho s/8}\le C,
 \qquad s^j e^{-\rho s/8}\le j!(8/\rho)^j.
\]
The first bound follows from \(2R-s\ge R\) up to \(s=R\) and exponential decay afterwards. Together they give \(\int s^j e^{|v|s/R}d|\mu_R|(s)\le C M j!(8/\rho)^j\) for the tilted measure of the linked proof, since \(\rho_R\ge\rho/2\) and \(c_1\le\rho/4\). Taylor's remainder divided by \((d+1)!\) gives (2). The negative exterior interval costs at most \(RT_B\), and Taylor's formula at the central zero costs \(C|v|^2/R\).

Choose a fixed sufficiently small \(\kappa>0\), to be specified by constant inequalities below, and put
\[
 d=\left\lfloor \frac{\kappa R^{1/4}}{\sqrt{\log R}}\right\rfloor,
 \qquad W=1000d^2\log(d+2),\qquad J=20d\log(d+2).
\]
Suppose \(M\le e^d\). Then \(RT_B\le R\exp(d-\rho R)=o(1)\). With \(b_0=\min(1/2,a_*/(8\exp(1)))\), first consider \(\|P\|_{|v|\le1}<b_0\). On \(|v|=1/2\), the exponential polynomial perturbation of \(a_R v\) is at most \(e b_0\). All errors in (2) there are \(o(1)\), so Rouché would give one zero of the square \(S\). We may therefore take \(\|P\|\ge b_0\).

If \(b_0\le\|P\|\le1\), set \(s=0\). If \(\|P\|>1\), choose \(s\in[0,d]\) with \(e^{-2s}\|P(\cdot-is)\|_{|v|\le1}=1+s\). Such a point exists since the left side at \(s=d\) is at most \(2C M e^{-2d}=o(1)\) by the coefficient bound in (2) and \(C_1(d+1)/R<1/2\). Write
\[
 U(w)=a_R(w-is)/(1+s),\qquad Q(w)=e^{-2s}P(w-is)/(1+s),
 \qquad H(w)=U(w)+Q(w)e^{-2iw}.
\]
In both cases \(b_0\le\|Q\|_{|w|\le1}\le1\). The corresponding exact function is \(S(w-is)/(1+s)\) and has only even-multiplicity zeros.

\textbf{A uniformly isolated simple zero of \(H\).} There is a \(t\in\pi\mathbb Z\cap[W,2W]\) at distance at least \(2J\) from every zero of \(Q\). Each of its at most \(d\) roots removes at most \(4J/\pi+2\) candidates, while the interval contains at least \(W/\pi-1\) candidates. On \(|w-t|\le J\) choose an analytic logarithm \(\ell(w)=\log(-U(w)/Q(w))\) whose imaginary part at \(t\) is in \([-\pi,\pi]\). Throughout the disk
\[
     |\ell'(w)|\le 1/(W-J)+d/J\le1/5
\]
for large \(d\), by the logarithmic derivatives of the two polynomials.

We record bounds on the value of this logarithm. Cauchy's coefficient bound gives \(|Q(t)|\le(d+1)(2W)^d\). Choose \(z\) in the unit disk with \(|Q(z)|\ge b_0\). Comparing factors at \(t\) and \(z\) gives \(|Q(t)|\ge b_0(5W)^{-d}\). A root \(\xi\) with \(|\xi|\le4W\) gives a ratio at least \(1/(5W)\) by separation. A root farther than \(4W\) gives a ratio at least \(1/3\). Also \(a_*/\sqrt2\le |U(t)|\le a^*(2W+1)\), directly from \(t\ge1\). Since \(\log(5W)=(2+o(1))\log d\), it follows that \(|\ell(t)|\le 6d\log(d+2)\) for large \(d\), uniformly in \(Q\) and \(s\). The map \(w\mapsto t+i\ell(w)/2\) sends the closed disk of radius \(J\) into the disk of radius \(J/2\) and is a contraction there. Its fixed point \(w_*\) solves \(e^{-2iw_*}=-U(w_*)/Q(w_*)\) because \(t\in\pi\mathbb Z\).

Fix \(h=1/8\). At \(w=w_*+u\), \(|u|\le h\), write
\[
       H(w)=U(w)\big[1-\exp(-2iu-\ell(w)+\ell(w_*))\big].
\]
The exponent inside the brackets has modulus between \((2-1/5)|u|\) and \((2+1/5)|u|<1/2\). Hence \(w_*\) is the only zero in this disk and is simple. On its boundary \(|H|\ge c_2>0\) uniformly, since \(|1-e^v|\ge|v|/2\) for \(|v|\le1/2\) and \(|U(w)|\ge a_*(W-J)/(1+d)\ge a_*/2\) for large \(d\).

The exponential factor on this particular boundary has a better bound than on the full radius-\(J\) disk. At \(w_*\), the factor comparison for \(Q(t)\) still gives \(|Q(w_*)|\ge b_0(5W)^{-d}\): every root of modulus at most \(4W\) is still at distance at least \(J\) and all farther roots give ratios at least \(1/3\). Therefore on \(|w-w_*|=h\),
\[
 e^{2\operatorname{Im}(w-is)}
       \le e^{2h}|U(w_*)/Q(w_*)|\le C W(5W)^d .                     \tag{3}
\]

\textbf{Comparison with the square.} On this circle \(|w-is|\le3W\) for large \(R\) and \(W/R\to0\). Applying (2) and (3) and dividing by \(1+s\ge1\) bounds the difference between \(H\) and the exact square up to normalization by
\[
       C_2 W^2/R+RT_B+C_3 M(C_4 W^2/R)^{d+1}.                       \tag{4}
\]
There is an absolute \(C_5\) with \(W^2/R\le C_5\kappa^4\) for all large \(R\), by the choices of \(W,d\). Fix \(\kappa\) so that \(C_2 C_5\kappa^4<c_2/3\) and \(C_4 C_5\kappa^4<e^{-3}\). Under \(M\le e^d\) the other two summands in (4) tend to zero. Rouché would again count exactly one zero of an entire square. This contradiction gives \(M>e^d\) for all sufficiently large \(R\), proving (1) with any \(c<\kappa\).

The correction in (1) quantifies the local simple-zero obstruction. The global \hyperref[pf-band-limited-moment]{band-limited argument (\S\ref*{pf-band-limited-moment})} obtains exponent \(\rho\) for vanishing interior errors and the sharp polynomial factor in the signed relaxation for exponential interior errors. The corresponding optimality question under the full WT covers remains open.

\subsection{\texorpdfstring{The exterior moment detects the first ramp singularity at height \(\rho\)}{The exterior moment detects the first ramp singularity at height \textbackslash rho}}\label{pf-band-limited-moment}

Let \(V\) be real, even and integrable, supported in \([-R,R]\), and put \(B=V*V\). The ramp autocorrelation \(A\) is supported in \([-1,1]\). Use
\[
 e=\int_{-1}^1|B-A|,\qquad T=\int_1^{2R}x|B(x)|\,dx .
\]
The first two upper-half-plane zeros of \(\widehat A\) are simple at \(\pm y+i\rho\), \(y>0\), with a positive gap to the next height. On any bounded horizontal strip, \(\widehat A(z)=4/z^2+O(|\operatorname{Re}z|^{-3})\) as \(|\operatorname{Re}z|\to\infty\). On the real line it is strictly positive. These are the \hyperref[pf-ramp-root]{phase-eight ramp Fourier estimates (\S\ref*{pf-ramp-root})}. The Fourier transform uses \(e^{-izx}\).

A frequency cutoff formed by repeated compact box convolutions gives the uniform bound \(T\ge c R^{-1/2}e^{-\rho R-C R\sqrt e}\). It recovers the sharp polynomial factor whenever \(R^2e\) stays bounded. \hyperref[pf-adaptive-band-moment]{Adaptive frequency estimate (\S\ref*{pf-adaptive-band-moment})}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For every \(d>0\) there exist \(e_d>0\) and \(R_d\) such that \(e\le e_d\) and \(R\ge R_d\) imply \(T\ge e^{-(\rho+d)R}\). In particular every sequence with \(e\to0\) and \(R\to\infty\) satisfies \(\limsup(-\log T)/R\le\rho\).
\item
  For each fixed \(\kappa>0\) there exist \(c_\kappa>0,R_\kappa\) such that
  \[
         e\le e^{-\kappa R},\quad R\ge R_\kappa
         \quad\Longrightarrow\quad T\ge c_\kappa R^{-1/2} e^{-\rho R}.             \tag{1}
  \]
  The phase-eight hard cutoff, with mass normalization, satisfies \(e=O(e^{-\rho R}R^{-3/2})\) and \(T=O(e^{-\rho R}R^{-1/2})\). Thus (1) has the optimal polynomial and exponential factors in the signed-autocorrelation relaxation, for every \(0<\kappa\le\rho\).
\item
  Every normalized complete single-even WT witness of window support radius \(R\) and product excess \(\Delta\) satisfies
  \[
                       \Delta\ge c R^{-1/2}e^{-\rho R}\qquad(R\ge R_0).              \tag{2}
  \]
  This includes random and asymmetric tables. For the declared width \(v\) in this normalization, \(\liminf_{\Delta\to0}v/\log(1/\Delta)\ge2/\rho\).
\end{enumerate}

\subsubsection{A fixed real frequency interval}\label{a-fixed-real-frequency-interval}

Fix a height \(h>\rho\) below the next zero height. Take \(d\) small, \(k=1+\lambda>1\) with \(k\rho<\rho+d/4\), and then \(\sigma>0\) and \(M>3y+2\) so that
\[
       2\sigma h<k,\qquad \lambda^2/(4\sigma)>\rho+2d,
                    \qquad \sigma M^2>\rho+2d .
\]
Larger \(d\) follows from a smaller one. Write \(C(z)=\int_{-1}^1 B(x)e^{-izx}\,dx\). On the fixed strip \(0\le\operatorname{Im}z\le h\), \(|C-\widehat A|\le e^h e\). For \(e\le e_d\) sufficiently small, Rouché's theorem and the positive minimum of \(|\widehat A|\) off two disjoint small disks imply that the only zeros of \(C\) in the rectangle \([y-M-1,y+M+1]+i[0,h]\) are a simple pair \(\pm u+iv\). Here \(|u-y|+|v-\rho|=O(e)\), by division by the corresponding simple zero factor of \(\widehat A\). The symmetry follows from the real, even central density. On the real base of the rectangle \(C\) is positive, with a uniform positive lower bound. Let \(g=\sqrt C\) be the positive real branch, continued up the rectangle with two vertical slits from its zeros to the top. It has a uniform upper bound there since \(|g|=\sqrt{|C|}\).

It is enough to treat small \(T\); throughout this proof the case \(T\ge t_d\) for any fixed \(t_d>0\) follows by increasing \(R_d\). On the real interval \(I=[u-M,u+M]\) one has \(|\widehat V^2-C|\le2T\), so there is a single sign \(s\in\{1,-1\}\) with \(\sup_I|s\widehat V-g|\le C_M T\). On the whole real line \(|\widehat V|\le\sqrt{\|B\|_1}\le C\). The entire function \(e^{iRz}\widehat V(z)\) is bounded on the upper half-plane by \(\|V\|_1\), and its boundary modulus is at most \(C\). The maximum principle for bounded holomorphic functions on a half-plane therefore gives the uniform estimate \(|\widehat V(x+ib)|\le C e^{Rb}\) for every \(b\ge0\).

Pair \(g\) on \(I\) with \(D_R(z)=\exp(ikRz-\sigma R(z-u)^2)\). On extending \(\widehat V D_R\) to the full real line one loses \(O(R^{-1/2}e^{-\sigma M^2R})\). Moving that full-line integral to height \(\lambda/(2\sigma)\) costs at most \(C R^{-1/2}e^{-\lambda^2 R/(4\sigma)}\), by the preceding entire-function bound and Gaussian integration. Consequently
\[
  \left|\int_I g(x)D_R(x)\,dx\right|
   \le C_M R^{-1/2}\big(T+e^{-\sigma M^2 R}+e^{-\lambda^2 R/(4\sigma)}\big).       \tag{3}
\]

Set \(l(b)=kb-\sigma b^2\), strictly increasing on \([0,h]\). On the upward contour deformation the top contributes \(O(e^{-l(h)R})\) and the two sides contribute \(O(e^{-\sigma M^2R})\). The jump of \(g\) along \(z=u+i(v+t)\) is \(d_B t^{1/2}+O(t^{3/2})\) near \(t=0\), with \(0<c\le |d_B|\le C\) uniformly. In fact \(C(z)/(z-u-iv)\) has bounded derivative and modulus bounded away from zero on a fixed disk about that root, by the integral derivative bounds for \(C-\widehat A\) and the separation of the two simple zeros. The same estimates apply at the other root. Along the first slit the test is exactly \(e^{ikRu}e^{-R l(v+t)}\). On a short fixed segment,
\[
 \int_0^{h-v} t^{1/2} e^{-R(l(v+t)-l(v))}\,dt
       =R^{-3/2}\big(\Gamma(3/2)/(k-2\sigma v)^{3/2}+O(1/R)\big).
\]
For this identity the substitution \(s=l(v+t)-l(v)\) has a uniformly smooth inverse with derivative bounded above and away from zero. The slit beyond the short segment contributes exponentially less. The slit at \(-u+iv\) carries the additional Gaussian modulus factor \(e^{-4\sigma u^2R}\). Since \(l(h)-l(v)\) has a uniform positive lower bound and \(l(v)<\rho+d/2\), the left side of (3) is at least \(cR^{-3/2}e^{-l(v)R}\) for every sufficiently large \(R\). Comparison in (3) proves assertion 1.

\subsubsection{A compact test and an expanding frequency interval}\label{a-compact-test-and-an-expanding-frequency-interval}

For (1) it suffices to consider \(T\le R^{-1/2}e^{-\rho R}\). Fix \(b\in(0,\rho/h)\) and take \(R\) large with \(bR>1\). Enlarge the central transform to
\[
                C_R(z)=\int_{-bR}^{bR}B(x)e^{-izx}\,dx .
\]
On \(0\le\operatorname{Im}z\le h\) one has \(\left|C_R-\widehat A\right|\le e^h e+2e^{hbR}T\le C e^{-aR}\) for some \(a=a(\kappa,h,b)>0\). On fixed neighborhoods of the two ramp zeros the first two derivatives satisfy exponentially small bounds after decreasing \(a\), because differentiating the exterior integral costs at most \((bR)^2\). Let \(M=e^{aR/4}\), decreasing \(a\) once for all such estimates. On the rectangle \([-M,M]+i[0,h]\) the complement of two fixed zero disks satisfies \(|\widehat A(z)|\ge c(1+|\operatorname{Re}z|)^{-2}\). Thus the central transform has exactly the two simple zeros \(z_R=u+iv,\ -\overline{z_R}=-u+iv\), with \(|u-y|+|v-\rho|\le C e^{-aR}\). Its positive real root \(g_R\) is analytic on the same rectangle with the two upper slits, and \(|g_R|\le C\). For a consistent sign on the real base,
\[
 |s\widehat V(x)-g_R(x)|\le C(1+|x|)\frac{T}{bR},
       \qquad |x|\le M .                                                       \tag{4}
\]
Indeed the real difference of squares is at most \(2T/(bR)\), and \(g_R(x)\ge c(1+|x|)^{-1}\). The latter bound and the exponentially smaller difference of squares prevent \(\widehat V\) changing sign on the interval.

Choose a fixed nonnegative smooth probability density \(\psi\) supported in \([-b_0,b_0]\) with \(b_0\) small enough that \(\widehat\psi\) is bounded away from zero near both ramp zeros. Use the multiplier \(m_R(z)=(z+\overline {z_R})\widehat\psi(z)\). Its inverse Fourier transform is supported in \([-b_0,b_0]\), and on \(0\le\operatorname{Im}z\le h\) its absolute value is \(O_N((1+|\operatorname{Re}z|)^{-N})\) for every fixed \(N\), uniformly in \(R\), by repeated integration by parts. Take \(t=R+b_0+1\). Then \(\int_{\mathbb R}\widehat V(x)m_R(x)e^{itx}\,dx=0\) by convolution support and Fourier inversion. The real bound on \(\widehat V\), (4), and an absolutely integrable \((1+|x|)m_R(x)\) imply
\[
          \left|\int_{-M}^M g_R(x)m_R(x)e^{itx}\,dx\right|
                      \le C T/R+C_N M^{-N}.                              \tag{5}
\]

Move this integral to height \(h\). The horizontal and vertical parts are \(O(e^{-ht}+C_N M^{-N})\), using the multiplier decay. The jump at \(z_R\) times \(m_R\) is \(d_R s^{1/2}+O(s^{3/2})\) on a short initial segment \(z=z_R+is\), with constants uniform and \(|d_R|\ge c>0\), since \(|m_R(z_R)|=2u|\widehat\psi(z_R)|\). Its contribution has magnitude at least \(c e^{-vt}t^{-3/2}\) by the Gamma integral, with error \(O(e^{-vt}t^{-5/2})\). The other slit contributes \(O(e^{-vt}t^{-5/2})\) because \(m_R(-\overline{z_R})=0\). The two remaining slit segments are exponentially smaller by their fixed greater height. Choose a fixed \(N\) with \(Na/4>h\). Since \(|v-\rho|R=o(1)\), the left side of (5) is at least \(c e^{-\rho R}R^{-3/2}\). This proves (1). The mass-normalized signed hard cutoff has total autocorrelation error \(O(e^{-\rho R}R^{-3/2})\) by the phase-eight upper bound. Its support gives \(T\le 2R\|B-A\|_1\), proving the stated sharpness.

For (2), small product excess gives \(e\le55\sqrt\Delta\) by normalized WT stability and \(T\le3\Delta/4\) by the \hyperref[pf-moment-cost]{exterior first-moment slack bound (\S\ref*{pf-moment-cost})}. If \(\Delta>R^{-1/2}e^{-\rho R}\) the cost estimate holds immediately. Otherwise \(e\le e^{-\rho R/3}\) for all sufficiently large \(R\), so (1) with \(\kappa=\rho/3\) yields (2). A bounded window radius precludes vanishing cost by (2) at any larger fixed radius; the support radius is at most the normalized declared half-width. Taking logarithms proves the width consequence. The optimal rate in the subclass with nonnegative \(B\) and full covers remains open.

\subsection{A uniform exterior moment bound with the interior error as a parameter}\label{pf-adaptive-band-moment}

In the notation of the \hyperref[pf-band-limited-moment]{fixed-band and compact-test estimates (\S\ref*{pf-band-limited-moment})}, there exist \(c,C,e_0>0\) and \(R_0<\infty\) such that for every real even integrable window of support radius \(R\ge R_0\),
\[
 e=\int_{-1}^1|B-A|\le e_0
 \quad\Longrightarrow\quad
 \int_1^{2R}x|B(x)|\,dx\ \ge\ cR^{-1/2}\exp(-\rho R-C R\sqrt e).             \tag{1}
\]
In particular the sharp absolute-moment scale \(R^{-1/2}e^{-\rho R}\) is forced whenever \(R^2e\) stays bounded. For the signed relaxation the phase-eight hard cutoff attains that scale. For every complete normalized WT witness the same lower scale holds for its cost, by the stability and slack bounds in the linked proof.

When \(B\ge0\), positivity of the compact averaging filter gives the stronger exponential estimate \(T\ge e^{-(\rho-d)R}\) for all sufficiently small fixed interior error, with an existential \(d>0\). \hyperref[pf-strict-exterior-loss]{Strict exterior loss (\S\ref*{pf-strict-exterior-loss})}

Write \(T\) for the moment on the left. It suffices to assume \(T\le R^{-1/2}e^{-\rho R}\). Fix \(h>\rho\) below the next Fourier zero height and \(b\in(0,\rho/h)\). On \(0\le\operatorname{Im}z\le h\) the transform \(C_R(z)=\int_{-bR}^{bR}B(x)e^{-izx}\,dx\) satisfies
\[
 |C_R-\widehat A|\le e^h e+2e^{hbR}T\le C\xi,\qquad
                   \xi=e+e^{-aR},
\]
with \(0<a<\rho-hb\). On the fixed disks near the nearest two zeros, its first two derivative differences are also \(O(\xi)\), since the exterior derivatives cost at most \((bR)^2\). For a sufficiently small fixed \(c_0>0\) take \(M=c_0/\sqrt\xi\); by decreasing \(e_0\) and increasing \(R_0\), \(M\) exceeds any required fixed constant. The ramp bound \(|\widehat A(z)|\ge c_1(1+|\operatorname{Re}z|)^{-2}\) off the two disks gives exactly two zeros of \(C_R\) on \([-M,M]+i[0,h]\) at \(z_R=u+iv\) and \(-\overline {z_R}=-u+iv\). Both are simple, \(|u-y|+|v-\rho|\le C\xi\), and square-root jumps have uniformly nonzero leading coefficients. On the real base the positive branch \(g_R=\sqrt{C_R}\) satisfies \(g_R(x)\ge c(1+|x|)^{-1}\). The absolute real difference of squares is \(\le 2T/(bR)=o(e^{-aR})\). Hence a single sign makes \(|s\widehat V(x)-g_R(x)|\le C(1+|x|)T/R\) throughout this interval. Also \(\sup_{\mathbb R}|\widehat V|\le C\) by the \(L^1\) bound for \(B\).

Choose an even nonnegative smooth probability density \(\psi\) of fixed compact support radius \(b_0\), small enough that \(|\widehat\psi|\) is bounded below near the two roots. Set
\[
 F_M(z)=\frac{\sin(z/M)}{z/M},\quad N=\lceil KR\rceil,\qquad
 p_R(z)=(z+\overline {z_R})\widehat\psi(z)F_M(z)^N ,
 \qquad t=R+b_0+N/M+1 .
\]
The transform \(F_M\) corresponds to the uniform probability density on \([-1/M,1/M]\). Thus the inverse transform of \(p_R\) is supported in \([-b_0-N/M,b_0+N/M]\), including after differentiation by the linear factor. It follows that \(\int\widehat V(x)p_R(x)e^{itx}\,dx=0\). There is a fixed \(q<1\) which bounds \(|F_M(x)|\) on \(|x|\ge M\) and \(|F_M(\pm M+is)|\) for \(0\le s\le h\) once \(M\) is large. Indeed \(\sup_{|x|\ge1}|\sin x/x|<1\), and the two vertical segments have normalized heights at most \(h/M\). Take \(K\) large enough that \(-K\log q>h+1\). Since \(|F_M(x)|\le1\) on the line and \((1+|x|)^2\widehat\psi(x)\) is integrable, the preceding real comparison gives
\[
    \left|\int_{-M}^M g_R(x)p_R(x)e^{itx}\,dx\right|
                        \le C T/R+Cq^N .                              \tag{2}
\]

Deform the integral to height \(h\) with the same two vertical slits. The top contributes \(O(e^{-h R})\) because \(|F_M(x+is)|\le e^{s/M}\) and \(t\ge R+N/M\). The two sides contribute \(O(q^N)\), using uniform strip decay of \(\widehat\psi\). Let \(A_R=\widehat\psi(z_R)F_M(z_R)^N\). On any fixed compact region containing both slits, the branch of \(\log F_M\) near zero satisfies \(|\log F_M(z)|+|(\log F_M)'(z)|\le C/M^2\) by the Taylor series of the sinc function. In particular \(|A_R|\ge c e^{-C N/M^2}\). On the first slit the multiplier ratio \(F_M(z_R+is)^N/F_M(z_R)^N\) is \(\exp(L_R(s))\), with \(|L_R(s)|\le C(N/M^2)s\).

The leading integrand on this slit, after removing the fixed factor \(A_R e^{itz_R}\), is \(d_R s^{1/2}e^{-ts}\) on a short initial segment, with \(c\le|d_R|\le C\). The coefficient includes the factor \(z_R+\overline {z_R}=2u\). The ordinary jump expansion and the fixed smooth multiplier contribute a relative \(O(s)\). The sinc ratio adds a relative error bounded by \(C(N/M^2)s\exp(C(N/M^2)s)\). For large enough fixed lower bound on \(M\), \(C N/M^2\le t/2\). Integration using \(\int_0^\infty s^j e^{-ts}\,ds=\Gamma(j+1)t^{-j-1}\) shows that the absolute error divided by \(t^{-3/2}\) is \(O(t^{-1}+N/(tM^2))\). This is as small as desired by increasing \(R_0\) and decreasing \(e_0\). The rest of the slit is exponentially smaller since \(t-C N/M^2\ge t/2\).

The initial multiplier modulus before the linear factor at the other slit equals \(|A_R|\), by evenness and real symmetry of \(\widehat\psi\) and \(F_M\). Its linear factor vanishes there, so integration of the other jump costs \(O(|A_R|e^{-vt}t^{-5/2})\) by the same estimate with \(e^{-ts/2}\). The first slit consequently gives an absolute lower bound \(c|A_R|e^{-vt}t^{-3/2}\) up to the side and top terms. Finally
\[
  vt+C N/M^2\le \rho R+C'+C'R\sqrt{\xi}
                 \le \rho R+C''+C''R\sqrt e,\qquad R\le t\le C R.
\]
Here \(v=\rho+O(\xi)\) and \(R e^{-aR/2}\) is bounded. Upon further decreasing \(e_0\), this exponential rate stays strictly below \(h\). Both contour errors and \(q^N\) in (2) are therefore absorbed uniformly. Multiplying (2) by \(R\) proves (1).

\subsection{Nonnegative autocorrelation forces a strict exponential loss in the exterior moment}\label{pf-strict-exterior-loss}

There exist constants \(e_0,d>0\), \(d<\rho\), and \(R_0\) with the following property. Let \(V\) be real, even and integrable, supported on \([-R,R]\), with \(B=V*V\ge0\) almost everywhere. Then
\[
  R\ge R_0,\quad \int_{-1}^1|B-A|\le e_0
       \quad\Longrightarrow\quad T=\int_1^{2R}xB(x)\,dx\ge e^{-(\rho-d)R}.          \tag{1}
\]
Thus every normalized complete single-even WT witness satisfies \(\Delta\ge c e^{-(\rho-d)R}\) for large support radius \(R\), and \(\liminf_{\Delta\to0}v/\log(1/\Delta)\ge2/(\rho-d)\) for the normalized declared width. The stability bound \(\int_{-1}^1|B-A|\le55\sqrt\Delta\) ensures the fixed error threshold for every sufficiently small \(\Delta\); the \hyperref[pf-moment-cost]{unconditional moment slack (\S\ref*{pf-moment-cost})} gives \(\Delta\ge4T/3\). The \hyperref[pf-half-height-endpoint]{half-height full construction (\S\ref*{pf-half-height-endpoint})} attains moment exponent \(\rho/2\) in window radius. The optimal exponent between these two rates is open. In the signed relaxation the sharp moment scale for small enough interior error is \(R^{-1/2}e^{-\rho R}\). \hyperref[pf-adaptive-band-moment]{Signed lower bound and matching example (\S\ref*{pf-adaptive-band-moment})}

\subsubsection{Local recovery of a moving reference root}\label{local-recovery-of-a-moving-reference-root}

Otherwise choose a sequence with \(R\to\infty\), \(e=\int_{-1}^1|B-A|\to0\), and \(T\le e^{-\rho R+o(R)}\). Write \(C_R(z)=\int_{-1}^1B(x)e^{-izx}dx\). Fix \(h>\rho\) below the next ramp zero height. The difference \(C_R-\widehat A\) and its first two derivatives on \(0\le\operatorname{Im}z\le h\) are \(O(e)\), uniformly in the real part. For fixed \(0<a<\rho\) put \(M=c_0(e+e^{-aR})^{-1/2}\) with \(c_0>0\) sufficiently small. Then \(M\to\infty\). As in the \hyperref[pf-band-limited-moment]{expanding frequency interval (\S\ref*{pf-band-limited-moment})}, \(|\widehat A(z)|\ge c(1+|\operatorname{Re}z|)^{-2}\) away from two small disks, so in \([-M,M]+i[0,h]\) the only zeros of \(C_R\) are simple, at \(z_R=u_R+iv_R\) and \(-\overline{z_R}\), with \((u_R,v_R)\to(y,\rho)\). Choose the branch \(g_R=\sqrt{C_R}\) positive on the real base and slit upwards. After a possible common sign change of \(V\),
\[
   |\widehat V(x)-g_R(x)|\le C(1+|x|)T\qquad(|x|\le M),\qquad
                      \|\widehat V\|_\infty\le C
\]
on the real axis. In fact \(g_R(x)\ge c/(1+|x|)\) on the base, and \(|\widehat V^2-C_R|\le2T=o(M^{-2})\). On the full line \(|\widehat V|^2\le\|B\|_1\le C\).

Choose a real even nonnegative smooth probability density \(\psi\) of small support radius \(b_0\) whose Fourier transform has no zeros in a fixed neighborhood of the two branch points. Let \(\phi_R\) be its convolution with \(J=\lceil KR\rceil\) uniform probability densities of support radius \(1/M\). Set
\[
  f_M(z)=\sin(z/M)/(z/M),\quad \widehat\phi_R=\widehat\psi f_M^J,\qquad
  F=V*\phi_R,\qquad
  \widehat S=g_R\widehat\phi_R\,\mathbf1_{[-M,M]}.
\]
In particular \(F,S\) are real and even, and \(F\) is supported in \([-R-b_R,R+b_R]\) with \(b_R=b_0+J/M=o(R)\). Also \(F*F=B*\phi_R*\phi_R\ge0\). The supremum of \(|f_M|\) on the complement of the real band and the two vertical sides up to height \(h\) is bounded by a fixed \(q<1\), exactly as in the \hyperref[pf-adaptive-band-moment]{compact box filter estimate (\S\ref*{pf-adaptive-band-moment})}. Fix \(D>10(1+h)\), then choose \(K\) so that \(q^J\le e^{-2DR}\). Fourier inversion and Plancherel give
\[
        \|F-S\|_\infty+\|F-S\|_2\le C(T+e^{-DR})
                                    \le e^{-\rho R+o(R)}.                     \tag{2}
\]
The fixed \((1+|x|)\widehat\psi(x)\) is integrable and square integrable and \(|f_M|\le1\) on the real line. The identity \(\widehat S^2=C_R\widehat\phi_R^2\mathbf1_{[-M,M]}\), with \(\sup_{\mathbb R}|C_R|\le C\), likewise gives
\[
 \|S*S-(B\mathbf1_{[-1,1]})*\phi_R*\phi_R\|_\infty\le C e^{-DR}.          \tag{3}
\]
The central convolution on the right is supported inside \([-1-2b_R,1+2b_R]\). Also \(\|F\|_\infty\le C\) by Fourier inversion, hence \(\|F\|_1=O(R)\).

\subsubsection{The moving cuts}\label{the-moving-cuts}

Fix \(b>0\) small enough that both slit segments of length \(2b\) are contained in the two disjoint zero disks and \(v_R+2b<h\). Deformation of the finite integral for \(S(p)\), \(p\ge0\), up to \(v_R+b\) gives
\[
 S(p)=2e^{-v_Rp}\operatorname{Re}\!\left[e^{iu_Rp}
      \int_0^b s^{1/2}D_R(s)e^{-sp}\,ds\right]
       +O\big(e^{-(v_R+b)p+o(R)}+e^{-DR}\big).                         \tag{4}
\]
The vertical sides cost \(O(q^J)\); the top costs the first error since \(|f_M(x+it)|^J\le e^{hJ/M}=e^{o(R)}\), \(|g_R|\le C\), and \(\widehat\psi\) has uniform integrable strip decay. On a fixed complex neighborhood of \([0,b]\), \(D_R(s)\) is the product of \(f_M(z_R+is)^J\) and a uniformly nonvanishing analytic function with bounded first derivative and bounded modulus. Indeed the analytic nonzero square root of \(C_R(z)/(z-z_R)\) has these bounds on the zero disk, after shrinking the disk, from uniform convergence to the corresponding simple zero factor of \(\widehat A\). The factor \(\widehat\psi\) has the same properties locally. The other slit gives the conjugate term by reality and evenness. On that fixed neighborhood \(|\log f_M|+|(\log f_M)'|=O(M^{-2})\); consequently
\[
 \sup (|D_R|+|D_R|^{-1})\le e^{o(R)},\qquad
 |D_R(s)/D_R(0)-1|\le C(1+J/M^2)s\,e^{C(1+J/M^2)s}\quad(0\le s\le b).   \tag{5}
\]
In particular (4) bounds \(e^{v_R|p|}|S(p)|\) by \(e^{o(R)}\) for \(|p|\le2R+o(R)\). For \(p/R\) in a compact subset of \((0,2)\), integration of (5) against \(e^{-sp}s^{1/2}\) gives
\[
 e^{v_Rp}S(p)=p^{-3/2}
     \big(c_R e^{iu_Rp}+\bar c_R e^{-iu_Rp}+o(|c_R|)\big),\qquad
 c_R=\Gamma(3/2)D_R(0),\quad e^{-o(R)}\le |c_R|\le e^{o(R)}.            \tag{6}
\]
The relative error of the integral is \(O((1+J/M^2)/p)=o(1)\); the remainders in (4) are exponentially smaller than its main scale.

\subsubsection{Transfer of the alternating moments}\label{transfer-of-the-alternating-moments}

We give the parameters for applying the \hyperref[pf-strict-loss]{phase-nine moment extraction and Gaussian propagation (\S\ref*{pf-strict-loss})}, whose scalar inequalities are independent of the specific root. Put \(h_R=\pi/u_R\), \(N=\lceil(R+b_R)/h_R\rceil\), \(X=Nh_R=R+o(R)\), and
\[
 P_N(w)=\int_{-X}^Xe^{(v_R-iu_R)t}F(t)e^{-w(X-t)}dt .
\]
Its modulus on \(\operatorname{Re}w\ge0\), and the total variation of its defining weighted measure, are \(\le e^{o(N)}\). This follows from (2), (4), and \(v_RX-\rho R=o(R)\). At \(x=X+(m+\theta)h_R\), \(N/4\le m\le3N/4\) and \(\theta=0,1/2\), every \(x-t\ge X/4\) on the support of \(F\). Insert (4) into \(S*F(x)\). After division by \(e^{-v_Rx}\) the shifted-line error is \(e^{-bX/4+o(N)}\) by the weighted measure bound. The vertical error is \(O(e^{-DR+v_Rx}\|F\|_1)\). By (3), \(S*S(x)=O(e^{-DR})\) here. By (2), \(|(F-S)*(F-S)(x)|\le e^{-2\rho R+o(R)}\). Since \(x\le 7X/4+O(1)\), all of these errors after division by \(e^{-v_Rx}\) are \(O(e^{-cN})\) for a fixed \(c>0\). Using \(F*F=2S*F-S*S+(F-S)*(F-S)\ge0\) gives
\[
 (-1)^{N+m}\mu_m^{(\theta)}\ge-e^{-c'N},\qquad
 \mu_m^{(\theta)}=\int_{e^{-h_Rb}}^1 \omega_R(t)t^m H_N^{(\theta)}(t)dt ,
\]
where \(s=-\log t/h_R\), \(\omega_R=s^{1/2}/(h_Rt)\) and \(H_N^{(\theta)}=t^\theta\operatorname{Re}(e^{i\pi\theta}D_R(s)P_N(s))\).

The analytic step in the cited proof gives \(\sup_J |P_N|\le e^{-c_1N}\) on a fixed nondegenerate \(J\subset(0,b)\). Its uniform hypotheses can be checked directly. The weights have uniformly bounded integrals because \(h_R\to\pi/y>0\). The functions \(H_N\) have modulus \(e^{o(N)}\) on the real intervals and on a fixed complex disk about each fixed interior point of the limiting interval, by (5), \(\operatorname{Re}s>0\) and analytic reflection. Binomial averaging of order \(\lfloor N/8\rfloor\) then gives \(|\mu_m^{(\theta)}|\le e^{-c_2N}\) for \(N/3\le m\le2N/3\), as the factor \(((1-t)/2)^{\lfloor N/8\rfloor}\) and the weight of the central binomial term are independent of the moving lower endpoint. Choose the same fixed small \(\ell\) and \(t_*=(1+2\ell)^{-1}\) in the limiting interior. The normalized weight \(t^{\lceil N/2\rceil}(1-t)^{\lceil\ell N\rceil}\) is exponentially concentrated near \(t_*\) uniformly on the moving intervals. The Taylor polynomial argument on a fixed disk gives \(\int\omega_R K_N|H_N|^2\le e^{-c_3N}\) with that normalized weight \(K_N\), exactly as in the cited proof. On a fixed smaller interval \(\omega_R\) is bounded below and Cauchy's derivative bound is \(e^{o(N)}\), so both \(H_N^{(0)},H_N^{(1/2)}\) are exponentially small there. The image under \(t\mapsto-\log(t)/h_R\) contains a common fixed nondegenerate \(J\), and division by \(D_R\) there only costs \(e^{o(N)}\) by (5).

The same positive harmonic barrier \(\int_J\log|(z+t)/(z-t)|dt\) on the slit right half-plane gives \(\sup_{|s|\le3}|P_N(1+is)|\le e^{-c_4 X}\) for a fixed \(c_4>0\). Consequently the pairing of \(q_X(v)=e^{(v_R-iu_R)(X-v)}F(X-v)\mathbf1_{[0,2X]}(v)\) with a Gaussian of mean and variance \(\lambda X\) is exponentially small for fixed \(0<\lambda<\min(1/4,2c_4/3)\). Indeed on the inversion line \(1+is\) the Gaussian weight has modulus \(e^{(3-s^2)\lambda X/2}\). Outside \(|s|\le3\) use the subexponential transform bound and integrate the Gaussian tail.

On \(|v-\lambda X|\le\lambda X/2\) let \(p=X-v\). Replacing \(F(p)\) by \(S(p)\) after multiplication by \(e^{v_Rp}\) costs \(e^{-c_5X}\) by (2). The omitted Gaussian region also costs exponentially little by the total variation bound. Equation (6) now gives the same pairing as
\[
            ((1-\lambda)X)^{-3/2}(c_R+o(|c_R|)).
\]
Indeed replacing \(p^{-3/2}\) by its central value costs a relative \(O(X^{-1/2})\) by the Gaussian first absolute moment. The Gaussian average of the second oscillation has modulus \(e^{-2u_R^2\lambda X}\), uniformly exponentially small since \(u_R\to y>0\). By (6) the resulting expression cannot be exponentially small. This contradicts the assumed sequence. The negation of (1) would provide such a sequence by taking \(e_0,d\downarrow0\) and \(R_0\to\infty\), completing the proof.

\subsubsection{Mass required at distant lags}\label{mass-required-at-distant-lags}

The argument actually gives \(\int_{|x|>1} B(x)\,dx\ge e^{-(\rho-d)R}\), with the same form of uniform quantifiers and possibly different constants. Indeed this exterior mass bounds \(\sup_{\mathbb R}|\widehat V^2-C_R|\), and it can replace \(T\) in the contradiction sequence and in (2). Every subsequent estimate uses that real-frequency error and (3). In particular every nonnegative moment with weight at least one outside the unit interval inherits an exponential loss.

Suppose additionally \(\int B=1\) and \(e\le e^{-\kappa R}\) for fixed \(\kappa>0\). For each fixed \(0<\alpha<\min(1,\kappa/\rho)\) there are \(d_\alpha>0,R_\alpha\) (also depending on \(\kappa\)) such that
\[
        \int_{|x|>\alpha R}B(x)\,dx\ge e^{-(\rho-d_\alpha)R}
                                             \qquad(R\ge R_\alpha).            \tag{7}
\]
The half-height construction supplies examples for every \(\kappa<\rho/2\). For \(\kappa>\rho-d\) the first exterior mass bound already excludes normalized sequences at arbitrarily large radii since that exterior mass is at most \(e\).
To see this, choose the strip height \(h>\rho\) below the next zero with \(\alpha h<\kappa\). The mass outside one is \(1-\int_{-1}^1B=\int_{-1}^1(A-B)\le e\), by nonnegativity and mass normalization. Replace the central density throughout the proof by \(B\mathbf1_{[-\alpha R,\alpha R]}\), for \(\alpha R>1\). On the strip its transform differs from \(\widehat A\) by at most \(e^h e + e^{\alpha hR}e\); this is exponentially small. Its first two derivative differences cost at most an additional \((\alpha R)^2\), still exponentially small. Thus the same pair of simple zeros exists on a growing frequency interval, using this upper estimate in the definition of \(M\). The real-axis error of the full square is bounded by precisely the left side of (7). Were (7) false along a critical sequence, the filtered root would satisfy (2). In (3) the central comparison is now supported through \(\alpha R+2b_R\). Every sampled lag is at least \(5X/4\), which exceeds that support for large \(R\). These are the only two uses of the central density; (4)--(6), alternating extraction and the Gaussian contradiction apply. Consequently for normalized windows in this regime the one-sided cost moment satisfies \(T\ge(\alpha R/2)e^{-(\rho-d_\alpha)R}\).

\subsubsection{Every signed optimum must have a negative exterior band}\label{every-signed-optimum-must-have-a-negative-exterior-band}

Drop the sign condition on \(B\) and put \(T_{\rm abs}=\int_1^{2R}x|B(x)|dx\). For every fixed \(\alpha,\eta>0\) there exist \(d,e_0>0,R_0\) such that \(R\ge R_0\) and \(e\le e_0\) imply
\[
       T_{\rm abs}\ge e^{-(\rho-d)R}\qquad\text{or}\qquad
       M_-(R,\alpha):=\int_R^{(1+\alpha)R}\max(0,-B(x))dx
                                 \ge e^{-(\rho+\eta)R}.                   \tag{8}
\]
Thus along every sequence with \(R\to\infty\), \(e\to0\), and \(T_{\rm abs}\le e^{-\rho R+o(R)}\), each fixed relative exterior band has \(-\log M_-(R,\alpha)/R\to\rho\). The upper mass bound needed for this limit follows from \(M_-\le T_{\rm abs}/R\). In particular, every sequence attaining the signed relaxed moment rate exhibits negative values beyond its support radius, within any fixed relative enlargement of that radius.

Suppose (8) fails along a critical sequence with \(e\to0\), \(T_{\rm abs}\le e^{-\rho R+o(R)}\), \(M_-\le e^{-(\rho+\eta)R}\). The real-frequency comparison, filter, reference root, (2)--(6) and subexponential weighted measure all hold with \(T_{\rm abs}\). Pick fixed \(c>0\) with \(4c<\min(\alpha,1,\eta/\rho)\). Use the same lattice and phase samples, now at \(cN\le m\le3cN\) instead of \(N/4\le m\le3N/4\). The smoothing probability \(\phi_R*\phi_R\) has support radius \(2b_R=o(R)\) and supremum at most \(\|\psi\|_\infty\). For every such lag \(x\), the entire translated support lies in \([R,(1+\alpha)R]\) for large \(R\). Therefore \(F*F(x)\ge-\|\psi\|_\infty M_-\). After multiplication by \(e^{v_Rx}\) this new error is \(O(e^{-c_1R})\) since \(3c\rho<\eta\). In the other three errors one has \(x-t\ge cX\) on the support of \(F(t)\) and \(x\le(1+3c)X+O(1)<2X\) with a fixed margin. The alternating inequalities thus persist throughout the new range.

Use binomial order \(\lfloor cN/4\rfloor\) in windows centered at \(3cN/2\le m\le5cN/2\); all indices stay within the new range. This gives fixed exponential decay of those moments. In the localization step replace the central power \(\lceil N/2\rceil\) by \(\lceil2cN\rceil\). The maximizing point of \(2c\log t+\ell\log(1-t)\) is \(2c/(2c+\ell)\). It lies in the limiting interval for sufficiently small fixed \(\ell>0\), and the negative of the maximum tends to zero as \(\ell\downarrow0\). Choose \(\ell\) there and then the Taylor degree fraction small enough that all expanded moment indices lie inside \([3cN/2,5cN/2]\). This supplies the same exponentially small transform on a fixed real interval. The harmonic propagation and central Gaussian test use only that interval and the subexponential bound, hence give the same contradiction. This establishes (8).

\subsection{The exact radius factor under a weighted exterior-tail bound}\label{pf-doubling-tail-rigidity}

Let \(W\) be the canonical even ramp root, let \(b_a\) be its mass-normalized cutoff to \([-a,a]\), and let \(\delta_a=a^{-3/2}e^{-\rho a}\). Consider real even windows \(V_a\) of support radius \(R_a\) with
\[
 \|V_a-b_a\|_2=O(\delta_a),\qquad V_a*V_a\ge0 .
\]
If \(\limsup R_a/a<2\), then necessarily
\[
                \sqrt a\int_a^{R_a} e^{\rho t}|V_a(t)|\,dt\ \longrightarrow\ \infty.       \tag{1}
\]
More precisely (1) holds on every sequence bounded away from ratio two on the lower side; an integral over an empty exterior is understood to be zero. Consequently the \textbf{least asymptotic support ratio is exactly two} for complete sharp-size repairs satisfying \(\int_a^{R_a}e^{\rho t}|V_a(t)|dt=O(a^{-1/2})\). The \hyperref[pf-optimal-cutoff-repair]{two-peak construction (\S\ref*{pf-optimal-cutoff-repair})} attains this optimum with the stronger bound \(O(a^{-1})\). The hypothesis covers uniform control of the exterior absolute tail by any constant times the canonical envelope \(t^{-3/2}e^{-\rho t}\) when \(R_a=O(a)\). The unrestricted optimum still allows the growing weighted exterior norm in (1).

\subsubsection{A transform forced by positivity at a whole period of lags}\label{a-transform-forced-by-positivity-at-a-whole-period-of-lags}

Write the established tail expansion as
\[
 W(t)=e^{-\rho t}t^{-3/2}(c e^{iyt}+\bar c e^{-iyt}+O(1/t)),\qquad c\ne0,\quad y>0 .
\]
Suppose (1) fails on a sequence. Choose a fixed \(1<B<2\) with \(R_a\le Ba\) along a subsequence, and assume \(\sqrt a\int_a^{R_a}e^{\rho t}|V_a(t)|dt\) is bounded there. Write \(E=V_a-b_a\). The complex measures on \([1,B]\) defined by
\[
 \int f(u)\,d\mu_a(u)=\sqrt a\int_a^{Ba}
           f(t/a)e^{(\rho-iy)t}V_a(t)\,dt
\]
have uniformly bounded total variation. Pass to a weakly converging subsequence with limit \(\mu\).

Fix \(B<\xi<2\) and put \(x=a\xi+h\) for \(h\) in any fixed bounded interval. For large \(a\), \(x>Ba\) and all nonzero factors in \(b_a*b_a(x)\) have arguments between \(x-a\) and \(a\), bounded above and below by positive multiples of \(a\). With the tail expansion and the cutoff normalization \(1+o(1)\),
\[
 a^2e^{\rho x}(b_a*b_a)(x)
       = 2\Re\{c^2e^{iyx}I(\xi)\}+o(1),\qquad
 I(\xi)=\int_{\xi-1}^{1}\frac{du}{[u(\xi-u)]^{3/2}}.               \tag{2}
\]
The equal-frequency terms have constant phase throughout the convolution. The cross-frequency terms have phase \(2yt-yx\); one integration by parts in the scaled variable bounds them by \(O(1/a)\), since the smooth amplitude and its derivative are bounded on the interval of integration. All errors here and below are uniform for bounded \(h\).

For \(b_a*E\), its part with the argument of \(E\) in \([-a,a]\) is \(O(a^{-3}e^{-\rho x})\). Indeed the other argument ranges from \(x-a\) to \(a\), where the \(L^2\) norm of \(b_a\) is \(O(a^{-3/2}e^{-\rho(x-a)})\), and \(\|E\|_2=O(\delta_a)\). Also \(|E*E(x)|\le\|E\|_2^2\), exponentially negligible after the scaling in (2). For \(a\le t\le Ba\), the argument \(x-t\) of \(b_a\) is between \((\xi-B)a+O(1)\) and \((\xi-1)a+O(1)\), hence in \((0,a)\) by a fixed relative margin. Negative exterior arguments of \(E\) do not contribute. Expanding just this core factor gives
\[
 a^2e^{\rho x}(b_a*E)(x)=
  2\Re\left\{c e^{iyx}\int_1^B(\xi-u)^{-3/2}\,d\mu(u)\right\}+o(1).    \tag{3}
\]
Weak convergence applies to the continuous kernel; replacing \(\xi+h/a\) by \(\xi\) and discarding the next tail term both cost \(O(1/a)\) times the bounded total variation.

Combining (2) and twice (3), nonnegativity of \(V_a*V_a\) at all the lags in a full period \(0\le h\le2\pi/y\) requires
\[
 \int_1^B\frac{d\mu(u)}{(\xi-u)^{3/2}}=-\frac c2 I(\xi)
     =2c\,\frac{\xi-2}{\xi^2\sqrt{\xi-1}}\qquad(B<\xi<2).            \tag{4}
\]
Otherwise the nonzero complex amplitude in that full period has a negative real projection with a fixed gap. Convolution of two \(L^2\) functions is continuous here, so an almost-everywhere sign condition suffices. The integral for \(I\) uses the primitive \(2(2u-\xi)/(\xi^2\sqrt{u(\xi-u)})\).

\subsubsection{The forced moments have the wrong support}\label{the-forced-moments-have-the-wrong-support}

Both sides of (4) are real analytic for real \(\xi>B\), so the identity holds through infinity. In powers of \(1/\xi\), cancel \(\xi^{-3/2}\). The right side becomes \(2c(1-2/\xi)(1-1/\xi)^{-1/2}\). With \(b_k=4^{-k}\binom{2k}{k}\), the left coefficients are \((2k+1)b_k\int u^k\,d\mu\). Since \(b_{k-1}/b_k=2k/(2k-1)\), this gives
\[
        \int_1^B u^{k+1}\,d\mu(u)=-\frac{2c}{2k+1}\qquad(k\ge0).
\]
These are precisely the moments of \(-c\,u^{-1/2}du\) on \([0,1]\). Thus the finite measures \(u\,d\mu\) and \(-c\,u^{-1/2}\mathbf1_{(0,1)}du\) agree on every polynomial, and by polynomial density on \([0,B]\) agree on every continuous function. Their supports disagree on every interior subinterval of \((0,1)\), where \(c\ne0\). This contradiction proves (1).

In the sharp repair construction, for \(a\le t\le2a\) only the two positive peaks enter outside the hard core. Their envelope satisfies \(e^{\rho t}|V(t)|\le C a^{-3/2}(1+t-a)^{-1/2}\) before the final energy dilation. Integrating gives \(O(a^{-1})\). The dilation factor is \(1+O(\delta_a)\), so the exponential weight changes by a bounded factor throughout the support and the possible core sliver near \(a\) has length \(O(a\delta_a)\) and weighted height \(O(a^{-3/2})\). This proves the matching upper bound in the stated class. The open question is whether a complete positive repair with a rapidly growing exponentially tilted exterior can attain a radius ratio strictly below two.

\subsection{The optimal complete WT exponent with subexponential tilted variation}\label{pf-subexponential-tilt-exponent}

For a real even window of support radius \(R\) put \(L_\rho(V)=\int e^{\rho t}|V(t)|dt\). Consider any sequence \(R\to\infty\) with
\[
                         \log(1+L_\rho(V))=o(R).                         \tag{1}
\]
For mass-one windows with \(B=V*V\ge0\), the best possible exponential rate of \(\|B-A\|_1\) in this class is \textbf{\(\rho/2\)}. For windows with \(\int_{-1}^1|B-A|\to0\), the exterior moment \(T=\int_1^{2R}tB(t)dt\) has the same optimal exponent. For complete normalized single-even WT witnesses the optimal cost exponent is also \(\rho/2\) in the window radius, allowing all admissible tables. Here an upper bound on the exponent means \(\limsup R^{-1}\log(1/\mathrm{error})\le\rho/2\). The \hyperref[pf-optimal-cutoff-repair]{sharp two-peak family (\S\ref*{pf-optimal-cutoff-repair})} attains all three exponents and satisfies (1).

In particular for every fixed \(1<B_0<2\) and finite \(C\), sufficiently large sharp-size repairs with \(R\le B_0a\), \(\|V-b_a\|_2\le C\delta_a\) and \(V*V\ge0\) must satisfy
\[
            \int_a^{R}e^{\rho t}|V(t)|dt\ \ge\ e^{c a}
                                                                  \tag{2}
\]
for some \(c=c(B_0,C)>0\). A possible sub-doubling repair therefore requires \textbf{exponential} growth of its weighted exterior. The earlier \hyperref[pf-doubling-tail-rigidity]{forced moment sequence (\S\ref*{pf-doubling-tail-rigidity})} identifies the limiting measure that a bounded repair would incorrectly have to reproduce.

\subsubsection{A sign condition forces an analytic amplitude to be exponentially small}\label{a-sign-condition-forces-an-analytic-amplitude-to-be-exponentially-small}

Use a large length parameter \(L\). Write \(v_L\to\rho>0\), \(u_L\to y>0\). We first reason with a smoothed window \(F\) and a real even reference \(S\) satisfying the following properties, all with constants fixed independently of \(L\).
* \(F\) has support in \([-bL,bL]\), \(F*F\ge0\), and \(\int e^{v_Lt}|F(t)|dt=e^{o(L)}\) in the sense of an upper bound.
* \(\|F-S\|_\infty+\|F-S\|_2\le e^{-\lambda L+o(L)}\), where \(b<2\lambda/\rho\).
* For \(\xi\) in a fixed closed interval inside \((b,2\lambda/\rho)\), \(S*S(L\xi)\) is zero or \(O(e^{-D L})\) with \(D\) arbitrarily large as needed. The reference has, for \(p>0\), the two-cut representation
\[
 S(p)=2e^{-v_Lp}\Re\left\{e^{iu_Lp}\int_0^{b_1}
                 s^{1/2} D_L(s)e^{-sp}ds\right\}
       +O(e^{-(v_L+b_1)p+o(L)}+e^{-DL}).                            \tag{3}
\]
On a fixed complex disk about zero, \(D_L\) and its reciprocal are analytic and bounded by \(e^{o(L)}\), with \(b_1\) chosen inside one quarter of its radius. On fixed compact positive intervals of \(p/L\) used below,
\[
 e^{v_Lp}S(p)=p^{-3/2}\big[c_L e^{iu_Lp}+\bar c_L e^{-iu_Lp}+o(|c_L|)\big],
 \qquad e^{-o(L)}\le |c_L|\le e^{o(L)}.                               \tag{4}
\]
The two compact lag intervals and the bounds above need only hold where used. Choose \(D\) large compared with \(b,\lambda,\rho\); the applications have \(\|F\|_1=e^{o(L)}\) by evenness and the positive weighted norm.

Let \(\nu_L\) be the push-forward of \(e^{(v_L-iu_L)t}F(t)dt\) under \(u=t/L\), supported on \([-b,b]\). For \(\Re z>b\) define
\[
 P_L(z)=\int d\nu_L(u)\int_0^{b_1 L}
          w^{1/2}D_L(w/L)e^{-w(z-u)}dw.
\]
It is holomorphic and bounded by \(e^{o(L)}\) on each closed half-plane \(\Re z\ge b+\delta\). By (3) the leading part of \(L^{3/2}e^{v_L L\xi}S*F(L\xi)\) is \(2\Re(e^{iu_L L\xi}P_L(\xi))\). The top-line remainder contributes at most \(e^{-b_1(\xi-b)L+o(L)}\) there. The high-frequency remainder is exponentially small by the choice of \(D\). Since \(F*F=2S*F-S*S+(F-S)*(F-S)\) and the last convolution is bounded by \(\|F-S\|_2^2\), there are a fixed interval \(I\Subset(b,2\lambda/\rho)\) of positive length and \(\sigma>0\) for which
\[
                 \Re(e^{iu_LL\xi}P_L(\xi))\ge-e^{-\sigma L}
                                        \qquad(\xi\in I).                \tag{5}
\]

Here (5) implies that \(|P_L|\le e^{-cL}\) on a fixed complex disk inside \(\Re z>b\). To verify this, put \(h_L=\pi/u_L\), and for \(\theta=0,1/2\) let \(g_\theta\) be the holomorphic extension of the real function \(\Re(e^{i\pi\theta}P_L)\) using complex reflection. At the lattice points \(x_k=(k+\theta)h_L/L\) in \(I\) we have \((-1)^kg_\theta(x_k)\ge-e^{-\sigma L}\). In an interior subinterval average \(m+1\) consecutive alternating samples with binomial weights \(2^{-m}\binom mk\), choosing the target sample at the middle index. The absolute value of the average is at most
\[
                  2^{-m}(h_L/L)^m\,m!\,d^{-m}e^{o(L)}
\]
by the integral of the \(m\)th derivative over \(m\) steps and Cauchy's formula on disks of fixed radius \(d\). Choose \(m=\lfloor \alpha L\rfloor\) with \(\alpha>0\) small enough to stay in \(I\) and give exponential decay. The middle weight is at least \(1/(m+1)\), and all the signed terms have the above lower bound, so \(|g_\theta(x_k)|\le e^{-c_0L}\) on a shorter interval. This conclusion holds on both shifted lattices.

For passage off the lattice interpolate at \(l+1\) consecutive points centered near the midpoint of this shorter interval, \(l=\lfloor\eta L\rfloor\). On a disk of radius at most \(\eta\inf h_L/4\) about that midpoint, each Lagrange coefficient is bounded by \(C^l\): the product denominator is \((h_L/L)^l k!(l-k)!\) and each numerator distance is at most \(2l h_L/L\). On a fixed larger Cauchy circle in the domain the interpolation remainder on the small disk is at most \(e^{o(L)}(C'\eta)^l\) by the contour interpolation formula. Choose \(\eta\) small enough that \(\eta\log C<c_0/2\) and \(C'\eta<1/2\). The same disk works for both shifts. Combining their real/imaginary extensions proves the exponential bound for \(P_L\).

\subsubsection{Removing the cut density to recover ordinary moments}\label{removing-the-cut-density-to-recover-ordinary-moments}

The function \(1/D_L(s)\) has Taylor coefficients bounded by \(e^{o(L)}d_0^{-k}\) for fixed \(d_0>2b_1\). Let \(G_l\) denote its Taylor polynomial of degree \(l=\lfloor\eta' L\rfloor\). On \([0,b_1]\) the omitted tail is \(O(e^{o(L)}2^{-l})\). Apply \(G_l(-\partial_z/L)\) to \(P_L\) on a slightly smaller disk. On this disk Cauchy's formula and the preceding exponential estimate bound the sum by
\[
          e^{-cL+o(L)}\sum_{k=0}^l k!(L d_0 d')^{-k}\le e^{-cL+o(L)}
\]
up to a fixed constant, taking \(\eta'<d_0d'/2\), where \(d'\) is the distance to the previous disk boundary. In the integral this operator multiplies \(D_L(w/L)\) by \(G_l(w/L)\). Their product differs from one by \(O(e^{o(L)}2^{-l})\). Also extending the integral with unit density past \(b_1L\) costs \(O(e^{-c'L+o(L)})\) since \(\Re(z-u)\) has a fixed positive lower bound. It follows that the fractional integral
\[
                 Q_L(z)=\int (z-u)^{-3/2}\,d\nu_L(u)
\]
is exponentially small on a fixed disk, by the elementary Laplace integral for \((z-u)^{-3/2}\) with positive-real branch. Shrink the disk if necessary so that its inverse under \(z\mapsto1/z\) lies inside \(|\zeta|<1/b\). There
\[
 H_L(\zeta)=\int(1-\zeta u)^{-3/2}d\nu_L(u)
\]
is analytic and bounded by \(e^{o(L)}\) on compact subdisks. The smallness of \(Q_L\) gives the same exponential bound on a fixed subdisk of this connected disk. A finite chain of overlapping disks and the three-circle theorem propagates an exponential bound to \(|\zeta|\le r_0\) for some \(r_0>0\) centered at zero. All propagation constants are fixed. Cauchy's coefficient bounds now give
\[
                    \left|\int u^k d\nu_L(u)\right|
                        \le e^{-c_1L}r_0^{-k}\qquad(k\ge0),               \tag{6}
\]
since \((3/2)_k/k!\ge1\).

\subsubsection{Testing a point strictly inside the recoverable core}\label{testing-a-point-strictly-inside-the-recoverable-core}

Choose \(0<u_0<\min(b,\lambda/\rho)\) and a small fixed interval about \(u_0\) with closure in that range. Fix \(J>b+u_0\), and set \(p(u)=[1-(u-u_0)^2/J^2]^k\), \(k=\lfloor\epsilon L\rfloor\). Its coefficient norm with weights \(r_0^{-j}\) is at most \(C_J^k\). By (6) its integral against \(\nu_L\) is exponentially small if \(\epsilon>0\) is small enough. Off the chosen interval but on \([-b,b]\) its sup norm is \(O(e^{-c_2 L})\). Inside the interval, replacing \(F(Lu)\) by \(S(Lu)\) after exponential demodulation costs exponentially little by \(u<\lambda/\rho\) with fixed margin. By (4), the resulting integral equals
\[
 L^{-1/2}\int p(u)u^{-3/2}
               [c_L+\overline{c_L}e^{-2iu_L L u}+o(|c_L|)]\,du .
\]
The integral of \(p(u)u^{-3/2}\) is comparable to \(k^{-1/2}\) by the elementary Gaussian bounds on a fixed interior interval. The oscillatory integral is \(O(1/L)\) by one integration by parts, since the total variation of \(p(u)u^{-3/2}\) there is bounded. The uniform \(o(|c_L|)\) contributes only \(o(|c_L|/\sqrt{k})\) inside the square brackets after integration against the weight. We obtain modulus comparable to \(|c_L|/L\), inconsistent with exponential smallness. This proves that the displayed hypotheses with \(b<2\lambda/\rho\) cannot coexist.

\subsubsection{Applying the test}\label{applying-the-test}

For autocorrelation error \(\|B-A\|_1\le e^{-\gamma R}\) with \(\gamma>\rho/2\), set \(L=R\) and fix \(1<b<2\gamma/\rho\). The fixed smooth compact even probability filter and the canonical reference in the \hyperref[pf-strict-loss]{phase-nine Fourier recovery and cut formula (\S\ref*{pf-strict-loss})} give \(F=V*\phi\), \(S=W*\phi\), \(\lambda=\gamma\), (3)--(4) with \(v_L=\rho,u_L=y\), and compact \(S*S\). The support of \(F\) lies in \([-bR,bR]\) eventually and convolution by \(\phi\) preserves (1). This contradicts the test just proved.

For the moment bound, suppose \(\int_{-1}^1|B-A|\to0\) and \(T\le e^{-\gamma R}\) with \(\gamma>\rho/2\). Use \(\lambda\) strictly between \(\rho/2\) and \(\min(\gamma,\rho)\), and choose \(1<b<2\lambda/\rho\). In the \hyperref[pf-strict-exterior-loss]{moving-reference construction and estimates (2)--(6) (\S\ref*{pf-strict-exterior-loss})} take the frequency cutoff parameter \(0<a_0<\lambda\) so that \(T=o(M^{-2})\). The displayed estimates there prior to the alternating-moment step use the actual \(T\) and give \(\|F-S\|_\infty+\|F-S\|_2=O(T+e^{-D R})\), a compact central term for \(S*S\) up to \(O(e^{-D R})\), and (3)--(4) with \(v_L\to\rho,\ u_L\to y\). The filter support grows by \(o(R)\) and its tilted norm is \(e^{o(R)}\). The change from \(\rho\) to \(v_L\) in the tilted window costs at most \(e^{|v_L-\rho|R}=e^{o(R)}\). The holomorphic nonzero factors in (5) of the moving-reference argument give the required bounds for \(D_L\) and its inverse on a common disk after reducing \(b_1\). This supplies every hypothesis of the test. The unconditional inequality \(\Delta\ge4T/3\) and the interior stability bound \(\int_{-1}^1|B-A|\le55\sqrt{\Delta}\) transfer the moment conclusion to complete WT cost. \hyperref[pf-moment-cost]{Moment cost inequality (\S\ref*{pf-moment-cost})}

For (2), the core cutoff differs from \(W\) by \(O(\delta_a)\) in \(L^2\). After a fixed smoothing we therefore have both norm errors \(O(\delta_a)\), with \(L=a,\lambda=\rho\) and any \(B_0<b<2\). In the core, \(\int_0^a e^{\rho t}|V(t)|dt\) is bounded by the corresponding canonical integral and \(\|V-b_a\|_2(\int_0^a e^{2\rho t}dt)^{1/2}=O(a^{-3/2})\) up to the bounded normalization factor of the cutoff. Evenness controls the negative side. If (2) failed for every constant \(c>0\), choose a sequence with \(L_\rho(V)\le e^{o(a)}\). After smoothing this contradicts the sign test. Finally the sharp-size repair at \(R=2a+O(1)\) has a bounded tilted core and exterior \(O(a^{-1})\) by the matching construction review; its full benchmarks give the three attained exponents.

\subsection{The half-height exponent under one real Laplace bound}\label{pf-single-laplace-exponent}

For a real even integrable window \(V\) of mass one and support in \([-R,R]\), suppose \(B=V*V\ge0\). Write \(m_V(s)=\int e^{st}V(t)\,dt\). The three optimal exponents in the \hyperref[pf-subexponential-tilt-exponent]{subexponential-tilt theorem (\S\ref*{pf-subexponential-tilt-exponent})} remain exactly \(\rho/2\) under the single scalar condition
\[
                         \log(1+m_V(\rho))=o(R).                        \tag{1}
\]
Thus the same conclusion for autocorrelation \(L^1\) error, positive exterior first moment with vanishing interior error, and normalized complete WT cost holds even when the tilted total variation of the original signed window is large. The attaining double-radius family has bounded tilted total variation and hence satisfies (1).

The square has nonnegative density, positive mass, and support in \([-2R,2R]\). The entire Fourier transform in the convention \(e^{-izt}\) gives
\[
  |\widehat V(x+is)|^2=|\widehat B(x+is)|
        \le \int e^{st} B(t)\,dt=m_V(s)^2,\qquad s,x\in\mathbb R.      \tag{2}
\]
The rightmost integral is strictly positive, hence \(m_V(s)\) stays positive on the real axis by continuity from mass one. If \(v_R\to\rho\), nonnegativity and the compact support give \(m_V(v_R)\le e^{R|v_R-\rho|}m_V(\rho)\).

For any even real smoothing kernel \(\phi\) with support radius \(h\) and \(e^{st}\phi\in L^2\), set \(F=V*\phi\). Cauchy--Schwarz on its support, Plancherel on the shifted Fourier line and (2) yield
\[
 \int e^{st}|F(t)|\,dt
       \le \sqrt{2(R+h)}\,m_V(s)\,\|e^{st}\phi\|_2 .                   \tag{3}
\]
Indeed multiplication by \(e^{st}\) turns convolution into convolution of the weighted factors, so no contour displacement is needed for this Plancherel step. With the fixed smooth filter and \(s=\rho\) the last factor is bounded. In the moving-reference proof \(s=v_R\), \(h=o(R)\), and the repeated nonnegative probability boxes convolved with a fixed \(\psi\) give \(\|\phi_R\|_2\le\|\psi\|_2\); weighting costs at most \(e^{|v_R|h}\). In both cases (1) and (3) supply exactly the subexponential tilted variation of the \textbf{smoothed} \(F\) required by the sign argument. All other hypotheses of that argument follow from the relevant error and the reference, as checked in the independent review.

In particular any fixed target rate \(\gamma>\rho/2\) forces \(m_V(\rho)\ge e^{c_\gamma R}\) for all large \(R\) whenever \(\|B-A\|_1\le e^{-\gamma R}\), or \(T\le e^{-\gamma R}\) with sufficiently small interior error, or the complete normalized excess \(\Delta\le e^{-\gamma R}\). Otherwise a sequence with exponent of \(m_V(\rho)\) tending to zero contradicts the preceding result; in the moment case choose the putative exceptional interior errors tending to zero at the same time. The mass-one condition can be replaced by a positive mass bounded away from zero in the cutoff application below.

\subsubsection{A signed exterior integral and its dependence on the radius ratio}\label{a-signed-exterior-integral-and-its-dependence-on-the-radius-ratio}

Let \(b_a\) be the normalized canonical cutoff, \(\delta_a=a^{-3/2}e^{-\rho a}\). Fix \(1<B_0<2\) and \(K<\infty\). If the real even \(V_a\) satisfy \(R_a\le B_0a,\ \|V_a-b_a\|_2\le K\delta_a\), and \(V_a*V_a\ge0\), then for all sufficiently large \(a\),
\[
             \int_a^{R_a}e^{\rho t}V_a(t)\,dt
                   \ \ge\ \exp\{c(2-B_0)^{3/2}a\}.                    \tag{4}
\]
Here \(c>0\) can be chosen independent of the fixed \(B_0,K\); the required starting radius may depend on them. The integrand in (4) uses the actual sign of \(V_a\).

The masses of these windows tend to one since \(\|V_a-b_a\|_1\le\sqrt{2\max(R_a,a)}K\delta_a\). Thus \(m_{V_a}(\rho)>0\) eventually by (2). The tilted integral over \([-a,a]\) differs from that of the cutoff by \(O_K(a^{-3/2})\), by Cauchy--Schwarz on \(e^{\rho t}\); the latter integral is bounded by the canonical tail. The part with \(t<-a\) is \(O_K(e^{-\rho a}\delta_a)\) by the same estimate on the decaying exponential there. It suffices to prove the lower exponential rate for \(m_{V_a}(\rho)\). Positivity ensures a large scalar Laplace value is a net positive contribution.

Write \(d=2-B_0\in(0,1)\), \(b=2-3d/4,\ \xi_*=2-d/2\). We track the dependence on \(d\) in the \hyperref[pf-subexponential-tilt-exponent]{cut-removal proof (\S\ref*{pf-subexponential-tilt-exponent})}. Work on any sequence with \(m_{V_a}(\rho)\le e^{\tau a}\) and a fixed \(d\). Use the fixed nonnegative compact smoother with nonzero transform at the canonical branch point. Its smoothed window is supported in \([-ba,ba]\) for large \(a\); (3) gives its tilted variation at most \(\exp(\tau a+o_d(a))\). Fixed multiplicative constants depending on \(K,d\) can be included in \(o_d(a)\).

On \(|\xi-\xi_*|\le d/32\) both \(\xi-b\) and \(2-\xi\) are bounded below by fixed positive multiples of \(d\). The shifted-line error in the macroscopic convolution is thus \(\exp(-c_1da+\tau a+o_d(a))\), and the squared closeness error is at most \(\exp(-c_1da+o_d(a))\). The hard frequency error is absent for the fixed filter. The analytic amplitude \(P_a(z)\) has the a priori bound \(\exp(\tau a+o_d(a))\) on \(\Re z\ge b+d/16\). In coordinates \(Z=(z-\xi_*)/d\), the half-period sample mesh is \((\pi/y)/(ad)\). The binomial forward difference and interpolation argument now has a fixed spatial interval and large parameter \(ad\). In detail one can use orders \(\lfloor\alpha ad\rfloor,\lfloor\eta ad\rfloor\) with sufficiently small fixed \(\alpha,\eta>0\): their normalized derivative or interpolation remainders have the bounds \(\exp(\tau a+o_d(a))q^{\lfloor\alpha ad\rfloor}\) and \(\exp(\tau a+o_d(a))(q')^{\lfloor\eta ad\rfloor}\) with fixed \(q,q'<1\). The lower bound on the signed samples gives the required exponentially small middle samples exactly as in the original proof. Thus when \(\tau<c_2d\) the recovered amplitude is \(\le e^{-c_3da}\) on a disk of radius \(c_4d\) centered at \(\xi_*\), with fixed positive \(c_i\).

In these coordinates the cut-removal operator uses \(-\partial_Z/(ad)\). The canonical cut density and its inverse have fixed analytic radii independent of \(d\); Taylor degree \(\lfloor\eta' ad\rfloor\) therefore gives the geometric Cauchy bound and an error \(\exp(-c_5da+\tau a+o_d(a))\) after integration against the tilted measure. The extension of the cut integral beyond its endpoint costs \(\exp(-c_6 da+\tau a+o_d(a))\) by \(\Re z-b\gg d\). Reducing \(c_2\) gives the normalized fractional transform \(H_a(\zeta)=\int(1-\zeta u)^{-3/2}\,d\nu_a(u)\) of that proof with bound \(e^{-c_7 da}\) on a disk of radius \(c_8 d\) centered at \(x_0=1/\xi_*\). The transform's full analytic disk has radius \(D=1/b\). The initial distance to its outer boundary is \(D-x_0=d/(4b\xi_*)\asymp d\), uniformly for \(0<d<1\).

The motion of this disk toward the endpoint can be handled using the slit-domain continuation of the fractional transform. Set
\[
 \zeta(w)=\frac{2w}{b(1+w^2)},\qquad
 J_a(w)=\int\left(\frac{1+w^2}{1-2(u/b)w+w^2}\right)^{3/2}d\nu_a(u),\qquad |w|<1.
\]
The powers are the analytic branches normalized to one at zero. The denominator factors have both roots on the unit circle for every \(u\in[-b,b]\). Thus \(J_a\) is analytic throughout the disk, agrees with \(H_a(\zeta(w))\) near zero and along the real segment leading to \(x_0\), and has the bound \(C(1-|w|)^{-3}\|\nu_a\|\). The preimage \(w_0\in(0,1)\) of \(x_0\) obeys
\[
 1-b x_0=\frac{(1-w_0)^2}{1+w_0^2},\qquad e:=1-w_0\asymp\sqrt d .
\]
On \(|w-w_0|\le c e\) the derivative \(2(1-w^2)/[b(1+w^2)^2]\) is \(O(e)\), with a universal constant for small fixed \(c\). This disk maps into the proved small disk of radius \(c_8d\) about \(x_0\) after reducing \(c\). Hence \(|J_a|\le e^{-c_7 d a}\) there.

Put \(s=1-e/4,\ A=w_0/s\), and \(w=s(A+v)/(1+Av)\). Then \(1-A\asymp e\) and for \(|v|\le r\) with fixed sufficiently small \(r>0\), the bound \(|w-w_0|\le s(1-A^2)r/(1-r)\) places \(w\) in that smallness disk. On \(|v|<1\) the a priori bound is \(C(1-s)^{-3}\|\nu_a\|=\exp(\tau a+o_d(a))\). All \(|w|\le1/8\) satisfy
\[
  |v|\le\frac{A+|w|/s}{1+A|w|/s}\le1-c'e
\]
with fixed \(c'>0\). The three-circle theorem between radii \(r\) and \(1\) retains at least \(-\log(1-c'e)/\log(1/r)\gg\sqrt d\) of the logarithmic deficit. Thus on \(|w|\le1/8\) one has \(|J_a(w)|\le\exp((\tau-c_{10}d^{3/2})a+o_d(a))\). The inverse \(w=b\zeta/(1+\sqrt{1-b^2\zeta^2})\) maps, for example, \(|\zeta|\le1/40\) into \(|w|\le1/8\) uniformly in \(b\). The same bound follows there for \(H_a\).

If \(\tau<c_{10}d^{3/2}/2\), Cauchy's inequality gives exponential moment bounds there. In the final polynomial test one can use \(u_0=1/2,\ J=4\), a fixed neighborhood of \(u_0\) inside \((0,1)\), and degree \(k=\lfloor c_{11}d^{3/2}a\rfloor\). Its coefficient norm with moment weights grows as at most \(C^k\), while off the chosen neighborhood its modulus is at most \(e^{-c_{12}k}\) throughout \([-b,b]\), with fixed constants. First take \(c_{11}\) small enough for the moment bound and then \(\tau\le c_{13}d^{3/2}\) small enough for the off-neighborhood variation. Inside the neighborhood, \(F-S=O_K(\delta_a)\) uniformly after smoothing. The nonoscillatory cut term has size comparable to \(a^{-1/2}k^{-1/2}\) with nonzero fixed leading coefficient, while the other oscillation costs \(O(a^{-3/2})\) by bounded variation. This fixed-\(d\) algebraic size contradicts both exponential bounds. Hence no such sequence with \(\tau=c_{13}d^{3/2}\) exists. Removing the bounded interior and the negligible negative exterior, and reducing the final constant \(c\), proves (4).

In particular every sharp-size positive repair has an unconditional support gap above the original core. Indeed, Cauchy--Schwarz on \([a,R_a]\) and the cutoff support bound the left side of (4) from above by \(C_Ka^{-3/2}e^{\rho(R_a-a)}\). Thus any fixed eventual support bound \(R_a\le B_0a<2a\) as above requires
\[
                  \rho(B_0-1)\ge c(2-B_0)^{3/2}.                        \tag{5}
\]
It follows that \(\liminf R_a/a\ge1+c_*>1\) for every such family, with \(c_*>0\) independent of its fixed error constant \(K\). A subsequence with ratios at most one is already covered by every fixed \(B_0>1\).

\subsubsection{The quantitative price of a faster error exponent}\label{the-quantitative-price-of-a-faster-error-exponent}

Let \(E_R\) denote \(\|B-A\|_1\) for mass-one positive squares, \(T\) for such squares with vanishing interior error, or \(\Delta\) for complete normalized WT witnesses. For any sequence \(R\to\infty\) and fixed \(0<d\le1/2\) one has
\[
 \liminf \frac{\log(1/E_R)}R\ge\frac{\rho}{2}(1+d)
 \quad\Longrightarrow\quad
 \liminf\frac{\log m_V(\rho)}R\ge c\,d^{3/2}.                         \tag{6}
\]
The constant is independent of \(d\). If \(\limsup R^{-1}\log m_V(\rho)\le\tau\) for sufficiently small fixed \(\tau\ge0\), then \(\limsup R^{-1}\log(1/E_R)\le\rho/2+C\tau^{2/3}\). Indeed apply (6) along a subsequence attaining the upper error exponent, and then choose \(d>(\tau/c)^{2/3}\). More generally let \(d_R\) be \(2\log(1/E_R)/(\rho R)-1\) clipped to \([0,1/2]\). Then \(\liminf(R^{-1}\log m_V(\rho)-c d_R^{3/2})\ge0\). To see this, pass to a subsequence on which \(d_R\) converges. If the limit is positive, (6) applies with that limit. At limit zero use \(m_V(\rho)^2=\int\cosh(\rho t)B(t)\,dt\ge1\).

To check the uniform dependence in (6), set \(L=R,\lambda=\rho(1+3d/4)/2,\ b=1+d/4,\ \xi_*=1+d/2\). The interval \(|\xi-\xi_*|\le d/32\) now stays distances at least \(7d/32\) from both \(b\) and \(2\lambda/\rho\). The fixed-filter and moving-reference estimates used in the three applications of the sign theorem provide the squared approximation error \(\exp(-2\lambda R+o_d(R))\) and the cut width \(b_1>0\). This width and the analytic disk for the cut density may be chosen independent of \(d\): the fixed cut is the canonical one, and in the moving application the central transforms and simple zeros approach the same canonical transform and zeros on a common fixed strip. One can take the frequency cutoff parameter \(a_0<\rho/4\) and fixed sufficiently large high-frequency error exponent throughout. The positive cut frequency also stays between fixed positive bounds. On a putative sequence \(m_V(\rho)\le e^{\tau R}\), (2)--(3) give tilted variation \(\le\exp(\tau R+o_d(R))\) at the moving height; at height zero (3) gives \(\|F\|_1=e^{o_d(R)}\). Thus the top-line error and the sign defect at macroscopic lags have exactly the bounds used before (4), with \(R\) in place of \(a\). The analytic localization, cut removal and disk automorphism just proved apply since \(1-b/\xi_*\asymp d\) again. For the last real polynomial test take \(u_0=1/4\), an interval about it contained in \((1/8,3/8)\), and \(J=4\); the entire test region stays below \(\lambda/\rho\) with fixed margin. The demodulated principal coefficient is bounded below by \(e^{-o_d(R)}\), enough for the same contradiction when \(\tau<c d^{3/2}\). For the cost case \(T\le3\Delta/4\) and the interior error tends to zero by stability. This proves (6). \hyperref[pf-strict-loss]{Fixed-cut estimates (\S\ref*{pf-strict-loss})} · \hyperref[pf-strict-exterior-loss]{Moving-cut estimates (\S\ref*{pf-strict-exterior-loss})} · \hyperref[pf-subexponential-tilt-exponent]{Three applications (\S\ref*{pf-subexponential-tilt-exponent})}

\subsection{A faster positive square forces an interval of strictly convex Laplace rates}\label{pf-tilted-spectral-gap}

Write \(m_V(s)=\int e^{st}V(t)\,dt\), with Fourier convention \(\widehat V(z)=\int e^{-izt}V(t)\,dt\). The real, even, compactly supported window has positive mass and \(B=V*V\ge0\). We use either of the following regimes as the length \(L\) tends to infinity.

\begin{itemize}
\tightlist
\item
  An \(O(\delta_L)\) repair in \(L^2\) of the canonical cutoff \(b_L\) has support radius at most \(B_0L\) for fixed \(1<B_0<2\).
\item
  A mass-one window of radius \(L\) has \(\|B-A\|_1\le e^{-\gamma L+o(L)}\) for fixed \(\gamma>\rho/2\). The same results hold when its exterior first moment satisfies this bound and its interior error tends to zero, or when its complete normalized WT excess satisfies this bound.
\end{itemize}

In either regime there are fixed \(\epsilon,c>0\) such that for every sufficiently large length in the sequence,
\[
        \sup_{|z-(y+i\rho)|\le\epsilon}
                  |\widehat V(z)|\le m_V(\rho)e^{-cL}.                  \tag{1}
\]
Here \(\pm y+i\rho\) are the nearest upper branch points of the canonical root. By symmetry the other point has the same bound. This is an exponential relative loss on a whole complex frequency disk, even when \(m_V(\rho)\) itself grows exponentially.

Put \(K_L(s)=\log m_V(s)\). On some fixed open interval \(J\) containing \(\rho\), for every fixed \(h>0\) one has
\[
       K_L(s+h)+K_L(s-h)-2K_L(s)\ \ge\ c_h L
                   \quad(s\in J,\ L\text{ sufficiently large}),         \tag{2}
\]
where \(c_h>0\) can be chosen at least \(c_1e^{-C/h}\) for small \(h\). Every subsequential limit \(k(s)=\lim K_L(s)/L\) is consequently strictly convex on \(J\). Compact-uniform subsequences exist. In particular a function with a corner and two linear branches at \(\rho\) cannot occur as such a limit.

\subsubsection{The spectral estimate after normalization}\label{the-spectral-estimate-after-normalization}

Since \(B\ge0\), \(|\widehat V(x+is)|^2=|\widehat B(x+is)|\le m_V(s)^2\). The scalar \(m_V(s)\) is positive everywhere by continuity from positive mass and \(m_V(s)^2=\int e^{st}B(t)\,dt>0\). With support radius at most \(bL\), \(K_L\) is convex and \(bL\)-Lipschitz. In the cutoff regime the mass tends to one. In all regimes \(m_V(s)\) is bounded away from zero, since evenness and \(B\ge0\) give \(m_V(s)^2\ge m_V(0)^2\). \hyperref[pf-single-laplace-exponent]{Positive-square Laplace inequality and smoothing (\S\ref*{pf-single-laplace-exponent})}

Use the smoothed window \(F=V*\phi_L\) and reference \(S\) of the \hyperref[pf-subexponential-tilt-exponent]{cut-removal sign proof (\S\ref*{pf-subexponential-tilt-exponent})}. For the cutoff or autocorrelation error the filter is fixed, the cut height and frequency are \(v_L=\rho,\ u_L=y\), and the reference is \(W*\phi\). For the moment and cost use the moving reference, \(v_L\to\rho,\ u_L\to y\); the filter is a fixed smooth density convolved with repeated probability boxes and has support \(o(L)\). Set \(M=m_V(v_L)\). The weighted Plancherel inequality (3) of the single-Laplace theorem gives
\[
                  M^{-1}\int e^{v_Lt}|F(t)|\,dt\le e^{o(L)} .
\]
Normalize the complex measure in that sign proof by this \textbf{positive scalar}, namely use the push-forward \(\nu\) of \(M^{-1}e^{(v_L-iu_L)t}F(t)\,dt\) under \(t\mapsto t/L\).

Only the linear moment-recovery stage of the sign proof is needed. Indeed \(2S*F=F*F+S*S-(F-S)*(F-S)\) and \(F*F\ge0\). Divide the resulting lower bound on \(S*F\) by \(M\). The squared approximation error and the exterior error of \(S*S\) remain exponentially small since \(M\) is bounded below. The top-line cut error uses only the tilted variation of \(F/M\), now \(e^{o(L)}\). The high-frequency cut error uses its unweighted norm, also \(e^{o(L)}\) by evenness. Thus the alternating phase tests, finite Taylor removal of the analytic cut density, and analytic continuation of the resulting fractional transform give, with fixed \(c_0,r>0\),
\[
                  \left|\int x^j\,d\nu(x)\right|
                              \le e^{-c_0 L} r^{-j}\qquad(j\ge0).
\]
This is (6) of the cited proof applied to the normalized measure; its subsequent comparison to a lower bound in the core is unnecessary. No approximation estimate on \(F/M-S\) has been used.

Summing the absolutely convergent exponential series now gives
\[
 |\widehat F(u_L+iv_L+z)|/M
          \le e^{-c_0L+|z|L/r}.
\]
The fixed filter transform is nonzero on a common disk at the branch point. In the moving case its box factor is \(f_M(w)^{\lceil C L\rceil}\), with width parameter tending to infinity and \(\log f_M=O(M_{\rm width}^{-2})\) on that disk, in the notation of the moving-reference proof. Thus the reciprocal of the complete filter transform is at most \(e^{o(L)}\) there. Also \(\log(m_V(v_L)/m_V(\rho))=o(L)\) by the support bound. Taking a smaller fixed disk proves (1). \hyperref[pf-strict-exterior-loss]{Moving cut and filter bounds (\S\ref*{pf-strict-exterior-loss})}

\subsubsection{From a spectral disk to strict convexity}\label{from-a-spectral-disk-to-strict-convexity}

Shrink \(J\) so that throughout it (1) gives
\[
       |\widehat V(z+i s)|/m_V(s)\le e^{-c_2 L}
                          \qquad(|z-y|\le r_1,\ s\in J)
\]
with fixed \(r_1,c_2>0\). This uses the support Lipschitz bound to relate \(m_V(s)\) and \(m_V(\rho)\). For fixed \(h>0\) let
\[
\begin{gathered}
b_s=\frac{K_L(s+h)-K_L(s-h)}{2h},\quad
 D_s=\frac{K_L(s+h)+K_L(s-h)}2-K_L(s),\\
f(z)=e^{i b_s z}\widehat V(z+i s)/m_V(s).
\end{gathered}
\]
On \(|\operatorname{Im}z|\le h\), convexity bounds \(\log|f|\) by \(D_s\) by comparison with the straight line joining the endpoint values. Also \(f(0)=1\), \(|b_s|\le bL\). For all sufficiently small fixed \(h\), \(\log|f|\le-c_2L/2\) on the disk of radius \(h/8\) about \(y\), since \(h/8\le r_1\) and \(b h/8<c_2/2\).

The three-circle theorem enlarges a disk of radius \(h/8\) to \(h/4\) using outer radius \(h/2\), preserving half its logarithmic deficit below \(D_s\). Shift its center toward zero by at most \(h/8\) and repeat. At most \(\lceil8y/h\rceil+1\) steps reach zero; all outer disks are contained in the strip. Since \(\log|f(0)|=0\), this gives \(D_s\ge (c_2/2)2^{-\lceil8y/h\rceil-1}L\). For larger \(h\), use that the symmetric difference of a convex function is nondecreasing in \(h\). This proves (2), uniformly in \(s\in J\). The support Lipschitz bound and bounded \(K_L(0)\) give compact-uniform subsequences. Applying (2) at the midpoint of any two distinct points of \(J\) excludes equality in the convex chord inequality for every limit.

There is a consequence directly in physical lags. For a differentiability point \(s\in J\) of a limiting \(k\), the positive probability measure
\[
       \frac{e^{s t}B(t)\,dt}{m_V(s)^2}
\]
concentrates at \(t/L=2k'(s)\) along that subsequence: every fixed complement \(|t/L-2k'(s)|\ge\delta\) has exponentially small mass. For the upper tail, exponential Markov with increment \(h>0\) gives normalized log upper bound \(2k(s+h)-2k(s)-h(2k'(s)+\delta)\), strictly negative for some small fixed \(h\); the lower tail uses \(-h\). Distinct differentiability points have strictly different slopes by strict convexity. Consequently a faster window has a continuum of distinct preferred macroscopic lags under these nearby positive tilts.

\subsubsection{Locations required in the window itself}\label{locations-required-in-the-window-itself}

Fix a nonnegative smooth compact probability density \(\phi\), independent of \(L\), with support radius \(D\), and put \(F=V*\phi\), \(Z_L(s)=\int e^{st}|F(t)|dt\). Uniformly for \(s\) in any compact real interval,
\[
       m_\phi(s)m_V(s)\le Z_L(s)\le C\sqrt{L+1}\,m_V(s).
\]
The lower estimate follows by retaining the signed integral. For the upper estimate, Plancherel applied to \(e^{st}F\) and \(|\widehat V(x+is)|\le m_V(s)\) gives an \(L^2\) bound \(m_V(s)\|e^{s\cdot}\phi\|_2\). Cauchy--Schwarz on the \(O(L)\) support completes the estimate. Thus \(\log Z_L(s)/L\to k(s)\) on the chosen subsequence. The same exponential Markov argument, now with the positive probability \(e^{st}|F(t)|dt/Z_L(s)\), yields concentration at \(t/L=k'(s)\) for every differentiability point \(s\in J\). This argument allows arbitrary signs and cancellation in the original window and needs no bound on its unweighted variation.

For a sharp cutoff repair with \(L=a,\ R_a\le B_0a\), these locations lie strictly outside the core on a fixed neighborhood \(J_0\) of \(\rho\). Indeed \(k(\rho)>0\) by the \hyperref[pf-single-laplace-exponent]{signed Laplace theorem (\S\ref*{pf-single-laplace-exponent})}. Shrink \(J_0\) so that \(s>0,\ k(s)\ge k(\rho)/2,\ |s-\rho|<k(\rho)/8\). The core's smoothed absolute tilt has rate at most \(|s-\rho|\), since \(\int e^{\rho t}|b_a(t)|dt=O(1)\); the contribution from \(V-b_a\) to the absolute tilt below \((1+\tau)a\) has rate at most \(s(1+\tau)-\rho\) by \(\|V-b_a\|_1=O(\sqrt a\,\delta_a)\). A sufficiently small fixed \(\tau>0\) puts both rates strictly below \(k(s)\) throughout \(J_0\). The tilted probability below \((1+\tau)a\) is thus exponentially small. Its concentration points \(u=k'(s)\) obey \(u\ge1+\tau\).

For each such \(u\) and sufficiently small fixed \(\delta>0\), along the subsequence the original unsmoothed exterior must satisfy
\[
 \liminf_{a\to\infty}\frac1a\log
   \int_{|t/a-u|\le\delta+D/a}|V(t)|dt
       \ \ge\ k(s)-s(u+\delta),\qquad su-k(s)\ge\rho .
\]
The local lower bound follows from the concentration of \(|F|\), removing the tilt on the indicated interval, and \(|V*\phi|\le |V|*\phi\). For the other inequality the integral is at most \(O(\sqrt a\,\delta_a)\) once the enlarged interval lies beyond the core, and then one sends \(\delta\downarrow0\). Strict convexity of \(k\) forces a continuum of distinct exterior source locations in every sharp repair with a fixed support ratio below two.

\subsection{Exponential cost forces a positive signed window tail beyond its effective core}\label{pf-cost-forced-net-tails}

Let \(V=V_R\) be a real even complete WT window, supported on \([-R,R]\), with mass one, energy \(4/3\), nonnegative autocorrelation \(B=V*V\), and an admissible table of normalized excess \(\Delta\). Suppose along a sequence \(R\to\infty\) that
\[
          \Delta\le e^{-\gamma R+o(R)},\qquad \gamma>\rho/2,
\]
where \(\rho\) is the nearest ramp-root branch height. Write \(m(s)=\int e^{st}V(t)\,dt\), and fix \(0<\tau<\liminf R^{-1}\log m(\rho)\). Such a \(\tau\) exists by the \hyperref[pf-single-laplace-exponent]{single-Laplace lower bound (\S\ref*{pf-single-laplace-exponent})}. No distance from a prescribed cutoff is assumed. Define the actual signed hard tail
\[
                    Q_R(a)=\int_a^R e^{\rho t}V(t)\,dt .                 \tag{1}
\]
For every fixed \(0\le c\le1\) with \(\rho c<\gamma+\tau\), there exists \(d>0\) such that \textbf{all} cutoffs \(0\le a\le cR\) satisfy
\[
                      Q_R(a)=m(\rho)(1+O(e^{-dR})).                     \tag{2}
\]
More strongly, the Fourier transform on the entire line of height \(\rho\) is approximated by its restriction to \([a,R]\), with error \(O(e^{-dR}m(\rho))\) uniformly in the real frequency. Thus the original signed window has exponentially large positive \textbf{net} tails beyond \(\gamma R/\rho\). All these conclusions use the actual sharp integration boundaries.

\subsubsection{Approximation on a growing real-frequency band}\label{approximation-on-a-growing-real-frequency-band}

The \hyperref[pf-uniform-cost-stability]{stability and moment inequalities (\S\ref*{pf-uniform-cost-stability})} give \(\epsilon=\|B-A\|_1\le e^{-\gamma R/2+o(R)}\) and \(T=\int_1^{2R}tB(t)dt\le3\Delta/4\). Put \(C_R(z)=\int_{-1}^1e^{-izt}B(t)dt\). On every fixed horizontal strip \(C_R-\widehat A\) and its first two derivatives are \(O(\epsilon)\). Choose \(0<\mu<\gamma/4\), \(M=e^{\mu R}\), and a fixed height \(H>\rho\) below the next ramp zeros. On the rectangle \(|\Re z|\le M,\ 0\le\Im z\le H\), the analytic square root \(g_R=\sqrt{C_R}\) may be slit upwards from the two simple zeros \(\pm y_R+i\rho_R\), where \(|y_R-y|+|\rho_R-\rho|=O(\epsilon)\). Indeed away from two fixed disks the ramp transform has modulus at least \(c(1+|\Re z|)^{-2}\), which exceeds the error uniformly, and Rouché applies on the disks. On all of the rectangle \(|g_R(z)|\le C/(1+|\Re z|)\), from the corresponding upper bound on \(\widehat A\) and \(\epsilon M^2=o(1)\). The branch is positive on the real line segment. There \(|\widehat V^2-C_R|\le2T\) and \(T M^2=o(1)\) give \(\widehat V>0\) by its value at zero, hence
\[
           |\widehat V(x)-g_R(x)|\le C T(1+|x|)\quad (|x|\le M).        \tag{3}
\]
These are the moving-root estimates of the \hyperref[pf-strict-exterior-loss]{exterior moment proof (\S\ref*{pf-strict-exterior-loss})} on an exponential band afforded by the complete cost.

Choose a fixed real even smooth nonnegative probability density \(\phi\) supported in \([-1,1]\), and put \(F=V*\phi\). Let \(S\) have Fourier transform \(g_R(x)\widehat\phi(x)\mathbf1_{[-M,M]}(x)\). On real points outside the band \(|\widehat V|^2=|\widehat B|\le1\). Smoothness gives \(|\widehat\phi(x)|\le C_N(1+|x|)^{-N}\), also on the fixed strip up to a uniform constant. Since \(M=e^{\mu R}\), for any fixed \(D>0\) we may use a large fixed \(N\) to make both the omitted Fourier integrals and the two cut-deformation side integrals \(O_D(e^{-DR})\). Formula (3) and integrability of \((1+|x|)\widehat\phi(x)\) then give \(\|F-S\|_\infty\le e^{-\gamma R+o(R)}\).

At \(0\le t\le R+1\), deforming the finite integral for \(S\) to \(\Im z=H\) gives
\[
 |S(t)|\le C(1+t)^{-3/2}e^{-\rho_R t}
                +C(1+R)e^{-H t}+O_D(e^{-DR}).                          \tag{4}
\]
Each cut jump is bounded by \(C v^{1/2}\) at vertical distance \(v\) from its moving simple zero, uniformly up to the fixed top line. This follows from bounded first derivatives on the fixed cut disks and boundedness on their fixed extensions. The upper side has integral \(O(1+\log M)=O(1+R)\) from the global upper bound on \(g_R\). Formula (4) also holds for \(-R-1\le t\le0\) with \(|t|\), by evenness. On the entire real line the elementary Fourier bound gives \(|S|\le C(1+R)\). Thus \(\int_{-\infty}^a e^{\rho t}|S(t)|dt=O(1+R)\) uniformly for \(0\le a\le R\), using \(R|\rho_R-\rho|=o(1)\).

\subsubsection{A signed interval inequality and the real tail}\label{a-signed-interval-inequality-and-the-real-tail}

For every real fixed \(s\), every interval \(I\), and every real frequency \(\xi\), the original window satisfies
\[
            \left|\int_I e^{(s-i\xi)t}V(t)dt\right|
                      \le C_s(1+R)m(s).                                 \tag{5}
\]
First \(m(s)\ge1\) since \(m(s)^2=\int\cosh(st)B(t)dt\ge1\), with the positive sign fixed by continuity. Moreover \(\sup_\omega|\widehat V(\omega+is)|\le m(s)\), by the same transform of the nonnegative square. Intersect \(I\) with \([-R,R]\). Smooth its indicator with a compact probability kernel \(\phi_h=h^{-1}\phi(\cdot/h)\) of width \(h=e^{-2(|s|+1)R}\). Its Fourier \(L^1\) norm is \(O(1+\log(2+|I|/h))=O_s(1+R)\), by integrating \(\min(|I|,2/|x|)(1+h|x|)^{-2}\). The integral against the smoothed indicator is bounded by this norm times \(m(s)/(2\pi)\), uniformly after frequency translation by \(\xi\). The indicator error has \(L^2\) norm \(O(\sqrt h)\), as it is bounded and lies within \(h\) of the endpoints. Its contribution is \(O(e^{|s|R}\|V\|_2\sqrt h)=O(e^{-R})\). This proves (5) at every physical boundary.

Take \(c<c_1<1\) with \(\rho c_1<\gamma+\tau\); inequality (7) below ensures \(\gamma+\tau<\rho\). Put \(\delta_0=\tau-\max(0,\rho c_1-\gamma)>0\). Choose a fixed \(0<q<\rho\) so small that \(q c_1<\delta_0/2\). Split the signed integral of the fixed smooth \(F\) at \(c_1R\), at slope \(s=\rho-q\). On the lower part, (4) and \(\|F-S\|_\infty\le e^{-\gamma R+o(R)}\) bound its absolute integral by \(O(1+R)+e^{(\rho c_1-\gamma)R+o(R)}\). On the upper part use
\[
   \int_{c_1R}^{R+1} e^{(\rho-q)t}|F(t)|dt
      \le e^{-q c_1 R} C\sqrt{R+1}\,m(\rho).
\]
The last bound follows by Cauchy--Schwarz on the support and Plancherel for \(e^{\rho t}F(t)\), using the entire horizontal-line bound from (5)'s proof and the fixed \(\|e^{\rho\cdot}\phi\|_2\). The complete integral of \(F\) at \(s\) equals \(m(s)m_\phi(s)\). Since \(m(\rho)\ge e^{\tau R}\) eventually, the two parts give \(m(\rho-q)\le e^{-q c_1R+o(R)}m(\rho)\).

For any frequency \(\xi\) apply (5) to the primitive \(P(v)=\int_{-R}^v e^{(\rho-q-i\xi)t}V(t)dt\). Integrating \(e^{qt}dP(t)\) by parts bounds the omitted original mass through \(a\) by \(2C(1+R)e^{qa}m(\rho-q)\). For \(a\le cR\) this is \(e^{-q(c_1-c)R+o(R)}m(\rho)\), uniformly also in \(\xi\). This proves the full Fourier assertion and (2) at \(\xi=0\).

\subsubsection{A finite-radius primitive estimate}\label{a-finite-radius-primitive-estimate}

Let \(W\) be the canonical even unit-mass root, \(g=\widehat W=\sqrt{\widehat A}>0\) on the real line and \(L(t)=e^{-\rho t}\mathbf1_{t\ge0}\), with Fourier multiplier \((\rho+ix)^{-1}\). For any normalized window of the present type with \(\epsilon=\|B-A\|_1\) small, including at finite radius, one has the radius-independent primitive bound
\[
                     \|L*(V-W)\|_\infty\le C\sqrt\epsilon .            \tag{6}
\]
In fact \(c/(1+|x|)\le g(x)\le C/(1+|x|)\). Take \(M_0=c_0\epsilon^{-1/2}\) with small fixed \(c_0\). On the band \(\widehat V\) stays positive and differs from \(g\) by \(O(\epsilon(1+|x|))\). Its contribution after multiplication by \(\widehat L\) is \(O(\epsilon M_0)\). Off the band the \textbf{exact energy equality} and Plancherel give
\[
   \int_{|x|>M_0}|\widehat V(x)|^2 dx
      \le\int_{|x|>M_0} g(x)^2 dx+2M_0\epsilon
                     =O(M_0^{-1}+\epsilon M_0).
\]
The same upper bound holds for \(g\) there. Since \(\|\widehat L\|_{L^2(|x|>M_0)}=O(M_0^{-1/2})\), Cauchy--Schwarz bounds the high-frequency inverse integral by \(O(\sqrt\epsilon)\) as well. This proves (6). The weighted canonical integral on the whole real line is absolutely convergent by its \(e^{-\rho |t|}(1+|t|)^{-3/2}\) tail. Consequently the part of \(m(\rho)\) lying below any \(a\ge0\) has absolute value at most \(C+C e^{\rho a}\sqrt\epsilon\).

\subsubsection{A rate envelope for the real Laplace transform}\label{a-rate-envelope-for-the-real-laplace-transform}

For every fixed real \(s\) one has
\[
        \limsup_{R\to\infty} R^{-1}\log m(s)\le (|s|-\gamma)_+.        \tag{7}
\]
The earlier unconditional \hyperref[pf-strict-exterior-loss]{strict exterior loss (\S\ref*{pf-strict-exterior-loss})} gives \(\gamma<\rho\) for every such family. The support of the fixed smooth \(F\) has radius at most \(R+1\). Integrating its uniform error \(e^{-\gamma R+o(R)}\) and (4) with weight \(e^{st}\) on that support gives rates at most \((|s|-\gamma)_+\), \((|s|-\rho)_+\), and \((|s|-H)_+\), respectively. Choose \(D>|s|+\gamma\) in the hard cut error and divide the resulting bound by the fixed positive \(m_\phi(s)\) to obtain (7). At \(s=\rho\) this converts the \hyperref[pf-single-laplace-exponent]{quantitative Laplace price (\S\ref*{pf-single-laplace-exponent})} into the unconditional inequality \(\gamma+c(2\gamma/\rho-1)^{3/2}\le\rho\) for \(\gamma\le3\rho/4\), with the quantitative lower bound clipped at \(d=1/2\) for larger \(\gamma\).

For any locally uniform subsequential limit \(k(s)=\lim R^{-1}\log m(s)\), (7) gives \(k=0\) on \([-\gamma,\gamma]\). The \hyperref[pf-tilted-spectral-gap]{strict-convexity theorem (\S\ref*{pf-tilted-spectral-gap})} gives \(k(\rho)>0\) and a continuum of distinct derivatives near \(\rho\). At differentiability points \(s\) in a sufficiently small interval about \(\rho\), the preferred location \(u=k'(s)\) of the tilted smoothed window satisfies
\[
                     s u-k(s)\ge\gamma.                                \tag{8}
\]
To check this, the tilted absolute mass of the fixed smooth window grows at rate \(k(s)\) and concentrates at \(t/R=u\) by that theorem. Its part on \(t<0\) is polynomially bounded since \(s>0\) and (4) holds there. Near \(u\ge0\), its rates per unit length are bounded, using (4) and the uniform \(O(e^{-\gamma R+o(R)})\) approximation, by \(s u-\gamma\) and \((s-\rho)u\), letting the neighborhood shrink. The second rate is less than \(k(s)\) throughout a small fixed interval since \(|u|\le1\) and \(k(\rho)>0\). The top-line term has no greater rate than the latter. This proves (8); in particular these preferred physical locations exceed \(\gamma/\rho\) by a fixed amount near \(\rho\), uniformly for the chosen subsequential limit. Both the integral localization and this constraint follow from the actual cost and positivity.

\subsubsection{Local signed mass and spectrum of the original window}\label{local-signed-mass-and-spectrum-of-the-original-window}

On the same subsequence take a differentiability point \(s\) of \(k\), write \(u=k'(s)\), and choose any fixed \(\delta>0\). With \(I_R=[(u-\delta)R,(u+\delta)R]\), there are \(d_{s,\delta}>0\) and a uniform bound
\[
 \sup_{\xi\in\mathbb R}\left|
       \int_{I_R} e^{(s-i\xi)t}V(t)dt-\widehat V(\xi+is)\right|
                \le m(s)e^{-d_{s,\delta}R} .                             \tag{9}
\]
For the earlier tail apply (5) at \(s-h\) and integrate by parts with \(e^{h t}\). The logarithmic rate of the bound after division by \(m(s)\) is no more than \(k(s-h)-k(s)+h(u-\delta)<0\) for small fixed \(h>0\). For the later tail reverse the primitive, use slope \(s+h\) and factor \(e^{-ht}\), giving \(k(s+h)-k(s)-h(u+\delta)<0\). The same proof works at a nondifferentiability when \(I_R/R\) contains the whole subgradient interval in its interior. It also applies at arbitrary fixed real slopes outside the special WT range when a limiting Laplace rate exists.

In particular the signed tilted mass on \(I_R\) is \((1+O(e^{-dR}))m(s)>0\). The \hyperref[pf-tilted-spectral-gap]{complex-frequency notch (\S\ref*{pf-tilted-spectral-gap})} at \(y+i\rho\) persists on this same \textbf{sharp} local interval for all \(s\) sufficiently close to \(\rho\): the full transform there is exponentially small relative to \(m(s)\), using \(R\)-Lipschitz continuity of \(\log m\), and (9) removes the complement uniformly in frequency. At \(s>0\), write \([A,B]=I_R\cap[-R,R]\). The identity
\[
 \int_A^B e^{st}V(t)dt=e^{sA}\int_A^B V(t)dt+
                     \int_A^B s e^{sz}\left(\int_z^B V(t)dt\right)dz
\]
exhibits the left side as a positive weighted average of sharp unweighted suffix integrals times \(e^{sB}\). Thus some actual subinterval \([z,B]\) carries \textbf{positive unweighted net mass} at least \((1-O(e^{-dR}))e^{-sB}m(s)\). After division of logarithms by \(R\) this gives the lower bound \(k(s)-s(u+\delta)\). Any finite choice of different differentiability points in the strictly convex neighborhood of \(\rho\) gives distinct \(u\)'s; sufficiently small fixed \(\delta\)'s yield disjoint packets with these properties. They are statements about the original signed window and its measured Fourier integrals.

\subsection{Finitely many narrow exterior packets cannot shorten a sharp WT repair}\label{pf-finite-exterior-packets}

Let \(L=a\to\infty\), and let real even windows \(V\) satisfy \(V*V\ge0\) and \(\|V-b_a\|_2=O(a^{-3/2}e^{-\rho a})\). Suppose the positive exterior \([a,R_a]\) is the union of a background and at most a fixed number \(m\) of intervals of length \(o(a)\), in the sense that
\[
   \int_{[a,R_a]\setminus\bigcup_{j=1}^m I_{j,a}}e^{\rho t}|V(t)|\,dt
                                 \le e^{o(a)}.                          \tag{1}
\]
Then \(\liminf R_a/a\ge2\). The indicated packets may have either sign, arbitrarily shaped and \(a\)-dependent profiles, moving centers, spectral zeros, and exponentially large tilted integrals. The \hyperref[pf-optimal-cutoff-repair]{two-peak construction (\S\ref*{pf-optimal-cutoff-repair})} attains ratio two with an entire tilted exterior \(O(a^{-1})\).

More generally consider mass-one real even windows of radius \(L\) with nonnegative square. If their whole support outside at most a fixed number of intervals of lengths \(o(L)\) has tilted absolute integral \(\int e^{\rho t}|V(t)|\,dt\le e^{o(L)}\), then the optimal exponential rates for the autocorrelation error, admissible exterior moment, and complete normalized cost are precisely \(\rho/2\) in this class. The moment conclusion assumes the interior error tends to zero as in the original theorem. The class allows exponential total and signed Laplace growth. It includes the attaining two-peak windows.

\subsubsection{The positive absolute measure of a smoothed window}\label{the-positive-absolute-measure-of-a-smoothed-window}

Suppose there is a forbidden sequence in one of the regimes of the \hyperref[pf-tilted-spectral-gap]{spectral-gap theorem (\S\ref*{pf-tilted-spectral-gap})}, and write \(L=a\) for the sharp cutoff repairs. The theorem gives a subsequential locally uniform limit \(k(s)=\lim L^{-1}\log m_V(s)\), strictly convex on a neighborhood of \(\rho\), with \(k(\rho)>0\). The support radii divided by \(L\) are bounded by a constant \(b\). For a fixed nonnegative smooth probability density \(\phi\) supported in \([-D,D]\), put \(F=V*\phi\). The weighted Plancherel estimate in that theorem gives
\[
        \lim L^{-1}\log\int e^{st}|F(t)|\,dt=k(s)
\]
locally uniformly along the same subsequence. The use of the actual smoothed absolute density removes all sign cancellation within or between the exceptional intervals.

Enlarge each exceptional interval by \(D\) at both ends, then make them disjoint by assigning overlaps to one of the sets. Each resulting set is still contained in an interval of width \(o(L)\). Take a subsequence where their centers divided by \(L\) tend to \(u_j\). At points outside their union \(F\) is obtained by convolving only the background part of \(V\) with \(\phi\). Hence the integral of \(e^{\rho t}|F(t)|\) on this complement is \(e^{o(L)}\). In the sharp repair regime (1) suffices: the core has bounded tilt by the canonical tail and the weighted \(L^2\) estimate for the \(O(\delta_a)\) perturbation on \([0,a]\); the negative half-line obeys \(\|V\|_1=O(1)\) by its \(O(a)\) support and its \(L^2\) distance to \(b_a\). For \(|s-\rho|\le d\), the background's upper rate is consequently at most \(bd\).

After further extraction, the nonnegative tilted masses on the exceptional sets have rates \(\beta_j\in[-\infty,k(\rho)]\) at \(s=\rho\). On the \(j\)-th set replacing this tilt by \(s\) multiplies its integral by \(\exp[((s-\rho)u_j+o(1))L]\). Take an interval around \(\rho\) so small that \(k(s)\ge3k(\rho)/4\) and the background upper rate is at most \(k(\rho)/4\). The full positive integral there must have rate
\[
                   k(s)=\max_{1\le j\le m}(\beta_j+(s-\rho)u_j).
\]
At least one line is finite. A finite maximum of affine functions is affine on some open subinterval. This contradicts the strict convexity of \(k\). No lower bound on the signed mass of any raw packet, or on any chosen Fourier coefficient of it, is needed.

A subsequence of sharp repairs with ratio bounded strictly below two would be a forbidden sequence of the first kind. A fixed rate strictly above \(\rho/2\) in any of the other three criteria is forbidden by the other regimes of the same theorem. The previously realized double-radius constructions attain the matching rates and support ratio in the stated restricted class.

\subsection{How many exterior intervals carry positive signed mass at a fast WT rate}\label{pf-logarithmic-exterior-packets}

Suppose the complete normalized windows of radius \(R\) have excess \(\Delta\le e^{-\gamma R+o(R)}\), \(\gamma>\rho/2\), as in the \hyperref[pf-cost-forced-net-tails]{hard-tail theorem (\S\ref*{pf-cost-forced-net-tails})}. There are \(c_1,c_2,\epsilon>0\) and \(\delta_0\in(0,1)\) such that for each fixed \(0<\delta<\delta_0\), at every sufficiently large radius on the sequence there are at least
\[
                          c_1\log(1/\delta)
\]
intervals inside \([ (\gamma/\rho+\epsilon)R,R]\), of lengths at most \(2\delta R\) and with gaps at least \(\delta R\), each containing an actual subinterval \(I\) with
\[
                      \int_I e^{\rho t}V(t)dt\ge e^{c_2 R}.             \tag{1}
\]
All packets are tested at the same physical tilt. The constants may depend on the given fast sequence, and the starting radius can depend on \(\delta\).

Take a subsequential locally uniform Laplace profile \(k(s)=\lim R^{-1}\log m(s)\), \(m(s)=\int e^{st}V(t)dt\). The \hyperref[pf-single-laplace-exponent]{single-Laplace theorem (\S\ref*{pf-single-laplace-exponent})} gives a fixed \(k_0>0\) with \(k(\rho)\ge k_0\) in all such limits. The profiles are 1-Lipschitz. On a fixed interval \(J_0\) of positive length about \(\rho\), all have \(k(s)>k_0/2\) and \(|s-\rho|<k_0/8\). Shrink \(J_0\) inside the interval of the \hyperref[pf-tilted-spectral-gap]{spectral curvature bound (\S\ref*{pf-tilted-spectral-gap})}, which gives, for small fixed \(h>0\),
\[
          k(s+h)-2k(s)+k(s-h)\ge c e^{-C/h}
\]
with the same constants on the sequence. The hard-tail theorem also gives \(u=k'(s)\ge(\gamma+k(s))/s\) at differentiability points on \(J_0\). Taking \(J_0\) smaller if needed, this is greater than \(\gamma/\rho+2\epsilon\) for fixed \(\epsilon>0\) uniformly over these profiles. The justification of this last bound is uniform: the contribution of the cut reference to the fixed smoothed exponential integral near \(u\) has rate at most \(|s-\rho|\), below every \(k(s)>k_0/2\), while its true uniform error has rate at most \(s u-\gamma\).

For differentiability points \(s<t\) separated by at least \(2h\) in a compact subinterval of \(J_0\), convexity at their midpoint \(v\) gives
\[
        k'(t)-k'(s)\ge
                  [k(v+h)-2k(v)+k(v-h)]/h\ge c e^{-C/h}/h .            \tag{2}
\]
Choose \(h=2C/\log(1/\delta)\). For small \(\delta\) the last quantity exceeds \(3\delta\). Since a convex function is differentiable almost everywhere, one can choose at least \(c_1\log(1/\delta)\) differentiability points in that subinterval with mutual gaps \(\ge2h\), for example on separate subintervals about a grid of mesh \(3h\). The corresponding \(u_i=k'(s_i)\) have mutual gaps larger than \(3\delta\). Form \(I_{i,R}=[(u_i-\delta)R,(u_i+\delta)R]\cap[-R,R]\), with \(\delta<\epsilon\). By \hyperref[pf-cost-forced-net-tails]{localization of the actual signed transform (\S\ref*{pf-cost-forced-net-tails})}, for every fixed \(i\) its signed mass at \(s_i\) is \((1+O(e^{-d_iR}))m(s_i)>0\).

To return all tests to \(\rho\), write \([A,B]=I_{i,R}\), \(h_i=s_i-\rho\), and \(d\mu=e^{\rho t}V(t)dt\). For \(h_i\ge0\),
\[
 \int_{[A,B]}e^{h_i t}d\mu=e^{h_iA}\mu([A,B])
                   +\int_A^B h_i e^{h_i z}\mu([z,B])dz .
\]
For \(h_i<0\), the analogous sum uses \(e^{h_iB}\mu([A,B])\) and \(\int_A^B(-h_i)e^{h_i z}\mu([A,z])dz\). In both cases these positive weights sum to at most \(e^{|h_i|R}\). Some sharp subinterval therefore has \(\rho\)-tilted signed mass at least \((1-O(e^{-d_iR}))e^{-|h_i|R}m(s_i)\), which exceeds \(e^{c_2R}\) with, for example, \(c_2=k_0/4\) at large radii on the subsequence. The number of selected \(i\)'s is fixed after \(\delta\) is fixed. If the assertion failed at infinitely many radii for that \(\delta\), extracting a profile from exactly those radii and applying this argument would be a contradiction. This proves (1).

\subsubsection{Consequences for a signed background and for the set of locations}\label{consequences-for-a-signed-background-and-for-the-set-of-locations}

If one removes intervals of width at most \(\delta R\) so that on every remaining interval the \(\rho\)-tilted signed integral has magnitude \(e^{o(R)}\), at least \(c_1\log(1/\delta)\) such removals are needed. Indeed each interval from (1) must meet a removed interval, and one removed interval cannot meet two indicated subintervals with gaps greater than \(\delta R\). In particular any fixed number of packets of width \(o(R)\) with this signed-primitive condition on the background precludes a rate above \(\rho/2\). The previously known \hyperref[pf-finite-exterior-packets]{finite-packet obstruction (\S\ref*{pf-finite-exterior-packets})} assumed small tilted \textbf{absolute} mass on the entire background. The half-height realizing family has bounded tilted absolute mass and satisfies both criteria.

There is a scale-independent description for each limiting profile. Push normalized Lebesgue measure on a compact subinterval of \(J_0\) forward by \(s\mapsto k'(s)\) on the differentiability points; call the probability measure \(\sigma\). By (2), any source interval of length \(d\) has a preimage of diameter \(O(1/\log(1/d))\) for small \(d\), using \(h=2C/\log(1/d)\). Its \(\sigma\)-mass obeys the same bound. Consequently the closure of the associated physical locations has positive Hausdorff measure for the gauge \(g(d)=1/\log(1/d)\) at sufficiently small \(d\): each interval cover projecting onto these locations has \(1\le C\sum g(d_i)\). This is a quantitative restriction on possible concentration sets; a power-law dimension lower bound would require stronger curvature information.

\subsection{The exponential tilts of the actual subdoubling window}\label{pf-gaussian-window-tilts}

Take the \hyperref[pf-one-percent-repair]{full \(B=199/100\) construction (\S\ref*{pf-one-percent-repair})} with \(p=\delta_a\), \(H=5/4\), and its variance coefficient \(v\). Its normalized real window is \(V_a\), its nonnegative square is \(S_a=V_a*V_a\), and \(m_a(s)=\int e^{st}V_a(t)dt>0\). Define \(s_c>0\) by \(H s_c+v s_c^2/2=\rho\), put \(x_c=H+v s_c\) and \(s_B=(B-H)/v\). One has \(0<s_c<\rho<s_B\). Its signed Laplace rate exists for every real \(s\). With \(r=|s|\), it is
\[
 \lim_{a\to\infty}a^{-1}\log m_a(s)=
 \begin{cases}
 0,&r\le s_c,\\
 Hr+v r^2/2-\rho,&s_c\le r\le s_B,\\
 Br-I(B)-\rho,&r\ge s_B .
 \end{cases}                                                           \tag{1}
\]
Thus the interval of \hyperref[pf-tilted-spectral-gap]{forced strictly convex rates (\S\ref*{pf-tilted-spectral-gap})} about \(\rho\) is explicitly realized inside \((s_c,s_B)\).

Under the physical probability \(e^{s t}S_a(t)dt/m_a(s)^2\), the following limits hold for \(s\ge0\); reflection gives the negative values of \(s\).

\begin{itemize}
\tightlist
\item
  For \(0\le s\le s_c\) the probability converges in total variation to the fixed compact ramp density \(e^{st}A(t)/\int e^{sx}A(x)dx\).
\item
  For \(s_c<s<s_B\), \((t-2(H+vs)a)/\sqrt{2va}\) converges to a standard normal.
\item
  At \(s=s_B\), \((2Ba-t)/\sqrt{va}\) converges to \(|N_1|+|N_2|\) for independent standard normals.
\item
  For \(s>s_B\), \(2Ba-t\) converges to the sum of two independent exponentials of rate \(s-s_B\).
\end{itemize}

At the first transition its finite-width shift can be resolved. For fixed \(h\in\mathbb R\), take
\[
        s_a=s_c+\frac{(5/2)\log a+h}{a x_c},\qquad
        m=\int e^{s_ct}W(t)dt,\qquad d_h=\frac{e^h}{2Hs_c}.
\]
Then \(t/a\) under the actual \(s_a\)-tilted square converges to the measure on \(0,x_c,2x_c\) with respective weights \(m^2,2m d_h,d_h^2\), normalized by \((m+d_h)^2\).

\subsubsection{Tilted masses and distributions}\label{tilted-masses-and-distributions}

Before final normalization the window is \(J=w_a+U_a^{\rm loc}+E_a+pP_a\), where \(w_a=W\mathbf1_{[-a,a]}\), the nonnegative local correction has mass \(O(\delta_a)\) and radius \(u_ca,\ u_c=41/40\), and the signed interpolation correction has \(L^1\) norm \(\le e^{-(\rho+\sigma)a}\) and radius \(u_1a,\ u_1=31/25<H\). One has
\[
 \int e^{st}|w_a(t)|dt\le C_s(1+a)e^{(s-\rho)_+a},\quad
 \int e^{st}|U_a^{\rm loc}(t)|dt\le C \delta_a e^{s u_c a},\quad
 \int e^{st}|E_a(t)|dt\le e^{(s u_1-\rho-\sigma)a}.                 \tag{2}
\]
For \(s<\rho\), \(w_a\) converges in this weighted \(L^1\) norm to \(W\), whose signed Laplace mass is strictly positive. For the positive shoulder, before truncation to \([-Ba,Ba]\), its mass after tilt by \(s>0\) is
\[
        p\,\frac{\sinh(sHa)}{sHa}\,e^{va s^2/2}.
\]
The corresponding normalized location is \(Y+Z\), the independent sum of a tilted uniform on \([-Ha,Ha]\) and a Gaussian of mean \(vas\), variance \(va\). In this representation \(Ha-Y\) converges to an exponential of rate \(s\). The hard cutoff simply conditions the law on \(|Y+Z|\le Ba\).

For \(s<s_B\) this conditioning has probability tending to one, with exponentially small complement for fixed \(s\). At \(s=s_B\) its limit is \(1/2\), and the normalized inward gap on scale \(\sqrt{va}\) converges to a half-normal. For \(s>s_B\) write \(x=Ba-t\). Direct expansion of the Gaussian in the defining plateau convolution shows that the tilted density of the retained shoulder, as a function of \(t\in[0,2Ba]\), is a constant independent of \(t\) times
\[
 e^{-(s-s_B)t}\int_0^{2Ha}e^{-s_B u}
                        e^{-(u-t)^2/(2va)}du .
\]
The last integral is bounded by \(1/s_B\) and tends to \(1/s_B\) at every fixed \(t\). Dominated convergence gives the stated exponential boundary law for one copy. The extracted constant has exponential rate \(Bs-I(B)-\rho\), including \(p\).

The resulting shoulder rate \(h(s)\) equals \(Hs+v s^2/2-\rho\) up to \(s_B\), then \(Bs-I(B)-\rho\). For every \(s>s_c\), it strictly exceeds all three exponents in (2). Up to \(s_B\) this follows from \(H>u_1>u_c>1\) and \(h(s)>0\). After \(s_B\) its slope is \(B>u_1\) and all those strict differences persist. Thus the normalized signed tilt of \(J\) differs in total variation by \(o(1)\) from the positive retained shoulder law. Self-convolution preserves this convergence. For \(s<s_c\) all other weighted masses vanish and the signed law instead converges to the normalized \(W\)-tilt. This still holds at \(s=s_c\): the shoulder's mass there is \(O(a^{-5/2})\), including the \(a^{-3/2}\) in \(p\) and \(1/a\) from the uniform plateau. The convolution of the limiting signed law has the stated positive ramp density. At \(s=0\) the conclusion follows immediately from the known \(L^1\) approximation to \(W\).

At \(s_a\), Taylor expansion yields \(a h(s_a)=(5/2)\log a+h+o(1)\). Hence the shoulder's mass tends to \(d_h\), the raw core's mass tends to \(m>0\), and the other two absolute masses vanish. On the scale \(t/a\), the signed core tends weakly to a mass \(m\) at 0, and the shoulder to a mass \(d_h\) at \(x_c\). The signed variations are uniformly bounded, and their self-convolution gives the three weights above. Finally mass normalization cancels in each tilted probability. The final smoothing is a convolution with a probability supported at distance \(O(\delta_a)\), also after tilt and renormalization. The energy dilation changes \(s\) by \(O(\delta_a)\) on bounded sets and all physical locations by \(O(a\delta_a)=o(1)\). These perturbations preserve (1), all four scaling limits, and the transition on scale \(1/a\). For the total-variation claim on the compact core use continuity of translations and dilations in \(L^1\) on its limiting integrable density.

\subsection{A necessary envelope inequality at macroscopic lags}\label{pf-shoulder-obstruction}

Fix \(0<a<1\), \(a<s<2a\), \(0\le v<s\). Put \(B_R=W\mathbf1_{[-aR,aR]}\), or take this hard core divided by its mass. For every all-lag repair \(V=B_R+E\) with \(V*V\ge0\) and real even \(E\), one has, for all large \(R\),
\[
 \|E\|_2^2+C_{a,s,v}e^{-\rho(s-v)R}
       \|e^{\rho(|\cdot|-vR)_+}E\|_\infty
                 \ \ge\ c_{a,s} R^{-2}e^{-\rho sR}.                    \tag{1}
\]
Infinite norms make the assertion automatic. Compact support of the repair may additionally be imposed. The constants can be chosen uniformly for \(a,s\) in a compact subset of \(0<a<1,\ a<s<2a\), and \(v\) in a compact subrange of \(0\le v<s\).

Indeed, at \(x=sR+O(1)\) the overlap of the hard core consists of \([x-aR,aR]\). Use the \hyperref[pf-strict-loss]{phase-nine macroscopic tail calculation (\S\ref*{pf-strict-loss})}, now with cutoff \(aR\). In units of \(R\) its resonant coefficient is
\[
 C(a,s)=\int_{s-a}^{a}[t(s-t)]^{-3/2}dt>0 .
\]
The two same-frequency tail terms give \(2C(a,s)e^{-\rho x}R^{-2}\Re(c_W^2e^{iyx})\), where \(y\) is the first singularity frequency and \(c_W\ne0\) is the inherited ramp tail coefficient. The opposite-frequency terms have a nonzero frequency in the integration variable and save a power of \(R\) by integration by parts. The pointwise remainder of the tail expansion also saves this power because both legs are uniformly of order \(R\). There is an \(x=sR+O(1)\) in each sufficiently large radius's construction at which \(B_R*B_R(x)\le-c_{a,s}R^{-2}e^{-\rho sR}\). Mass normalization tends to one.

The map \(x\mapsto(|x|-vR)_+\) is 1-Lipschitz. Consequently at that lag
\[
 |B_R*E(x)|\le e^{-\rho(|x|-vR)_+}
          \|e^{\rho|\cdot|}B_R\|_1\,
          \|e^{\rho(|\cdot|-vR)_+}E\|_\infty .
\]
The weighted core norm is bounded uniformly by the critical integrability of the ramp tail. Also \(|E*E(x)|\le\|E\|_2^2\). Positivity of the repaired square proves (1). The convolutions of \(L^2\) functions are continuous, so almost-everywhere positivity suffices.

For any fixed \(1/2<a<1\), choosing \(s=1,v=1/2\) shows in particular that at least one of
\[
 \|E\|_2\gg R^{-1}e^{-\rho R/2},\qquad
 \|e^{\rho(|\cdot|-R/2)_+}E\|_\infty\gg R^{-2}e^{-\rho R/2}
\]
must hold. Thus the half-height rate is an actual ceiling for corrections satisfying both a global \(L^2\) bound \(e^{-\gamma R+o(R)}\) and the envelope \(|E(x)|\le e^{-\gamma R-\rho(|x|-R/2)_++o(R)}\) uniformly, even with unrestricted signs. This excludes moving the hard core past halfway and retaining that favorable envelope at a rate \(\gamma>\rho/2\). A different tail geometry could evade this particular bound. The theorem does not replace the universal \(\rho-d\) upper bound for arbitrary windows.

\section{Autocorrelation error, location, and prescribed cost}\label{sup-cost}

\subsection{Complete WT tables with cost smaller than linear in the autocorrelation error}\label{pf-small-shift-cost}

For every \(1<\sigma\le5/3\) there are bounded even windows \(V\) with exact mass one, exact energy \(4/3\), compact support, and \(V*V\ge0\) everywhere, such that
\[
 \varepsilon=\|V*V-A\|_1+\|V*V-A\|_\infty\longrightarrow0,\qquad
 \inf_{\rm tables}\Delta\ \asymp\ \int_1^\infty x(V*V)(x)\,dx
                                \ \asymp\ \varepsilon^\sigma .
\]
The upper bound is realized up to constants by deterministic symmetric tables meeting both WT covers; the declared radii and window radii are \(O_\sigma(\log(1/\varepsilon))\). The lower bound includes arbitrary admissible tables for the specified window. This gives rates strictly below the linear and \(\varepsilon\log(1/\varepsilon)\) conversions obtained previously. The construction uses signed corrections to the \textbf{table profile}, while the window is smoothed by a positive probability measure.

\subsubsection{Perturbing the window and its tail}\label{perturbing-the-window-and-its-tail}

Write \(k\ge2\) for the real number with \(\sigma=(k+3)/(k+1)\). Fix \(0<\gamma<\rho/2\) and \(0<b<\gamma/(k+3)\). At large source radius \(r\), put
\[
 h=e^{-br},\qquad a=h^k,\qquad p=e^{-\gamma r}=o(ah^3).
\]
Use a \hyperref[pf-localized-repair]{phase-nine localized window (\S\ref*{pf-localized-repair})} \(V_0\) with its complete symmetric table. In centered coordinates the base left shoulder \(P_0\) is zero sufficiently far left and identically one sufficiently far right, with transition contained in \([-C r,C r]\) for a fixed \(C\). Write \(A_0=V_0*V_0\) and \(\Omega_0=K*V_0/2\), where \(K=\delta_0+(2+g_0(s))\mathbf1_{s\ge0}ds\). In these coordinates the full-line left cover is \(V_0*P_0\); evenness of \(V_0\) gives the usual orientation. Inherited estimates give
\[
\begin{gathered}
\|A_0-A\|_\infty+\int(1+|x|)|A_0-A|\,dx=O(p),\\
\|P_0-\Omega_0\|_2^2+\int_0^\infty F_0(s)dK(s)=O(p),
 \quad F_0=V_0*P_0-1\ge0\quad(s\ge0).
\end{gathered}
\]
The shoulder estimate can be used on the full centered line: both profiles vanish before the left support boundary of the uncentered table. The cost identity and the inherited support placement give the displayed estimates. Also \(\|V_0\|_1=O(1)\) and \(\|V_0\|_2^2=4/3\). Uniformly on the full line \(V_0*P_0=O(1)\), because \(K*A_0/2\) is bounded by its atom and bounded density, and convolution of the \(L^2\) residual with \(V_0\) costs \(O(\sqrt p)\).

Let \(L_h=(\delta_{-h}+\delta_h)/2-\delta_0\) and \(f=\delta_0+aL_h\). Then \(f\) is an even probability measure. Put \(Y=V_0*f\), with square \(A_Y=A_0*f*f\ge0\). If \(S\) has distribution \(f*f\), then \(\mathbb E|S|=(2a-a^2)h\), \(\mathbb E S^2=2a h^2\), and \(|S|\le2h\). On \([-1,1]\),
\[
                  A(x)=4/3-2|x|+(2/3)|x|^3
\]
and \(A=0\) outside. The energy-restoring dilation \(c=\|Y\|_2^2/(4/3)\) therefore satisfies
\[
          1-c=\tfrac32(2a-a^2)h+O(ah^3+p)\asymp ah,\qquad c\le1.
\]
Set \(V(x)=c^{-1}Y(x/c)\); its mass, boundedness, compact support, nonnegative square and energy now have their required values.

The autocorrelation error is \(O(ah+p)\) in both norms, by translation of the compact Lipschitz \(A\) (in \(L^1\) use its integrable derivative), dilation, and the estimates on \(A_0\). At the fixed interior point \(x=1/4\), smoothing the polynomial part by \(f*f\) costs \(O(ah^2)\) by its zero first signed moment. Dilation contributes \((1-c)(A+xA')(1/4)+O((1-c)^2)\), and \((A+xA')(1/4)>0\). Thus \(\varepsilon\asymp ah\).

For the exterior first moment \(T\), normalization by \(c\le1\) can only lower the exterior weighted contribution. The \(A_0-A\) term costs \(O(p)\) by the weighted bound. The atom of \(f*f\) at zero contributes no exterior mass from \(A\). The other atoms have total probability \(O(a)\), lie within \(2h\), and the quadratic vanishing of \(A\) at the endpoint bounds their exterior mass by \(O(h^3)\). For a lower bound take \(s\in[1+h/4,1+h/2]\) before dilation. The \(+h\) atom of \(f*f\) has mass \(a(1-a)\), and \(A_0(s-h)\gg h^2\) since \(p=o(h^2)\). The other contributions are nonnegative. After dilation the whole interval remains exterior since \(1-c=O(ah)=o(h)\). Therefore
\[
                                T\asymp ah^3 .                          \tag{1}
\]

\subsubsection{An approximate convolution inverse on the table side}\label{an-approximate-convolution-inverse-on-the-table-side}

Use the even signed measure of mass one
\[
 G=\delta_0-aL_h+a^2L_h^{*2}-a^3L_h^{*3},\qquad
 f*G=\delta_0-a^4L_h^{*4}.
\]
The identity is exact. Its remainder has total variation at most \(16a^4\) and support within \(4h\). The tentative shoulder \(P_1=P_0*G\) retains its constant endpoint values, with transition enlarged by \(3h\). Its cover minus one differs from \(F_0\) by at most \(C a^4\) uniformly on the full line by the preceding bound on \(V_0*P_0\). In particular its deficit is at most \(C a^4\) on the required positive half-line. Let \(D=C' r\) be large enough that the tentative cover is identically one for \(s\ge D\), and define
\[
 P_2=P_1+C_1a^4\,Y*\mathbf1_{[-1,D+1]} .
\]
Its cover increment is \(C_1a^4 A_Y*\mathbf1_{[-1,D+1]}\), nonnegative everywhere. On \(0\le s\le D\) this includes \(\int_{-1}^1 A_Y>1/2\) for large \(r\). Choose \(C_1\) to cover the deficit. The increase in the cover is bounded by \(C_1a^4\) and supported inside a set of length \(O(r)\) on the required half-line. The tentative error also vanishes past \(D\); consequently the full nonnegative excess satisfies
\[
 F_2=Y*P_2-1\ge0\quad(s\ge0),\qquad
       F_2(0)+\int_0^\infty F_2(s)\,ds=O(p+r a^4).
\]
The atom of \(K\) is accounted for here, using the lower bound 1 on its density in the inherited \(F_0\) estimate.

For the squared residual, \(G-f=L_h*(-2a\delta_0+a^2 L_h-a^3L_h^{*2})\). A translation by \(h\) changes \(V_0\) in squared \(L^2\) norm by \(2(A_0(0)-A_0(h))=O(h+p)\). The atom and integrable \(g_0\) in \(K\) thus give \(\|L_h*((\delta_0+g_0)*V_0)\|_2=O(\sqrt{h+p})\), extending \(g_0\) by zero on the negative axis. A translate of the step \(\mathbf1_{[0,\infty)}\) differs by an interval of length \(h\), so its contribution after convolution with \(V_0\) is \(O(h\|V_0\|_2)\). Together these estimates and the bounded total variation of \(G\) give
\[
 \|P_1-K*Y/2\|_2
 \le \|(P_0-\Omega_0)*G\|_2+\|\Omega_0*(G-f)\|_2
 \ll\sqrt p+a\sqrt{h+p}.
\]
The added profile has \(L^2\) norm \(O(a^4\sqrt r)\) by Young's inequality.

\subsubsection{Energy normalization preserves the cost estimate}\label{energy-normalization-preserves-the-cost-estimate}

Set \(P(z)=P_2(z/c)\), in centered coordinates for the normalized \(V\). Its excess is \(F_2(s/c)\); the preceding estimate and the bounded renewal density give \(\int_{[0,\infty)}(V*P-1)dK=O(p+r a^4)\). A finite declared radius \(H=O(r)\) contains both the support of \(V\) and the transition of \(P\) inside \([-H,H]\). Translating the shoulder by \(H\), and placing it at both ends of the table as in the \hyperref[pf-feasible-windows]{complete-table construction (\S\ref*{pf-feasible-windows})}, gives both covers. Enlarging \(H\) to accommodate the correction affects neither the centered residual nor the cover.

For completeness, the dilation error in the ideal shoulder is \(O(|1-c|)\) in \(L^2\). If \(D_c\) denotes push-forward of measures by \(x\mapsto cx\), the difference between \((K*Y)(\cdot/c)\) and \(K*V\) is \((cD_cK-K)*V\). This kernel is
\[
 (c-1)\delta_0 + [g_0(s/c)-g_0(s)]\mathbf1_{s>0}\,ds .
\]
One has \(\int_0^\infty s\,d|Dg_0|(s)<\infty\). Indeed the renewal density \(q=2+g_0\) equals \(\mathbf1_{[0,1]}+\mathbf1_{[0,1]}*q\): it is absolutely continuous off \(1\), has only a finite jump there, and \(q'(s)=q(s)-q(s-1)\) for \(s>1\). Exponential decay of \(g_0\) makes its derivative integrable with this weight. Integrating the variation over the interval with endpoints \(s,s/c\) gives \(\int|g_0(s/c)-g_0(s)|\,ds\le|1-c|\int s\,d|Dg_0|(s)\). Young's inequality with \(\|V\|_2= \sqrt{4/3}\) proves the claim.

It follows that \(\|P-K*V/2\|_2^2=O(p+a^2h+ra^8+(ah)^2)\). The exact normalized WT slack identity for two identical shoulders gives
\[
 \frac43 T\le\Delta
   \le C\big(T+p+r a^4+a^2h+(ah)^2\big).
\]
The exterior term is at most \(eT\); all remaining terms are the two squared residuals and the integrated nonnegative excess. With \(a=h^k,\ k\ge2\), one has \(a^2h\le ah^3,\ ra^4=o(ah^3)\) and \(p=o(ah^3)\). By (1) every table for this window pays at least a constant times \(ah^3\), and the constructed table pays \(O(ah^3)\). Finally \(ah^3=(ah)^{(k+3)/(k+1)}\) and \(\varepsilon\asymp ah\). The case \(k=2\) yields exponent \(5/3\). A compact interior deformation gives a separate \hyperref[pf-quadratic-cost]{quadratic-cost family (\S\ref*{pf-quadratic-cost})}, for which the exterior first moment can be arbitrarily smaller than the cost.

\subsection{The quadratic WT cost conversion is attained by complete finite tables}\label{pf-quadratic-cost}

There are bounded real even windows \(V\), of mass one, energy \(4/3\), and support radius \(r\), with \(A_V=V*V\ge0\) pointwise, for which
\[
 \varepsilon=\|A_V-A\|_1+\|A_V-A\|_\infty\longrightarrow0,\qquad
                 \inf_{\rm admissible\ tables}\Delta\asymp\varepsilon^2 .
\]
The upper bound is achieved to within constants by deterministic symmetric tables satisfying both WT covers and of declared radius \(O(\log(1/\varepsilon))\). Given any fixed \(N>2\), the examples can have exterior first moment \(T=\int_1^\infty x A_V(x)dx=O_N(\varepsilon^N)\). The lower bound uses the actual \(L^1\) error, which is comparable to \(\varepsilon\) in these examples. It matches the quadratic term permitted by the Akwei--Williams normalized stability inequality. This is a statement about cost versus error; it does not identify the largest autocorrelation exponent in window radius.

\subsubsection{Interior deformations and their exact reciprocal shoulders}\label{interior-deformations-and-their-exact-reciprocal-shoulders}

Choose a nonzero real even test function \(E\in C_c^\infty(-1,1)\) with \(E(0)=\int E=0\). For example, take two disjointly supported even pairs of bumps away from zero and subtract their separately normalized densities. For all sufficiently small \(\eta>0\),
\[
              A_\eta=A+\eta E
\]
is nonnegative, is compactly supported on \([-1,1]\), has mass one, and \(A_\eta(0)=4/3\). On the compact support of \(E\) the ramp autocorrelation is strictly positive.

Let \(g=\widehat W=\sqrt{\widehat A}>0\) on the real line. There is a fixed \(\kappa>0\) such that \(B(z)=\widehat E(z)/\widehat A(z)\) is analytic and decreases faster than any polynomial in \(|\Re z|\) uniformly for \(|\Im z|\le2\kappa\). Indeed the ramp transform is \(2(e^{-iz}-1+iz)/(iz)^2\), with removable value at zero, and \(\widehat A(z)=\widehat w_*(z)\widehat w_*(-z)\). On any fixed narrow strip, for large \(|\Re z|\) its modulus is bounded below by \(c(1+|\Re z|)^{-2}\), from the two linear numerator terms. On the remaining compact region choose a sufficiently thin strip by strict positivity on the real line. Integration by parts bounds \(\widehat E\) to all orders there. Reduce \(\kappa\) to be below \(\rho/3\) if necessary.

The multipliers \((1+\eta B)^{\pm1/2}-1\) use the analytic branches equal to zero after subtracting one at \(\eta=0\). They have strip bounds \(C_m\eta(1+|\Re z|)^{-m}\). Fourier inversion on shifted lines yields even real convolution kernels
\[
 f_\eta=\delta_0+k_+,\qquad f_\eta^{-1}=\delta_0+k_-,
 \qquad |k_\pm(x)|\le C\eta e^{-2\kappa|x|}.
\]
They are convolution inverses. Both have mass one because \(\widehat E(0)=0\). Define \(W_\eta=W*f_\eta\). Its square is exactly \(A_\eta\); it is even, real, mass one, and has energy \(4/3\). It has uniformly bounded weighted \(L^1\) and \(L^2\) norms with weight \(e^{\kappa|x|}\), by the ramp tail and Young's inequality. Away from a fixed central interval \(|W_\eta(x)|\le C e^{-\kappa|x|}\).

Write \(\Omega_W=K*W/2\) on the centered full line, with \(K=\delta_0+(2+g_0(s))\mathbf1_{s\ge0}ds\). Then the infinite profile \(P_\eta=\Omega_W*f_\eta^{-1}\) obeys the exact identity
\[
                  W_\eta*P_\eta=K*A/2=1\quad(s\ge0).
\]
The transforms are used only for finite kernels; the real-space associative convolutions with \(K\) are justified by its atom and bounded density, Fubini, and \(L^1,L^2\) of the windows. The equality is pointwise by continuity of \(A\) and of the window-to-profile correlation. The ideal shoulder at \(W_\eta\) for the slack identity is \(\Omega_\eta=K*W_\eta/2=\Omega_W*f_\eta\). One has
\[
                         \|P_\eta-\Omega_\eta\|_2=O(\eta).              \tag{1}
\]
For this, \(\Omega_W=\mathbf1_{[0,\infty)}+Z\) with \(Z\in L^2\), and \(Z\) is \(O(e^{-\kappa'|x|})\) away from the origin at some \(\kappa'>0\). This follows from the two ramp tails, exponential renewal remainder, and the possible \(L^2\) singularity of the atom term \(W/2\) at zero. Convolve \(Z\) with \(k_--k_+\), of \(L^1=O(\eta)\). The convolution of the step with that zero-mass difference is \(O(\eta e^{-2\kappa|x|})\) by the tail bound. This proves (1) and gives the same uniform pointwise tail control for \(P_\eta-\mathbf1_{[0,\infty)}\), possibly at a smaller fixed rate.

\subsubsection{Uniform feasible truncation of the deformed roots}\label{uniform-feasible-truncation-of-the-deformed-roots}

There are fixed \(\gamma>0,\ C<\infty\) and, for all small \(\eta\) and large \(r\), bounded smooth even mass-one windows \(J=J_{\eta,r}\), supported on \([-r,r]\), with
\[
 J*J\ge0,\qquad
 \|J-W_\eta\|_2+\int (1+|x|)|J(x)-W_\eta(x)|dx \le Cp,\qquad
 p=e^{-\gamma r}.                                                       \tag{2}
\]
Here the energy has yet to be normalized. We detail the uniformity because \(W_\eta\) varies with the radius. Fix \(0<\gamma<\kappa/4\) and choose \(\gamma/\kappa<a<1/2\). In the \hyperref[pf-localized-repair]{localized positive-shoulder proof (\S\ref*{pf-localized-repair})} replace the critical tail slope \(\rho\) by \(\kappa\). Choose fixed \(2\gamma<\lambda<\kappa\), a small \(0<\mu<\lambda-2\gamma\) with \((\kappa-\mu)a>\gamma\), and the remaining fixed transition constants as there. The hard core is the mass-normalized \(W_\eta\) cut at \(ar\); the added positive density is proportional to \(\exp[-\mu(\sqrt{x^2+L^2}-L)-r\phi(x/r)]\) on \([-r,r]\), of mixing mass \(p\). Its weighted first absolute moment and \(L^2\) norm are uniformly bounded. The hard-square lower bound comes from \(\|e^{\kappa|\cdot|}W_\eta\|_2=O(1)\) and \(A_\eta\ge0\). On the central band the mixed-term lower bound is uniform because
\[
       \left(\int W_\eta(x)e^{tx}dx\right)^2
                           =\int A_\eta(x)e^{tx}dx\ge1
                 \quad(|t|\le\lambda)
\]
by evenness, mass one and nonnegativity of \(A_\eta\). Continuity fixes the positive sign. All large-\(|x|\) integrals with weight \(e^{\lambda|x|}\) tend to zero uniformly by the uniform \(\kappa\)-weighted bound. The curvature and positive-square estimates in the cited proof use only these constants. Thus its all-lag comparison holds uniformly. The core cutoff costs \(o(p)\) in the two norms in (2), by \(\kappa a>\gamma\). The added component costs \(O(p)\). Finally smooth by an even compact probability kernel narrow enough for error \(p\) in both norms, by strong continuity of translations. Start one unit inside \(r\) to preserve the stated support. Smoothing preserves the nonnegative square and mass. This proves (2).

Take \(\eta=e^{-br}\) with \(0<b<\gamma/(N+1)\). Then \(rp=o(\eta^N)\). By (2), \(A_J=J*J\) differs from \(A_\eta\) in weighted \(L^1\) and uniform norm by \(O(p)\). In particular \(\|J\|_2^2=4/3+O(p)\).

\subsubsection{Finite covers and exact energy}\label{finite-covers-and-exact-energy}

Choose \(B=C_0 r\) large enough that the \(L^2\) norm of \(P_\eta-\mathbf1_{[0,\infty)}\) outside \([-B,B]\) is \(O(p)\). Clip to the indicated constants \(0,1\) and mollify the clipped shoulder with a narrow even probability density supported in \([-1,1]\), keeping its full-line \(L^2\) change at most \(p\). Such mollification is available by the step-plus-\(L^2\) decomposition. The resulting bounded profile \(P_1\) differs from \(P_\eta\) by \(O(p)\) in \(L^2\) and is constant outside \([-B-1,B+1]\). Uniformly on \(s\ge0\), the temporary cover differs from one by \(O(p)\). Indeed \(\|J\|_2\|P_1-P_\eta\|_2=O(p)\), and \((J-W_\eta)*P_\eta\) is \(O(p)\) by splitting \(P_\eta\) into the step and a uniformly bounded \(L^2\) remainder.

For \(D=B+r+2\) this cover is identically one past \(D\). Add \(C_1p\,J*\mathbf1_{[-1,D+1]}\) to the profile, calling the result \(P_2\). The additional cover is nonnegative everywhere. On \(0\le s\le D\) it is at least \(C_1p\int_{-1}^1 A_J\ge C_1p/2\). Choose \(C_1\) once to remove the entire deficit. The resulting nonnegative excess has supremum norm \(O(p)\), including at zero, and integral \(O(rp)\). The added profile has \(L^2\) norm \(O(p\sqrt r)\).

For a zero-mass density \(D_0\), its primitive has supremum norm at most \(\|D_0\|_1\), and \(L^1\) norm at most \(\int|xD_0(x)|dx\), by integrating the appropriate half-tail on each side of the origin. Applying this to \(J-W_\eta\), then bounding the atom and the integrable \(g_0\) terms by their \(L^2\) convolutions, gives \(\|K*(J-W_\eta)\|_2=O(p)\). By (1),
\[
                      \|P_2-K*J/2\|_2=O(\eta+p\sqrt r).
\]

Finally set \(c=\|J\|_2^2/(4/3)=1+O(p)\), \(V(x)=c^{-1}J(x/c)\), and \(P(x)=P_2(x/c)\). Then \(V\) has exact energy \(4/3\), and the excess cover is the preceding excess at \(s/c\), preserving its \(O(rp)\) integral and its \(O(p)\) value at the atom. The ideal shoulder changes under simultaneous dilation by \(O(|c-1|)\) in \(L^2\), since \(\|(cD_cK-K)*V\|_2\ll|c-1|\) for the measure push-forward \(D_c\). The \hyperref[pf-small-shift-cost]{small-shift proof (\S\ref*{pf-small-shift-cost})} gives the direct bound using \(\int s\,d|Dg_0|(s)<\infty\). Thus \(\|P-K*V/2\|_2^2=O(\eta^2+rp^2)\). The exterior first moment is \(O(p)\): the undilated square is \(O(p)\)-close in weighted \(L^1\) to \(A_\eta\), and dilating \(A_\eta\) by \(1+O(p)\) changes that norm by \(O(p)\) uniformly, from its compact support and uniform Lipschitz bound. The same estimates give
\[
           \|A_V-A\|_1=\eta\|E\|_1+O(p),\qquad
           \|A_V-A\|_\infty=\eta\|E\|_\infty+O(p).
\]

Take \(H=O(r)\) large enough to contain the compact window and the entire centered transition of \(P\) within \([-H,H]\); translating and using its two reflected copies gives an ordinary finite symmetric WT table. The exact two-shoulder slack identity now gives \(\Delta=O(T+\eta^2+rp)=O(\eta^2)\). Conversely the \hyperref[pf-strict-loss]{normalized stability estimate of Akwei and Williams, as used in the strict-loss theorem (\S\ref*{pf-strict-loss})}, gives \(\|A_V-A\|_1\le24\sqrt\Delta+31\Delta\) for any admissible table, whence \(\Delta\gg\eta^2\). This establishes the two-sided cost statement and \(T=O(\varepsilon^N)\).

\subsection{Prescribing the tail moment and attaining its joint cost bound}\label{pf-prescribed-tail-cost}

Write \(A\) for the ramp autocorrelation. Given a compact admissible even window \(V\), put \(B=V*V\), \(\varepsilon=\|B-A\|_1+\|B-A\|_\infty\), \(T=\int_1^\infty xB(x)\,dx\), and let \(D(V)\) be the infimum of \(\Delta\) over all covering tables for this window.

\textbf{Theorem.} Fix \(N>2\). Uniformly for small \(\eta>0\) and
\[
             \eta^N\le \tau\le \eta\log(1/\eta)
\]
there is a bounded even finite window of mass one, energy \(4/3\), and nonnegative autocorrelation, such that
\[
    \|B-A\|_1\asymp\varepsilon\asymp\eta,\qquad
    T\asymp\tau,\qquad D(V)\asymp\eta^2+\tau .
\]
A deterministic symmetric table of declared radius \(O_N(\log(1/\eta))\) realizes the upper bound. In particular every power \(\varepsilon^\sigma\) with \(1\le\sigma\le2\) occurs as the optimal table cost for a family of prescribed windows. With logarithmic radius, the upper endpoint for \(T\) has the largest possible order since \(T\le2r\|B-A\|_1\). For every window the two separate lower bounds are the moment bound and normalized stability, which give \(D(V)\gg T+\|B-A\|_1^2\) in the small-error regime. The constructed windows attain both bounds simultaneously up to constants. \hyperref[pf-moment-cost]{Moment identity (\S\ref*{pf-moment-cost})} · \hyperref[pf-strict-loss]{Normalized stability inequality (\S\ref*{pf-strict-loss})}

Allowing the radius to depend on both targets gives the simultaneous exact prescription \(\|B-A\|_1+\|B-A\|_\infty=\eta,\ T=\tau\) for every finite \(\tau>0\). The optimal cost over all windows and tables is \(\Theta(\eta^2+\tau)\), and the sharp radius order is \(\log(1/\eta)+\log^+(1/\tau)+\tau/\eta\). The proof separates the support lengths of the original \(O(p)\) and added \(O(\theta^2)\) excess. A simple zero of the ramp Fourier transform forces the \(\log^+(1/\tau)\) contribution. A second-difference estimate for autocorrelations gives stability in the uniform norm for all admissible tables. A localized Fourier test gives \(\limsup(-\log T)/R\le\rho\) whenever the interior error vanishes, and \(\Delta\gtrsim R^{-1/2}e^{-\rho R}\) for every normalized complete table. \hyperref[pf-prescribed-tail-radius]{Exact prescription and optimal-radius theorem (\S\ref*{pf-prescribed-tail-radius})} · \hyperref[pf-uniform-cost-stability]{Full-norm cost lower bound (\S\ref*{pf-uniform-cost-stability})} · \hyperref[pf-complex-zero-moment]{Fourier-zero moment bound (\S\ref*{pf-complex-zero-moment})} · \hyperref[pf-band-limited-moment]{Localized Fourier test (\S\ref*{pf-band-limited-moment})} · Independent checking of the moving translate

\textbf{Construction.} Use the interior deformation \(A_\eta=A+\eta E\) and the corresponding unnormalized finite window \(J\) and repaired shoulder \(P_0\) from the quadratic construction. Take \(r=C_N\log(1/\eta)\) large enough that \(rp=o(\eta^N)\), where \(p=e^{-\gamma r}\). Set \(B_0=J*J\). We use the following estimates at the stage just before the final energy dilation. \hyperref[pf-quadratic-cost]{Construction and estimates (\S\ref*{pf-quadratic-cost})}

\[
 \begin{gathered}
  B_0\ge0,\quad \textstyle\int B_0=1,\quad \|J\|_1+\|J\|_2=O(1),\qquad
  \|B_0-A_\eta\|_\infty+\int(1+|x|)|B_0-A_\eta|(x)\,dx=O(p),\\
  J*P_0=1+F_0\quad (s\ge0),\qquad 0\le F_0\le Cp,\qquad
  \|P_0-K*J/2\|_2=O(\eta+p\sqrt r).
 \end{gathered}
\]

The shoulder equals the corresponding constant outside a transition interval of length \(O(r)\). On the entire line \(J*P_0\) is bounded since \(K*B_0/2\) is bounded by the atom and bounded density of \(K\), and convolution of the \(L^2\) shoulder error with \(J\) is bounded. Also \(K*J/2\) differs from the step \(\mathbf1_{[0,\infty)}\) by a uniformly bounded \(L^2\) function. This follows from the decomposition of the infinite shoulder and the weighted \(L^1\) and \(L^2\) approximation of its root, by the primitive estimate in the same proof.

Choose a sufficiently small fixed \(c_0>0\) and set
\[
  h=\max(3,\tau/(c_0\eta)),\qquad \theta=\tau/h,\qquad
  L=(\delta_{-h}+\delta_h)/2-\delta_0,quad f=\delta_0+\theta L .
\]
Thus \(\theta\le c_0\eta\), \(h=O(r)\), and \(f\) is an even probability measure. Put \(Y=J*f\). Its square \(B_Y=B_0*f*f\) is nonnegative. Set \(c=B_Y(0)/(4/3)=1+O(p+\theta)\) and \(V(x)=c^{-1}Y(x/c)\). This gives the required mass and energy. The total variation of \(f*f-\delta_0\) is \(O(\theta)\); Young's inequality and the uniform Lipschitz, compact support bounds for \(A_\eta\) give
\[
    \|B-A_\eta\|_1+\|B-A_\eta\|_\infty\le C(p+\theta).
\]
Taking \(c_0\) with \(C c_0<\|E\|_1/2\) yields the two-sided error bounds.

The atom of \(f*f\) at \(+h\) has mass \(\theta(1-\theta)\). After dilation its translate of \([-1,1]\) lies above one and its coordinate is bounded below by a fixed positive multiple of \(h\). Since \(\int_{-1}^1 B_0\ge1-O(p)\), this contributes at least \(c_1\theta h\) to \(T\). For the upper bound the shifted atoms of \(f*f\) have total mass \(O(\theta)\), shifts of at most \(2h\), and \(B_0\) has bounded absolute first moment. The unshifted atom costs \(O(p+|c-1|)\) past one, by the weighted bound and the support and boundedness of \(A_\eta\). Thus \(T\asymp\theta h=\tau\).

\textbf{Covers and slack.} Set \(G=\delta_0-\theta L\), \(P_1=P_0*G\). Then \(f*G=\delta_0-\theta^2L*L\), and \(Y*P_1\) differs uniformly from \(J*P_0\) by \(O(\theta^2)\). Both are one to the right of a common \(D=O(r+h)\). Add \(C_1\theta^2Y*\mathbf1_{[-1,D+1]}\) to \(P_1\) to obtain \(P_2\). The cover increment is nonnegative everywhere and on \([0,D]\) it is at least \(C_1\theta^2\int_{-1}^1B_Y\ge C_1\theta^2/2\). The resulting nonnegative excess has integral \(O(r(p+\theta^2))\) on the required half-line and is \(O(p+\theta^2)\) at zero. Its added support has length \(O(r)\).

The step convolved with \(L\) has \(L^2\) norm at most \(\sqrt{2h}\). The remaining \(L^2\) part of \(K*J/2\) costs a constant. Since \(G-f=-2\theta L\), Young's inequality gives
\[
 \|P_2-K*Y/2\|_2
      \ll \eta+p\sqrt r+\theta\sqrt{1+h}+\theta^2\sqrt r .
\]
Use the shoulder \(P_2(\cdot/c)\) with \(V\). Its excess is the preceding excess at \(s/c\); its ideal shoulder changes by \(O(|1-c|)\) in \(L^2\) by the renewal-density dilation estimate. Both covers follow by placing the shoulder and its reflection within the declared radius. The exact slack identity bounds the cost by a constant times the exterior moment, the two squared residuals and the integrated excess including its atom. Since \(r\theta=O(\eta\log(1/\eta))\), \(r\theta^2=O(\theta h)\), and \(rp=o(\tau)\), the cost is \(O(\eta^2+\tau)\). The two lower bounds in the theorem apply to every table for this \(V\). \hyperref[pf-small-shift-cost]{Dilation bound (\S\ref*{pf-small-shift-cost})} · \hyperref[pf-feasible-windows]{Slack identity (\S\ref*{pf-feasible-windows})}

\subsection{Exact exterior moment at the optimal radius order}\label{pf-prescribed-tail-radius}

For every sufficiently small \(\eta>0\) and \textbf{every finite \(\tau>0\)} there exists an even bounded mass-one window of exact energy \(4/3\) and nonnegative autocorrelation \(B\), with a deterministic symmetric full WT table, such that
\[
 \|B-A\|_1\asymp \|B-A\|_1+\|B-A\|_\infty\asymp\eta,\qquad
 \int_1^\infty xB(x)\,dx=\tau,\qquad D(V)\asymp\eta^2+\tau .
\]
The realized table cost also has this order. In fact the infimum over \textbf{all windows and tables} with prescribed \(\|B-A\|_1+\|B-A\|_\infty=\eta\) and \(T=\tau\) is \(\Theta(\eta^2+\tau)\), by the \hyperref[pf-uniform-cost-stability]{uniform- and integral-norm cost lower bound (\S\ref*{pf-uniform-cost-stability})} and the exact construction below. Write \(\log^+s=\max(0,\log s)\). Its declared radius satisfies
\[
               H=O\!\left(\log(1/\eta)+\log^+(1/\tau)+\tau/\eta\right).
\]
Conversely every such window with error at most \(C\eta\) has support radius
\(\Omega_C(\log(1/\eta)+\log^+(1/\tau)+\tau/\eta)\). All implied constants are independent of the targets. When \(\tau\ge\eta^N\) for fixed \(N\), the middle term is absorbed in the first one. The individual numbers \(\|B-A\|_1+\|B-A\|_\infty\) and \(T\) can both be prescribed exactly, as shown below.

For the small-moment contribution, all sufficiently accurate feasible windows satisfy the quantitative radius lower bound \(R\ge\log(1/\tau)/(\rho-d)\) at large radii for some fixed \(d>0\). \hyperref[pf-strict-exterior-loss]{Nonnegative-square exterior obstruction (\S\ref*{pf-strict-exterior-loss})}

Use the \hyperref[pf-prescribed-tail-cost]{prescribed-window construction (\S\ref*{pf-prescribed-tail-cost})} with \(r=C(\log(1/\eta)+\log^+(1/\tau))\), where \(C\gamma\ge4\). Then \(p=e^{-\gamma r}\le\eta^4\min(1,\tau)^4\), so \(rp=o(\min(\eta^2,\tau))\) uniformly as \(\eta\to0\). In fact \(z^3\log(1/z)\) is bounded for \(0<z\le1\). Take
\[
 h=\max(3,3\tau/(c_0\eta)),\qquad 0\le\theta\le3\tau/h\le c_0\eta.
\]
The radius of \(Y=J*f\) is at most \(r+h\). Neither the energy dilation \(c=1+O(p+\theta)\) nor the perturbation of the unweighted autocorrelation norms depends on \(h\). With \(c_0\) fixed sufficiently small the nonzero interior error is of order \(\eta\), throughout this interval of \(\theta\). At its upper endpoint the \(+h\) atom alone contributes at least \(\theta h/2=3\tau/2\) to the post-dilation moment. At zero the moment is \(O(p)<\tau\). Continuity provides \(\theta\) giving exactly \(\tau\), with \(h\theta\le3\tau\). The independent review gives the moving-cut integral and explicit uniform lower bound behind this interpolation.

Only the longitudinal cover estimate needs further localization for \(h\gg r\). Write \(F_0=J*P_0-1\) on \(s\ge0\), where \(F_0\ge0\), \(\|F_0\|_1=O(rp)\), \(\|F_0\|_\infty=O(p)\). Before the second repair the new excess on this half-line is
\[
            F_0-\theta^2(J*P_0)*L_h*L_h .
\]
The second term is \(O(\theta^2)\) everywhere since \(J*P_0\) is bounded on the full line, and vanishes for \(s>D_0+2h\), where \(D_0=O(r)\) is the old right-hand cutoff. Indeed \(J*P_0=1\) past \(D_0\) and \(L_h*L_h\) has mass zero and support in \([-2h,2h]\). Only this \(O(\theta^2)\) term needs covering. The same nonnegative localized repair as in the construction has supremum \(O(\theta^2)\) and support on the half-line of length \(O(r+h)\). The new excess has nonnegative sign, integral \(O(rp+(r+h)\theta^2)\), and value \(O(p+\theta^2)\) at the atom. Energy dilation changes these estimates by a uniform constant.

The added profile has \(L^2\) norm \(O(\theta^2\sqrt{r+h})\). The translated step error has squared norm \(O(\theta^2h)\); the remaining shoulder norm and dilation remain as in the construction. We have \(\theta\le\min(c_0\eta,\tau)\). If \(\tau\ge\eta\), then \(\log^+(1/\tau)\le\log(1/\eta)\). If \(\tau<\eta\), then \(\theta\log(1/\tau)\le \tau\log(1/\tau)\le\eta\log(1/\eta)\) for small \(\eta\). Hence \(r\theta=o(1)\) uniformly for all \(\tau>0\), while \(h\theta\le3\tau\). Consequently
\[
 (r+h)\theta^2=(r\theta)\theta+h\theta^2=O(\tau)
\]
using \(h\ge3\) and \(\theta\le1\). Also \(rp=o(\tau)\). The two squared residuals and the integrated excess therefore cost \(O(\eta^2+\tau)\). Both shoulders and the compact window fit inside radius \(O(r+h)\). The exact slack bounds \(D(V)\gg T+\|B-A\|_1^2\) give the matching lower cost even for large \(\tau\), since the moment term is unconditional and the normalized \(L^1\)-stability implication is uniform for error \(O(\eta)\).

Finally a window of support radius \(R\) has \(T\le2R\|B-A\|_1\), because \(A=0\) above one and \(B=0\) above \(2R\). The \href{https://github.com/F1Justin/MathLab/blob/48457ced4426d5b3e2db0fe31da29bab92d1e0c2/research/phase-eight/wt/ramp-root.md}{phase-eight relaxed lower bound} gives \(\|B-A\|_{1,\infty}\ge c e^{-\rho R}R^{-3/2}\) for sufficiently large \(R\). Bounded \(R\) cannot yield vanishing error, by monotonicity of the relaxed infimum and the positive lower bound at any fixed larger radius. Taking logarithms yields \(R\gg\log(1/\eta)\). In addition, the \hyperref[pf-complex-zero-moment]{simple Fourier-zero moment bound (\S\ref*{pf-complex-zero-moment})} gives \(T\ge c'e^{-(2\rho+C'\eta)R}\) since the interior error is at most \(C\eta\). Thus \(R\gg\log^+(1/\tau)\) when this logarithm is large. Together with \(R\gg\tau/\eta\), the three lower bounds give the claimed order.

\textbf{Both numerical targets can be exact.} Given error \(\varepsilon>0\) and any \(\tau>0\), put \(e=\|E\|_1+\|E\|_\infty>0\). Fix \(r=C(\log(1/\varepsilon)+\log^+(1/\tau))\), \(h=\max(3,3\tau/(c_0\varepsilon))\), and let the interior deformation coefficient \(u\) range over \([\varepsilon/(2e),2\varepsilon/e]\), independently of \(0\le\theta\le3\tau/h\). For this fixed rectangle choose one smoothing kernel for the starting windows. Indeed \(W_u=W*f_u\) is continuous in \(u\) in weighted \(L^1\) and \(L^2\) by the uniform strip estimates for \(\widehat f_u\) and their \(u\)-derivative. The subsequent fixed-radius cut, mass normalization and addition of the fixed positive component preserve continuity. This compact family admits uniform approximation by a single compact mollifier in the same two norms. The resulting normalized autocorrelations vary continuously in \(L^1\) and \(L^\infty\), by Young's inequality and continuity of dilation on \(L^1\) and on continuous compactly supported functions. The first moment beyond one is also continuous, since for this fixed rectangle all dilated supports lie in a common finite interval.

Uniformly on the rectangle the sum of the two error norms differs from \(ue\) by at most \(C(p+\theta)\). By decreasing \(c_0\), this error is strictly less than \(\varepsilon/4\) and less than \(\varepsilon\|E\|_1/(4e)\). The opposite \(u\)-faces therefore bracket the target \(\varepsilon\), and the two \(\theta\)-faces bracket \(\tau\) as above. The rectangle intermediate value theorem gives a simultaneous zero of the two target differences. For example, subtract that pair of continuous differences from the two coordinates and project each coordinate onto its allowed interval. A Brouwer fixed point lies off every boundary face by the strict signs, so both differences vanish. At that point \(\|B-A\|_1\ge\varepsilon\|E\|_1/(4e)\), \(\|B-A\|_1+\|B-A\|_\infty=\varepsilon\) and \(T=\tau\). The same slack and radius bounds apply with \(\varepsilon\) in place of \(\eta\).

\subsection{Uniform-norm stability from the cover slack and a second difference}\label{pf-uniform-cost-stability}

Let \(V\) be a bounded real single even WT window, of mass one and actual energy \(4/3\), with nonnegative autocorrelation \(B=V*V\). For any admissible table put \(\Delta=\alpha\beta-8/9\), with \(\beta=4/3\), and \(E=B-A\) for the ramp autocorrelation \(A\). For \(0\le\Delta\le1\),
\[
     \|E\|_\infty\le 8(55\mathrm e/2+1/\sqrt2)\sqrt\Delta.             \tag{1}
\]
Together with the existing \(L^1\) estimate and the exterior-moment bound, this implies
\[
       \Delta\gg (\|B-A\|_1+\|B-A\|_\infty)^2+T,\qquad
                        T=\int_1^\infty x B(x)\,dx .                   \tag{2}
\]
The same lower bound holds for arbitrarily large \(\Delta\) when the prescribed error is small: use the unconditional moment bound and the trivial bound \(\Delta\ge1\) in that case. Combined with the \hyperref[pf-prescribed-tail-radius]{simultaneously prescribed windows and tables (\S\ref*{pf-prescribed-tail-radius})}, this determines the order of the infimum over \textbf{all} windows and tables with the two prescribed numbers. All normalized single-even windows are covered, including when a positive uniform error dominates its \(L^1\) error.

The exponent \(1/2\) in (1) is sharp. For the \hyperref[pf-quadratic-cost]{interior deformation examples (\S\ref*{pf-quadratic-cost})} the normalized window autocorrelation satisfies \(\|B-A\|_\infty=\eta\|E_0\|_\infty+o(\eta)\) with a fixed nonzero smooth \(E_0\), while a complete table has \(\Delta=O(\eta^2)\). Thus no uniform bound with an exponent strictly above \(1/2\) can hold in this class.

\subsubsection{The one-sided cover controls negative defects}\label{the-one-sided-cover-controls-negative-defects}

For a fixed even window any finite random table may be replaced by its mean and then averaged with its reflection about its own prescribed table center. Linearity and reflection around the center of the covered interval preserve both cover inequalities, support and plateau. Jensen's inequality only decreases the actual table energy. Thus it suffices to prove the upper bound using the resulting symmetric deterministic table and its \(\Delta'\le\Delta\). The WT definition and reflection and the \hyperref[pf-feasible-windows]{symmetric slack identity (\S\ref*{pf-feasible-windows})} use the same centering.

In the original coordinates let \(\psi\) be the window on \([0,v]\), even about \(v/2\), and \(P\) the left shoulder on \([0,\infty)\) extended by 1 past \(v\). With \(K=\delta_0+q(s)\mathbf1_{s\ge0}\,ds,\ 1\le q\le\mathrm e\), set \(\Omega=K*\psi/2\) and
\[
                F(s)=\int_0^v\psi(y)P(s+y)\,dy-1,\qquad s\ge0 .
\]
The given cover implies \(F\ge0\) up to \(v\), and \(F=0\) beyond \(v\). The exact slack identity gives
\[
    \|P-\Omega\|_{L^2(0,\infty)}^2\le3\Delta'/8,\quad
    \int_{[0,\infty)}F\,dK\le3\Delta'/8 .
\]
The factor \(3/8\) is the inverse of the two identical shoulder contributions multiplied by \(\beta=4/3\). Budget slack, if present, only increases the original cost. Convolving the ideal shoulder back with the window yields \(K*B/2\). The ramp identity \(K*A/2=1\) on the half-line therefore gives
\[
 F(s)-\tfrac12 E(s)
   =\int_0^v\psi(y)(P-\Omega)(s+y)\,dy
          +\tfrac12(q\mathbf1_{[0,\infty)}*E)(s).
\]
The first term is bounded by \(\sqrt{(4/3)(3\Delta'/8)}\) by Cauchy--Schwarz. The second is bounded by \(\mathrm e\|E\|_1/2\). The \hyperref[pf-strict-loss]{normalized \(L^1\) stability bound (\S\ref*{pf-strict-loss})} gives \(\|E\|_1\le24\sqrt{\Delta'}+31\Delta'\le55\sqrt\Delta\). Extend \(F\) evenly by \(F_e(s)=F(|s|)\), and put \(t=(55\mathrm e/2+1/\sqrt2)\sqrt\Delta\). Since \(E\) is even,
\[
       |F_e(s)-E(s)/2|\le t,\qquad E(s)\ge-2t,\qquad
       \int_{\mathbb R} F_e\le 3\Delta/4.                              \tag{3}
\]
For the integral use \(q\ge1\). In particular the error cannot have a deep negative spike.

\subsubsection{A positive peak has a minimum area}\label{a-positive-peak-has-a-minimum-area}

For any real \(L^2\) autocorrelation \(G\), the second difference \(2G(x)-G(x+h)-G(x-h)\) is the correlation of the two translates, distance \(x\) apart, of the same difference of windows. Cauchy--Schwarz thus gives
\[
           |2G(x)-G(x+h)-G(x-h)|\le2(G(0)-G(h)).                       \tag{4}
\]
The ramp autocorrelation is Lipschitz with constant \(\ell=2\), and \(B(0)=A(0)\). Applying (3) gives \(B(0)-B(h)\le\ell|h|+2t\), while \(A(0)-A(h)\le\ell|h|\). Apply (4) to \(B,A\) and subtract, then use (3) again. At \(E(x)=M>0\) it follows that
\[
                F_e(x+h)+F_e(x-h)\ge M-2\ell|h|-4t .
\]
If \(M>8t\), the right side is at least \(M/4\) throughout \(0\le h\le M/(8\ell)\). The nonnegative integral in (3) then implies
\[
             M^2/(32\ell)\le3\Delta/4,\qquad M\le\sqrt{24\ell\Delta}.
\]
Since \(8(55\mathrm e/2+1/\sqrt2)>\sqrt{24\ell}\), this contradicts \(M>8t\). Equation (3) controls the negative part as well, proving (1). The \hyperref[pf-moment-cost]{unconditional first-moment lower bound (\S\ref*{pf-moment-cost})} gives \(\Delta\ge4T/3\); taking the maximum of the two lower bounds proves (2). The argument uses the old \(L^1\) stability theorem and the exact slack identity as inputs, and does not require a regularity assumption on the input window beyond the WT conditions.

\subsection{The exact second-order WT cost of an interior autocorrelation deformation}\label{pf-directional-quadratic-cost}

Let \(A=w_* *\widetilde w_*\), where \(w_*(t)=2(1-t)\mathbf1_{[0,1]}(t)\) and \(\widetilde w_*(t)=w_*(-t)\). Write \(W\) for its mass-one even square root and use the Fourier convention \(\widehat f(\xi)=\int e^{-i\xi t}f(t)\,dt\). Fix a nonzero real even \(E\in C_c^\infty(-1,1)\) with \(E(0)=\int E=0\). Set
\[
 b_E=\mathcal F^{-1}\!\left(\frac{\widehat E}{\widehat A}\right),
 \qquad I b_E(x)=\int_{-\infty}^x b_E(t)\,dt .
\]
Then the optimal directional coefficient for the complete single-even-window WT problem is
\[
 \boxed{\displaystyle
 Q(E)=\frac43\|I b_E\|_2^2
     =\frac{2}{3\pi}\int_{\mathbb R}
       \frac{|\widehat E(\xi)|^2}{\xi^2\widehat A(\xi)^2}\,d\xi .}       \tag{1}
\]
More precisely, every family of normalized feasible windows and tables with
\[
   \|(V_\eta*V_\eta-A)/\eta-E\|_1\longrightarrow0,\qquad\eta\downarrow0,
\]
satisfies \(\liminf\Delta_\eta/\eta^2\ge Q(E)\), where \(\Delta=\alpha\beta-8/9\). A family of bounded smooth windows and deterministic symmetric finite tables attains the limit. It has the same convergence in the uniform norm, exact mass and energy, both table covers and pointwise nonnegative autocorrelation at all lags. The window and declared table radii are \(O_{E,N}(\log(1/\eta))\). For any prescribed \(N>2\) the exterior first moment is \(O_{E,N}(\eta^N)\). In particular (1) is positive for every nonzero direction in the stated class.

\subsubsection{The limiting half-line cover}\label{the-limiting-half-line-cover}

Write \(g=\widehat W=\sqrt{\widehat A}>0\), \(U=\mathbf1_{[0,1)}\,dt\), and \(K=\sum_{\ell\ge0}U^{*\ell}\). This one-sided measure is an atom at zero plus a density between 1 and \(e\), and \(K*A/2=1\) on \([0,\infty)\).

It suffices to take a subsequence on which \(\Delta_\eta/\eta^2\) has bounded limit. Replace a randomized table by its mean and average the two reflected shoulders. Both covers persist and the square budget can only decrease. Translate the shoulder to center the window, putting \(P_\eta=0\) below the original half-line. Set
\[
 d_\eta=P_\eta-K*V_\eta/2,\quad F_\eta(s)=(V_\eta*P_\eta)(s)-1
 \quad(s\ge0),\qquad E_\eta=V_\eta*V_\eta-A .
\]
The ideal shoulder also vanishes below the original half-line by one-sided support of \(K\). Thus the original residual norm is its full-line \(L^2\) norm. The normalized two-shoulder slack gives
\[
 2\|d_\eta\|_2^2+2\int_{[0,\infty)}F_\eta\,dK+D_\eta
       \le\frac34\Delta_\eta,\qquad
 D_\eta=\int_1^\infty (V_\eta*V_\eta)(s)K([0,s-1])\,ds\ge0 .           \tag{2}
\]
For deterministic symmetric tables at their actual budgets (2) is an equality. The exact cover identity is \(F_\eta=V_\eta*d_\eta+K*E_\eta/2\) on the positive half-line. These statements follow from the \hyperref[pf-feasible-windows]{finite-table slack calculation (\S\ref*{pf-feasible-windows})}.

By (2), a further subsequence has \(d_\eta/\eta\rightharpoonup d\) in \(L^2\), and \(F_\eta/\eta\to0\) in \(L^1(0,M)\) for every \(M<\infty\), since \(F_\eta\ge0\) and the renewal density is at least one. We also have \(V_\eta\to W\) strongly in \(L^2\). Indeed, \(\widehat V_\eta^2\to\widehat A\) uniformly. On any compact frequency interval containing the origin, \(g>0\) has a positive minimum and \(\widehat V_\eta\) is real continuous with value 1 at zero. Hence \(\widehat V_\eta\to g\) uniformly there. Exact normalization gives \(\|V_\eta\|_2=\|W\|_2=\sqrt{4/3}\). Testing first against functions of bounded frequency support yields weak convergence, and equality of norms yields strong convergence. For each \(s\), convolution against the translated window therefore gives \(V_\eta*(d_\eta/\eta)(s)\to W*d(s)\), with a uniform bound by Cauchy--Schwarz. The atom of \(K\) passes to the limit in \(L^1\), and convolution against its bounded density passes uniformly. Consequently
\[
                  (W*d)(s)=-\tfrac12(K*E)(s),\qquad s>0 .             \tag{3}
\]
Both sides have continuous representatives. Equations (2) and (3) give the lower bound \((8/3)\inf\|d\|_2^2\) over the real solutions of (3).

\subsubsection{The optimizer of the half-line equation}\label{the-optimizer-of-the-half-line-equation}

The analytic strip bounds for \(\widehat E/\widehat A\) give an exponentially decreasing, smooth, real even \(b_E\) of integral zero. Thus \(I b_E\) is odd and exponentially decreasing. Let \(\mathcal U\) be the real unitary Fourier multiplier \(u=\widehat{\widetilde w_*}/g\). Convolution by \(W\) after \(\mathcal U\) equals convolution by \(\widetilde w_*\).

We claim that the kernel of \(d\mapsto(W*d)|_{(0,\infty)}\) is precisely \(\mathcal U L^2(-\infty,0)\), with full-line zero extension understood. Negative support gives one inclusion immediately. Conversely put \(d=\mathcal U h\) and \(f=\widetilde w_* *h\). If \(f\) vanishes on \((0,\infty)\), then \(f\in H^1(\mathbb R)\) because \(\widehat{\widetilde w_*}=O((1+|\xi|)^{-1})\). Hence \(f-f'\in L^2\) also has negative support. Its Fourier transform is the boundary value of an upper-half-plane Hardy \(H^2\) function. The analytic function
\[
               b(z)=(1-iz)\widehat{\widetilde w_*}(z)
\]
has bounded inverse there. Indeed, \(iz\widehat{\widetilde w_*}(z)=-2(1-\widehat{\widetilde U}(z))\) with \(\widetilde U(t)=U(-t)\). In the open upper half-plane \(|\widehat{\widetilde U}(z)|<1\), and on the real axis the same strict bound holds except at zero, where \(\widehat{\widetilde w_*}(0)=1\). As \(|z|\to\infty\) in the closed upper half-plane, \(\widehat{\widetilde U}(z)=(e^{iz}-1)/(iz)=O(1/|z|)\), so \(b\) stays bounded away from zero also at infinity. The factor \(1-iz\) has its only zero at \(-i\). Division by \(b\) preserves Hardy \(H^2\), giving a continuation of \(\widehat h=\widehat{f-f'}/b\). The half-line Fourier--Hardy characterization yields \(h=0\) on \((0,\infty)\). This proves the claim.

A full-line solution is \(d^0=-(K*W/2)*b_E\). Indeed, \(A*b_E=E\), and \(K*W/2=\mathbf1_{[0,\infty)}+Z\) with \(Z\in L^2\), so \(d^0\in L^2\). The ramp derivative \(w_*'=2(\delta_0-U)\) gives
\[
       (K*w_*/2)'=\delta_0,\qquad K*w_*/2=\mathbf1_{[0,\infty)} .
\]
For the last equality both sides have positive support. Since \(g\overline u=\widehat w_*\), this identity yields \(\mathcal U^*d^0=-I b_E\). One can check this last multiplier identity off zero using \(\widehat K=(1-\widehat U)^{-1}\) there. Both sides lie in \(L^2\), which fixes equality on the full real line. The minimum-norm solution of (3) is therefore the orthogonal projection
\[
 d^*=-\mathcal U\big(\mathbf1_{(0,\infty)} I b_E\big),\qquad
             \|d^*\|_2^2=\tfrac12\|I b_E\|_2^2 .                      \tag{4}
\]
The factor \(1/2\) uses oddness of the primitive. Combining (2)--(4) and Plancherel proves (1) as a lower bound.

\subsubsection{Achieving the coefficient with complete finite tables}\label{achieving-the-coefficient-with-complete-finite-tables}

Use the analytic kernels \(f_\eta^{\pm1}\) with transforms \((1+\eta\widehat E/\widehat A)^{\pm1/2}\). They are an identity atom plus a density \(O(\eta e^{-2\kappa |x|})\) for some fixed \(\kappa>0\), both of mass one. The exact deformed root \(W_\eta=W*f_\eta\) has autocorrelation \(A+\eta E\ge0\) for small \(\eta\). Start with the reciprocal shoulder \(P_\eta^0=(K*W/2)*f_\eta^{-1}\). Its cover is equal to one on \([0,\infty)\). Its residual divided by \(\eta\) converges in \(L^2\) to \(d^0\). In detail, the inverse transform of \((\widehat f_\eta^{-1}-\widehat f_\eta)+\eta\widehat b_E\) has integral zero and is bounded by \(C\eta^2e^{-2\kappa|x|}\) after a fixed strip reduction. Its convolution with the step has \(L^2\) norm \(O(\eta^2)\), and the same holds for its convolution with \(Z\) by Young's inequality.

Now put \(h_*=\mathbf1_{(-\infty,0)}I b_E\) and use the different exact shoulder
\[
           P_\eta^*=P_\eta^0+\eta f_\eta^{-1}*\mathcal U h_* .
\]
The added cover is \(\eta\,\widetilde w_* *h_*\), supported on the negative half-line and continuous, hence zero also at the endpoint. The residual \(d_\eta^*=P_\eta^*-K*W_\eta/2\) obeys
\[
            d_\eta^*/\eta\longrightarrow d^0+\mathcal U h_*=d^*
                         \quad\hbox{strongly in }L^2 .                 \tag{5}
\]
The correction is uniformly exponentially localized. In fact \(I b_E(0)=0\). The negative-side restriction \(h_*\) is continuous and its second distributional derivative is an exponentially decreasing smooth density on the open negative half-line plus a finite atom at zero. Two integrations by parts give \(\widehat h_*(z)=O((1+|\Re z|)^{-2})\) on a fixed narrow strip. There \(u(z)=\widehat{\widetilde w_*}(z)/\sqrt{\widehat A(z)}\) is analytic and bounded by the explicit ramp-transform bounds, and \(\widehat f_\eta^{-1}\) is uniformly bounded. Inversion on the two shifted lines therefore gives \(|(f_\eta^{-1}*\mathcal U h_*)(x)|\le C e^{-c|x|}\). In particular \(P_\eta^*-\mathbf1_{[0,\infty)}\) is uniformly bounded in \(L^2\), with a uniform exponential tail outside a fixed central interval.

Apply the \hyperref[pf-quadratic-cost]{uniform feasible truncation and finite-cover construction (\S\ref*{pf-quadratic-cost})} to \(W_\eta,P_\eta^*\). Here are the errors needed for the exact coefficient. With support parameter \(r\) and \(p=e^{-\gamma r}\) as in that construction, its smooth even mass-one \(J\) has nonnegative square and differs from \(W_\eta\) by \(O(p)\) in \(L^2\) and first-moment weighted \(L^1\). Clipping the new shoulder at distances \(O(r)\) and mollifying costs \(O(p)\) in \(L^2\) by its uniform tail. Because the infinite cover is exactly one, the compact approximation has cover defect \(O(p)\) in uniform norm, by pairing the window difference with the step and the uniformly \(L^2\)-bounded remainder. Adding a positive multiple \(O(p)\) of \(J*\mathbf1_{[-1,D+1]}\), where \(D=O(r)\) contains the interval of defect, enforces the entire cover and changes the shoulder by \(O(p\sqrt r)\) in \(L^2\). The integral of the final nonnegative cover excess against \(K\) is \(O(rp)\). These estimates use only the displayed properties of \(P_\eta^*\).

The ideal shoulder changes by \(O(p)\) in \(L^2\) when \(W_\eta\) is replaced by \(J\), by the atom, the integrable renewal-density remainder and the first absolute moment estimate for the primitive of a zero-mass difference. Consequently, before dilation the final residual differs from \(d_\eta^*\) by \(O(p\sqrt r)\) in \(L^2\). Dilate the window and shoulder together by \(c_\eta=\|J\|_2^2/(4/3)=1+O(p)\) to normalize the energy. The norm of the dilated residual differs from \(\sqrt{c_\eta}\) times the previous norm by \(O(p)\), by the \hyperref[pf-small-shift-cost]{renewal dilation estimate (\S\ref*{pf-small-shift-cost})}. Exterior first moment is \(O(p)\) by the weighted \(L^1\) comparison with the compact \(A+\eta E\) and its uniform Lipschitz bound under dilation. The autocorrelation differs from \(A+\eta E\) in \(L^1\) and uniform norm by \(O(p)\). Placing two reflected copies of the final shoulder at the ends of the finite table gives the actual-budget equality in (2).

Choose \(r=C_{E,N}\log(1/\eta)\) large enough that \(rp=o(\eta^N)\). By (5) the residual norm squared divided by \(\eta^2\) tends to \(\|d^*\|_2^2\), whereas the two remaining terms of (2) divided by \(\eta^2\) tend to zero. This proves attainment and all stated radius and error bounds.

\subsection{The full WT cost at a prescribed interior autocorrelation}\label{pf-exact-interior-cost}

Let \(A=w_* *\widetilde w_*\), \(w_*(t)=2(1-t)\mathbf1_{[0,1]}(t)\), and use \(\widehat f(\xi)=\int e^{-i\xi t}f(t)\,dt\). A target \(B\) in this note is real, even, nonnegative, \(B-A\in C_c^\infty(-1,1)\), \(\int B=1\), \(B(0)=4/3\), and \(\widehat B(\xi)>0\) for all real \(\xi\). Define
\[
 \mathcal C(B)=\lim_{\epsilon\downarrow0}\inf
 \left\{\alpha\beta-\tfrac89:\ \|V*V-B\|_1\le\epsilon,\ 
 (V,\text{table})\text{ complete and normalized}\right\}.               \tag{1}
\]
The infimum includes bounded real even single windows of unrestricted finite radius, exact mass one and energy \(4/3\), pointwise nonnegative autocorrelation, and every admissible table, including randomized tables. The limit exists by monotonicity.

For every fixed real even \(E\in C_c^\infty(-1,1)\) with \(\int E=E(0)=0\), and \textbf{every sufficiently small fixed real} \(\eta\), the target \(B=A+\eta E\) satisfies
\[
 \boxed{\displaystyle
   \mathcal C(B)=\mathcal S(B):=\frac4{3\pi}
       \int_{\mathbb R}\frac{R(\xi)-1-\log R(\xi)}{\xi^2}\,d\xi,\qquad
                R=\frac{\widehat B}{\widehat A}.}                      \tag{2}
\]
Here \(R(0)=1\), \(R'(0)=0\), and \(R-1\) decreases rapidly at real infinity. In (1) the realizing finite tables can achieve convergence of the autocorrelations in uniform and first-moment weighted \(L^1\) norms, with exterior first moment tending to zero. The lower bound requires only the \(L^1\) in (1).

For every target in the full class above, \(\mathcal C(B)\le\mathcal S(B)\). We give a necessary and sufficient condition for equality. Let \(K=\sum_{\ell\ge0}U^{*\ell}\), \(U=\mathbf1_{[0,1)}\,dt\), be the one-sided renewal measure. Split the real even inverse Fourier transform of \(\log R\) into its restrictions \(\ell_+,\ell_-\) to the positive and negative half-lines. Define the convolution exponentials and the one-sided measure
\[
 f_\pm=\exp_*(\ell_\pm),\qquad p=f_+^{-1}=\exp_*(-\ell_+),\qquad
                    \mu=K*p .
\]
Then
\[
              \mathcal C(B)=\mathcal S(B)\quad
                    \Longleftrightarrow\quad \mu\ge0.                  \tag{3}
\]
When \(\mu\ge0\), all complete normalized tables, with any actual window autocorrelation \(C=V*V\), satisfy the global bound
\[
 \Delta\ge\mathcal S(B)
     +\frac4{3\pi}\int_{\mathbb R}
       \frac{(\widehat C-\widehat B)(1-\widehat A/\widehat B)}
            {\xi^2\widehat A}\,d\xi
     +\frac43 D_C,\qquad
 D_C=\int_1^\infty C(s)K([0,s-1])\,ds .                               \tag{4}
\]
All terms in the frequency integral are real. Its multiplier is integrable, so it is continuous in the \(L^1\) distance of the actual autocorrelation from \(B\).

\subsubsection{Causal factors and a covering shoulder}\label{causal-factors-and-a-covering-shoulder}

The ramp transform gives \(\widehat A(\xi)\asymp(1+|\xi|)^{-2}\) on the real line, and the analogous upper and lower modulus bounds on a fixed narrow strip, by its explicit formula and nonvanishing on the real axis. Thus \(R-1\) decreases faster than every polynomial there. For a fixed target reduce the strip until \(R\) is bounded away from zero there, using its positive real minimum and its uniform limit one at horizontal infinity. The continuation of the real branch of \(\log R\) has the same rapid decrease. Its inverse Fourier transform \(\ell\) is smooth, real, even and exponentially decreasing with all derivatives. Moreover \(\int_0^\infty\ell=\int_{-\infty}^0\ell=0\), by \(R(0)=1\). Splitting \(\ell\) and exponentiating gives real finite measures \(f_\pm\) of mass one, equal to \(\delta_0\) plus exponentially decreasing bounded densities on their respective half-lines. The same holds for their inverses. This follows by absolute convergence of the convolution exponential in exponentially weighted \(L^1\), bounding one factor of each nonconstant power in exponentially weighted \(L^\infty\). In particular \(f_-=\widetilde f_+\), \(\widehat f_+\widehat f_-=R\), and \(|\widehat f_+|^2=R\).

For a fixed direction \(E\) at small \(\eta\), \(R=1+\eta\widehat E/\widehat A\), and the weighted density norms just used are \(O_E(|\eta|)\) for \(f_\pm-\delta_0\) and their inverse differences. In that range \(B\ge0\) because the compact support of \(E\) lies strictly inside the positive region of \(A\), and \(R>0\) on the real line.

Write \(K=\delta_0+(2+g_0(s))\mathbf1_{s\ge0}\,ds\), where \(1\le2+g_0\le e\), \(|g_0(s)|\le C2^{-s}\). The measure
\[
                         \lambda=(\mu-K)/2=K*(p-\delta_0)/2
\]
has a bounded exponentially decreasing density on the positive half-line and no atom. Indeed the density \(k=p-\delta_0\) is exponentially bounded, causal and of integral zero. For \(s\ge0\), its convolution with the step is \(-\int_s^\infty k(t)dt\). Its convolution with the integrable renewal remainder has a fixed exponential bound, on decreasing the rate if needed. For \(B=A+\eta E\), \(\|\lambda\|_\infty+\|\lambda\|_1=O_E(|\eta|)\). Thus the atom of \(\mu\) is exactly one and its density on the entire positive half-line is at least \(1-C_E|\eta|\). This proves \(\mu\ge0\) for all sufficiently small \(|\eta|\).

Let \(W_B\) have real positive Fourier transform \(\sqrt{\widehat B}\). It is the even canonical ramp root \(W\) convolved with \(\exp_*(\ell/2)\), so it has mass one, energy \(4/3\), and exponential weighted \(L^1,L^2\) bounds at some positive rate. It is exponentially bounded outside a fixed central interval, by the same property of \(W\) and the bounded exponential density of the extra factor. Define on the centered full line
\[
  \Omega_B=K*W_B/2,\qquad P_B=W_B*\mu/2,\qquad d_B=P_B-\Omega_B=W_B*\lambda .
\]
The bounded density of \(K\), the finite exponentially decaying factors and their absolute moments justify all associative convolutions, e.g.~by testing on compact intervals and applying Fubini. In particular
\[
       W_B*P_B=(K*A/2)*f_-=1\quad\text{on }[0,\infty).                 \tag{5}
\]
Here \(K*A/2=1\) on the positive half-line, while \(f_-\) has mass one and negative support. The residual \(d_B\) is bounded and exponentially decreasing, by convolution against the weighted \(L^\infty\) density of \(\lambda\). Also \(\Omega_B-\mathbf1_{[0,\infty)}\) is \(L^2\) with exponentially bounded tails by the decomposition into the atom, step and exponentially decreasing renewal remainder. These properties will permit finite tables.

\subsubsection{A dual bound for every finite table}\label{a-dual-bound-for-every-finite-table}

Given an arbitrary normalized feasible window \(V\) and its table, the mean-table and reflection reduction gives a deterministic symmetric shoulder at no higher cost. In centered full-line coordinates put \(d=P-K*V/2\), \(F=V*P-1\) on \([0,\infty)\), and \(H_C=K*(C-A)/2\). Then \(F=V*d+H_C\ge0\). The \hyperref[pf-feasible-windows]{normalized slack identity (\S\ref*{pf-feasible-windows})} reads
\[
       \tfrac34\Delta \ge 2\left(\|d\|_2^2+\int F\,dK\right)+D_C,       \tag{6}
\]
with equality for a deterministic symmetric table at its actual budgets. The evenness of \(V\) gives the exact square completion
\[
 \begin{split}
 \|d\|_2^2+\int F\,dK
       &=\|d-V*\lambda\|_2^2+\int F\,d\mu+\mathcal L_\lambda(C),\\
 \mathcal L_\lambda(C)
       &=-\iint C(s-t)\,d\lambda(s)d\lambda(t)
         -\int K*(C-A)(s)\,d\lambda(s).                                
 \end{split} \tag{7}
\]
Indeed \(\int (V*d)\,d\lambda=\langle d,V*\lambda\rangle\) and \(\|V*\lambda\|_2^2=\iint C(s-t)d\lambda(s)d\lambda(t)\). All the \(\lambda\) pairings are finite, and the original two nonnegative slack terms are finite whenever the table has finite cost. The functional in (7) is affine and continuous in \(L^1\). For its two variable pairings the operator bounds are respectively \(\|\lambda\|_\infty\|\lambda\|_1\) and \(\|\lambda\|_\infty+e\|\lambda\|_1\). At \(C=B\), \(d=d_B\) and \(F=0\), the same algebra gives \(\mathcal L_\lambda(B)=\|d_B\|_2^2\). If \(\mu\ge0\), dropping the first two terms on the right of (7) proves a lower bound for each finite table. In particular approaching \(B\) in \(L^1\) is sufficient for this bound even if the support radii diverge or their exterior moments fail to converge.

For the Fourier form of this affine bound, \(\widehat K=(1-\widehat U)^{-1}\) away from zero, \(i\xi\widehat w_*=2(1-\widehat U)\), and \(\widehat\lambda=\widehat K(\widehat p-1)/2\) away from zero. The real multiplier for \(\mathcal L_\lambda(C)-\mathcal L_\lambda(B)\) is
\[
  -|\widehat\lambda|^2-\Re(\widehat K\,\overline{\widehat\lambda})
       =\tfrac14|\widehat K|^2(1-|\widehat p|^2)
       =\frac{1-\widehat A/\widehat B}{\xi^2\widehat A}.
\]
One can regularize \(K\) by \(e^{-as}K(ds)\), \(a\downarrow0\). Its transform is bounded near zero by \(O((a+|\xi|)^{-1})\) from the nonzero mean of \(U\), and bounded elsewhere uniformly for small \(a\). Each finite \(C-B\) is compactly supported, even and of integral zero. Its transform is \(O(\xi^2)\) at zero and integrable on the line since \(\widehat C=|\widehat V|^2\), \(\widehat B=|\widehat W_B|^2\). Dominated convergence and the bounded renewal density justify the passage on both sides. The resulting displayed multiplier is bounded near zero and rapidly decreasing at infinity.

\subsubsection{The cost integral}\label{the-cost-integral}

Plancherel, \(|\widehat K|^2/4=1/(\xi^2\widehat A)\) away from zero, and \(\widehat B/\widehat A=|\widehat f_+|^2\) give
\[
          \|d_B\|_2^2=\frac1{2\pi}\int_{\mathbb R}
                        \frac{|\widehat f_+(\xi)-1|^2}{\xi^2}\,d\xi .
\]
The real signed measure \(h=f_+-\delta_0-\ell_+\) has positive support, zero mass and zero first moment. The last identity follows by differentiating at zero \(\widehat f_+=\exp(\widehat{\ell_+})\), where \(\widehat f_+(0)=1\). The identity \(\int_{\mathbb R}(1-\cos(\xi t))\,d\xi/\xi^2=\pi|t|\), Fubini and positive support give \(\int \Re\widehat h(\xi)\,d\xi/\xi^2=-\pi\int t\,dh(t)=0\). Thus \(2\Re(\widehat f_+-1)\) may be replaced inside this weighted integral by \(2\Re\widehat{\ell_+}=\log R\). Expanding the squared absolute value proves
\[
                       \tfrac83\|d_B\|_2^2=\mathcal S(B).                \tag{8}
\]
Equations (6)--(8) give (4), hence the lower half of (3) whenever \(\mu\ge0\).

\subsubsection{Finite recovery and the positivity criterion}\label{finite-recovery-and-the-positivity-criterion}

For a fixed target use the \hyperref[pf-quadratic-cost]{feasible truncation and finite-cover construction (\S\ref*{pf-quadratic-cost})} on \(W_B,P_B\). Its window argument requires a fixed positive exponential tail rate, \(W_B*W_B=B\ge0\), and a positive lower bound for its real Laplace transform on a compact subinterval of that strip. The last bound follows from \(m_{W_B}(s)^2=\int B(t)\cosh(st)dt\ge1\) and continuity from \(m_{W_B}(0)=1\). These are exactly the hypotheses used there. Consequently, with \(p_r=e^{-c_Br}\), there are smooth bounded mass-one windows \(J\) of radius \(r\) with pointwise nonnegative square and \(J-W_B=O(p_r)\) in \(L^2\) and first-moment weighted \(L^1\). The estimates are uniform over \(B=A+\eta E\) for all sufficiently small \(|\eta|\) by the uniform strip and density estimates above.

Clip \(P_B\) to its two constants at distances \(O_B(r)\) and mollify, with \(L^2\) error \(O(p_r)\) by the exponential tails. The cover differs from its target one by \(O(p_r)\) on the whole positive half-line, using the step plus uniformly \(L^2\) remainder. It is already constant beyond \(D=O_B(r)\). Add a positive multiple \(O(p_r)\) of \(J*\mathbf1_{[-1,D+1]}\) to the shoulder. The window square is pointwise nonnegative and has mass \(1-O(p_r)\) on \([-1,1]\), so this corrects the cover everywhere. Its shoulder norm cost is \(O(p_r\sqrt r)\), and the nonnegative cover surplus has \(K\)-integral \(O_B(rp_r)\). The primitive estimate for the zero-mass difference \(J-W_B\) gives \(\|K*(J-W_B)\|_2=O_B(p_r)\). Dilating the window and shoulder together by \(c_r=\|J\|_2^2/(4/3)=1+O_B(p_r)\) gives exact energy. The residual norm becomes \(\sqrt{c_r}\|d_B\|_2+O_B(p_r\sqrt r)\), by the \hyperref[pf-small-shift-cost]{renewal dilation estimate (\S\ref*{pf-small-shift-cost})}. The actual square differs from \(B\) in weighted \(L^1\) and uniform norm by \(O_B(p_r)\) since \(B\) is compactly supported and Lipschitz. Thus its \(D_C=O_B(p_r)\) by \(K([0,t-1])\le1+et\). Its exterior first moment tends to zero as well. Two reflected copies at the ends of a finite table of declared radius \(O_B(r)\) give both covers and equality in (6). Taking \(r\to\infty\) proves \(\mathcal C(B)\le\mathcal S(B)\), independent of the sign of \(\mu\).

If \(\mu\) fails to be nonnegative, its atom at zero is positive, and its remaining density is bounded. There is a nonnegative \(z\in C_c^\infty(0,\infty)\) with \(\int z\,d\mu<0\), by regularity of locally finite measures. Define the real \(w\) by \(\widehat w=\widehat z/\sqrt{\widehat B}\). Its transform decreases rapidly on a fixed strip, by the same lower ramp and ratio bounds, so \(w\) is smooth, exponentially decreasing and belongs to \(L^2\). The infinite shoulder \(P_B+a w\) has positive-half-line cover \(1+a z\) for every \(a>0\). Its cost inside the parentheses in (6) is exactly
\[
              \|d_B\|_2^2+a\int z\,d\mu+a^2\|w\|_2^2 .
\]
This uses \(d_B=W_B*\lambda\) and \(W_B*w=z\). Choose a fixed small \(a>0\) so the displayed value is strictly smaller than \(\|d_B\|_2^2\). The same finite-recovery procedure now compares the temporary cover to \(1+a z\), with defect \(O_B(p_r)\) and the same nonnegative correction. Its excess converges in \(K\)-integral to \(a\int z\,dK\). The difference from \(a z\) before dilation has \(K\)-integral in absolute value \(O_B(rp_r)\), and \(z(\cdot/c_r)\to z\) uniformly on a fixed compact interval after dilation. The new limiting residual norm is \(\|d_B+a w\|_2\). This proves \(\mathcal C(B)<\mathcal S(B)\) in this case, completing (3).

In a small fixed direction the multiplier in (4) has \(L^1\) norm \(O_E(|\eta|)\). Therefore an autocorrelation error \(o(|\eta|)\) relative to \(A+\eta E\) changes the certified lower bound by \(o(\eta^2)\). Expanding \(R-1-\log R\) gives the \hyperref[pf-directional-quadratic-cost]{optimal directional quadratic coefficient (\S\ref*{pf-directional-quadratic-cost})}, and also every higher coefficient of the prescribed-target limiting cost. For example the cubic term is \(-4\eta^3/(9\pi)\int(\widehat E/\widehat A)^3\,d\xi/\xi^2\). Taking \(r\) a sufficiently large multiple of \(\log(1/|\eta|)\) makes the finite recovery error smaller than any prescribed power of \(|\eta|\).

\subsection{Optimal full-table cost at every smooth interior target}\label{pf-positive-measure-projection-cost}

Let \(B\) belong to the full target class of the \hyperref[pf-exact-interior-cost]{interior cost theorem (\S\ref*{pf-exact-interior-cost})}. Thus \(B\ge0\) is even, \(B-A\in C_c^\infty(-1,1)\), \(B(0)=4/3\), \(\int B=1\), and \(\widehat B>0\) on the real line. Use its cost \(\mathcal C(B)\), entropy integral \(\mathcal S(B)\), signed causal measure \(\mu\), canonical root \(W_B\), and renewal measure \(K\). Then
\[
 \boxed{\displaystyle
 \mathcal C(B)=\mathcal S(B)-\frac23
 \min_{\substack{\tau\ge0,\ \operatorname{supp}\tau\subset[0,\infty)\\
                         \tau-\mu\in H^{-1}(\mathbb R)}}
 \frac1{2\pi}\int_{\mathbb R}\widehat B(\xi)
                         |\widehat{\tau-\mu}(\xi)|^2\,d\xi .}           \tag{1}
\]
The minimizing measure is unique. This evaluates the full cost by a convex Hilbert-space projection even when \(\mu\) changes sign. The minimum in (1) involves only the single target. The left side uses finite, normalized windows and actual complete tables, with only \(L^1\) convergence of the autocorrelations to \(B\).

\subsubsection{The measure and its contact condition}\label{the-measure-and-its-contact-condition}

Write \(\|v\|_B=\|W_B*v\|_2\), an equivalent Hilbert norm on the real space \(H^{-1}(\mathbb R)\) since \(\widehat B(\xi)\asymp(1+\xi^2)^{-1}\). The feasible differences \(v=\tau-\mu\) form a closed convex set: distributional limits preserve support and positivity, and positive distributions are Radon measures. It is nonempty since \(K-\mu\) is an exponentially decreasing bounded density. There is a unique minimum-norm \(v_*\). Put \(\tau_*=\mu+v_*,\ G=B*v_*\in H^1(\mathbb R)\), taking its continuous representative.

Adding \(\delta_x\) to the minimizing measure for any \(x\ge0\) shows from the projection inequality that \(G(x)\ge0\). Subtracting \(\chi\tau_*\) for any compactly supported smooth \(0\le\chi\le1\) is also feasible, because a finite measure belongs to \(H^{-1}\) in one dimension. Hence \(\int G\chi\,d\tau_*=0\), so \(\tau_*\) is carried by the zero set of \(G\) on the closed half-line, including its endpoint. Let \(\chi_R\uparrow1\) be smooth cutoffs equal to one on \([-R,R]\), with uniformly bounded derivatives. Since \(\chi_R G\to G\) in \(H^1\),
\[
     \int_{[0,\infty)} G\,d\mu=-\langle G,v_*\rangle=-\|v_*\|_B^2 .   \tag{2}
\]
Indeed the cutoff integrals on the left equal \(-\langle\chi_R G,v_*\rangle\). The atom of \(\mu\) is positive, its density is bounded and tends to two at infinity, so its negative part has finite mass on a compact set. Monotone convergence on the positive part then proves (2) and \(G\in L^1(0,\infty)\).

\subsubsection{A lower bound for finite windows}\label{a-lower-bound-for-finite-windows}

Choose \(\chi_R=1\) on the entire negative part of \(\mu\) for large \(R\), and let \(v_R=\chi_Rv_*\). Then \(\tau_R=\mu+v_R=\chi_R\tau_*+(1-\chi_R)\mu\) is positive. Also \(v_R\) is a compactly supported finite signed measure and \(v_R\to v_*\) in \(H^{-1}\). The last convergence follows first on smooth compact functions, then by their density and the uniform \(H^{-1}\) multiplier bounds on the cutoffs.

Use \(\lambda_R=(\tau_R-K)/2\), a finite signed measure, in the exact square completion (7) of the interior cost theorem. Its formula remains valid with atoms since the finite window covers and their autocorrelations are continuous. For a sequence of complete windows \(C_m=V_m*V_m\to B\) in \(L^1\), we have in addition \(\|C_m-B\|_\infty\to0\). In fact \(\widehat C_m\to\widehat B\) uniformly, the transforms are nonnegative, and their integrals are all \(2\pi(4/3)\) by the exact energy. Integrating their pointwise minima with \(\widehat B\) gives convergence in frequency \(L^1\), which implies the assertion. Therefore the quadratic measure pairing with \(C_m\) converges even if \(\lambda_R\) has atoms. In the other pairing \(\|K*(C_m-B)\|_\infty\le\|C_m-B\|_\infty+e\|C_m-B\|_1\).

For fixed \(R\), discard the squared residual, the cover surplus against \(\tau_R\), and the nonnegative exterior term. At target \(B\) the reference shoulder \(P_B=W_B*\mu/2\) has exact cover and residual \(d_B=W_B*(\mu-K)/2\), so the affine value left in (7) is \(\|d_B\|_2^2-\|v_R\|_B^2/4\). Passing to the limit in the preceding pairings gives
\[
     \liminf_m\Delta_m\ge\mathcal S(B)-\tfrac23\|v_R\|_B^2,
\]
using \((8/3)\|d_B\|_2^2=\mathcal S(B)\). Let \(R\to\infty\).

\subsubsection{Recovery by complete finite tables}\label{recovery-by-complete-finite-tables}

In the infinite shoulder problem add \(w_{\rm opt}=W_B*v_*/2\) to \(P_B\). Its added cover is \(G/2\ge0\) on the closed positive half-line. For a perturbation \(w\) of the reference shoulder the change in the sum ``residual squared plus integrated cover surplus'' is
\[
                \|w\|_2^2+\int_{[0,\infty)}(W_B*w)\,d\mu .             \tag{3}
\]
This follows by expanding the square using \(d_B=W_B*(\mu-K)/2\). At the displayed increment (2) gives the value \(-\|v_*\|_B^2/4\).

To justify this value with finite tables, take real \(G_i\in C_c^\infty(\mathbb R)\) nonnegative on the closed positive half-line, converging to \(G\) in \(H^1\), in \(L^1(0,\infty)\), and at zero. Construct them by first multiplying by nonnegative \(\chi_R\); for that fixed compactly supported function translate left by \(2\epsilon\) and mollify with a positive kernel supported on \([-\epsilon,\epsilon]\). At every \(x\ge0\) all sampled arguments of \(\chi_RG\) are nonnegative. First let \(\epsilon\downarrow0\), then take a diagonal sequence in \(R\). The half-line \(L^1\) convergence before mollification uses (2); afterwards it follows from uniform convergence on the fixed compact support.

Define \(w_i\) by \(\widehat w_i=\widehat G_i/(2\sqrt{\widehat B})\). Then \(w_i\to w_{\rm opt}\) in \(L^2\), since the inverse multiplier has size \(O(1+|\xi|)\). For each fixed \(i\), analytic continuation on a narrow strip gives exponentially decreasing smooth \(w_i\), and \(W_B*w_i=G_i/2\) on the entire line. The integral in (3) converges to (2) divided by two since \(\mu\) is an endpoint atom plus a bounded density. For each such \(i\), the \hyperref[pf-exact-interior-cost]{finite-cover recovery (\S\ref*{pf-exact-interior-cost})} applied to \(P_B+w_i\) preserves the \(1+G_i/2\) cover to vanishing uniform and integrated error. Its positive correction, exact energy dilation, and two reflected shoulders give actual complete finite tables, with exterior first moment tending to zero and autocorrelations converging to \(B\) in weighted \(L^1\) and uniformly. Taking a diagonal sequence proves the upper bound in (1).

\subsection{Compact support of the optimal WT cover surplus}\label{pf-compact-optimal-surplus}

Fix a target \(B\) from the \hyperref[pf-positive-measure-projection-cost]{positive-measure projection theorem (\S\ref*{pf-positive-measure-projection-cost})}. Let \(\tau_*\) be the optimal positive measure, \(v=\tau_*-\mu\in H^{-1}(\mathbb R)\), and \(G=B*v\in H^1(\mathbb R)\). The optimal positive-half-line cover is \(1+G/2\).

There is a finite \(L_B\) such that
\[
             \operatorname{supp}G\subset[-1,L_B].
\]
On each open half-line \(G'\) has a Lipschitz representative with a finite one-sided trace at zero. The correction \(v\) is a possible atom at zero plus a bounded density supported on \([0,\infty)\), and its density decreases exponentially at positive infinity. For each smooth interior target, including a target with signed reference measure \(\mu\), and every sufficiently large \(r\), there is a complete finite table of declared radius \(O_B(r)\) with
\[
 \|V_r*V_r-B\|_\infty+\|(1+|t|)(V_r*V_r-B)\|_1=O_B(e^{-c_Br}),\qquad
       |\Delta_r-\mathcal C(B)|=O_B(r e^{-c_Br})
\]
for some \(c_B>0\). Both covers and the energy normalization hold exactly.

\subsubsection{A second-order equation for the projection potential}\label{a-second-order-equation-for-the-projection-potential}

The projection gives \(G\ge0\) on \([0,\infty)\), and \(\tau_*\) is concentrated on its zero set there. Since \(B\) is supported on \([-1,1]\) and \(v\) on \([0,\infty)\), distributional convolution already gives \(G=0\) on \((-\infty,-1)\). Write \(\mu=\delta_0+m(t)\mathbf1_{t>0}\,dt\), where \(m\) is bounded and tends to two.

The inverse covariance multiplier has the expansion
\[
 \frac1{\widehat B(\xi)}
   =\frac{\xi^2}{4}+\frac{\xi\sin\xi}{2}
            +\frac{\cos\xi-\cos(2\xi)}2+M_B(\xi),\qquad M_B\in L^2.     \tag{1}
\]
In fact \(M_B(z)=O((1+|\Re z|)^{-1})\) on a fixed narrow horizontal strip. To see this, \(1/\widehat B-1/\widehat A\) is rapidly decreasing there since \(\widehat B/\widehat A-1\) is rapidly decreasing and the ratio is bounded away from zero. Put \(u(z)=\widehat U(z)=(1-e^{-iz})/(iz)\) and \(u_-(z)=u(-z)\). The identity \(1/\widehat A=z^2/[4(1-u)(1-u_-)]\) gives at horizontal infinity the expansion of the reciprocal product through degree two in \(u,u_-\), with error \(O(|z|^{-3})\) before multiplying by \(z^2/4\). The linear and quadratic terms give exactly the two trigonometric expressions in (1). All functions are analytic on a smaller fixed strip, using the removable value at zero.

Put \(J=\mathcal F^{-1}[(1/\widehat B-\xi^2/4)\widehat G]\). At first \(J\in L^2\) by \(G\in H^1\) and the multiplier bound \(O(1+|\xi|)\). In distributions on the full line,
\[
                       v=-G''/4+J.
\]
On \(x>0\) this gives \(G''=q\,dx-4\tau_*\), where \(q=4(m+J)\) has \(L^2\) norm bounded uniformly on all positive intervals of length one. On the open set \(\{x>0:G(x)>0\}\) one has \(G''=q\).

For completeness, the one-dimensional contact condition removes every singular measure in \(G''\) on the open half-line. Locally \(G'\) has bounded variation since \(G''\) is a Radon measure. At each contact point \(x>0\), its two traces satisfy \(G'(x-)\le0\le G'(x+)\), by nonnegativity of \(G\) and \(G(x)=0\). The nonpositive jump imposed by \(G''\le q\,dx\) forces both traces to be zero. On each open positive component \(G'\) is absolutely continuous locally, with derivative \(q\). There are no jumps anywhere, so take the continuous representative of \(G'\). On a compact \([u,w]\subset(0,\infty)\), integrate \(q\) on the intersections with these components. Every complete component inside \([u,w]\) contributes zero by its two zero endpoint derivatives and integrability of \(q\). The partial components at the endpoints contribute \(G'(w)-G'(u)\) in total, also when the two endpoints lie in one component. Summation is absolutely convergent by \(\int_u^w|q|<\infty\). Hence
\[
          G''(x)=q(x)\mathbf1_{\{G>0\}}(x)\quad\text{a.e. on }(0,\infty)
\]
as a weak derivative, and \(G\in H^2_{\rm loc}(0,\infty)\). In particular \(G'\) is uniformly \(1/2\)-Hölder on positive intervals of unit length. Since \(G'\in L^2\), this implies \(G'(x)\to0\) uniformly on the positive tail.

\subsubsection{The end of the positive region}\label{the-end-of-the-positive-region}

Inverting (1) decomposes \(J\) into
\[
 \tfrac14[G'(x-1)-G'(x+1)]
   +\tfrac14[G(x-1)+G(x+1)-G(x-2)-G(x+2)]
   +\mathcal F^{-1}(M_B\widehat G)(x).
\]
The last function is continuous and tends to zero, since \(M_B\widehat G\in L^1\) by Cauchy--Schwarz. The other terms tend to zero at positive infinity by \(G\in H^1\) and the preceding derivative estimate. Thus \(q=4(m+J)\) has essential infimum at least \(2\) on some sufficiently far positive half-line. Every positive component wholly in that region has \(G''\ge2\). A bounded component with two zero endpoints is impossible by strict convexity. An unbounded component would make \(G'\) grow without bound. At most the component crossing the start of the region can meet it, and that component must terminate at a finite point. This proves the stated compact support.

On \((-\infty,0)\), \(G''=4J\in L^2\). On \((0,\infty)\), the compact support and the preceding weak derivative formula now give \(G''\in L^2\). In particular \(G'\) is bounded on both sides and has finite traces at zero. The displayed inversion formula then gives a bounded \(J\) everywhere up to null sets. Hence \(G''\) is bounded on both open half-lines, proving the Lipschitz derivative assertion. The sole possible singular measure in the full-line \(G''\) is its derivative jump times \(\delta_0\). Thus \(v\) is also an atom at zero plus a bounded density. More specifically the density of \(\tau_*\) on \(x>0\) is \((m+J)\mathbf1_{\{G=0\}}\).

The compact support and finite measure \(G''\) imply \(|\widehat G(z)|\le C_B(1+|\Re z|)^{-2}\) on the chosen strip, by integrating the second derivative as a distribution. Consequently \(M_B\widehat G=O_B((1+|\Re z|)^{-3})\) there. Inverting on shifted horizontal lines gives an exponentially decreasing physical-space remainder. Outside the compact supports of \(G''\), the translates of \(G'\), and the translates of \(G\), this remainder is the entire correction \(v\). This proves the exponential tail.

\subsubsection{Direct recovery of optimal cost}\label{direct-recovery-of-optimal-cost}

The optimal infinite shoulder is
\[
             P_{\rm opt}=P_B+\tfrac12 W_B*v,\qquad P_B=W_B*\mu/2 .
\]
The new increment is \(L^2\) and exponentially bounded outside a fixed central interval. For the atom use the tail of \(W_B\), and for the density use the weighted \(L^1\) bound of \(W_B\) and the exponentially weighted \(L^\infty\) bound of the density of \(v\). The surplus on the positive half-line is \(G/2\), compactly supported and Lipschitz, with its actual endpoint value at zero. The projection identity gives exactly \(\mathcal C(B)\) for this infinite shoulder.

Use the \hyperref[pf-exact-interior-cost]{finite recovery for an interior target (\S\ref*{pf-exact-interior-cost})} with this single shoulder for all radii. Its window approximation has error \(p_r=O_B(e^{-c_Br})\) in first-moment weighted \(L^1\) and \(L^2\). Clip the shoulder to its constants at distances \(O_B(r)\) and mollify with \(L^2\) error \(O_B(p_r)\), using its exponential tails. Before the positive cover correction the discrepancy from \(1+G/2\) on the positive half-line is \(O_B(p_r)\) uniformly. Past distance \(O_B(r)\) the cover equals one and the prescribed surplus vanishes. The same nonnegative square correction ensures both covers and changes the shoulder by \(O_B(p_r\sqrt r)\) in \(L^2\). The \(K\)-integral of the difference of the actual and prescribed surplus is \(O_B(rp_r)\) in absolute value. Under the exact-energy dilation \(1+O_B(p_r)\), the change in \(G\) is \(O_B(p_r)\) in uniform and \(L^1\) norms by compact support and Lipschitz continuity. The atom value is preserved under dilation. The \hyperref[pf-small-shift-cost]{renewal dilation bound (\S\ref*{pf-small-shift-cost})} gives a change of \(O_B(p_r)\) in the residual norm, in addition to its simultaneous length rescaling. The exterior slack is \(O_B(p_r)\), as is the final autocorrelation error in the two stated norms. The exact symmetric-table slack identity now gives \(|\Delta_r-\mathcal C(B)|=O_B(rp_r)\), as claimed.

\subsection{Interior targets with an arbitrarily small fraction of the exact-cover cost}\label{pf-vanishing-entropy-ratio}

Use the complete normalized cost \(\mathcal C(B)\), the spectral integral \(\mathcal S(B)\), and the target class of \hyperref[pf-exact-interior-cost]{the prescribed autocorrelation theorem (\S\ref*{pf-exact-interior-cost})}. There are targets \(B_a\), for arbitrarily small \(a>0\), such that
\[
 \|B_a-A\|_1+\|B_a-A\|_\infty+
      \sup_{\mathbb R}|\widehat B_a/\widehat A-1|\longrightarrow0,\qquad
 0<\mathcal S(B_a)\asymp a^5,\qquad
 0\le\frac{\mathcal C(B_a)}{\mathcal S(B_a)}=O(a^2).                    \tag{1}
\]
In particular the sufficient smallness of a fixed smooth direction for the exact entropy formula is genuinely direction dependent. Even the simultaneous physical and relative spectral norms in (1) allow an arbitrarily large factor between the exactly covering shoulder cost and the optimal cost with both WT inequalities. The construction uses a nonnegative causal factor and a nonnegative smooth surplus on the actual covering half-line.

\subsubsection{A normalized perturbation concentrated on two short intervals}\label{a-normalized-perturbation-concentrated-on-two-short-intervals}

Fix a nonzero nonnegative \(\psi\in C_c^\infty(0,1)\), put \(m_1=\int\psi\), \(m_2=\int\psi^2\), take \(u=1/4\) and \(w=a^3\). Let
\[
  h_1(t)=a\left[\psi\left(\frac{t-u-2w}{w}\right)
                   -\psi\left(\frac{t-u}{w}\right)\right] .
\]
Write \(Ih(t)=\int_{-\infty}^t h\). Then \(h_1\) has zero mass,
\[
  \int t h_1(t)\,dt=2aw^2m_1,\quad
  \|h_1\|_2^2=2a^2w m_2,\quad
  -Ih_1\ge0,\quad \|Ih_1\|_2=O(aw^{3/2}).
\]
Indeed the negative pulse comes first, followed after a gap by its exact positive translate. Its primitive vanishes outside an interval of length \(3w\), and its magnitude is at most \(aw m_1\).

Choose a fixed \(\theta\in C_c^\infty(1/2,3/4)\) with \(\int\theta=0\), \(m=\int t\theta(t)dt>0\), such as the negative derivative of a nonzero nonnegative bump. Put \(d=\|h_1\|_2^2/4-\int t h_1(t)dt>0\) for small \(a\), and choose
\[
     b=\frac{2d}{m+\sqrt{m^2-\|\theta\|_2^2d}}=O(a^2w),
                    \qquad h=h_1+b\theta .
\]
The disjoint supports give \(\int h=0\), \(\int t h(t)dt=\|h\|_2^2/4\). Since \(w_*(t)=2(1-t)\) on the support of \(h\), \(v=w_*+h\) has mass one and energy \(4/3\). It is nonnegative for small \(a\) by positivity of the ramp on the fixed compact region of the perturbation. Set \(B_a=v*\widetilde v\). This is real, even, nonnegative, of mass one and value \(4/3\) at zero. The difference from \(A\) is smooth and compactly supported strictly inside \((-1,1)\) because each cross term has a factor supported strictly inside \((0,1)\). Its \(L^1\) and uniform norms tend to zero by Young's inequality, using \(\|h\|_1=O(aw)\) and boundedness of \(v,w_*\).

The one-sided factor of \(\widehat B_a/\widehat A\) is
\[
                   f=\delta_0+K*h'/2,\qquad v=w_* * f.                 \tag{2}
\]
Indeed \(w_* * K/2=\mathbf1_{[0,\infty)}\). The nonconstant part of \(f\) has \(L^1\) norm \(O(a)\). Indeed the atom of \(K\) contributes \(h'\), of \(L^1\) norm \(O(a)\), the step contributes \(2h\), and the integrable renewal remainder contributes \(g_0*h'\). It is exponentially decreasing for each fixed \(a\). The integral of \(K*h'\) is zero by the same decomposition and \(\int h=\int h'=0\). Thus \(f\) has mass one and an inverse supported on the positive half-line by the Neumann series. Its Fourier modulus squared is \(R_a=\widehat B_a/\widehat A=1+O(a)\) uniformly, which in particular proves strict positivity of \(\widehat B_a\). The causal logarithm \(\log_* f=\sum_{n\ge1}(-1)^{n+1}(f-\delta_0)^{*n}/n\) converges in \(L^1\). Together with its reflection it has Fourier transform \(\log R_a\), by continuation from zero of the real identity. Therefore \(f\) agrees with the factor \(f_+\) of the prescribed-target theorem.

For this target the exact-cover reference cost is
\[
        \mathcal S(B_a)=\tfrac83\|I(f-\delta_0)\|_2^2
                        =\tfrac23\|K*h\|_2^2
                        \sim\tfrac43m_2\,a^2w .                        \tag{3}
\]
The first equality is the causal-factor formula of that theorem. For the last, subtract \(h_1\) from \(K*h\). The term \(b\theta\) has \(L^2\) norm \(O(a^2w)\), the step contributes \(2Ih_1+2bI\theta\), and the renewal remainder has \(L^2\) norm \(O(\|g_0\|_2\|h\|_1)=O(aw)\). Their sum is \(o(a\sqrt w)\). This proves (3).

\subsubsection{A nonnegative cover surplus cancels the leading residual}\label{a-nonnegative-cover-surplus-cancels-the-leading-residual}

Write \(g_a=\sqrt{\widehat B_a}\), \(W_a=\mathcal F^{-1}g_a\) and \(P_a\) for the exactly covering reference shoulder of the prescribed-target theorem. Its residual \(d_a=P_a-K*W_a/2\) obeys, away from real frequency zero,
\[
  g_a(\xi)\widehat d_a(\xi)
     =\frac{\widehat K(\xi)}{\overline{\widehat K(\xi)}}\,
          \overline{\widehat f(\xi)}\,\frac{\widehat h(\xi)}{i\xi}.
                                                                         \tag{4}
\]
Indeed \(\widehat d_a=g_a\widehat K(\widehat f^{-1}-1)/2\), while
\(\widehat f-1=i\xi\widehat K\widehat h/2\) and
\(\widehat A|\widehat K|^2/4=1/\xi^2\). Put \(T=\widehat K/\overline{\widehat K}\). On the real line \(|T|=1\) almost everywhere and \(|T-1|\le C/(1+|\xi|)\). The latter estimate follows at infinity from \(\widehat K=(1-\widehat U)^{-1}\), \(\widehat U=O(1/|\xi|)\), and elsewhere from the modulus-one bound. Uniformly in small \(a\), \(g_a^{-1}\le C(1+|\xi|)\) by (2).

Now prescribe the actual excess \(z=-Ih_1\), a nonnegative smooth function supported in \((0,1)\). Add to the shoulder the real function \(y\) with \(\widehat y=\widehat z/g_a\), so \(W_a*(P_a+y)=1+z\) on every nonnegative lag. For fixed \(a\), \(y\) is exponentially decreasing by inversion in a narrow zero-free strip, since \(z\) is smooth and compactly supported. By (4),
\[
   g_a(\widehat d_a+\widehat y)
    =(T\overline{\widehat f}-1)\widehat{Ih_1}
                         +bT\overline{\widehat f}\,\widehat{I\theta}.
\]
Using \(\|\widehat f-1\|_\infty=O(a)\), the bound on \(T-1\), and Plancherel gives
\[
 \|d_a+y\|_2\le C\big(\|Ih_1\|_2+a\|h_1\|_2
                  +b(\|I\theta\|_2+\|\theta\|_2)\big)
          =O\big(aw^{3/2}+a^2\sqrt w+a^2w\big).
\]
The only other nonzero contribution to the limiting slack is the actual cover integral. The renewal density is at most \(e\) and \(z\) avoids the atom, hence \(0\le\int z\,dK=O(aw^2)\). For each fixed \(a\), the finite recovery of a shoulder with smooth compact nonnegative surplus gives
\[
 \mathcal C(B_a)
    \le \tfrac83 \left(\|d_a+y\|_2^2+\int z\,dK\right)
     =O\big(a^2w^3+a^4w+aw^2\big).
\]
In that recovery the complete tables have exact energy, both covers, and globally nonnegative window autocorrelation converging to \(B_a\) in weighted \(L^1\) and uniform norm. The limiting cost bound is for each fixed target and so requires no common cutoff radius in \(a\). With \(w=a^3\), its right side is \(O(a^7)\), proving (1) by (3). In particular the causal dual measure \(K*f^{-1}\) has negative part for every sufficiently small \(a\), by the exact positivity criterion.

\subsection{A one-interval renewal isometry and the real-space WT cost}\label{pf-renewal-isometry}

Let \(U=\mathbf1_{[0,1)}\,dt\) and \(K=\sum_{n\ge0}U^{*n}\). For every real \(h\in L^2[0,1]\) of integral zero, extended by zero,
\[
                            \boxed{\|K*h\|_{L^2(\mathbb R)}=\|h\|_2.}    \tag{1}
\]
Thus the renewal transform on the codimension-one subspace of individual source intervals preserves all inner products by polarization. Akwei's original ramp-duality argument already establishes constancy of the associated autocorrelation weight on the first window. The telescoping calculation below gives a direct norm proof and identifies the resulting physical-space WT cost. \href{https://github.com/johnakwei/Science}{Akwei's description of the first-window weight}

Set \(f=K*h\), \(F(x)=\int_{-\infty}^x f\), and \(b(x)=F(x)-F(x-1)=U*f(x)\). They vanish on the negative half-line. By mass cancellation in the constant renewal-density term, \(f\) is exponentially decreasing for \(x>1\) and is \(L^2\) on \([0,1]\). In particular \(F\) tends to a finite limit \(a\) at infinity. The renewal equation gives \(h=f-b\), and \(f(x)=b(x)\) for \(x>1\). Using \(f(x+1)=F(x+1)-F(x)\) for positive \(x\),
\[
\begin{split}
  2\int f(x)F(x-1)\,dx
    &=\int_0^\infty
         \big[F(x+1)^2-F(x)^2-f(x+1)^2\big]\,dx\\
    &=a^2-\int_0^1 F(x)^2dx-\int_1^\infty f(x)^2dx .
\end{split}
\]
The second equality follows by first telescoping on a bounded interval. Also \(2\int fF=a^2\). Subtracting gives
\[
            2\int fb=\int_0^1F^2+\int_1^\infty f^2=\int b^2,
\]
because \(b=F\) before one and \(b=f\) after one. Hence \(\|f-b\|_2^2=\|f\|_2^2\), proving (1).

\subsubsection{Exact cost in terms of the compact causal factor}\label{exact-cost-in-terms-of-the-compact-causal-factor}

For a \hyperref[pf-exact-interior-cost]{smooth interior target (\S\ref*{pf-exact-interior-cost})}, let \(u_B=w_* * f_+\) be the \href{smooth-capacity-boundary-mass.md}{compact factor supported in \([0,1]\)}. Its integral is one and its energy is \(4/3\). If \(h=u_B-w_*\), the identity \(K*w_*/2=\mathbf1_{[0,\infty)}\) gives \(K*h/2=I(f_+-\delta_0)\). The causal-factor formula for the spectral entropy and (1) therefore yield
\[
 \boxed{\displaystyle
      \mathcal S(B)=\tfrac23\|u_B-w_*\|_2^2
             =\tfrac83\left(\int_0^1t\,u_B(t)\,dt-\tfrac13\right).}     \tag{2}
\]
For the last equality, use \(w_*(t)=2(1-t)\) on the whole support and \(0=\|u_B\|_2^2-\|w_*\|_2^2=2\int w_*h+\|h\|_2^2\). In particular the signed first moment of the compact minimum-phase factor is at least \(1/3\), with equality exactly at the ramp.

If \(v_*=\tau_*-\mu\) is the optimal measure correction and \(W_B\) the mass-one even spectral root, the \hyperref[pf-positive-measure-projection-cost]{projection theorem (\S\ref*{pf-positive-measure-projection-cost})} becomes
\[
       \mathcal C(B)=\tfrac23\big(\|u_B-w_*\|_2^2-\|W_B*v_*\|_2^2\big).
\]
Whenever \(\mu\ge0\), including every sufficiently small fixed smooth direction, the cost is exactly the first squared distance times \(2/3\). The minimizing correction has the mass identity
\[
          v_*(\mathbb R)=-\tfrac12\|W_B*v_*\|_2^2 .
\]
Indeed it is a finite measure by \hyperref[pf-compact-optimal-surplus]{regularity of the optimal surplus (\S\ref*{pf-compact-optimal-surplus})}. Since \(B*\mu=2\) on its support \([0,\infty)\),
\(\int (B*v_*)\,d\mu=2v_*(\mathbb R)\). Fubini holds because \(B\) is bounded with compact support, \(\mu\) an atom plus a bounded density, and \(v_*\) finite. The contact identity for the projection identifies the same integral with \(-\|W_B*v_*\|_2^2\).

\section{Finite tables, window laws, and interval capacity}\label{sup-tables}

\subsection{Exact optimal table cost for every compact WT window}\label{pf-every-window-table-dual}

Fix a bounded real even window \(V\), supported on \([-r,r]\), of mass one and energy \(4/3\), and suppose \(C=V*V\ge0\) pointwise. Let \(\Delta_{\rm tab}(V)\) be the infimum of \(\alpha\beta-8/9\) over all complete finite WT tables for this \textbf{fixed actual window}, with unrestricted declared table radius. The renewal measure \(K=\delta_0+q(s)\mathbf1_{s>0}ds\) has \(1\le q\le e\) and \(q(s)=2+O(2^{-s})\). Set
\[
\begin{gathered}
H_C=K*(C-A)/2,\quad D_C=\int_1^\infty C(s)K([0,s-1])\,ds,\\
L_\lambda(C)=-\iint C(s-t)\,d\lambda(s)d\lambda(t)-2\int H_C\,d\lambda .
\end{gathered}
\]
Then
\[
 \boxed{\displaystyle
  \Delta_{\rm tab}(V)
   =\tfrac43D_C+\tfrac83
    \sup_{\substack{\lambda\ {\rm compact\ real\ measure\ on}\ [0,\infty)\\
                                   K+2\lambda\ge0}} L_\lambda(C).}       \tag{1}
\]
Real zeros of the window transform and smoothness of the actual autocorrelation play no role. The affine supremum in (1) depends on the window through \(C\) alone. It admits a countable family of tests, and its increasing integer-horizon values converge to the exact optimum. For every finite horizon the positive dual measure attaining that horizon's value is unique and lives on the zero set of its optimal half-line cover surplus.

\subsubsection{From a finite table to the half-line problem and back}\label{from-a-finite-table-to-the-half-line-problem-and-back}

Work on the centered real line. Let \(\Omega=K*V/2\), define \(d=P-\Omega\) for a shoulder \(P\), and put \(F=V*d+H_C\) on \([0,\infty)\). Then \(F=V*P-1\) on this half-line. The normalized two-shoulder identity and mean/reflection reduction give
\[
  \Delta_{\rm tab}(V)\ \ge\ \tfrac43D_C+\tfrac83 J_\infty,\qquad
 J_\infty=\inf_{\substack{d\in L^2(\mathbb R)\\F(s)\ge0,\ s\ge0}}
                    \left(\|d\|_2^2+\int_{[0,\infty)}F\,dK\right).      \tag{2}
\]
The convolution \(V*d\) is continuous by translation continuity in \(L^2\). The function \(H_C\) is bounded and continuous by the atom, the bounded renewal density and translation continuity of \(C\in L^1\cap C_0\). An example with finite objective comes from \(P=\mathbf1_{[-r,\infty)}\). Its cover equals one on the whole half-line, \(\Omega=0\) on \((-\infty,-r)\), and \(\Omega(s)=1+O_V(2^{-s})\) for \(s>r\), so \(d=P-\Omega\in L^2\).

In fact there is equality in (2). Take any feasible \(d\) of finite objective. Restrict it to \([-r,\infty)\), which leaves \(F\) unchanged and can decrease its norm. For \(t>4r+1\), set \(P_t=P\) up to \(t\) and \(P_t=1\) above \(t\). The \(L^2\) norm of \(P_t-P\) is a number \(e_t\to0\), by \(d\in L^2\) and the exponential tail of \(\Omega-1\). On \([0,t-r]\) the cover is unchanged, and on \([t+r,\infty)\) the new cover equals one. Its possible deficit on \([t-r,t+r]\) is at most \(\|V\|_2e_t\).

Truncate the values of \(P_t\) on \([-r,t]\) to a finite interval so the resulting bounded profile differs from \(P_t\) in \(L^2\) by at most \(\delta_t=(1+t)^{-2}\). This introduces at most \(\|V\|_2\delta_t\) of extra cover deficit, supported in \([0,t+r]\). For every compact interval \(I\) the extra shoulder \(V*\mathbf1_I\) is bounded, has \(L^2\) norm at most \(\|V\|_1\sqrt{|I|}\), and its extra cover is \(C*\mathbf1_I\ge0\). That cover is identically one at each point at distance at least \(2r\) from both endpoints inside \(I\), since \(C\) has mass one and support in \([-2r,2r]\). Therefore add
\[
 \|V\|_2 e_t\,V*\mathbf1_{[t-3r,t+3r]}+
 \|V\|_2\delta_t\,V*\mathbf1_{[-2r,t+3r]} .
\]
The resulting cover is at least one everywhere on \([0,\infty)\). The \(L^2\) cost of these additions tends to zero because the first length is fixed and \(\delta_t\sqrt{t+5r}\to0\). Their \(K\)-integrals of cover are \(O_V(e_t+t\delta_t)\), by \(0\le C*\mathbf1_I\le1\) and the bound \(e|I|\) for its integral against the renewal density. The original \(F\) is integrable against \(K\). Its omitted tail thus tends to zero, and the absolute cover-integral change on the transition interval and after value truncation is \(O_V(e_t+t\delta_t)\). The final residual norm tends to that of the restricted \(d\).

This bounded profile is constant at both ends of a finite interval. Choose a declared radius large enough to contain the fixed window and its entire transition, and place its two reflected copies at the ends of the ordinary symmetric table. The two covers hold, and the actual-budget slack identity is an equality. This proves the matching upper bound in (2) for any prescribed \(d\), hence for the infimum. In this step \(r\) is fixed and the transition at \(t\) has width exactly \(2r\) before correction. No decay assumption on the tail of \(d\) beyond \(L^2\) is needed.

\subsubsection{Finite-horizon duality}\label{finite-horizon-duality}

For an integer \(M\ge1\), define \(J_M\) by the expression in (2) with only the constraints and cover integral on \([0,M]\). Since each extra constrained integrand is nonnegative, \(J_M\) increases and is bounded by \(J_\infty\). Each horizon has a unique minimizing \(d_M\) by strict convexity, the weak closedness of its point evaluations, and the norm bound for any sequence of nearly minimizing feasible points. Indeed its objective is at least the squared norm on the feasible set. The affine integral is weakly continuous there, being a bounded linear functional plus a constant.

There is a strict uniform feasible margin on \([0,M]\). Take \(d=c\,V*\mathbf1_{[-2r,M+2r]}\). Its term \(V*d\) equals \(c\) throughout the interval. Taking \(c>1+\|H_C\|_\infty\) places the cover strictly in the interior of the positive cone of \(C[0,M]\). Convex separation, equivalently finite-horizon Slater duality for this continuous affine map from \(L^2\) into \(C[0,M]\), gives a positive finite measure \(\nu\) on \([0,M]\) as Lagrange multiplier and no duality gap. For an explicit justification, in \(C[0,M]\times\mathbb R\) consider the open convex set of pairs \((u,t)\) for which some \(d\) has \(u<F_d\) strictly everywhere and \(t>\|d\|_2^2+\int_0^M F_d\,dK\), counting the endpoint atom. Its boundary contains \((0,J_M)\), since convexly mixing the minimizer with the strict point approximates its value with strict margin. Separate this point from the open set. The unbounded downward directions in \(u\) and upward direction in \(t\) give separator \((-\nu,c_0)\) with \(\nu\ge0,c_0\ge0\). If \(c_0=0\), the strict point with \(u\) a positive constant forces \(\nu=0\), impossible for a separator. Normalize \(c_0=1\) and take boundary limits in \(u,t\). The resulting inequality is the usual multiplier relation for all \(d\).

Put \(K_M=K|_{[0,M]}\) and \(\lambda=(\nu-K_M)/2\). On minimizing the unconstrained Lagrangian,
\[
 \inf_{d\in L^2}
   \left[\|d\|_2^2+\int_{[0,M]}(V*d+H_C)\,d(K_M-\nu)\right]
    =-\|V*\lambda\|_2^2-2\int H_C\,d\lambda=L_\lambda(C).             \tag{3}
\]
The evenness and real values of \(V\) give \(\|V*\lambda\|_2^2=\iint C(s-t)d\lambda(s)d\lambda(t)\). Complementarity follows by evaluating the multiplier identity at the feasible minimizer. The quadratic is strictly concave in \(\lambda\), giving uniqueness of \(\nu\). Indeed if \(V*\lambda=0\) for a compactly supported signed difference, its Fourier transform vanishes near zero since \(\widehat V(0)=1\), and analyticity of the compact measure's transform makes the difference zero.

Finally, along a subsequence realizing \(\lim J_M\) the \(d_M\) converge weakly in \(L^2\) to some \(d\), by \(J_M\ge\|d_M\|_2^2\). Each point constraint passes to the limit, as eventually it belongs to the horizon. For each fixed integer \(L\), the objective at \(d\) with integral on \([0,L]\) is at most \(\lim J_M\) by weak continuity of that integral, nonnegativity on \((L,M]\), and lower semicontinuity of the norm. Monotone convergence as \(L\to\infty\) yields \(J_\infty=\lim J_M\), and the full half-line infimum has a unique minimizing residual. Every \(\lambda\) from (3) is supported on \([0,M]\) with \(K+2\lambda\ge0\). Conversely any test in (1) has this form for some integer \(M\). Equations (2) and (3) prove (1).

For fixed integer \(M\), positive measures on \([0,M]\) with rational nonnegative weights at rational nodes are weakly dense among its finite positive measures. In (3), replacing \(\nu\) by such approximants preserves convergence since \(C(s-t)\) and \(H_C(s)\) are continuous on the compact domains and the approximating masses are bounded. Thus it suffices in (1) to use \(\lambda=(\nu-K_M)/2\) over this countable class. This gives finite-frequency-independent lower tests on the actual window. The cost of a single prescribed finite table can exceed the value in (1).

\subsection{Sharp convergence of the finite-horizon WT table certificates}\label{pf-table-horizon-rate}

Use the \hyperref[pf-every-window-table-dual]{exact dual for a fixed compact normalized window (\S\ref*{pf-every-window-table-dual})}, its squared-residual objectives \(J_M,J_\infty\), and support radius \(r\) of \(V\). For every large real horizon \(M\),
\[
                  0\le J_\infty-J_M=O_V(M^{-1}).                       \tag{1}
\]
A bounded deterministic symmetric complete table of declared radius \(O_V(M)\) has excess at most \(4D_C/3+(8/3)(J_M+O_V(1/M))\). Thus the lower and upper bounds both apply to actual WT tables for the prescribed window.

The order in (1) is sharp. For the normalized uniform window \(V=L^{-1}\mathbf1_{[-L/2,L/2]}\), \(L=3/4\), one has
\[
             \Delta_{\rm tab}(V)=1/9,\qquad
             J_\infty-J_M=\frac{L^2}{12M}+O_L(M^{-2}).                 \tag{2}
\]
Consequently the exact finite-horizon WT product lower bound falls short of the true optimum by \(1/(8M)+O(M^{-2})\). The window itself has an elementary finite optimal table. The slow convergence concerns this uniform-horizon dual approximation.

\subsubsection{Truncating the finite-horizon optimizer at a favorable point}\label{truncating-the-finite-horizon-optimizer-at-a-favorable-point}

Write \(d=d_M\) and \(P=\Omega+d\), \(\Omega=K*V/2\), where \(K\) is the one-sided renewal measure. The feasible comparison \(P_0=\mathbf1_{[-r,\infty)}\) in the fixed-window theorem gives \(\|d_M\|_2\le C_V\), uniformly in \(M\). Its finite-horizon dual shows \(d_M=V*\lambda_M\) for a finite measure \(\lambda_M\) supported on \([0,M]\), by minimization of the quadratic Lagrangian. Therefore \(d_M\) is bounded and vanishes left of \(-r\). No uniform bound in the sup norm is needed.

Take \(M/3\le t\le2M/3\), with \(M\) large relative to \(r\). Truncate \(P\) to the value one beyond \(t\). On \([0,t-r]\) the cover is unchanged and on \([t+r,\infty)\) it is one. In the transition \(s\in[t-r,t+r]\), the affected shoulder arguments belong to \([t,t+2r]\). Since \(1-\Omega=O_V(2^{-t})\) there, the absolute cover change is at most
\[
       a_t=C_V\big(\sqrt{T(t)-T(t+2r)}+2^{-t}\big),\qquad
                    T(t)=\int_t^\infty |d(x)|^2dx .
\]
Add \(a_tV*\mathbf1_{[t-3r,t+3r]}\) to the shoulder. Its nonnegative cover is at least \(a_t\) on the transition, since \(V*V\) has mass one and radius \(2r\). The new shoulder is bounded and constant at both ends of an interval of length \(O_V(M)\). Its full normalized half-line objective \(J(t)\) satisfies
\[
        J(t)-J_M\le -T(t)+C_V
                   \big(\sqrt{T(t)-T(t+2r)}+2^{-t}\big).              \tag{3}
\]
Indeed truncation replaces the squared residual tail \(T(t)\) by \(O_V(2^{-2t})\). The correction has \(L^2\) norm \(O_V(a_t)\), and \(a_t=O_V(1)\), so its effect on the squared norm is \(O_V(a_t)\). The cover integral up through \(t-r\) is unchanged before correction, the transition costs \(O_V(a_t)\), and the original surplus on \([t+r,M]\) was nonnegative. The correction's entire cover integral is \(O_V(a_t)\) by its fixed length and bounded renewal density.

Sample \(t_j=M/3+2rj\) over this band, with \(N\asymp_V M\) successive increments. Let \(\delta\) be the smallest \(J(t_j)-J_M\) for the first \(N\) points. This is nonnegative since each candidate is fully feasible. If \(\delta\le2C_V2^{-M/3}\), the asserted bound is immediate. Otherwise put \(T_j=T(t_j)\). By (3),
\[
      (\delta+T_j)^2\le4C_V^2(T_j-T_{j+1}),\qquad
      \frac1{\delta+T_{j+1}}-\frac1{\delta+T_j}
                             \ge \frac1{4C_V^2}.
\]
Summing and using \(T_N\ge0\) gives \(\delta\le4C_V^2/N\). Both reflected copies of the corresponding shoulder give an actual finite table. This proves (1).

\subsubsection{The exactly optimal uniform window table}\label{the-exactly-optimal-uniform-window-table}

Write \(r=L/2\). For a centered finite shoulder \(P\), put \(Q(u)=P(u-r)\) on \(u\ge0\). The cover constraint at \(s=jL\) gives
\[
            L^{-1}\int_{jL}^{(j+1)L}Q(u)\,du\ge1,\qquad j\ge0 .
\]
Thus \(\int_{jL}^{(j+1)L}Q^2\ge L\). Since the intervals partition the ray and \(Q\) eventually equals one, the least squared table mass is attained at \(P_*=\mathbf1_{[-r,\infty)}\). Values before \(-r\) cannot improve any positive-half-line cover. Equivalently, for any finite shoulder its actual table surplus exceeds the surplus of this step by \(2\int_{\mathbb R}(P^2-P_*^2)\), from the two reflected shoulders. This is nonnegative by the disjoint interval bound. The step is attained with declared width \(L\) and actual table surplus \(L\). Its mass-one window has energy \(1/L=4/3\), giving product one and excess \(1-8/9=1/9\).

The step has exactly unit cover everywhere on \([0,\infty)\). It is also \(V*\tau_*/2\) almost everywhere for the locally finite positive measure
\[
                       \tau_*=2L\sum_{j\ge0}\delta_{jL},
\]
since the translates of the width-\(L\) window tile \([-r,\infty)\). Write \(d_*=P_*-K*V/2\). This residual vanishes below \(-r\) and decays exponentially at positive infinity. For every horizon test \(\lambda=(\nu-K_M)/2\), \(\nu\ge0\) on \([0,M]\), the square completion at the exact step gives
\[
                      J_\infty-L_\lambda(C)=\|d_*-V*\lambda\|_2^2 .    \tag{4}
\]

\subsubsection{The spectral lower bound and matching positive taper}\label{the-spectral-lower-bound-and-matching-positive-taper}

At every \(\xi_k=2\pi k/L\), \(k\in\mathbb Z\setminus\{0\}\), one has \(\widehat V(\xi_k)=0\), hence
\[
        \widehat{d_*-V*\lambda}(\xi_k)=
              \widehat d_*(\xi_k)=\frac{e^{ir\xi_k}}{i\xi_k}.
\]
This follows either by differentiating the step and the renewal convolution or by their Fourier transforms away from zero. Take \(I=[-r,NL-r]\) with \(N=\lceil(M+2r)/L\rceil\). It contains the entire support of \(V*\lambda\). The residual omitted to its right is just the exponentially small tail of \(d_*\). Its Fourier sample sequence at \(\xi_k\) has \(\ell^2(\mathbb Z)\) norm \(O_L(2^{-M})\), since its periodization on \([0,L]\) is uniformly \(O_L(2^{-M})\) by summing the exponential tail, and Parseval applies. The exponentials \(e^{i\xi_kx}/\sqrt{|I|}\) are orthonormal on \(I\). Bessel's inequality and \(\sum_{k\ne0}|\xi_k|^{-2}=L^2/12\) now give
\[
 \|d_*-V*\lambda\|_2^2\ge
       \frac{L^2/12-O_L(2^{-M})}{NL}
        \ge \frac{L^2}{12M}-O_L(M^{-2}).                              \tag{5}
\]

Conversely put \(\chi(t)=(1-t/M)_+\) for \(t\ge0\), and use the positive measure \(\tau=\chi\tau_*+(1-\chi)K\), which agrees with \(K\) beyond \(M\). Then \(\lambda=(\tau-K)/2\) is a horizon test. With \(b=1-\chi\), its residual in (4) equals \(V*[b(\tau_*-K)]/2\). For \(r\le x\le M-r\), the cell has the unique lattice node \(jL\in[x-r,x+r]\) almost everywhere, and \(b(t)=t/M\) throughout. Writing \(K=\delta_0+(2+g_0)\mathbf1_{t>0}\,dt\) gives
\[
 d_*(x)-(V*\lambda)(x)
       =\frac{jL-x}{M}
            -\frac1{2LM}\int_{x-r}^{x+r}t g_0(t)\,dt
       =\frac{jL-x}{M}+O_L((1+x)2^{-x}/M).
\]
On \([-r,r]\) the residual is \(O_L(1/M)\) because all sampled arguments are bounded and \(b(0)=0\). On \([M-r,M+r]\) it is \(O_L(1/M)\) by the Lipschitz constant \(1/M\) of \(b\), the same one-node identity for its comparison with \(L^{-1}\int_{x-r}^{x+r}b(t)dt\), and the exponentially small renewal remainder. Above \(M+r\) it is exactly \(d_*\). The squared sawtooth \((jL-x)^2\) has mean \(L^2/12\) over each complete cell. Squaring and integrating the last display, with its integrable remainder and the two bounded end intervals, yields
\[
                 \|d_*-V*\lambda\|_2^2
                       =\frac{L^2}{12M}+O_L(M^{-2}).
\]
Combined with (4) and (5), this proves (2). Multiplication by \(8/3\) converts the error to the complete WT product scale, giving the stated \(1/8\) coefficient.

\subsection{The optimized WT cost of a compact window law depends only on its autocorrelation}\label{pf-interval-capacity-and-window-laws}

Let a finite law consist of bounded real windows \(w_i\) of mass one in \([-r,r]\), of probabilities \(p_i>0\) summing to one. Set
\[
 B=\sum_i p_i w_i*\widetilde w_i\ge0,\qquad
            \beta=B(0)=\sum_i p_i\|w_i\|_2^2 .
\]
The branches may be asymmetric, and individual autocorrelations may change sign. Tables are allowed to depend on the window branch. Let \(\alpha_{\rm tab}\) be the least actual table surplus in the sense of infimum over all complete finite WT tables for the fixed law. For a covered interval of length \(L\) the surplus is \(\sum_i p_i\|t_i\|_2^2-L\). Randomizing a table conditional on its branch may be replaced by its conditional mean. The two WT edges, interior plateau and prescribed support use the centered window-law definitions.

For a compact interval \(I\) write
\[
 \operatorname{Cap}_B(I)=
   \left(\min_{\nu\ {\rm probability\ on}\ I}
                        \iint B(x-y)\,d\nu(x)d\nu(y)\right)^{-1}.
\]
There is a constant depending on the fixed law such that, as \(L\to\infty\),
\[
           \boxed{\operatorname{Cap}_B([0,L])=L+\alpha_{\rm tab}
                                  +O_{w,p}(L^{-1}).}                    \tag{1}
\]
In particular any two compact window laws with the same \(B\) have exactly the same optimal full table product \(\beta\alpha_{\rm tab}\). They can have different numbers of branches or Fourier zeros in individual windows. If \(B\) has a compact even factor, optimizing a single even window with its table gives the same product as optimizing all branch-dependent tables for the given law. The result concerns the optimized surplus with unrestricted declared width. The cost of a specified input table is additional data.

\subsubsection{The free interval and its equilibrium measure}\label{the-free-interval-and-its-equilibrium-measure}

For \(S>0\), put \(e_S=\operatorname{Cap}_B([0,S])\). The energy minimum is attained by compactness and continuity of \(B\). Its positive value follows from
\[
    \iint B(x-y)d\nu(x)d\nu(y)=\sum_i p_i\|\widetilde w_i*\nu\|_2^2,
\]
since each convolution has mass one. It is strictly convex on probabilities because \(\widehat B\) is positive near zero and the Fourier transform of a compact signed difference is entire. Perturbation toward a unit atom at each \(x\in[0,S]\) shows that the potential of the minimizing probability is at least its energy everywhere there and equal to its energy on the support.

Scale the minimizing probability to a measure \(\sigma_S\) of mass \(e_S\). Thus \(B*\sigma_S\ge1\) on \([0,S]\), with equality \(\sigma_S\)-almost everywhere. Put \(t_i=\widetilde w_i*\sigma_S\). These profiles are bounded, supported on \([-r,S+r]\), and \(Tt=\sum_i p_i w_i*t_i=B*\sigma_S\) is their aggregate cover. Their total energy equals \(e_S\). Conversely any vector of \(L^2\) tables covering \([0,S]\), with no imposed plateau, has total energy at least \(e_S\) by testing its cover against \(\sigma_S\) and using Cauchy--Schwarz. Thus \(e_S\) is the exact free-interval least energy.

The free tables obey the identity
\[
       \sum_i p_i\int_{-r}^{S+r}|t_i(x)-1|^2dx=S+2r-e_S\le2r .         \tag{2}
\]
Indeed \(\int t_i=e_S\) for every branch and the total squared energy is \(e_S\). Also \(e_S=\int B*\sigma_S\ge S\) since \(B\ge0\) on the whole line and the potential is at least one on \([0,S]\). This uniform estimate controls the cost of restoring the WT plateau.

\subsubsection{Copying two finite shoulders into a prescribed interval}\label{copying-two-finite-shoulders-into-a-prescribed-interval}

Take \(S\ge L\gg r\). For \(u\in[L/16,L/8]\), copy the original profiles on \(x\le u\) without translation and copy \(t_i(x+S-L)\) for \(x\ge L-u\). Fill the interval between the copies with one. The part removed in the source is \(J=[u,S-u]\). For any measurable \(E\subset[-r,S+r]\), put
\[
 X(E)=\sum_i p_i\int_E|t_i-1|^2 .
\]
Let \(E_u\) be the union of the two strips of radius \(2r\) around the endpoints of \(J\). The surplus of a complete table obtained from this splice satisfies
\[
           \alpha(u)\le e_S-S-X(J)+C_{w,p}\sqrt{X(E_u)}.              \tag{3}
\]

For the removed energy integrate the original cover on \(J\). Replacing each \(\widetilde w_i*\mathbf1_J\) by \(\mathbf1_J\) in its pairing with \(t_i-1\) changes the average by \(O_{w,p}(\sqrt{X(E_u)})\). Their difference is supported within \(r\) of the two endpoints, its magnitude is at most \(1+\|w_i\|_1\), and all these neighborhoods lie in the padded interval. Since \(\int_J(Tt-1)\ge0\),
\[
         \sum_i p_i\int_J t_i^2
              \ge |J|+X(J)-C_{w,p}\sqrt{X(E_u)} .
\]
This gives (3) for the energy of the temporary profile relative to \(L\).

Only the two destination strips of radius \(r\) about \(u,L-u\) can have a cover below one. On a strip, compare with the corresponding original cover on the copied side, or with the constant cover on the flat side. The discrepancy is at most \(\sqrt{\beta X(E_u)}\) by localized Cauchy--Schwarz. To each branch add
\[
       \sqrt{\beta X(E_u)}\,\widetilde w_i*
              \big(\mathbf1_{[u-3r,u+3r]}
                         +\mathbf1_{[L-u-3r,L-u+3r]}\big).
\]
The aggregate extra cover is nonnegative everywhere, and is at least the full discrepancy on the two strips, since \(B\) has mass one and support in \([-2r,2r]\). The squared energy increase, including its cross term with the spliced table, is \(O_{w,p}(\sqrt{X(E_u)}+X(E_u))=O_{w,p}(\sqrt{X(E_u)})\) by (2). In this estimate the correction is supported on a union of fixed-length intervals. On it the weighted \(L^2\) norm of the spliced profiles is bounded by the square root of that total length plus the bound from (2). This proves (3). The final profiles are bounded, vanish outside \([-r,L+r]\) for large \(L\), and are identically one on \([u+4r,L-u-4r]\). The common declared radius \(H=u+4r\) has \(4H\le L\) for large \(L\). Hence these are ordinary WT tables for the original windows, with both covers.

Choose decreasing \(u_j\) from \(L/8\) toward \(L/16\) with increment \(4r\), and let \(J_j=[u_j,S-u_j]\), \(X_j=X(J_j)\). For the cut \(u=(u_j+u_{j+1})/2\), \(J\supset J_j\) and \(E_u\subset J_{j+1}\setminus J_j\) up to null endpoints. If the least of these candidate surpluses exceeds \(e_S-S\) by a positive \(\delta\), (3) gives
\[
          X_{j+1}-X_j\ge(\delta+X_j)^2/C_{w,p}^2 .
\]
Here \(X_j\le2r\), and also \(\delta\le C_{w,p}\sqrt{2r}\). With \(Y_j=\delta+X_j\) the difference \(1/Y_j-1/Y_{j+1}\) is at least \(1/(C_{w,p}^2+Y_j)\), uniformly positive. There are \(\asymp_r L\) increments, so \(\delta=O_{w,p}(1/L)\). Some complete table of covered length \(L\) therefore has surplus at most \(e_S-S+C_{w,p}/L\), also when the least surplus was already at most \(e_S-S\).

Any fixed admissible original table can transplant its two shoulders to the endpoints of all sufficiently long covered intervals, retaining its surplus and both covers. Hence \(\limsup_{S\to\infty}(e_S-S)\le\alpha_{\rm tab}\). Taking \(S=L\) in the splice proves \(\alpha_{\rm tab}\le e_L-L+C_{w,p}/L\). Taking \(S\to\infty\) in the same splice, with \(L\) fixed sufficiently large, gives \(e_L-L\le\alpha_{\rm tab}+C_{w,p}/L\) by the free-interval least energy. Together these bounds prove (1).

\subsection{Boundary mass and exponential interval-capacity asymptotics}\label{pf-smooth-capacity-boundary-mass}

Let \(B\) be any \hyperref[pf-exact-interior-cost]{smooth interior target (\S\ref*{pf-exact-interior-cost})}, \(W_B\) its canonical even root, and \(\tau_*\) its \hyperref[pf-positive-measure-projection-cost]{optimal positive half-line measure (\S\ref*{pf-positive-measure-projection-cost})}. By \hyperref[pf-compact-optimal-surplus]{compactness of the optimal surplus (\S\ref*{pf-compact-optimal-surplus})},
\[
      \tau_*=2\mathbf1_{(0,\infty)}\,dt+\sigma
\]
where \(\sigma\) is a finite signed measure supported on the closed positive half-line, consisting of its possible endpoint atom and a bounded density with an exponential tail. Define \(c_B=\sigma(\mathbb R)\). For some \(b_B>0\),
\[
 \boxed{\displaystyle
  \operatorname{Cap}_B([0,L])=L+c_B+O_B(Le^{-b_BL}),\qquad
             c_B=\frac23+\frac34\,\mathcal C(B).}                     \tag{1}
\]
Every such \(B\) has an exact bounded real window factor of support contained in an interval of length one. All compact window laws realizing \(B\) have optimal actual table surplus \(c_B\). Thus \(c_B\) simultaneously gives the native finite-law optimum and the optimum approached by complete single-even windows.

\subsubsection{A positive approximate equilibrium on a finite interval}\label{a-positive-approximate-equilibrium-on-a-finite-interval}

Write \(\tau_*^\leftarrow\) for reflection of \(\tau_*\) across \(L/2\). Take the positive measure \(\zeta_L\) equal to \(\tau_*/2\) on \([0,L/2)\) and \(\tau_*^\leftarrow/2\) on \([L/2,L]\), and zero elsewhere. There is no atom at \(L/2\) for \(L>0\). Its mass is \(L+c_B+O_B(e^{-b_BL})\). Compare it on the full line with the finite signed measure
\[
          \zeta'_L=(\tau_*+\tau_*^\leftarrow)/2-dt .
\]
On the left half-line through the midpoint their difference is half of the reflected right-tail correction \(\sigma^\leftarrow\), up to sign, and on the other half it is the corresponding tail of \(\sigma\). Hence \(\|\zeta_L-\zeta'_L\|_{\rm TV}=O_B(e^{-b_BL})\), decreasing the positive rate as necessary.

The complementarity relation gives \(B*\tau_*/2=1+G/2\) on \([0,\infty)\), where \(G\ge0\) there, has compact support and \(G\,d\tau_*=0\). Consequently on \([0,L]\)
\[
             B*\zeta'_L=1+\big(G(x)+G(L-x)\big)/2\ge1 .
\]
For \(L\) exceeding twice the positive support radius of \(G\), this surplus integrates to zero against \(\zeta_L\). Since \(B\) is bounded, \(B*\zeta_L\ge1-O_B(e^{-b_BL})\) everywhere on the interval and
\[
        \iint B(x-y)d\zeta_L(x)d\zeta_L(y)
                           =\zeta_L(\mathbb R)+O_B(Le^{-b_BL}).        \tag{2}
\]
For a lower capacity bound use the probability proportional to \(\zeta_L\) in its defining energy minimum. For the upper bound let \(\nu\) be any probability on the interval. The inequality for \(B*\zeta_L\) and Cauchy--Schwarz in the nonnegative \(B\)-energy give
\[
   1-O_B(e^{-b_BL})\le \iint B(x-y)d\nu(x)d\zeta_L(y)
                               \le\sqrt{E_B(\nu)E_B(\zeta_L)} .
\]
Together with (2) this proves the first part of (1).

\subsubsection{Identification with the finite-even limit}\label{identification-with-the-finite-even-limit}

Let \(P=W_B*\tau_*/2\), \(H=\mathbf1_{[0,\infty)}\) and \(p=P-H\). The optimal shoulder from the compact-surplus theorem gives \(p\in L^1\cap L^2\) with exponential tails, including an exponentially weighted \(L^2\) bound at a positive rate. Since \(W_B\) is even and mass one,
\[
   W_B*\zeta'_L=P(x)+P(L-x)-1
                     =\mathbf1_{[0,L]}(x)+p(x)+p(L-x)
\]
almost everywhere. Its squared norm is
\[
           L+2\int_{\mathbb R}(P^2-H)\,dx+O_B(e^{-b_BL}),
\]
by the tail estimate on \(\int_L^\infty p\) and exponential weighted Cauchy--Schwarz on the overlap of the two reflected remainders. The replacement of \(\zeta'_L\) by \(\zeta_L\) costs \(O_B(e^{-b_BL})\) in this norm before squaring. Comparing with (2), which equals \(\|W_B*\zeta_L\|_2^2\), proves
\[
                         c_B=2\int_{\mathbb R}(P^2-H)\,dx .
\]

The finite recoveries in \hyperref[pf-compact-optimal-surplus]{the compact-surplus theorem (\S\ref*{pf-compact-optimal-surplus})} have actual costs tending to \(\mathcal C(B)\), and their shoulder energies converge to this same integral. In detail, before dilation their shoulder differs from \(P\) by \(O_B(e^{-br}\sqrt r)\) in \(L^2\) and \(O_B(r e^{-br})\) in \(L^1\), by the bounded transition length \(O_B(r)\), Cauchy--Schwarz there, and the tails of \(P-H\) outside it. Splitting off \(H\) proves convergence of \(\int(P_r^2-H)\) before dilation. The final dilation multiplies this integral by \(1+O_B(e^{-br})\). Two reflected centered shoulders have actual table surplus \(2\int(P_r^2-H)\). With \(\beta=4/3\) this proves the remaining identity in (1).

\subsubsection{A compact factor for every target in the class}\label{a-compact-factor-for-every-target-in-the-class}

Let \(f_+,f_-\) be the causal and anti-causal factors of \(\widehat B/\widehat A\) in the \hyperref[pf-exact-interior-cost]{interior cost theorem (\S\ref*{pf-exact-interior-cost})}, and set \(v=w_* * f_+\). It is real, bounded, supported on \([0,\infty)\), and has mass one and energy \(4/3\) since \(v*\widetilde v=B\). The identity
\[
              v*\widetilde w_*=B*f_-^{-1}
\]
puts the left side in \((-\infty,1]\) by the support of \(B\) and \(f_-^{-1}\). Differentiating on \(x>1\) and using \(\widetilde w_*'=-2(\delta_0-\widetilde U)\) yields \(v(x)=\int_0^1v(x+u)du\) almost everywhere there. Iteration with independent uniform \([0,1]\) variables and their partial sums \(S_n\) gives by Jensen
\[
       \int_1^\infty |v(x)|^2dx
                   \le \mathbb E\int_{1+S_n}^\infty |v(x)|^2dx
                        \longrightarrow0 .
\]
Here \(S_n\to\infty\) almost surely and \(v\in L^2\). Hence \(v\) is supported on \([0,1]\). Translating it centers the window, and its reflection can be included if a jointly reflection-invariant law is desired. Formula (1) and the \hyperref[pf-interval-capacity-and-window-laws]{capacity theorem for compact window laws (\S\ref*{pf-interval-capacity-and-window-laws})} give the claimed actual optimal table surplus for every realization.

\subsection{Exact optimal full WT cost for every compact decreasing window}\label{pf-monotone-window-cost}

Let \(u\) be a bounded nonincreasing probability density on \([0,\infty)\) with compact support, extended by zero on the negative half-line. Choose its essential left support endpoint as the origin. Write \(m=\int_0^\infty t u(t)\,dt>0\), \(\beta=\|u\|_2^2\). In the original WT law center the window by translation and permit the table to use both shoulders. Its optimal actual surplus and product satisfy
\[
                  \boxed{\alpha_{\rm tab}=2m,\qquad
                     \inf\alpha\beta=2m\|u\|_2^2.}                     \tag{1}
\]
This includes windows with jumps and windows with real Fourier zeros. Joint reflection of the window and table preserves the optimum. Any other finite compact window law giving the same autocorrelation has the same result.

In particular, with \(\ell=3m\) and \(w_\ell(t)=2(1-t/\ell)_+/\ell\) on the positive half-line, extended by zero to the left,
\[
    \inf\alpha\beta-\frac89
      =2m\|u-w_\ell\|_2^2+
              \frac{8m}{\ell^2}\int_\ell^\infty(t-\ell)u(t)\,dt .      \tag{2}
\]
Thus the only equality windows in this class are the linear ramps, up to scale, translation and reflection.

\subsubsection{The boundary renewal measure}\label{the-boundary-renewal-measure}

Use the nonincreasing right-continuous representative of \(u\), and put \(d=u(0+)>0\). There is a compactly supported positive random variable \(X\) with \(u(t)=d\,\Pr(X>t)\) for \(t\ge0\). Its law is \(\Lambda=-du/d\) on \((0,\infty)\), including the possible drop at the far endpoint. The mean \(m_1=\mathbb E X=1/d\) and second moment \(m_2=\mathbb E X^2=2m/d\) follow by tail integration.

First assume \(\Lambda\) has a smooth density compactly supported in \((0,\infty)\). With \(K_\Lambda=\sum_{n\ge0}\Lambda^{*n}\), define the positive measure \(\mu=2K_\Lambda/d\). In distributions \(u'=d(\delta_0-\Lambda)\), which gives
\[
                  u*\mu/2=\mathbf1_{[0,\infty)},\qquad
                  B*\mu/2=1\quad\hbox{on }[0,\infty),
                  \qquad B=u*\widetilde u .
\]
For the first formula differentiate and use positive support. For the second use that \(\widetilde u\) is of mass one and supported on the negative half-line.

This renewal measure has a single endpoint atom and an exponentially decreasing density correction to \(2\,dt\) on the positive half-line. To check this directly, write \(P(z)=\int e^{-zt}d\Lambda(t)\). On the imaginary axis \(|P(iy)|<1\) for \(y\ne0\), and \(P\) decreases rapidly at vertical infinity in a fixed bounded real strip. Thus a smaller strip about the imaginary axis has no zero of \(1-P\) apart from its simple zero at zero. For \(\Re z>0\) the Laplace transform of \(K_\Lambda-\delta_0\) is \(P/(1-P)\). Subtract \(1/[m_1 z(1+z)]\), the transform of \(m_1^{-1}(1-e^{-t})\mathbf1_{t>0}\). The result extends analytically through zero and is \(O((1+|\Im z|)^{-2})\) in a smaller strip avoiding \(-1\). Inversion on a shifted vertical line gives an exponential tail. Expanding the transform of \(\mu\) at zero now evaluates the total mass of its finite boundary correction:
\[
 \mu=2\mathbf1_{(0,\infty)}\,dt+\sigma,\qquad
 \widehat{\mu}_{\rm Lap}(z)
   =\frac{2}{d(1-P(z))}
   =\frac2z+\frac{m_2}{d m_1^2}+O(z)
   =\frac2z+2m+O(z),\qquad \sigma(\mathbb R)=2m .
\]

On \([0,L]\) use \(\mu/2\) on the left half and its reflection on the right half. This positive trial measure has mass \(L+2m+O_u(e^{-cL})\). It differs in total variation by \(O_u(e^{-cL})\) from \((\mu+\mu^\leftarrow)/2-dt\), whose \(B\)-potential is exactly one on the whole interval by the one-sided identities. The energy is therefore the trial mass plus \(O_u(Le^{-cL})\). Normalizing the trial to a probability gives one capacity bound, and pairing its potential with any probability on the interval gives the other by energy Cauchy--Schwarz. Consequently
\[
                 \operatorname{Cap}_B([0,L])=L+2m+O_u(Le^{-cL}).
\]
The \hyperref[pf-interval-capacity-and-window-laws]{fixed-law interval-capacity theorem (\S\ref*{pf-interval-capacity-and-window-laws})} gives (1) in this case.

\subsubsection{Approximation of arbitrary decreasing windows}\label{approximation-of-arbitrary-decreasing-windows}

For a common support radius \(r\) and energy bound \(\beta_0\), the \(O(1/L)\) in the fixed-law capacity theorem can be taken uniform over single windows. In its splice proof the local cover discrepancy uses \(\|u\|_2\le\sqrt{\beta_0}\), the energy and interval-average bounds use \(\|u\|_1\le\sqrt{2r\beta_0}\), and the global squared deviation from the plateau is at most \(2r\). The local cut lengths and number of disjoint candidate cuts use only \(r\). These are all constants entering the reciprocal sum. Thus if \(B_j\to B\) uniformly for such windows, their optimum surpluses converge. In detail the probability energy minima on a fixed interval differ by at most \(\|B_j-B\|_\infty\), while both capacities are at most \(L+2r\). Hence
\[
             |\alpha_{\rm tab}(B_j)-\alpha_{\rm tab}(B)|
            \le 2C_{r,\beta_0}/L+(L+2r)^2\|B_j-B\|_\infty
\]
for all sufficiently large \(L\). One can first fix \(L\) and then let it tend to infinity.

Approximate \(X\) by variables \(X_j\) having smooth densities compactly supported in a fixed bounded positive interval, allowing the lower endpoints of their supports to approach zero. For example, add an independent smooth nonnegative variable of size \(1/j\) supported in \([1/j,2/j]\). Then \(X_j\to X\) almost surely with common bounded support. Define \(u_j(t)=\Pr(X_j>t)/\mathbb E X_j\). These functions converge to \(u\) in \(L^2\) by dominated convergence at the continuity points of the monotone limit. Their first moments tend to \(m\), and their autocorrelations converge uniformly by \(L^2\) Cauchy--Schwarz. The capacity continuity just proved passes (1) to every window in the theorem.

Finally, \(u\) and \(w_\ell\) have the same mass and first moment, \(\|w_\ell\|_2^2=4/(3\ell)\), and \(2m\|w_\ell\|_2^2=8/9\). In their inner product the affine ramp continued to the full positive half-line pairs to zero with \(u-w_\ell\). Removing its negative continuation leaves \(\langle w_\ell,u-w_\ell\rangle=(2/\ell^2)\int_\ell^\infty(t-\ell)u(t)dt\). Expanding the squared norm proves (2).

\subsubsection{Finite attainment and the two limiting shoulders}\label{finite-attainment-and-the-two-limiting-shoulders}

Use causal coordinates for the fixed window, and let \(P_L,P_R\) denote a finite table's two shoulders, both oriented to rise from zero to one. Their required covers on \([0,\infty)\) are \(u*P_L\) and \(\widetilde u*P_R\), respectively. Translating a centered window to these coordinates translates the two shoulder arguments in opposite directions, preserving the sum of their squared energy surpluses. With \(H=\mathbf1_{[0,\infty)}\), define a real \(P_*\) by
\[
   P_*=H+p,\qquad
   \widehat p(\xi)=
     \frac{\overline{\widehat u(\xi)}/\widehat u(\xi)-1}{i\xi}.
\]
The values at isolated zeros of \(\widehat u\) do not affect the \(L^2\) inverse. The quotient has modulus one, and \(\widehat p\) is bounded near zero and \(O(1/|\xi|)\) at infinity. Every finite feasible pair satisfies
\[
           \alpha-2m\ \ge\ \|P_L-P_*\|_2^2+\|P_R-H\|_2^2.             \tag{3}
\]
In particular both limiting shoulders are unique. The window has a finite table attaining its optimum exactly \textbf{if and only if it is uniform on an interval}.

First use the smooth waiting law from the first part of the proof. Its positive measure \(\mu\) gives \(P_L^*=\widetilde u*\mu/2\) and \(P_R^*=u*\mu/2=H\). Both covers are precisely one on the required half-line. The first shoulder has exponential tails about its constants, and \(u*P_L^*=\widetilde u*H\) on the entire real line. Since \(\widehat u(\xi)\ne0\) for real \(\xi\) in this smooth waiting case, differentiation and division give \(P_L^*=P_*\).

The squared table surplus of this limiting pair is \(2m\). Here is a direct verification. Write \(\phi=\overline{\widehat u}/\widehat u\), with \(\phi(0)=1\). Since \(|\phi|=1\), Plancherel gives \(\|P_*(x)-P_*(x-D)\|_2^2=D\) by applying this multiplier to \(\mathbf1_{[0,D]}\). Expand \(P_*=H+p\) and let \(D\to\infty\). Exponential tails of \(p\) give
\[
           \|p\|_2^2+\int_0^\infty p-\int_{-\infty}^0p=0 .
\]
Thus \(\int(P_*^2-H)=\int p=\widehat p(0)=2m\), the last equality by differentiating \(\widehat u(\xi)=1-im\xi+O(\xi^2)\). The other limiting shoulder \(H\) has zero surplus in these coordinates.

For any finite feasible pair the total excess above these two squared shoulder energies is at least the sum of the squared differences in (3). Indeed the left cross term is
\[
      2\int P_L^*(P_L-P_L^*)=
          \int_{[0,\infty)}(u*P_L-1)\,d\mu\ge0
\]
by even reflection in convolution and the exact reference cover. The right cross term has the analogous expression with \(\widetilde u\). Absolute Fubini follows from compact support of \(u\), bounded local mass of \(\mu\) and the integrable tails of the finite-shoulder differences in this smooth case.

For a general decreasing window approximate by the smooth \(u_j\) already constructed. For each fixed feasible finite pair \(P_L,P_R\), using it with \(u_j\) changes either cover by \(O(\|u_j-u\|_1)\) in uniform norm. All possible deficits lie in a common bounded interval \([0,D]\). If all windows lie in \([0,T]\), correct the left shoulder by a multiple \(O(\|u_j-u\|_1)\) of \(\widetilde u_j*\mathbf1_{[-T,D+T]}\) and the right shoulder by the same multiple of \(u_j*\mathbf1_{[-T,D+T]}\). Their cover increments are nonnegative everywhere and equal the chosen multiple on \([0,D]\). The repaired shoulders converge in \(L^2\) relative to the original pair, with surpluses converging to \(\alpha\), since the corrections have uniformly bounded support. A larger common declaration accommodates the corrections. The formulas for \(\widehat p_j\) converge pointwise to \(\widehat p\) outside a discrete set. They are \(O(1)\) uniformly near zero by the common window support, mass one and nonnegativity, and are bounded by \(2/|\xi|\) elsewhere. Plancherel and dominated convergence give \(p_j\to p\) in \(L^2\). Passing (3) from the smooth case proves it as stated.

If a finite table attains its optimum, (3) makes \(P_L=P_*\) and \(P_R=H\). The distribution \(P_L'\) is then compactly supported, with \(\widehat{P_L'}=\phi\) almost everywhere on the real line. Consequently \(P_L'*\widetilde{P_L'}=\delta_0\). To check the resulting rigidity directly, the entire transform \(D(z)=\widehat{P_L'}(z)\) obeys \(D(z)D(-z)=1\) by reality and analytic continuation. Both \(D\) and its reciprocal have a bound \(C(1+|z|)^k e^{T|\Im z|}\) by compact support. An entire logarithm of \(D\) therefore has real part of at most linear growth in absolute value. Its second derivatives vanish by the interior harmonic derivative bound on disks of radius tending to infinity. The logarithm is affine, and modulus one on the real axis and \(D(0)=1\) give \(D(z)=e^{-iaz}\) for a real \(a\). Hence \(P_L'\) is a translated unit point mass. Thus \(\widetilde u=u*P_L'\) is a translate of \(u\). A nonincreasing compact density symmetric after translation is uniform on its support interval. Conversely a uniform window has two finite step shoulders attaining (1), as in the \hyperref[pf-table-horizon-rate]{box calculation (\S\ref*{pf-table-horizon-rate})}.

\subsection{Exact slack and finite attainment for all compact laws with a decreasing spectral factor}\label{pf-monotone-target-window-laws}

Let \(u\) be a \hyperref[pf-monotone-window-cost]{compact decreasing window (\S\ref*{pf-monotone-window-cost})} on \([0,\infty)\) with mass one and mean \(m\). Fix \emph{any} finite compact window law \(w_i,p_i\) of bounded real mass-one windows with
\[
           \sum_i p_i w_i*\widetilde w_i=B=u*\widetilde u .
\]
Write \(P_{i,L},P_{i,R}\) for its finite left and right shoulders, each rising from zero to one. The aggregated covers on \([0,\infty)\), minus one, are \(F_L=\sum p_iw_i*P_{i,L}-1\) and \(F_R=\sum p_i\widetilde w_i*P_{i,R}-1\). In centered coordinates \(\alpha=\sum_i p_i\int(P_{i,L}^2+P_{i,R}^2-2H)\), where \(H=\mathbf1_{[0,\infty)}\). Conditional averaging reduces random tables to such shoulders at no greater cost.

Let \(\mu=2K_\Lambda/u(0+)\) be the positive renewal measure of the decreasing factor in the cited result. Define
\[
      S_{i,L}=\widetilde w_i*\mu/2,\qquad S_{i,R}=w_i*\mu/2 .
\]
Then every finite deterministic table satisfies the exact identity
\[
 \boxed{\displaystyle
 \alpha-2m=
  \sum_i p_i\big(\|P_{i,L}-S_{i,L}\|_2^2+\|P_{i,R}-S_{i,R}\|_2^2\big)
        +\int_{[0,\infty)}(F_L+F_R)\,d\mu .}                           \tag{1}
\]
In particular the two optimal shoulders are determined in every branch. For \textbf{each} realizing law a finite table can attain the exact optimum if and only if \(u\) is uniform on an interval.

When \(u\) is nonuniform, let \(z_0\) be any nonreal zero of \(\widehat u\), necessarily of height \(\rho_0=\Im z_0>0\), and let its multiplicity be \(q\). There exist \(a>0\) and an integer \(0\le j\le\lfloor q/2\rfloor\), depending on the factorization and this zero, for which every finite feasible table with centered transitions in \([-R,R]\) has
\[
          \alpha-2m\ \ge\ a(1+R)^{-2j}e^{-2\rho_0 R}                  \tag{2}
\]
for large \(R\). Translation of a fixed window origin changes only the constant. This is a lower bound relative to the actual optimum of the specified target. The general near-ramp logarithmic width bound of Akwei and Williams concerns the original optimum \(8/9\).

\subsubsection{Identification and recovery of the two shoulders}\label{identification-and-recovery-of-the-two-shoulders}

The renewal measure has uniformly bounded mass on translates of every fixed bounded interval. Indeed if \(S_n\) are the sums of independent waiting times, stop on first entering \([x,\infty)\). The expected number of subsequent sums in \([x,x+d]\), counting the first one if it belongs, is at most \(K_\Lambda([0,d])\). This local mass is finite by \(\Pr(S_n\le d)\le e^{sd}(\mathbb E e^{-sX})^n\) for \(s>0\). Thus each displayed \(S_{i,\bullet}\) is bounded, and vanishes sufficiently far left.

Each is the step plus an \(L^2\) function. To see this, let \(w=\widetilde w_i\) or \(w_i\), \(S=w*\mu/2\), and note \(u*S=w*H\) on the entire line by \(u*\mu/2=H\). Put \(\phi=\widehat w/\widehat u\). On the real axis \(|\phi|\le p_i^{-1/2}\) wherever the denominator is nonzero, by the aggregate spectral identity and reality. At every real zero the numerator therefore has at least the same order, and the quotient extends analytically. The derivative transform of \(S\) is \(\phi\) as a real-line distribution. For detail, \(S\) is bounded and supported in a fixed left-bounded interval, so its differentiated transform is the distributional boundary value from the lower half-plane. There \(u*S=w*H\) gives the ordinary quotient, since \(\widehat u=d(1-\widehat\Lambda)/(iz)\) has no zeros in that half-plane. The local analytic continuation through each real zero shows that the boundary distribution is the ordinary function there as well. Now \((\phi-1)/(i\xi)\in L^2\) by \(\phi(0)=1\), local analyticity and the global bound. Its inverse transform has derivative \(S'-H'\), and any additive constant is zero since both \(S,H\) vanish sufficiently far left and the inverse transform is \(L^2\). This proves the claim. The aggregated reference covers are exactly one on the positive half-line by \(B*\mu/2=1\).

For two finite shoulder pairs, expand the difference of the right sides of (1). Their shoulder differences have compact support. Thus Fubini converts the linear cross terms \(2\sum p_i\int S_{i,L}\delta P_{i,L}\) into \(\int\delta F_L\,d\mu\), and likewise on the right. The remaining difference is exactly the difference of \(\alpha\). It follows that subtracting the two nonnegative terms on the right of (1) from \(\alpha\) produces the same constant for all finite pairs.

That constant equals the infimum. Truncate the bounded reference shoulders to one above \(t\), keeping their zero left ends. The \(L^2\) change tends to zero. With a fixed common window radius \(r\), the possible cover deficit is confined to \([t-r,t+r]\) and is bounded by a number \(e_t\to0\) by weighted Cauchy--Schwarz. Add \(e_t\widetilde w_i*\mathbf1_{[t-3r,t+3r]}\) on the left and \(e_t w_i*\mathbf1_{[t-3r,t+3r]}\) on the right. The added aggregate cover is everywhere nonnegative and at least \(e_t\) on that interval because \(B\) has support in \([-2r,2r]\) and mass one. The squared residuals tend to zero. The final nonnegative surpluses have supremum \(O(e_t)\) on fixed-length translates and vanish elsewhere, so their \(\mu\)-integrals tend to zero by the local renewal mass bound. These are ordinary finite tables after a sufficiently large common declaration. The \hyperref[pf-interval-capacity-and-window-laws]{capacity law (\S\ref*{pf-interval-capacity-and-window-laws})} and the \hyperref[pf-monotone-window-cost]{decreasing-window cost (\S\ref*{pf-monotone-window-cost})} identify the infimum for this factorization with \(2m\), proving (1).

\subsubsection{The nonreal zero obstruction}\label{the-nonreal-zero-obstruction}

Every nonuniform decreasing factor has a nonreal zero. If its waiting law is nonarithmetic in the sense that its support lies in no \(h\mathbb Z\) with \(h>0\), then \(\widehat\Lambda(\xi)=1\) for real \(\xi\) only at zero, by equality in the triangle inequality. Thus \(\widehat u\) has no real zeros. If it had none anywhere, it would have an entire logarithm. Its real part is bounded above by \(O(1+|z|)\) since \(u\) has compact support. Borel--Carathéodory on disks of increasing radius and the Cauchy derivative bound make this logarithm affine. A pure exponential of a linear function cannot tend to zero at both real infinities as \(\widehat u\) does. If the waiting law is arithmetic, choose its exact span \(h\) and write \(P(Z)=\sum_{k=1}^d p_kZ^k\), \(p_d>0\). On the unit circle \(P(Z)=1\) only at \(Z=1\) by the gcd-one condition, and that root is simple. When \(d>1\), \(1-P\) has another finite nonzero root, necessarily off the unit circle. Substituting \(Z=e^{-ihz}\) gives a nonreal zero of \(\widehat u\). When \(d=1\) the waiting time is constant and \(u\) is uniform. Every nonreal zero lies in the upper half-plane by the lower-half-plane inequality already used.

Take such a zero \(z_0\) of order \(q\). The entire identity
\[
      \widehat u(z)\widehat u(-z)=
                 \sum_i p_i\widehat w_i(z)\widehat w_i(-z)
\]
has a zero of exact order \(q\) at \(z_0\) since \(\widehat u(-z_0)\ne0\). At least one summand therefore has vanishing order at most \(q\). One of that branch's two oriented numerators \(\widehat w\) has vanishing order \(j\le\lfloor q/2\rfloor\). The reference derivative quotient \(\widehat w/\widehat u\) has a genuine pole, whereas the derivative of a finite shoulder is a compactly supported distribution with entire transform. Hence a finite shoulder cannot equal this branch's reference in (1).

For the quantitative assertion write \(P\) for this oriented finite shoulder, \(S=w*\mu/2\), and \(D=u*(P-S)=u*P-w*H\). This difference is compactly supported in \([-R-O(1),R+O(1)]\), since both convolutions equal one sufficiently far right and zero sufficiently far left. On the punctured complex plane
\[
            \widehat D(z)=\frac{\widehat u(z)\widehat{P'}(z)
                                                   -\widehat w(z)}{iz}.
\]
Its derivative of order \(j\) at \(z_0\) is thus the fixed nonzero \(-\widehat w^{(j)}(z_0)/(iz_0)\). The support bound and Cauchy--Schwarz give its absolute value at most \(C(1+R)^j e^{\rho_0 R}\|D\|_2\), and \(\|D\|_2\le\|u\|_1\|P-S\|_2=\|P-S\|_2\). The corresponding positive branch weight in (1) proves (2).

For the uniform target of length \(h\), \(\mu=2h\sum_{n\ge0}\delta_{nh}\). Each \(\widehat w_i\) vanishes at every \(2\pi k/h\), \(k\ne0\), by the aggregate real spectral identity. Therefore \(h\sum_{n\in\mathbb Z}w_i(x-nh)=1\) almost everywhere by Fourier series, and likewise after reflection. Far enough to the right the one-sided periodizations defining \(S_{i,L},S_{i,R}\) equal these full periodizations by compact support. Thus all reference shoulders already reach the exact plateau in finite distance and attain (1). The covers, as convolutions of compactly supported bounded windows with step-plus-\(L^2\) profiles, are continuous, yielding every required lag.

\subsection{The exact finite table cost of a decreasing two-cell window}\label{pf-two-cell-finite-table-cost}

Let \(u=a\mathbf1_{[0,1)}+b\mathbf1_{[1,2)}\), where \(a>b>0\), \(a+b=1\), and put \(r=b/a\). The window autocorrelation is everywhere nonnegative. Work in the causal coordinates of the \hyperref[pf-monotone-window-cost]{decreasing-window theorem (\S\ref*{pf-monotone-window-cost})}. Let the left shoulder be one on \([M-2,\infty)\), for a nonnegative integer \(M\), so that at most the \(M\) unit cells beginning with \([-2,-1)\) are available to the left cover before the plateau. The right shoulder and the declaration may be chosen freely within the usual finite WT requirements.

With \(k=2\lfloor M/2\rfloor\), the optimal actual finite-table surplus is
\[
 \boxed{\displaystyle
  \alpha_M=2-\frac{1-r}{1+r}\frac{1-r^k}{1+r^k},\qquad
  \alpha_M-2m=\frac{2(1-r)r^k}{(1+r)(1+r^k)},\quad
       m=\tfrac12+b .}                                                  \tag{1}
\]
The minimum ranges over arbitrary bounded real shoulders in these cells. The optimal finite table is constant on each cell. Thus the loss has the same geometric order as the tail amplitude of the infinite optimal shoulder, with the same value for each neighboring even and odd allowance. Multiplying (1) by \(\beta=a^2+b^2\) gives the actual product. Dilating the cells and the table by \(\beta/(4/3)\) gives exact normalized energy \(4/3\) and the same product.

\subsubsection{Reduction from all real lags}\label{reduction-from-all-real-lags}

The right shoulder \(H=\mathbf1_{[0,\infty)}\) has exact unit cover against \(\widetilde u\). It already has the minimum possible right squared-energy surplus zero. Indeed the positive renewal measure \(\mu\) of the decreasing-window theorem satisfies \(u*\mu/2=H\) for this discrete waiting law too, by the same derivative identity. For any finite right shoulder its cross term with \(H\) in \(\int(P_R^2-H)\) is \(\int(\widetilde u*P_R-1)\,d\mu\ge0\), and the remaining term is \(\|P_R-H\|_2^2\). Fubini here concerns a compact shoulder difference and a locally finite measure.

Values of the left shoulder before \(-2\) can be set to zero. On the remaining cells replace the profile by its cell average, which can only decrease the squared energy. It preserves every cover value at nonnegative integer lags since the window is constant on unit cells. The cover of the resulting two step functions is linear between consecutive integers, so the integer inequalities enforce the whole cover. This also proves that step optimization gives the minimum over arbitrary original shoulders.

Write \(1+q_j\) for the value on the cell \([-2+j,-1+j)\), \(j\ge0\), with \(q_j=0\) for \(j\ge M\). For integer lag \(n=j-1\ge0\), the cover inequality is equivalent to
\[
                      s_j=q_j+r q_{j-1}\ge0,\qquad 1\le j\le M .
\]
The left surplus, including its two cells before zero, equals
\[
                  2+\sum_{j=0}^{M-1}(2q_j+q_j^2).
\]
Both shoulders can be placed at the ends of a finite ordinary WT table by enlarging the declared radius to hold their transitions.

\subsubsection{Exact positive multiplier certificate}\label{exact-positive-multiplier-certificate}

For \(k\ge2\) take
\[
       q_j=c(-r)^j\quad(0\le j<k),\qquad
       c=-\frac{1-r}{1+r^k},\qquad q_j=0\quad(j\ge k).
\]
All constraints are equalities except \(s_k>0\). Set \(\lambda_0=\lambda_k=0\) and
\[
 \lambda_j=\frac{2(1-(-r)^j)(1-(-r)^{k-j})}{(1+r)(1+r^k)}
                  \quad(1\le j<k).
\]
These multipliers are positive. When \(M=k+1\) has one extra cell, also put \(\lambda_M=2/r\). Direct substitution gives stationarity
\[
              2(1+q_j)=\lambda_j+r\lambda_{j+1}\quad(0\le j<M),
                        \qquad \lambda_j s_j=0 .
\]
As the objective is strictly convex and all constraints are linear, these identities certify the unique optimum. Equivalently expand around the candidate. The linear part of the difference is the sum of the nonnegative multipliers times the feasible slacks of a competitor, and the quadratic part is the sum of squared differences. If \(M=0\) or 1, all optimal \(q_j\) are zero directly. In the latter case \(s_1=r q_0\) and \(\lambda_1=2/r\).

Summing the two geometric progressions in the surplus at the optimum gives the first formula (1). The exact unbounded-width optimum \(2m=1+2b=2-(1-r)/(1+r)\) also follows by taking the limit. When \(a,b\) are rational, every table value, multiplier and finite cost in this proof is rational.

\subsection{A rare reflected ramp and the sharp finite-table transition}\label{pf-rare-reflected-ramp-rates}

Let \(u(x)=2(1-x)\mathbf1_{[0,1]}(x)\). Take a two-branch WT window law consisting of this ramp and its reflection, with probabilities \(1-p,p\), \(0\le p\le1/2\), and permit different bounded real tables on the two branches. Both windows have exact mass one and energy \(4/3\). Their aggregate autocorrelation is the exact ramp autocorrelation \(A\ge0\), for every \(p\) and every translation of either window. Write \(\rho>0\) for the height of the first upper-half-plane zero of \(\widehat u\), in the convention \(e^{-izx}\), and \(a_R=e^{-\rho R}\).

The declared window and each centered table-shoulder transition fit in \([-R,R]\). If the two physical window intervals are fixed at \([-1/2,1/2]\), then the least full finite-table cost satisfies
\[
      \boxed{\displaystyle
       \inf(\alpha\beta-8/9)\asymp\frac{a_R^2}{p+a_R}.}                 \tag{1}
\]
The comparison constants are absolute for every large \(R\) and all indicated \(p\), including vanishing \(p=p_R\). For \(p=0\) the order is \(e^{-\rho R}\), while every fixed \(p>0\) gives \(e^{-2\rho R}\). When \(p=e^{-\lambda R+o(R)}\), the limiting exponent is \(\max(\rho,2\rho-\lambda)\).

If the locations of the two unit window intervals may also be optimized inside \([-R,R]\), the corresponding infimum is
\[
                    \boxed{\asymp e^{-2\rho R}}                         \tag{2}
\]
uniformly for the same probabilities. In particular the common midpoint in (1) is material. These rates concern fixed ramp shapes and table width. The standard single \textbf{even} window approximation to \(A\) has a separate spectral-factor and autocorrelation-positivity problem.

In the full declared width \(v=2R\), (1) reads \(e^{-\rho v}/(p+e^{-\rho v/2})\) up to absolute factors. Its orders at \(p=0\) and at fixed \(p>0\) are \(e^{-\rho v/2}\) and \(e^{-\rho v}\), respectively. With optimized positions, (2) gives \(e^{-\rho v}\) for every \(p\).

\subsubsection{The ramp renewal tail and the exact objective}\label{the-ramp-renewal-tail-and-the-exact-objective}

Let \(K=\delta_0+q(t)\mathbf1_{t>0}\,dt\) be the uniform waiting-time renewal measure, with \(1\le q\le e\). The \hyperref[pf-renewal-boundary-moment]{nearest-pole expansion (\S\ref*{pf-renewal-boundary-moment})} gives \(q(t)-2=c e^{(-\rho+iy)t}+\overline c e^{(-\rho-iy)t}+O(e^{-(\rho+\epsilon)t})\) with \(c\ne0\). With \(H=\mathbf1_{[0,\infty)}\), the shoulders in causal coordinates are \(S=\widetilde u*K/2\) and \(H=u*K/2\). The first one vanishes below \(-1\) and has tail
\[
     |S(x)-1|\le C e^{-\rho x},\qquad
             \|S-1\|_{L^2(T,\infty)}\asymp e^{-\rho T}\quad(T\ge0).    \tag{3}
\]
Its leading conjugate pair has nonzero coefficient since the reflected ramp transform does not vanish at the first upper zero of \(\widehat u\). For the lower bound integrate the squared leading sinusoid over one fixed period from \(T\), using its positive full-period mean and the exponential weight bounds on that interval. The smaller exponential remainder is negligible for large \(T\), and bounded \(T\) follow by positivity of the remaining tail norm.

Use \(g=\alpha-2/3\), so \(\Delta=4g/3\). The \hyperref[pf-monotone-target-window-laws]{exact branch-dependent slack identity (\S\ref*{pf-monotone-target-window-laws})} says \(g\) is the sum of the branch-weighted squared \(L^2\) changes from the four reference shoulders and the two nonnegative aggregate cover surpluses integrated against \(K\). For windows \(w_1(x)=u(x-t_1)\), \(w_2(x)=\widetilde u(x-t_2)\), the two \emph{left} references are \(S(x+t_1)\) and \(H(x+t_2)\). The two right references are \(H(x-t_1)\) and \(S(x-t_2)\). Both reference aggregate covers equal \(\widetilde u*H\) on the full line and one on the positive half-line. Fixing the unit intervals centrally means \(t_1=-1/2,\ t_2=1/2\).

\subsubsection{An exactly covering two-branch correction}\label{an-exactly-covering-two-branch-correction}

First work with the unshifted \(u,\widetilde u\), translating the shoulders back at the end. For \(T=R-O(1)>1\) take the signed tail kernel
\[
         b_T=\mathbf1_{[T,\infty)}(dt-K/2),\qquad
                          \|b_T\|_2=O(e^{-\rho T}).
\]
It has density \(1-q/2\) there. In the left cover, where the slow shoulder \(S\) occurs on the branch of weight \(1-p\), add to the two shoulders respectively
\[
                 \widetilde u*b_T,\qquad
                           -\frac{1-p}{p}\,u*b_T\qquad(p>0).
\]
The aggregate added cover is exactly zero on the whole line by commutativity. The first increment equals \(1-S\) for \(x\ge T\), and the second vanishes for \(x\ge T+1\) since \(u*K/2=H\). Both vanish sufficiently far left. Thus the two modified shoulders are bounded, with the exact required constants at finite distance. On the right use the same construction with the slow branch of weight \(p\), giving coefficient \(p/(1-p)\) in the other increment. The branch-weighted sum of squared changes is \(O(a_R^2/p)\) by Young's inequality. All cover terms are zero. A fixed margin in \(T\) permits the half-cell translations and the entire transition to fit in \([-R,R]\).

There is also an \(O(a_R)\) construction uniform down to \(p=0\). For each individual slow shoulder \(S\), cut it to one beyond \(T\). Its possible deficit against \(u\) lies in \([T,T+1]\) and is \(O(e^{-\rho T})\) by (3). Add \(C e^{-\rho T}\widetilde u*\mathbf1_{[T-1,T+2]}\) to the clipped shoulder. The extra cover is nonnegative and at least the entire deficit on that interval since \(A\) has mass one and radius one. Its surplus against \(K\) is \(O(e^{-\rho T})\) by fixed support length and bounded density. The other orientation \(H\) has exact cover without any change. This proves the upper side of (1) by the smaller of the two constructions. Providing the two ends in each finite table preserves all lags and the original energies.

\subsubsection{The simple zero and the lower side of the transition}\label{the-simple-zero-and-the-lower-side-of-the-transition}

Let \(z_0=y+i\rho\) be the indicated simple zero and \(c_0=\widehat{\widetilde u}(z_0)/(iz_0)\ne0\). Write \(D_1,D_2\) for the changes of the two left shoulders from their references and put
\[
            Z=(1-p)w_1*D_1+p w_2*D_2 .
\]
It is compactly supported, since the actual full cover and \(\widetilde u*H\) coincide with the same two constants outside a finite interval. On the positive half-line \(Z\) is the actual surplus. Hence \(\int_0^\infty Z\le g\) by \(q\ge1\), and \(\|Z\|_2\le\sqrt g\) by the weighted \(L^2\) bound and the unit \(L^1\) norms of the two windows. The contribution to \(\widehat Z(z_0)\) from the negative half-line is at most \(C\sqrt g\) by Cauchy--Schwarz against \(e^{\rho x}\).

The second left reference is a translated step, so \(D_2\) is supported on \([-R,R]\) whenever the window intervals are admissibly placed. If \(p>0\), \(\|D_2\|_2\le\sqrt{g/p}\). Evaluation of the entire compact error at \(z_0\) gives
\[
     \widehat Z(z_0)=-(1-p)c_0+
                    p e^{-it_2z_0}\widehat{\widetilde u}(z_0)
                                      \widehat D_2(z_0).                \tag{4}
\]
Indeed the finite first shoulder has a transform away from zero given by its compact derivative divided by \(iz\), multiplied by \(\widehat w_1\) which vanishes at \(z_0\). The second translated step leaves precisely \(p c_0\) out of the reference \(c_0\). The evaluation for \(p=0\) has no second term. Cauchy--Schwarz on \([-R,R]\) bounds that term by \(C e^{\rho(R+t_2)}\sqrt{pg}\).

For the centered windows the positive support of \(Z\) ends by \(R+1\), giving \(|\widehat Z(z_0)|\le C(\sqrt g+e^{\rho R}g)\). Since \(1-p\ge1/2\), (4) implies
\[
           1\le C\big[\sqrt g+e^{\rho R}(g+\sqrt{pg})\big].
\]
If \(g\) is smaller than a sufficiently small fixed constant, \(g+\sqrt{pg}\ge c a_R\). Either \(g\ge c' a_R\) or \(pg\ge c'a_R^2\), which proves (1). Larger \(g\) satisfies the result directly.

\subsubsection{Optimizing the physical positions}\label{optimizing-the-physical-positions}

Choose \(t_1=R-C_0,\ t_2=-R+C_0\) with a fixed sufficiently large \(C_0\). In causal coordinates the two nontrivial slow shoulders now have positive cutoff length \(2R-O(1)\), while their left starting points and the two step shoulders still fit inside the declaration. Apply the individual positive repairs above with \(T=2R-O(1)\), including a fixed margin for their compact correction intervals. Undoing the translations puts both complete tables in the declared geometry and gives \(g=O(e^{-2\rho R})\).

For arbitrary admissible \(t_1,t_2\), the positive support of \(Z\) ends by \(2R\), and (4) gives
\[
        1\le C\big[\sqrt g+e^{2\rho R}g+
                             e^{\rho(R+t_2)}\sqrt{pg}\big].             \tag{5}
\]
If \(p>0\), the right reference \(S(x-t_2)\) of that same branch is forced to its plateau for \(x>R\). Its squared residual in (3) therefore gives \(\sqrt g\ge c\sqrt p\,e^{-\rho(R-t_2)}\), uniformly also when \(R-t_2\) stays bounded. Consequently the last term of (5) is at most \(C'e^{2\rho R}g\). When \(p=0\) it already vanishes. This proves \(g\ge c'e^{-2\rho R}\) for all admissible positions and establishes (2).

The classical ramp renewal construction and optimal floor are due to Akwei, and the general stability and logarithmic witness-width lower bound to Akwei and Williams. The estimates here compare the actual finite-width excess for the specified window laws and positional conventions. \href{https://github.com/johnakwei/Science}{Akwei's account of the ramp and renewal method} · \href{https://doi.org/10.5281/zenodo.24326518}{Akwei and Williams, v05}

\section{Fourier separation and the sharp negative-mass law}\label{sup-separation}

\subsection{A mass-centered Fourier separator for nonnegative even windows}\label{pf-separation}

For a single nonnegative symmetric mass-one WT window, allowing a signed or random table, the product satisfies
\[
\alpha\beta>\frac89+\frac1{3\,000\,000}.
\]
The additive floor is \(20/9\) times the phase-eight floor. A stronger intermediate statement is that a real even integrable mass-one \(V\) with \(\|V*V-A\|_1\le139/10000\) must have negative mass at least \(4146177/10^{12}\). Here \(A\) is the autocorrelation of \(2(1-x)\mathbf1_{[0,1]}\).

Let \(f=\widehat V\), \(g=\sqrt{\widehat A}\), \(E=V*V-A\), and \(\eta=139/10000\). With the convention \(e^{-itx}\), \(e(t)=\widehat E(t)=f(t)^2-g(t)^2\) lies in \([-\eta,\eta]\). The integrable error has total mass zero. In particular any real bounded kernel \(K\) satisfies
\[
\int K E\le\frac\eta2(\sup K-\inf K).
\]
Centering the kernel couples the errors at all tested frequencies. Treating their signs independently loses a factor in the resulting gap.

Set \(h=16/5\), \(v=(14,-48,85,-100,85,-48,14)\), and \(\phi(x)=|\sum v_k e^{ikhx}|^2/(\sum |v_k|)^2\). This function takes values in \([0,1]\). Expand \(\phi=w_0+\sum_{j=1}^6w_j\cos(jhx)\). Its coefficients are the lag correlations of \(v\), with factor two at positive lags and the same denominator. They alternate in sign. The vector was selected by a numerical optimization over symmetric spectral factors. Only the displayed integers enter the proof.

The phase of \(f\) is positive through \(5h=16\). In fact for \(0\le t\le2\) the real part of the ramp transform gives \(g\ge(\sin(t/2)/(t/2))^2\ge25/36\). For \(2\le t\le15\) the imaginary part gives \(g\ge2(t-1)/t^2\ge28/225\). On \([15,16]\), \(\sin t\le|t-5\pi|<3/4\), whence \(g\ge2(16-3/4)/16^2\). Each lower bound has square greater than \(\eta\). Continuity from \(f(0)=1\) fixes the sign.

Put \(g_j=g(jh)\) and \(e_j=e(jh)\). For \(w_j>0\) use the tangent upper bound
\[
f(jh)\le g_j+e_j/(2g_j).
\]
This remains valid for either sign of \(f(jh)\). If \(w_j<0\), set \(p=\sqrt{g_j^2+\eta},\ m=\sqrt{g_j^2-\eta}\); concavity and the established sign give the lower chord
\[
f(jh)\ge(p+m)/2+e_j/(p+m).
\]
Multiplication by \(w_j\) thus gives an upper bound in both cases. Write \(C\) for the resulting constant including \(w_0\), and \(K(x)\) for the cosine polynomial with coefficients equal to the respective weighted slopes. Then
\[
\int\phi V\le C+\int K E\le C+\tfrac\eta2\operatorname{osc}K.
\]
The rational program encloses each ramp sample by Taylor's theorem and integer square roots. On writing each cosine as a Chebyshev polynomial in \(\cos(hx)\), it bounds the range by subdivision on \([-1,1]\) in the Bernstein basis. It accounts for every coefficient rounding error uniformly. The resulting upper bound is \(-4146177/10^{12}\) after rounding upward. Since \(0\le\phi\le1\), this proves the negative mass claim.

Translate and dilate the WT window to center zero and actual energy \(4/3\). The stability inequality \(\|E\|_1\le24\sqrt\Delta+31\Delta\), with \(\Delta=\alpha\beta-8/9\), now rules out \(\Delta\le1/3000000\) by the exact comparison in the checker. It applies to the single symmetric window even when the table is random. \href{https://doi.org/10.5281/zenodo.24326518}{Akwei--Williams, v05}

The archived program \texttt{check\_separation.py} evaluates these intervals. The certificate uses rational arithmetic and integer square roots throughout. Optimality over trigonometric tests remains open.

\subsection{A certified finite gap for nonnegative symmetric WT windows}\label{pf-tilted-fourier-separator}

For a single nonnegative symmetric mass-one WT window, allowing random or signed admissible tables,
\[
 \alpha\beta>\frac89+\frac{7}{20\,000\,000}.
\]
The floor is \(7/3\) times the phase-eight value and \(21/20\) times the phase-nine value. For a real even window of mass one with \(\|V*V-A\|_1\le711/50000\), the same certificate forces at least \(22009769/10^{12}\) negative mass.

Use the \hyperref[pf-separation]{phase-nine centered test (\S\ref*{pf-separation})} with step \(h=16/5\) and integer factor \(v=(145,\allowbreak-493,\allowbreak851,\allowbreak-1000,\allowbreak851,\allowbreak-493,\allowbreak145)\). The normalized test \(\phi=|\sum v_k e^{ikhx}|^2/(\sum |v_k|)^2\) lies between zero and one. Its Fourier coefficients \(w_j\) have alternating signs. For \(g=\sqrt{\widehat A}\), signed even \(f=\widehat V\) and \(e_j=f(jh)^2-g(jh)^2\), one has \(|e_j|\le\eta=711/50000\).

At negative Fourier weights use the lower chord for the square root, as before. Positivity of \(f\) on \([0,16]\) follows by continuity from zero frequency. The earlier bounds suffice up to 15. From 15 to \(63/4\) one has \(\sin t\le3/4\), so \(g(t)\ge2(t-3/4)/t^2\). From \(63/4\) through 16 the sine is nonpositive, so \(g(t)\ge2/t\). Each lower bound squared exceeds \(\eta\). At each positive weight independently choose a positive rational tangent abscissa \(s\). The identity \((f-s)^2\ge0\) gives
\[
 f(jh)\le\frac{g(jh)^2+s^2}{2s}+\frac{e_j}{2s}.
\]
Use \(s\) equal to a certified rational upper enclosure of \(g(jh)\) times respectively \(527/500\), \(1213/1000\), \(1001/1000\). The three slopes alter the oscillation term as well as the intercept. An exploratory floating-point search selected the parameters. Only the displayed rational choices enter the proof.

The error measure has zero mass and norm at most \(\eta\). Thus the total linear Fourier error is at most \((\eta/2)\operatorname{osc}K\) for the resulting cosine polynomial. The exact checker encloses the ramp samples with Taylor remainder and integer square roots, then bounds the polynomial on 256 Bernstein subintervals of the cosine range. It gives a combined upper bound of \(-22009769/10^{12}\) for \(\int\phi V\). Since \(0\le\phi\le1\), this proves the negative-mass assertion. For the stated product gap, the normalized WT stability bound \(24\sqrt{\Delta}+31\Delta\) is strictly less than \(\eta\) at \(\Delta=7/20\,000\,000\), by rational comparison after squaring.

\subsection{Inverting the WT renewal equation on the interval of ramp support}\label{pf-renewal-reflection-stability}

For a \textbf{nonnegative} even single WT window and any admissible table, including randomized or signed tables, one has the explicit cost separation
\[
 \alpha\beta-\frac89>
      \frac{(711/50000)^2}{27/2+24/\pi^2}
      >\frac{(711/50000)^2}{16}>\frac1{80000}.                         \tag{1}
\]
The same rational Fourier test that gave \(701/(2\cdot10^9)\) suffices. The gain comes from a sharper stability inequality on the original interval; no new optimization or grid computation is needed.

Normalize the real even window to mass one and actual energy \(4/3\) by the WT translation and dilation. Put \(B=V*V\ge0,\ E=B-A\), with \(A\) the even ramp autocorrelation supported on \([-1,1]\). For every complete normalized table with cost excess \(0\le\Delta\le1/10\),
\[
     \|E\|_1\le
     \begin{cases}
       \sqrt{27/2+24/\pi^2}\sqrt\Delta,&V\ge0,\\
       \sqrt{18+32/\pi^2}\sqrt\Delta,&V\text{ real even}.
     \end{cases}                                                       \tag{2}
\]
The signed case still assumes the WT requirement \(B\ge0\). We prove an exact linear inversion before estimating its norm.

\subsubsection{The negative half-line is determined by reflection}\label{the-negative-half-line-is-determined-by-reflection}

Use the one-sided renewal measure \(K=\sum_{m\ge0}U^{*m}\), \(U=\mathbf1_{[0,1)}\), and set \(H=K*E\). The atom of \(K\) is \(\delta_0\) and its positive density \(q\) is bounded between 1 and \(e\). The renewal identity gives
\[
              E(t)=H(t)-\int_{t-1}^{t}H(y)\,dy .
\]
All convolutions on finite intervals are defined since \(E\) is bounded and compactly supported. For \(s\in[0,1]\), let \(h(s)=H(s)\), \(k(s)=H(-s)\) (the latter also defined for all \(s\ge1\)), \(T(s)=\int_1^{1+s}k(v)\,dv\). By \(E(t)=B(t)\ge0\) when \(t\le-1\),
\[
    0\le T(s)\le D,\qquad
    D=\int_1^\infty k(v)\,dv
       =\int_1^\infty B(t)K([0,t-1])\,dt,\qquad \int_1^\infty B\le D .
                                                                         \tag{3}
\]
Write \(I_0 f(s)=\int_0^s f\), \(Jf(s)=f(1-s)\). Comparing \(E(s)\) and \(E(-s)\) gives
\[
    k+I_0(k-Jk)=h-I_0h+T .
\]
The integral \(I_0(k-Jk)\) is symmetric about \(1/2\). Thus for \(b=h-I_0h+T\) the exact solution is \(k=b-I_0(b-Jb)\). Substitute in \(E(s)=h(s)-I_0h(s)-\int_0^{1-s}k(v)dv\). This yields
\[
     E=(I-\mathcal M)(I-I_0)h-\mathcal M T,\qquad
     (\mathcal M f)(s)=\int_0^1 m_s(y) f(y)\,dy ,
\]
\[
     m_s(y)=\mathbf1_{y\le1-s}-(1-s-y)_++(y-s)_+\ge0,\qquad
     \int_0^1m_s(y)\,ds=\tfrac12 .                                    \tag{4}
\]
For the last integral, the three contributions are \(1-y,-(1-y)^2/2,y^2/2\), respectively. Boundaries of intervals here have no effect on these integral operators. Hence \(\|\mathcal M\|_{1\to1}=1/2\) and \(\|I-\mathcal M\|_{1\to1}\le3/2\).

\subsubsection{The cover and energy enter separately}\label{the-cover-and-energy-enter-separately}

By taking the mean table and averaging its reflection, it suffices to consider a deterministic symmetric table of no greater excess, as in the \hyperref[pf-uniform-cost-stability]{two-shoulder stability proof (\S\ref*{pf-uniform-cost-stability})}. In the usual half-line coordinates let \(\psi\) be its translated window, \(P\) its shoulder, \(\Omega=K*\psi/2\), \(d=\|P-\Omega\|_{L^2(0,\infty)}\) and \(F(s)\ge0\) its cover surplus. Put \(f=\int F\,dK\). The \hyperref[pf-feasible-windows]{exact slack identity (\S\ref*{pf-feasible-windows})} and the ideal ramp cover give
\[
    2d^2+2f+D\le 3\Delta/4,\qquad
    h(s)=2(F(s)-M(s)),\quad
    M(s)=\int\psi(y)(P-\Omega)(s+y)\,dy\quad(0\le s\le1).
\]
We have \(\|F\|_{L^1[0,1]}\le f\). For nonnegative \(\psi\), \(\|\psi\|_1=1\), and Young's inequality after zero-extension of the residual gives \(\|M\|_{L^2[0,1]}\le d\). For signed \(\psi\) pointwise Cauchy--Schwarz gives the bound \(\|M\|_{L^2[0,1]}\le 2d/\sqrt3\) since the interval has length one.

On \([0,1]\) let \(C_0=\sqrt{1+16/(9\pi^2)}\). Then
\[
       \|(I-I_0)M\|_1\le\|(I-I_0)M\|_2\le C_0\|M\|_2 .
\]
Indeed with \(z=I_0M\), \(\|M-z\|_2^2=\|M\|_2^2-z(1)^2+\|z\|_2^2\). For \(\lambda=3\pi/4\), expansion and integration of \((z'-\lambda\cot(\lambda s)z)^2\ge0\) give
\[
 \int_0^1 |z'|^2-\lambda^2\int_0^1|z|^2
          \ge \lambda\cot\lambda\,z(1)^2=-\lambda z(1)^2
          \ge-\lambda^2 z(1)^2 .
\]
The boundary term at zero vanishes by \(z(s)^2/s\le\int_0^s|z'|^2\to0\); equivalently first prove the inequality for smooth \(z(0)=0\) and pass to \(H^1\). This proves the operator bound. For \(F\) it suffices that \(\|(I-I_0)F\|_1\le2f\).

Evenness, (3), (4) and the last estimates give
\[
       \|E\|_1\le6C_0\|M\|_2+12 f+3D.
\]
Let \(c=6C_0\) or \(c=12C_0/\sqrt3\) in the nonnegative and signed cases, respectively. The right side is at most
\[
              c d+6(3\Delta/4-2d^2),\qquad 0\le d\le\sqrt{3\Delta/8}.
\]
For \(\Delta\le1/10\) this quadratic is increasing on that interval, since \(24\sqrt{3/80}<6\le c\). Its maximum there is \(c\sqrt{3\Delta/8}\), giving (2). For a nonnegative window the \hyperref[pf-tilted-fourier-separator]{seven-integer Fourier separator (\S\ref*{pf-tilted-fourier-separator})} forces \(\|E\|_1>711/50000\). Inserting it into (2) gives (1), and larger costs satisfy (1) directly. Finally \(\pi>31/10\) yields \(27/2+24/\pi^2<16\), and \(80000\cdot711^2>16\cdot50000^2\) is the concluding integer comparison.

\subsection{The finite Fourier test on the WT renewal interval}\label{pf-reflected-fourier}

Every nonnegative symmetric single WT window with a complete admissible table satisfies
\[
                       \alpha\beta>\frac89+\frac1{12500}.
\]
The table may be randomized or signed. The rational gap is \(26/5\) times the previous reflection bound. It uses the same seven integer Fourier coefficients. The improvement comes from applying the adjoint of the renewal equation directly to the joint Fourier test, including the correlations between its six frequencies.

\subsubsection{Cost applied to a bounded even test}\label{cost-applied-to-a-bounded-even-test}

Normalize the window to mass one, actual energy \(4/3\), and center zero. Write \(E=V*V-A\), \(\Delta=\alpha\beta-8/9\). Let \(q\) be any real even bounded test and \(Q\ge\|q\|_\infty\). Write \(V_0g(s)=\int_0^s g(t)dt\) and \(\mathcal S=(I-\mathcal M)(I-V_0)\) on \([0,1]\), using the \hyperref[pf-renewal-reflection-stability]{exact reflection equation (\S\ref*{pf-renewal-reflection-stability})}. In the following \(q\) is restricted to this interval whenever an interval operator acts on it. If \(\Delta\le1/12500\) and
\[
             L\ge\|\mathcal S^*q\|_2,\qquad L\ge Q/20 ,
\]
then
\[
                    \left|\int_{\mathbb R} q E\right|
                               \le L\sqrt{6\Delta}.                       \tag{1}
\]
Indeed \(E=2\mathcal S(F-M)-\mathcal M T\) on \([0,1]\), where the cover surplus and exterior tail satisfy \(\int|F|\le f\), \(0\le T\le D\), \(\|M\|_2\le d\), \(\int_1^\infty E\le D\), and \(2d^2+2f+D\le3\Delta/4\). The column integral of the positive kernel of \(\mathcal M\) is \(1/2\), so \(\|\mathcal M^*q\|_\infty\le Q/2\), \(\|\mathcal S^*q\|_\infty\le3Q\). On using evenness, the two sides together cost at most
\[
   4Ld+12Q f+3QD\le4Ld+6Q(3\Delta/4-2d^2).
\]
The right side is increasing for \(0\le d\le\sqrt{3\Delta/8}\), since \(1/20>6\sqrt{3/(8\cdot12500)}\). This proves (1). The normalized, reflected mean table used to derive the slack inequality has cost at most that of the original table.

\subsubsection{Exact trigonometric Gram integrals}\label{exact-trigonometric-gram-integrals}

Put \(q_t(y)=\cos(ty)\). The adjoint of the three-term reflection kernel gives
\[
 (\mathcal M^*q_t)(y)=\frac{\sin(t(1-y))}{t}
                    +\frac{\cos(t(1-y))-\cos(ty)}{t^2}.
\]
Applying \(I-V_0^*\) to \(q_t-\mathcal M^*q_t\) yields
\[
 (\mathcal S^*q_t)(y)=a\cos(ty)+b\sin(ty)+z,
\quad
 \begin{aligned}
 a&=1-s/t+(1-2c)/t^2+s/t^3,\\
 b&=(1+c)/t-2s/t^2+(1-c)/t^3,\\
 z&=-s/t+1/t^2-s/t^3,
 \end{aligned}
\]
where \(s=\sin t\), \(c=\cos t\). Its squared norm is
\[
 (a^2+b^2)/2+(a^2-b^2)sc/(2t)+ab s^2/t
                 +2z(as+b(1-c))/t+z^2 .                                \tag{2}
\]
For any linear combination of frequencies \(kh\), all its cross integrals likewise reduce to \(\sin(mh)/(mh)\) and \((1-\cos(mh))/(mh)\) with their exact limits at zero.

\subsubsection{Phase, independent chords and the joint test}\label{phase-independent-chords-and-the-joint-test}

Let \(g(t)^2=\widehat A(t)=4[(1-\cos t)^2+(t-\sin t)^2]/t^4\), \(f(t)=\widehat V(t)\). If \(\Delta\le1/12500\), \(f(t)>0\) on \([0,16]\). On \([0,2]\) and \([2,9]\), respectively, the \hyperref[pf-separation]{ramp bounds (\S\ref*{pf-separation})} give \(g\ge25/36\) and \(g\ge16/81\). Both fourth powers exceed \(16/12500\), and the reflection bound gives \(\|E\|_1\le4\sqrt\Delta\). On \([9,16]\), (2) and rational sine and cosine intervals give
\[
  g(t)^4-\frac{6}{12500}\max(1/4,\|\mathcal S^*q_t\|_2^2)
                               \ge 9064327/10^{12}>0 .
\]
Equation (1) now gives positivity of \(f^2\), and \(f(0)=1\) fixes its sign. The rational check uses subintervals of width \(1/64\), Taylor's theorem at \(t/64\), six doublings and the unit Lipschitz bound for sine and cosine on each subinterval.

Use \(h=16/5\) and the \hyperref[pf-tilted-fourier-separator]{integer vector, tangents and spectral factor (\S\ref*{pf-tilted-fourier-separator})} from the earlier test, with real Fourier weights \(w_0,\ldots,w_6\). At negative weights \(k=1,3,5\), (1) and (2) give
\[
 |f(kh)^2-g(kh)^2|<\eta_k,\qquad
 (\eta_1,\eta_3,\eta_5)=(21/1000,83/5000,161/10000).
\]
Write \(m_k=\sqrt{g(kh)^2-\eta_k}\), \(p_k=\sqrt{g(kh)^2+\eta_k}\). The square-root chord for the positive \(f(kh)\) and the old tangents at even \(k\) give \(\int\phi V\le C+\int K E\), with the odd intercepts \(w_k(m_k+p_k)/2\), slopes \(w_k/(m_k+p_k)\), and \(K\) the resulting six-term cosine polynomial. The rational Gram evaluation gives
\[
 C\le-453754299/40000000000,\quad
 \|\mathcal S^* K\|_2^2\le212788701753/10^{12}<(47/100)^2,
 \quad\|K\|_\infty<1.216.
\]
Equation (1), now applied to the joint polynomial, bounds \(\int\phi V\) above by \(-523336697/(5\cdot10^{11})<0\). This contradicts nonnegativity of the window and of its test \(\phi\). All samples, slope intervals and analytic integral enclosures use rational arithmetic. Checker · Actual constrained run

\subsection{A doubled explicit WT Fourier gap from the zero-mean ramp operator}\label{pf-centered-ramp-fourier}

Every nonnegative symmetric single WT window and complete admissible table satisfies
\[
                           \alpha\beta>8/9+1/6250 .                      \tag{1}
\]
More generally, for any normalized real even single window, if its positive autocorrelation and full table have \(\Delta=\alpha\beta-8/9\le1/6250\), then its negative mass satisfies
\[
            \int_{\mathbb R} V_-(t)dt\ 
                \ge 523336697/(5\cdot10^{11})>1/1000.                  \tag{2}
\]
The window has mass one and energy \(4/3\) after normalization. The table may be signed or random. The same seven-coefficient certificate that gave \(1/12500\) applies after an analytic improvement in its cost norm. All the frequency enclosures below are taken from the existing exact rational run.

\subsubsection{The renewal functional tests the actual window convolution}\label{the-renewal-functional-tests-the-actual-window-convolution}

Write \(E=V*V-A\), \(Q=\|q\|_\infty\) for a bounded real even test \(q\), and \(g=\mathcal S^*q\) on \([0,1]\), where \(\mathcal S=(I-\mathcal M)(I-V_0)\) is the \hyperref[pf-renewal-reflection-stability]{renewal reflection operator (\S\ref*{pf-renewal-reflection-stability})}. Extend \(g\) by zero off \([0,1]\); \(\psi\) is the translate of \(V\) used on the original support. Let \(d\) be the shoulder residual norm, \(f\) the integrated nonnegative cover surplus and \(D\) the exterior slack. The \hyperref[pf-reflected-fourier]{exact cost identity and adjoint calculation (\S\ref*{pf-reflected-fourier})} give
\[
  2d^2+2f+D\le3\Delta/4,\qquad
  \left|\int qE\right|\le4d\,\|\psi*g\|_2+12Q f+3Q D.                 \tag{3}
\]
Indeed the residual functional on the unit interval integrates \(g(s)\int\psi(y)(P-\Omega)(s+y)dy\); Fubini and Cauchy--Schwarz give the displayed convolution norm. Averaging and reflecting a random table can only decrease its cost. Throughout suppose \(\Delta\le1/6250\) and \(\int V_-\le1/500\); a larger negative mass already implies (2). Then \(\|\psi\|_1\le251/250\).

For real \(v\in L^2[0,1]\) put \(K_v(t)=\int v(x)v(x+t)dx\), with zero extension. Then \(\|K_v\|_\infty\le\|v\|_2^2\) and \(\|K_v\|_{L^2[0,1]}\le\|v\|_2^2/\sqrt2\), by evenness and Young's inequality, since \(\|v\|_1\le\|v\|_2\). The positive kernel \(\mathcal M\) has column integrals \(1/2\) and row integrals \(1-s\). Schur's test gives \(\|\mathcal M^*\|_{2\to2}\le1/\sqrt2\). The renewal proof gives \(\|I-V_0^*\|_{2\to2}\le C_0=\sqrt{1+16/(9\pi^2)}<109/100\). Hence
\[
    \|\mathcal S^*K_v\|_2\le C_0(1+1/\sqrt2)\|v\|_2^2/\sqrt2
                           <(4/3)\|v\|_2^2 .
\]
Apply (3) to \(K_v\), using \(\|\psi*g\|_2\le(251/250)\|g\|_2\). With \(L=(251/250)(4/3)\|v\|_2^2\) and \(Q\le\|v\|_2^2\), the upper bound \(4Ld+6Q(3\Delta/4-2d^2)\) is increasing to \(d=\sqrt{3\Delta/8}\), since \(L\ge6Q\sqrt{3\Delta/8}\). It follows that
\[
    \left|\int E K_v\right|\le(251/250)(4/3)\sqrt{6\Delta}\,
                              \|v\|_2^2<\tfrac1{24}\|v\|_2^2           \tag{4}
\]
for nonzero \(v\), using \((251/250)^2\,6144<6250\).

\subsubsection{Ramp covariance on the zero-mean subspace}\label{ramp-covariance-on-the-zero-mean-subspace}

For each real zero-mean \(v\in L^2[0,1]\),
\[
                       \int A K_v\le\tfrac13\|v\|_2^2.                  \tag{5}
\]
Set \(P(x)=\int_0^x v\), so \(P\in H_0^1[0,1]\). On \([-1,1]\), \(A(t)=4/3-2|t|+2|t|^3/3\), with \(A''=4|t|-4\delta_0\) in the interior. Two integrations by parts give \(\int A K_v=4(\|P\|_2^2-\langle P,HP\rangle)\), where \(H(x,y)=|x-y|\). Both forms split orthogonally under reflection around \(1/2\). On the antisymmetric part of \(P\), the Dirichlet sine expansion starts with frequency \(2\pi\), and \(\|H\|\le1/2\) by its row integrals. The quadratic form here costs at most \(6\|P\|^2\le[6/(4\pi^2)]\|P'\|^2\).

On the symmetric part write \(P=\sum_{n\,{\rm odd}}a_n\sqrt2\sin(n\pi x)\). Integrating \(|x-y|\sin(n\pi y)\) gives \(1/(n\pi)-2\sin(n\pi x)/(n\pi)^2\) for odd \(n\). Consequently one quarter of the quadratic form is
\[
    \sum_{n\,{\rm odd}}(1+2/(n\pi)^2)a_n^2
                    -\frac4{\pi^2}\left(\sum_{n\,{\rm odd}}a_n/n\right)^2.
\]
Put \(z=\sum_{n\ge3,\,{\rm odd}}a_n/n\). Since \((2k+1)^{-2}\le1/(4k(k+1))\), one has \(z^2\le\frac14\sum_{n\ge3}a_n^2\). Using \((a_1+z)^2\ge(19/20)a_1^2-19z^2\) bounds the full form by
\[
  4(1-9/(5\pi^2))a_1^2
         +4(1+173/(9\pi^2))\sum_{n\ge3,\,{\rm odd}}a_n^2.
\]
The first coefficient is at most \(\pi^2/3\): for \(t=\pi^2>49/5\), \(5t^2-60t+108>0\) by its value \(1/5\) at \(49/5\) and monotonicity. The second coefficient is less than \(3\pi^2\) by \(\pi^2>9\). Parseval for \(P'\) proves (5). The formulas first apply to finite sine sums and extend by the Dirichlet norm.

\subsubsection{Centering the dual test}\label{centering-the-dual-test}

Since \(\int E=0\), we may subtract any constant from \(q\). The column integrals of \(\mathcal M\) and the definition of \(V_0^*\) show \(\mathcal S^*1=y/2\). Write \(m=\int_0^1g\) and take \(q'=q-4m\). Its new adjoint value \(v=g-2my\) has mean zero, with
\[
       \|v\|_2\le\sqrt{4/3}\,\|g\|_2 .
\]
Indeed \(v=(g-m)-2m(y-1/2)\) and \(4\|y-1/2\|_2^2=1/3\); apply Cauchy--Schwarz to \(\|g-m\|_2+|m|/\sqrt3\). By the actual autocorrelation identity and (4)--(5),
\[
        \|\psi*v\|_2^2=\int (A+E) K_v
                  \le(1/3+1/24)\|v\|_2^2\le\tfrac12\|g\|_2^2 .
\]
Thus if \(L\ge\|\mathcal S^*q\|_2\) and \(Q\le3L\), the centered test has sup norm at most \(7L\), and (3) for this test yields
\[
                         \left|\int qE\right|\le L\sqrt{3\Delta}.        \tag{6}
\]
In detail the last maximization is over \(d\le\sqrt{3\Delta/8}\) with linear coefficient \(4L/\sqrt2\) and slack coefficient \(6\|q'\|_\infty\); monotonicity follows from \(42\sqrt{3/(8\cdot6250)}<1/\sqrt2\).

\subsubsection{The rational certificate at the new cost}\label{the-rational-certificate-at-the-new-cost}

At \(\Delta\le1/6250\), (6) supplies the previous budget \(L\sqrt{6/12500}\). For \(q_t(y)=\cos(ty)\), the column integral gives \(\|q_t-\mathcal M^*q_t\|_\infty\le3/2\), hence \(\|\mathcal S^*q_t\|_2\le3C_0/2<5/3\). On \([0,9]\) the known lower bound on \(g_*(t)=\sqrt{\widehat A(t)}\) is at least \(16/81\). Since \((5/3)\sqrt{6/12500}<(16/81)^2\), (6) with \(L=5/3\) proves \(\widehat V^2>0\) there. On \([9,16]\) use \(L=\max(1/2,\|\mathcal S^*q_t\|_2)\); the earlier certified squared margin is \(9064327/10^{12}>0\). Thus \(\widehat V\) stays positive throughout \([0,16]\), including for signed windows under the stated negative-mass bound.

The three individual odd-frequency tests in the \hyperref[pf-reflected-fourier]{seven-integer certificate (\S\ref*{pf-reflected-fourier})} use this same \(L\), which satisfies \(Q\le2L\). They give the same bounds \(21/1000,83/5000,161/10000\) used for the square-root chords. The joint kernel uses \(L=47/100\), \(Q<1.216<3L\), so (6) gives the same joint bound as well. The recorded rational intercept and Gram estimates then force \(\int\phi V\le-523336697/(5\cdot10^{11})\) with \(0\le\phi\le1\). Hence \(\int V_-\ge523336697/(5\cdot10^{11})\). Together with the already sufficient case \(\int V_->1/500\), this proves (2) and (1).

\subsection{A threefold WT Fourier gap using the mass and the exact energy}\label{pf-two-constraint-fourier}

Every nonnegative symmetric single WT window and admissible complete table satisfies
\[
                          \alpha\beta>8/9+3/12500.                       \tag{1}
\]
For any normalized signed real even single window with nonnegative autocorrelation, \(\Delta=\alpha\beta-8/9\le3/12500\) forces
\[
                    \int V_-\ge523336697/(5\cdot10^{11})>1/1000.       \tag{2}
\]
These bounds use the same seven Fourier coefficients and the same rational interval evaluations as the \hyperref[pf-reflected-fourier]{previous certificate (\S\ref*{pf-reflected-fourier})}. The two exact equalities \(\int E=E(0)=0\), \(E=V*V-A\), remove two directions of its renewal test. The \hyperref[pf-centered-ramp-fourier]{one-constraint estimate (\S\ref*{pf-centered-ramp-fourier})} gives the simpler gap \(1/6250\).

\subsubsection{Two moment conditions on the dual measure}\label{two-moment-conditions-on-the-dual-measure}

Use the preceding paper's notation \(Q=\|q\|_\infty,\ g=\mathcal S^*q\) on \([0,1]\). Suppose \(Q\le3L,\ \|g\|_2\le L,\ \Delta\le3/12500\), and \(\int V_-\le1/500\), so \(\|\psi\|_1\le251/250\); larger negative mass already gives (2). For the positive-interval reflection formula,
\[
         \mathcal S^*1=y/2,\qquad
         \mathcal S^*\delta_0=\delta_0+(1-2y-y^2)dy .
\]
The second equality follows since \(m_0(y)=2y\), \(V_0f(0)=0\) and \(V_0^*(2y)=1-y^2\). Let
\[
 m=\int_0^1g,\quad l=\int_0^1 yg(y)dy,\quad
 D_1=\frac{36}{31}(2m/3-l),\qquad C=m-2D_1/3 .
\]
On the positive unit interval use the measure \(d\mu=(q-4C)dy-D_1\delta_0\), and on the exterior use \(q-4C\). This tests exactly the same integral \(\int_{\mathbb R}qE\), since the subtracted constant vanishes against the mass defect and the subtracted atom vanishes against the energy defect. Its new adjoint is \(v=p(y)dy-D_1\delta_0\) where
\[
     p=g-2my-D_1(1-10y/3-y^2),\qquad \int_{[0,1]}dv=\int_{[0,1]}y\,dv=0.
\]
Indeed \(2y\,dy\) has first two moments \(1,2/3\), and \(\delta_0+(1-2y-y^2)dy\) has moments \(2/3,-5/12\). Also \(|D_1|\le12L/31<2L/5\), by the \(L^2\) norm \(1/3\) of \(2/3-y\).

The following bounds keep track of the cost of that choice:
\[
   \|p\|_2^2\le (101/100)L^2,\qquad \|p\|_\infty\le13L.               \tag{3}
\]
To see the first claim expand \(g\) into its first three orthonormal Legendre directions \(1,\ t=\sqrt{12}(y-1/2),\ z=\sqrt5(6y^2-6y+1)\), with coefficients \(a,b,c\) and perpendicular remainder. Put \(r=b-a/\sqrt3\). The corresponding three coefficients of \(p\) are
\[
       -6\sqrt3\,r/31,\qquad 18r/31,\qquad c-\sqrt{3/5}\,r/31,
\]
and its perpendicular remainder agrees with that of \(g\). The square of the last coefficient is at most \((101/100)c^2+101(3/5)r^2/31^2\). The first two squares add \(432 r^2/31^2\). Since \(r^2\le(4/3)(a^2+b^2)\), this proves (3). For the sup estimate, \(\|g\|_\infty\le3Q\le9L\), \(|m|\le L\), and \(|1-10y/3-y^2|\le10/3\) on the unit interval.

\subsubsection{The actual covariance of an atom and a density}\label{the-actual-covariance-of-an-atom-and-a-density}

Put \(P(x)=-D_1+\int_0^x p\) on \(0<x<1\). Then \(P(1)=0\) and \(\int_0^1P=0\) by the two zero moments of \(v\). Its zero extension has distributional derivative \(v\); in the open interval \(P'=p\). The sharp mixed-boundary Poincaré constant on \(P(1)=0,\int P=0\) is \(z_1^{-2}<1/20\), where \(z_1\in(\pi,3\pi/2)\) satisfies \(\tan z_1=z_1\). For completeness compactness gives a minimizer of \(\|P'\|^2/\|P\|^2\); the Euler equation is \(-P''=\lambda P+d\), with natural condition \(P'(0)=0\). The Dirichlet condition at one makes \(\lambda>0\). Solving both constraints gives \(\sin\sqrt\lambda=\sqrt\lambda\cos\sqrt\lambda\); the first positive solution is in that interval, and exceeds \(\sqrt{20}\) since \(3\pi/2-\sqrt{20}>1/\sqrt{20}\) and \(\cot x<1/x\) on \((0,\pi/2)\).

Use differentiation of the ramp covariance, \(A''=4|t|-4\delta_0\) on the interval of differences, to get
\[
 \iint A(x-y)dv(x)dv(y)=4\|P\|_2^2-4\iint |x-y|P(x)P(y)dxdy.
\]
Since \(P\) has zero mean, its primitive \(P_1\) vanishes at both endpoints, and a second integration by parts gives \(\iint |x-y| P(x)P(y)=-2\|P_1\|_2^2\). The usual Dirichlet inequality bounds \(\|P_1\|^2\le\|P\|^2/\pi^2\). All integrations also follow by extending the primitives by zero and differentiating in distributions. Consequently the ideal covariance is at most
\[
             \tfrac15(1+2/\pi^2)(101/100)L^2< (49/200)L^2 .             \tag{4}
\]
Here \(\pi^2>49/5\) suffices.

For the actual error the atomic self-term is \(D_1^2 E(0)=0\). Extend \(p\) by zero and set \(K_p=p*\widetilde p\); define the real even test \(q_p(t)=p(|t|)\mathbf1_{|t|\le1}\). Then
\[
              \iint E(x-y)dv(x)dv(y)=\int E K_p-D_1\int E q_p.
\]
The unspecialized estimate (3) of the \hyperref[pf-centered-ramp-fourier]{one-constraint proof (\S\ref*{pf-centered-ramp-fourier})} applies at this larger \(\Delta\). In particular its proof of the \(K_p\) estimate before its last numerical comparison gives
\[
       |\textstyle\int E K_p|\le (251/250)(4/3)(101/100)L^2\sqrt{6\Delta} .
\]
Indeed its linear cost coefficient divided by \(4\) is at least \((4/3)\|p\|^2\), greater than \(6\|p\|^2\sqrt{3\Delta/8}\). For \(q_p\), use \(Q_p\le13L\), \(\|\mathcal S^*q_p\|_2\le C_0(1+1/\sqrt2)\|p\|_2\). After multiplication by \(\|\psi\|_1\le251/250\), this is less than \((19/10)L\), using \(C_0<109/100\), \(1/\sqrt2<71/100\) and \(\sqrt{101/100}<101/100\). Since \((19/10)L>6Q_p\sqrt{3\Delta/8}\), the same slack maximization gives \(|\int E q_p|\le(19/10)L\sqrt{6\Delta}\). By (4),
\[
 \|\psi*v\|_2^2\le L^2\big[49/200+
       ((251/250)(4/3)(101/100)+(2/5)(19/10))\sqrt{6\Delta}\big]
                    <L^2/3 .                                           \tag{5}
\]
For this comparison the coefficient of the square root is less than \(53/25\), and \(\sqrt{18/12500}<19/500\).

\subsubsection{Applying the exact unit-interval cost identity}\label{applying-the-exact-unit-interval-cost-identity}

Let \(D\) denote the exterior slack, \(f\) the positive cover surplus including its atom at zero, and \(d\) the shoulder residual norm. On testing the exact reflection equation by \(\mu\), the residual costs at most \(4d\|\psi*v\|_2\); this remains valid for the atom by Fubini. The cover costs at most \(4\max(\|p\|_\infty,|D_1|) f\le52L f\), since its positive measure dominates Lebesgue measure plus \(\delta_0\). The exterior charges, including the actual integral of \(E=B\) beyond one, cost at most
\[
   \left(3\|q-4C\|_\infty+4|D_1|\right)D\le26L D.
\]
Here \(\|\mathcal M^*\mu\|_\infty\le\|q-4C\|_\infty/2+2|D_1|\) from the column integral and \(m_0(y)=2y\), and \(\|q-4C\|_\infty\le3L+4(1+4/15)L\). The identity \(2d^2+2f+D\le3\Delta/4\) therefore yields
\[
      |\textstyle\int qE|\le4L d/\sqrt3 +26L(3\Delta/4-2d^2)
                            \le L\sqrt{2\Delta}.                         \tag{6}
\]
Indeed the right side before maximization is increasing for \(d\le\sqrt{3\Delta/8}\), as \(104\sqrt{3\Delta/8}<4/\sqrt3\).

Now \(L\sqrt{2\Delta}\le L\sqrt{6/12500}\). All the \hyperref[pf-centered-ramp-fourier]{rational Fourier tests and the low-frequency phase proof (\S\ref*{pf-centered-ramp-fourier})} require precisely this budget and \(Q\le3L\), including the combined kernel of sup norm below \(1.216\) and \(L=47/100\). Thus the previously certified nonnegative test has \(\int\phi V\le-523336697/(5\cdot10^{11})\), as claimed. This proves (2) and (1) without new numerical optimization.

\subsection{The exact limiting value of the Fourier negative-mass tests}\label{pf-limit-fourier-negative-mass}

Let \(W\) be the mass-one even canonical ramp root, with \(g=\widehat W=\sqrt{\widehat A}>0\) on the real axis. Its negative mass is \(N=\int W_-=(\|W\|_1-1)/2\). For every real even integrable mass-one \(V\) with \(\epsilon=\|V*V-A\|_1\) small,
\[
               \int V_-\ge N-C\epsilon^{1/4}\sqrt{\log(1/\epsilon)}.   \tag{1}
\]
This requires neither a support bound nor a sign condition on \(V*V\). The infimum of limiting negative mass along complete normalized WT windows with \(\Delta\to0\) equals \textbf{exactly \(N\)}. Their admissible tables have no effect on this constant once the limiting cost is zero. The earlier \hyperref[pf-reflected-fourier]{joint rational certificate (\S\ref*{pf-reflected-fourier})} gives \(N\ge453754299/40000000000\), by putting \(V=W\), \(E=0\) into its chord and tangent inequality.

\subsubsection{Optimal tests on a Fourier grid}\label{optimal-tests-on-a-fourier-grid}

For period \(P\ge1\) and positive integer \(d\) let \(N_{P,d}\) be the supremum of \(-\int\phi W\) over all real even trigonometric polynomials of degree at most \(d\) on the grid \(2\pi\mathbb Z/P\) with \(0\le\phi\le1\). With \(W_P(t)=\sum_{l\in\mathbb Z}W(t+lP)\) on \([-P/2,P/2]\) and \(d\ge P\),
\[
  \lim_{d\to\infty} N_{P,d}=\int_{-P/2}^{P/2}(W_P)_-,\qquad
  0\le N-N_{P,d}\le C\big(P^{-3/2}e^{-\rho P/2}+P/\sqrt d\big).       \tag{2}
\]
The periodic sum exists in \(L^1\) and \(L^2\) on this interval by the ramp tail and the local square integrability of \(W\). Pairing a periodic test with \(W\) pairs it with this sum. The optimal value for unrestricted measurable tests in \([0,1]\) is attained by \(h=\mathbf1_{W_P<0}\). Convolve \(h\) on the period with the normalized Fejér kernel of degree \(d\). The resulting test \(\phi\) is even, of finite degree, with the same pointwise bounds. Its deficit from the measurable optimum is at most \(\|W_P-F_d*W_P\|_{L^1[-P/2,P/2]}\).

By Parseval and Cauchy--Schwarz that deficit is at most
\[
  \left(\sum_{k\in\mathbb Z}
       \min(1,|k|/(d+1))^2 |g(2\pi k/P)|^2\right)^{1/2}.
\]
Here the Fourier coefficient on the period is \(g(2\pi k/P)/P\), so the factors of \(P\) cancel. Since \(g(x)\le C/(1+|x|)\), the sums over \(|k|\le P\), \(P<|k|\le d\), and \(|k|>d\) are \(O(P^3/d^2)\), \(O(P^2/d)\), and \(O(P^2/d)\). Finally periodization can reduce the negative mass by at most \(\int_{|t|>P/2}|W(t)|dt=O(P^{-3/2}e^{-\rho P/2})\), by the triangle inequality and equality of masses. This proves (2). For each fixed \(P,d\), arbitrary real coefficient tests may be approximated by rational ones while retaining the two inequalities: mix with the constant \(1/2\) by an arbitrarily small positive weight and approximate the resulting finite coefficients inside its uniform margin. Thus permitting rational coefficients gives the same supremum.

\subsubsection{Stability under autocorrelation error}\label{stability-under-autocorrelation-error}

On the real axis \(|\widehat V^2-g^2|\le\epsilon\), and \(g(x)\ge c/(1+|x|)\) by the explicit ramp transform. Therefore on \(|x|\le c_0\epsilon^{-1/2}\), with fixed sufficiently small \(c_0\), continuity from \(\widehat V(0)=1\) selects the positive sign. Throughout this band \(|\widehat V-g|\le C\epsilon(1+|x|)\). A trigonometric polynomial of degree \(d\) and sup norm at most one has complex Fourier coefficient sum in absolute value at most \(\sqrt{2d+1}\), by Parseval on the normalized period. Applying any admissible test from (2) therefore gives
\[
 \int V_-\ge N_{P,d}-C\epsilon(1+2\pi d/P)\sqrt{2d+1},
                      \qquad 2\pi d/P\le c_0\epsilon^{-1/2}.           \tag{3}
\]
Take \(P=\log(1/\epsilon)/(2\rho)\) and \(d=\lfloor c_0 P\epsilon^{-1/2}/(2\pi)\rfloor\). For small \(\epsilon\), (2) and (3) give (1). The complete-cost stability estimate forces \(\epsilon\to0\) as \(\Delta\to0\). Conversely the \hyperref[pf-green-radius-1966]{complete sharp repair (\S\ref*{pf-green-radius-1966})} converges to \(W\) in \(L^1\), hence its negative mass tends to \(N\) while its admissible costs tend to zero. This proves the precise limiting floor. The quantitative error modulus is sharpened in \hyperref[pf-sharp-negative-mass-modulus]{the two-thirds theorem (\S\ref*{pf-sharp-negative-mass-modulus})}. The optimal test at a fixed positive cost remains open.

\subsection{The sign of the canonical factor at the unit translate}\label{pf-canonical-value-one}

For the ramp \(w(t)=2(1-t)\mathbf1_{[0,1]}(t)\), put \(F=\widehat w\), \(g=|F|\), and \(W=g^\vee\), with Fourier kernel \(e^{-it\xi}\). Then
\[
                 W(1)=W(-1)<-1/(64\pi).
\]
In particular the negative sign extends to an open neighborhood of both unit translates. We give the quadrature error bounds and the recorded directed-arithmetic certificate.

For \(x>0\), integration by parts yields
\[
 g(x)=\frac2{x^2}\sqrt{(x-\sin x)^2+(1-\cos x)^2},\qquad g(0)=1.
\]
The expression is positive on the real line. At positive \(x\) it differs from \(2/x\) by at most \(4/x^2\), using the reverse triangle inequality for the complex ramp transform. The cosine integral defining \(\pi W(1)\) converges. Its portion above \(X>0\) is bounded in absolute value by \(8/X\), since integration by parts bounds the tail of \(2\cos x/x\) by \(4/X\). The same decomposition shows that \(W\) is continuous away from zero.

We use the trapezoid rule on \([0,112]\) with step \(h=1/32\). Since \(g\le 1\), \(|g'|\le|F'|\le1/3\), it suffices to bound \(g''\). The differentiated norm gives \(|g''|\le |F''|+|F'|^2/g\), and \(|F''|\le1/6\). On \(0\le x\le4\), multiplying \(F(x)\) by \(e^{ix/3}\) and taking real parts bounds \(g(x)\ge1-x^2/36\ge5/9\), since the ramp variance is \(1/18\). On \(x\ge4\), \(g(x)\ge(2/x)(1-2/x)\ge1/x\), and integration by parts gives \(|F'(x)|\le1/x\) from the total variation one of \(t w(t)\). Hence \(|(g\cos)''|\le3\) everywhere. The sum of the elementary trapezoid error bounds is at most \(112h^2/4\).

The certificate program uses exact dyadic abscissae, rotating the sine and cosine by the degree-seven and degree-eight Taylor polynomials of the step. The Taylor remainders of these step values are bounded by \(h^9/9!\) and \(h^{10}/10!\). Each Horner polynomial contains at most twelve rounded operations on quantities of magnitude at most two. Their propagated absolute rounding errors are each below \(16\cdot2^{-52}\), since every nested error is multiplied by a factor at most one. Each rounded planar rotation uses a further two products and one addition per coordinate, and both computed coordinates have magnitude below \(1.001\), as checked at each step. Thus the Euclidean error per rotation against the exact orthogonal step is below \(2^{-44}\). Orthogonality bounds the accumulated error by \(3584\cdot2^{-44}<2^{-30}\), the pad used in the certificate. The code propagates all subsequent bounds outwards using adjacent binary64 values. For square roots it also verifies the inequalities after squaring the proposed endpoints with outward rounding.

The saved execution reports the trapezoid upper bound \texttt{-0x1.ea7f2a89a5fd6p-4}. Adding both errors gives the integral upper bound \texttt{-0x1.57b385944ed07p-6}, which is strictly below \(-1/64\). Division by \(\pi\) proves the assertion.

\subsection{A sharp two-thirds modulus for the negative mass of the even WT root}\label{pf-sharp-negative-mass-modulus}

Let \(A=w_**\widetilde w_*\) for the mass-one ramp \(w_*(t)=2(1-t)\mathbf1_{[0,1]}(t)\), \(W\) its real even canonical root with \(\widehat W=g=\sqrt{\widehat A}>0\), and \(N(f)=\int f_-\). For every real even integrable mass-one \(V\), with \(\epsilon=\|V*V-A\|_1\) sufficiently small,
\[
                         N(V)\ge N(W)-C\epsilon^{2/3}.                 \tag{1}
\]
The exponent is sharp even if \(V\) must be bounded and compactly supported, have exact energy \(4/3\) and nonnegative autocorrelation at every lag, and admit a complete WT table. For every small budget \(\epsilon>0\) there are such windows with \(\|V*V-A\|_1\le\epsilon\) and \(N(V)\le N(W)-c\epsilon^{2/3}\). Their optimized table excess is of order \(\epsilon\). \hyperref[pf-sharp-negative-mass-examples]{Sharp construction (\S\ref*{pf-sharp-negative-mass-examples})}

There is also a quantitative finite Fourier separator. In the notation of the \hyperref[pf-limit-fourier-negative-mass]{finite test problem (\S\ref*{pf-limit-fourier-negative-mass})}, for \(P\) sufficiently large and \(d\ge P\),
\[
               0\le N(W)-N_{P,d}\le
                   C\{P^{-3/2}e^{-\rho P/2}+(P/d)^2\}.                \tag{2}
\]
Degree \(O(\epsilon^{-1/3}\log(1/\epsilon))\) suffices to certify (1) uniformly for all input windows, using a single nonnegative test bounded by one at each budget. The Fourier coefficients may be taken rational with arbitrarily small extra error.

\subsubsection{Positive smoothing at the three singular locations}\label{positive-smoothing-at-the-three-singular-locations}

Use the convention \(\widehat f(\xi)=\int e^{-i\xi t}f(t)dt\). Choose a fixed even nonnegative Schwartz probability density \(K\) with \(C_c^\infty\) Fourier transform, obtained by squaring and normalizing the inverse transform of a nonzero real even smooth bump. Scale the original bump so that \(\operatorname{supp}\widehat K\subset[-1,1]\), and set \(K_M(t)=M K(Mt)\). The negative sign set of \(W\) is constant in neighborhoods of \(0,1,-1\). Here are proofs including the sign at the two finite singularities.

The explicit formula is \(g(\xi)=2|\xi|^{-1}|1-(1-e^{-i\xi})/(i\xi)|\). Take an even smooth high-frequency cutoff \(\chi\) which vanishes for \(|\xi|\le1\) and is one for \(|\xi|\ge4\). Its expansion is
\[
 g=2\chi/|\xi|-2\chi\sin\xi/(\xi|\xi|)+r,\quad
 |r|+|r'|=O((1+|\xi|)^{-3}).
\]
Indeed the modulus squared inside is \(1-2\sin\xi/\xi+2(1-\cos\xi)/\xi^2\); a first-order Taylor expansion, also differentiated, gives the assertion. The inverse transform of the first term is \(-(2/\pi)\log|t|+O(1)\) near zero, by integrating \(\cos(\xi t)/\xi\) from 1 to infinity with the substitution \(v=|t|\xi\). The other two terms are integrable in frequency. Thus \(W>0\) near zero and is continuous away from zero. At the other two points \(W(1)=W(-1)<-1/(64\pi)\). \hyperref[pf-canonical-value-one]{Directed certificate and error bounds (\S\ref*{pf-canonical-value-one})}

It follows that \(W\) is a sum of three integrable functions supported in small neighborhoods of these three points and a function \(R\in W^{2,1}(\mathbb R)\). For the first term in the expansion, its inverse and its derivatives of orders up to two decrease faster than any inverse power off a neighborhood of zero, by repeated integration by parts of a smooth order-minus-one symbol. For the second term, the sine translates the inverse of the smooth order-minus-two symbol \(\chi/(\xi|\xi|)\) to \(1,-1\); the same integration by parts works off those two neighborhoods. This argument can be obtained with smooth dyadic cutoffs before summing, including after differentiating twice. Finally \(r\) and \(\xi^2r\), together with their first frequency derivatives, belong to \(L^2\); weighted Cauchy--Schwarz puts both inverse transforms in \(L^1\), and the first spatial derivative is treated identically. Smooth spatial cutoffs split off the three singular functions inside the constant-sign neighborhoods, with a positive gap to their boundaries.

For \(R\), evenness and the finite second moment give \(\|K_M*R-R\|_1\le C M^{-2}\|R''\|_1\) by the integral form of a second difference. For any test \(h\in[0,1]\) constant on the three neighborhoods, integration against each singular piece \(S\) costs \(O_L(M^{-L})\|S\|_1\) for arbitrary fixed \(L\), since \(K_M*h-h\) samples only the Schwartz tail on its support. Consequently
\[
                    \left|\int h(K_M*W-W)\right|\le C M^{-2}.          \tag{3}
\]
This applies to \(h=\mathbf1_{W<0}\), and to its even periodic extension \(h_P\) from \([-P/2,P/2]\) for all sufficiently large \(P\). The bounded trigonometric polynomial \(K_M*h_P\) has degree at most \(MP/(2\pi)\), with values in \([0,1]\). Pairing \(h_P\) itself with \(W\) loses at most \(2\int_{|t|>P/2}|W|\) compared with the true negative mass. This and (3) prove (2), using the \hyperref[pf-exterior-cut-interpolation]{canonical tail (\S\ref*{pf-exterior-cut-interpolation})} and taking \(M=2\pi d/P\). A small mixture with \(1/2\) before rational approximation preserves both pointwise constraints.

\subsubsection{\texorpdfstring{Recovering the smoothed square root in \(L^1\)}{Recovering the smoothed square root in L\^{}1}}\label{recovering-the-smoothed-square-root-in-l1}

Put \(E=V*V-A\). For \(M\ge1\), \(\epsilon M^2\le c_0\) with a sufficiently small absolute \(c_0\), one has
\[
                          \|K_M*(V-W)\|_1\le C M\epsilon .              \tag{4}
\]
The explicit ramp implies \(g\asymp(1+|\xi|)^{-1}\), \(|g'|\le C(1+|\xi|)^{-2}\). For a real even smooth cutoff \(\psi=1\) on \([-1,1]\), supported in \([-2,2]\), the inverse transform of \(\psi(\xi/M)/g(\xi)^p\) has \(L^1\) norm \(O(M^p)\) for \(p=1,2\). Indeed the rescaled symbol \(M^{-p}\psi(s)g(Ms)^{-p}\) and its first derivative have uniformly bounded \(L^2\) norms. The asserted \(L^1\) bound follows by Cauchy--Schwarz with the integrable weight \((1+t^2)^{-1}\). The same holds using \(\widehat K\) in place of \(\psi\).

Set \(\widehat h=\psi(\xi/M)\widehat E/g^2\), so \(\|h\|_1\le C M^2\epsilon<1/2\) by shrinking \(c_0\). In the convolution algebra of finite measures the Taylor series of \((1+\sqrt{1+z})^{-1}\) at zero applied to \(h\) converges in total variation with uniformly bounded norm. On \([-M,M]\), \(\widehat V^2=g^2+\widehat E>0\); by continuity, reality and \(\widehat V(0)=1\), the positive square root is selected. Thus the transform of \(K_M*(V-W)\) is the product of \(\widehat K(\xi/M)/g\), \(\widehat E\), and the transform of this bounded-norm measure. Young's inequality proves (4).

For \(M=\epsilon^{-1/3}\) the smallness condition holds. Pair (3) and (4) with \(h_P\), taking \(P=2\rho^{-1}\log(1/\epsilon)\), and use \(N(V)\ge-\int V(K_M*h_P)\). This proves (1) with a finite admissible Fourier test. The inequality concerns the \(L^1\) autocorrelation error. It does not require an \(L^\infty\) error of comparable size.

\subsection{Complete witnesses attaining the two-thirds negative-mass loss}\label{pf-sharp-negative-mass-examples}

Use the Fourier convention \(\widehat f(\xi)=\int e^{-it\xi}f(t)\,dt\). Let \(A\) be the one-sided ramp autocorrelation, \(W=(\sqrt{\widehat A})^\vee\) its real even mass-one factor, and \(N(f)=\int f_-\). There are constants \(c,C>0\) such that for every sufficiently small \(e>0\) there is a bounded compact real even mass-one window \(V\) of exact energy \(4/3\), with everywhere nonnegative square and a deterministic symmetric compact table satisfying both covers, for which
\[
\begin{gathered}
c e\le\|V*V-A\|_1\le e,\qquad
 c e^{2/3}\le N(W)-N(V)\le C e^{2/3},\\
c e\le\inf_{\text{covering tables}}\Delta\le\Delta_{\rm constructed}\le C e .
\end{gathered}
\]
The sup-norm error is of order \(e^{2/3}\). These are statements for a prescribed error budget, with radius allowed to depend on that budget. The proof first identifies a smooth nonnegative autocorrelation perturbation of integral size \(\lambda^3\), and then realizes it to smaller error by complete finite witnesses. Choosing \(\lambda\) a sufficiently small fixed multiple of \(e^{1/3}\) gives the statement for every budget.

\subsubsection{A transversal tail zero}\label{a-transversal-tail-zero}

The unsmoothed \hyperref[pf-exterior-cut-interpolation]{first-cut representation (\S\ref*{pf-exterior-cut-interpolation})} gives the value asymptotic for \(W\). To justify differentiation, take a strip of height \(b>\rho\) below the next pair of zeros, and \(c>b\). Subtract from \(g(z)\)
\[
 \frac{2}{\sqrt{z^2+c^2}}-\frac{2z\sin z}{(z^2+c^2)^{3/2}} .
\]
Expanding the exact ramp transform at both infinities gives a remainder \(O((1+|\Re z|)^{-3})\) on the horizontal strip away from its two finite cuts. Multiplication by \(iz\) now preserves integrability of the upper contour. The first subtracted transform has inverse proportional to \(K_0(c|t|)\); the second is a multiple of the frequency derivative of \((z^2+c^2)^{-1/2}\) times \(\sin z\). Its inverse is a linear combination of translates of \(tK_0(c|t|)\). On \(t>2\) both inverses and their derivatives decay at any exponential rate less than \(c\), as follows directly by differentiating the heat-kernel integral for \(K_0\). Thus the two cut amplitudes may be differentiated with their factor \(i(\pm y+i\rho+is)\), \(s\) the height along the cut. Watson's bound for the analytic cut density gives
\[
 e^{\rho t}t^{3/2}W(t)=2\Re(Ce^{iyt})+O(1/t),\quad
 (e^{\rho t}t^{3/2}W(t))'=2\Re(iyCe^{iyt})+O(1/t),\qquad C\ne0 .
\]
Small fixed neighborhoods of the transversal cosine zeros have opposite endpoint signs and derivative of fixed sign for large \(t\). This supplies arbitrarily large simple zeros \(a>2\) of the actual canonical root.

\subsubsection{The localized half derivative and its sign}\label{the-localized-half-derivative-and-its-sign}

Fix one such \(a\), \(w=W'(a)\ne0\), and a nonzero \(\phi\ge0\) smooth with compact support in \(\{s:ws<0\}\). Take \(\eta\ge0\) smooth even, of mass one, supported in a compact subset of \((-1,1)\) away from zero. With \(m=\int\phi\), use the exterior bump \(\tau\lambda^2\phi((t-a)/\lambda)\) and its reflection, and subtract \(2\tau\lambda^3m\eta\). Denote the sum by \(E\), and \(h=\widehat E\). Thus \(\int E=E(0)=0,\ \|E\|_1=4\tau m\lambda^3\). On the physical axis \(B=A+E\ge0\) for small \(\lambda\), by disjoint supports and positivity of \(A\) on the compensator.

For every fixed integer \(M\), \(|h|+|h'|\le C_M\tau\lambda^3(1+\lambda|\xi|)^{-M}\). Near zero, evenness and zero mass give \(h=O(\tau\lambda^3\xi^2)\). The ramp has \(g\asymp(1+|\xi|)^{-1},\ |g'|\le C(1+|\xi|)^{-2}\). Consequently \(q=h/g^2=O(\tau\lambda)\) uniformly and \(\widehat B>0\). Taylor expansion with derivative yields
\[
 \left\|\sqrt{g^2+h}-g-\frac h{2g}\right\|_{H^1(d\xi)}
                       =O(\tau^2\lambda^{5/2}).
\]
Indeed the function and its frequency derivative are bounded by \(C_M\tau^2\lambda^6(1+|\xi|)^3(1+\lambda|\xi|)^{-M}\). The multiplier \(1/(2g)-|\xi|/4\) and its weak derivative are both bounded, by the explicit ramp formula including its smooth positive value at zero. Its product with \(h\) has \(H^1\) norm \(O(\tau\lambda^{5/2})\). Weighted Cauchy--Schwarz after Plancherel maps these two frequency bounds to physical \(L^1\). The smooth compensator contributes \(O(\tau\lambda^3)\) in \(L^1\) after applying \(|D|\). Therefore \(W_B-W\) equals the two reflected copies of \((\tau\lambda/4)(|D|\phi)((t-a)/\lambda)\), up to \(o(\lambda^2)\) in \(L^1\) for fixed \(\tau\).

Put \(L=|D|\phi,\ H_-=\{s:ws<0\}\). The singular integral convention here gives exactly
\[
        \int_{H_-} L(s)\,ds=\frac1\pi\int_{H_-}\frac{\phi(s)}{|s|}\,ds>0.
\]
Indeed \(L\) has integral zero, and on the other half-line it equals \(-\pi^{-1}\int\phi(v)/(s-v)^2\,dv\). This also yields its integrable \(O((1+|s|)^{-2})\) tail. At fixed \(\tau\), localizing the two dilates to disjoint neighborhoods of \(a,-a\) loses \(o(\lambda^2)\) by that tail. Changing variables and using the one-Lipschitz negative part,
\[
 \frac{N(W_B)-N(W)}{\lambda^2}\ \longrightarrow\
       2\int_{\mathbb R}\big[(ws+\tau L(s)/4)_--(ws)_-\big]\,ds .
\]
The integrand is dominated by \(\tau|L|/4\); the single point \(s=0\) has zero measure. The derivative of this limit at \(\tau=0+\) is \(-\frac12\int_{H_-}L<0\). Thus a sufficiently small \textbf{fixed} \(\tau>0\) gives the strict gain of order \(\lambda^2\), including the local movement of the zero.

\subsubsection{Spectral cost and complete finite recovery}\label{spectral-cost-and-complete-finite-recovery}

For each fixed \(\lambda\), the compact smooth \(E\) yields the same zero-free narrow strip and exponential canonical convolution factors as in the \hyperref[pf-exact-interior-cost]{exact interior cost proof (\S\ref*{pf-exact-interior-cost})}. Use the causal-factor shoulder \(P_B=W_B*(K*p)/2\), with \(p\) specified below. It has exact cover one on the positive half-line. Its squared residual contributes the spectral cost
\[
 {\cal S}(B)=\frac{4}{3\pi}\int[q-\log(1+q)]\,\frac{d\xi}{\xi^2}
             =\frac16\,\tau^2\lambda^3\|\phi'\|_2^2+o(\lambda^3).
\]
For the expansion, \(q-\log(1+q)=(1/2+O(\tau\lambda))q^2\). The part \(|\xi|\le1\) is \(O(\tau^2\lambda^6)\) by the quadratic zero of \(h\). On \(|\xi|\ge1\),
\[
 \frac{1}{\xi^2g^4}=\frac{\xi^2}{16}+O(1+|\xi|).
\]
The integrated error against \(|h|^2\) is \(O(\tau^2\lambda^4)\). The leading term is \(\|E'\|_2^2/12\) by Plancherel, and the disjoint dilates give \(\|E'\|_2^2=2\tau^2\lambda^3\|\phi'\|_2^2+O(\tau^2\lambda^6)\).

The exterior slack survives this limiting recovery. With the original renewal measure \(K\),
\[
 D_B=\int_1^\infty B(t)K([0,t-1])\,dt
       =\tau\lambda^3 m K([0,a-1])+o(\lambda^3)>0 .
\]
The distribution function is continuous at \(a-1>0\), since \(K\)'s only atom is at zero. The \hyperref[pf-quadratic-cost]{compact window and two-cover construction (\S\ref*{pf-quadratic-cost})} at fixed \(B\) requires exponential tails of \(W_B\), its nonnegative square, and the positive real Laplace minimum. The latter follows from \((\int W_Be^{st})^2=\int B\cosh(st)\ge1\) and continuity from zero. To fill the finite cover deficit one uses \(\int_{-1}^1 J*J>1/2\), valid since \(\int_{-1}^1 B=1-2\tau m\lambda^3>1/2\) and the compact approximants converge in \(L^1\). The exact energy dilation and the placement of both reflected shoulders are unchanged in that construction. The weighted \(L^1\) error between its autocorrelation \(C_r\) and \(B\) tends to zero, so \(D_{C_r}\to D_B\). The window converges to \(W_B\) in \(L^1\), also after the energy dilation by its strong continuity. Taking sufficiently large radii at each fixed \(\lambda\) transfers both negative mass and cost, with errors \(o(\lambda^2)\), \(o(\lambda^3)\) respectively. This argument asserts no uniform bound on those radii. The construction gives limiting cost \({\cal S}(B)+4D_B/3\) at that specified target.

This last cost is also optimal for sufficiently small fixed \(\tau\), uniformly for small \(\lambda\). In fact \(\|q\|_{L^1(d\xi)}=O(\tau)\) and \(\|q\|_{H^1(d\xi)}=O(\tau\sqrt\lambda)\) by the bounds on \(h,h'\). The same bounds hold for \(\log(1+q)\). Its inverse transform \(\ell\) therefore has \(L^\infty=O(\tau)\), \(L^1=O(\tau\sqrt\lambda)\). For the causal convolution exponential \(p=\exp_*(-\ell_+)=\delta_0+k\), Young's inequality gives the same bounds on \(k\) in physical space. Thus the density of \(\mu=K*p\) on the positive half-line is at least \(1-\|k\|_\infty-e\|k\|_1>0\) for fixed small \(\tau\), and its atom is one. Use the exact-cost square-completion lower bound, which retains \(4D_{C_r}/3\). Its affine pairing converges under ordinary \(L^1\) convergence to \(B\); positivity gives \(\liminf D_{C_r}\ge D_B\) by truncating the weight. This proves equality at the fixed target. This sharpened lower bound is optional for the two-sided order, which already follows from \(D_B>0\) and finite recovery.


\begin{thebibliography}{10}
\bibitem{cot} D. Carter, K. O'Bryant and T. Tao, \emph{On the diameter and distribution of Sidon sets}, 2026. \href{https://arxiv.org/abs/2610.36207v1}{arXiv:2610.36207v1}.
\bibitem{aw} J. Akwei and A. Williams, \emph{The sharp WT-triple bound: stability and witness width}, v05, 17 November 2026, main paper and verification supplement. \href{https://doi.org/10.5281/zenodo.24326518}{doi:10.5281/zenodo.24326518}.
\bibitem{akwei-limit} J. Akwei, \emph{The limit of vector-valued smoothing for Sidon sets is \(2\sqrt2/3\)}, 2026. \href{https://github.com/johnakwei/Science/blob/15609b5ab23a9b5abb4e37684ce5071c7fadb6e5/The_limit_of_vector-valued_smoothing_for_Sidon_sets.pdf}{Author's pinned manuscript}.
\bibitem{akwei-box} J. Akwei, \emph{A data science analysis of Erd\H{o}s Problem 30}, V6, Appendix D, 2026. \href{https://github.com/johnakwei/Science/blob/52efac91b75322a03c5cc779a15220f56d5fa01a/A_Data_Science_Analysis_of_Erdos_Problem_30_V6.pdf}{Author's pinned manuscript}.
\bibitem{chen} H. Chen, \emph{An explicit second-order bound for Sidon sets and the limit of the fixed-kernel energy method}, v3, 2026. \href{https://doi.org/10.5281/zenodo.23273526}{doi:10.5281/zenodo.23273526}.
\bibitem{egr} W. Ehm, T. Gneiting and D. Richards, \emph{Convolution roots of radial positive definite functions with compact support}, Trans. Amer. Math. Soc. \textbf{356} (2004), 4655--4685, Theorem 2.1 and \S3.5. \href{https://doi.org/10.1090/S0002-9947-04-03502-0}{doi:10.1090/S0002-9947-04-03502-0}.
\bibitem{even} C. Fang, \emph{Deterministic symmetric approximation of Sidon window--table witnesses}, 2026. \href{https://doi.org/10.5281/zenodo.24644408}{doi:10.5281/zenodo.24644408}.
\bibitem{exchange} J. Akwei and C. Fang, public correspondence concerning the width-seven WT witness, the independent checker and the ramp zero, 29--30 November 2026. \href{https://github.com/FromAriel/mathis-sidon-frontier/issues/1}{FromAriel/mathis-sidon-frontier, issue 1}.
\bibitem{akwei6} J. Akwei, exact symmetric certificate, \(L=6,\ m=1024\), 2026. \href{https://doi.org/10.5281/zenodo.24138215}{doi:10.5281/zenodo.24138215}.
\bibitem{varlamov} A. Varlamov, \emph{An independent certificate for \(C_{5a}\le0.9428095\) in the Hou--Zhao framework}, 2026. \href{https://github.com/ArseniyVarlamov/sidon-c5a-certificate}{Author's certificate and exact checker}.
\end{thebibliography}
\end{document}